\documentclass[10pt,letterpaper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=0.9in,headheight=14pt]{geometry}
\usepackage{mathtools,amssymb,amscd,mathrsfs,booktabs,enumitem,needspace}
\usepackage{xcolor,xurl}
\usepackage[pagebackref,colorlinks=true,linkcolor=magenta!75!black,citecolor=violet,
  urlcolor=blue!65!black,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Hecke-Compatible Families Soergel Duality for Real Groups},
  pdfauthor={Minghua Dou and Jiawei Yang}}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.2em}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\newcommand{\Acal}{\mathcal A}
\newcommand{\Bcal}{\mathcal B}
\newcommand{\Dcal}{\mathcal D}

\newcommand{\Hcal}{\mathcal H}

\newcommand{\Lcal}{\mathcal L}
\newcommand{\Ncal}{\mathcal N}
\newcommand{\OO}{\mathcal O}

\newcommand{\Tcal}{\mathcal T}

\newcommand{\one}{\mathbf 1}
\newcommand{\mi}{\mathfrak m}
\newcommand{\pp}{\mathfrak p}
\newcommand{\per}{\mathrm{per}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\LL}{\mathbf L}
\newcommand{\RR}{\mathbf R}
\newcommand{\bG}{\mathbb G}
\newcommand{\bP}{\mathbb P}
\newcommand{\bA}{\mathbb A}

\DeclareMathOperator{\Shv}{Shv}
\DeclareMathOperator{\Coh}{Coh}
\DeclareMathOperator{\Ind}{Ind}

\DeclareMathOperator{\Perf}{Perf}
\DeclareMathOperator{\Mod}{Mod}
\DeclareMathOperator{\RHom}{RHom}
\DeclareMathOperator{\REnd}{REnd}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Ext}{Ext}

\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\HH}{HH}

\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\Lie}{Lie}

\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\rk}{rk}

\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\cone}{cone}
\DeclareMathOperator{\DR}{DR}
\DeclareMathOperator{\Pro}{Pro}
\newcommand{\cpl}{\mathsf{c}}

\DeclareMathOperator{\fib}{fib}

\DeclareMathOperator{\pos}{pos}
\DeclareMathOperator{\Frac}{Frac}
\DeclareMathOperator*{\colim}{colim}

\newcommand{\dten}{\otimes^{\mathbf L}}
\newcommand{\dprod}{\times^{\mathbf R}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\mydoi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\title[Families Soergel duality for real groups]
  {Hecke-Compatible Families Soergel Duality for Real Groups}
\author[Minghua Dou]{Minghua Dou}
\thanks{Minghua Dou, \href{mailto:minghua.dou@outlook.com}{\nolinkurl{minghua.dou@outlook.com}}}
\author[Jiawei Yang]{Jiawei Yang}
\thanks{Jiawei Yang, \href{mailto:yangjw@stu.xmu.edu.cn}{\nolinkurl{yangjw@stu.xmu.edu.cn}}}
\date{December 14, 2026}
\begin{document}
\begin{abstract}
For a connected quasi-split real reductive group we compare sheaves on enhanced real
flags, summed over all pure inner forms, with periodic equivariant coherent sheaves on
the derived stack of Langlands parameters. The equivalence is linear over the dual
Cartan and intertwines finite Hecke convolution. We determine composition at the root
divisors and use completion at central characters to compare the higher operations.
Derived specialization at a point of the Cartan imposes a nilpotence condition on
the geometric fiber. We express this condition using vertical Euler operators,
determine their joint eigenvalues and characterize when specialization gives
the entire fiber.
\end{abstract}

\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}\label{sec:intro}

The real local Langlands correspondence assigns a finite packet of representations
to a Langlands parameter. Which representation in the packet should one follow when
the parameter varies? Even the choice of a real group on which to realize the
representations intervenes in this question. In the categorical formulation one
keeps the different real groups together. The objects that vary are sheaves, and
one asks for a correspondence that also identifies the maps between these objects.

There are two reasons why flags enter this problem. On the representation side,
the construction of an irreducible admissible representation as the unique
irreducible quotient of a standard representation starts with a representation of a
real Levi subgroup and a character of its split center \cite{Lan89}. A choice of
positive chamber enters the construction. In localization on the complex flag
variety, the choice of a lift of an infinitesimal character from the Weyl quotient
plays a related role. On the parameter side, a choice of Borel containing the
boundary monodromy records such a lift of the conjugacy invariant. At a regular
semisimple value there are finitely many choices. At a singular value a family of
flags can lie over a single element. The maps induced by forgetting and then
choosing a flag carry information precisely at these values.

Adams, Barbasch and Vogan \cite{ABV92} used equivariant sheaves on geometric
parameter spaces to study irreducible characters and their multiplicities.
Soergel \cite{Soe01} proposed a Koszul duality that relates blocks of
representations to equivariant sheaves on the dual side. For quasi-split groups
Bezrukavnikov and Vilonen \cite{BV21} established a block form of this duality
at regular integral infinitesimal character. In a geometric approach, Ionov
and Yun \cite[Theorems~1.7 and~1.9, \S10]{IY25} constructed free-monodromic
tilting sheaves on real flag varieties and used a real version of Soergel's
functor. These constructions give particular importance to the algebra of maps
between tilting objects.

To vary the character one can retain the torus bundle over the flag variety.
A local system along the fibers then carries an action of the group algebra of
the cocharacter lattice. This is the coordinate ring of the dual torus. On the
other side Ben-Zvi and Nadler \cite[Theorem~4.12 and Corollary~4.13]{BN13}
identified the geometry at a fixed monodromy in terms of loops on symmetric
flag quotients. Rotation of these loops is essential. The passage from
equivariant coherent sheaves on loops to differential operators uses the
class of rotation in degree two \cite{BN12,Ch23}. After inverting this
class one can ask for a single comparison with variable monodromy.
Ben-Zvi, Chen, Helm and Nadler formulated this question in
\cite[\S4.5, Conjecture~4.5]{BCHN25}. We treat all pure inner forms simultaneously.
The construction also identifies the finite Hecke action, including the maps
comparing different factorizations of a convolution.

A difficulty appears as soon as one tries to use regular parameters to construct
this comparison. A minimal real parabolic of an inner form can have a nonabelian
compact derived Levi. The monodromy of its closed flag orbit then lies entirely on
root divisors. On the other hand, the orbit carries its own torus of parameters.
We will work over this smaller torus, distinguish the translates of the orbit
at its generic point and determine how the maps between them extend across its
divisors. This is where the geometry of real flags enters the proof.

\subsection{The comparison}

Let $H_0$ be a connected quasi-split reductive group over $\R$, let $H$ be its
complexification, and let $G$ be the complex Langlands dual group. Choose a real
Borel $B_H=T_HN_H$ and a dual Borel pair $(B,T)$. Write $\Gamma=\operatorname{Gal}
(\C/\R)$ and let $\theta$ denote the pinned Galois action on $G$. A pure inner
label is a class $\xi\in\Theta=H^1(\R,H_0)$. For a cocycle $z$ representing $\xi$,
the real points of the twist $H_\xi$ are the fixed points of
$h\mapsto z\bar h z^{-1}$, where the bar denotes the real structure of $H_0$.
We retain the label even when two of these groups are isomorphic.

All categories are over $\C$. We use complexes with cohomological
grading, so $H^j(D[k])=H^{j+k}(D)$. On the real side we take sheaves
in the classical topology, with descent on a smooth presentation, and
allow arbitrary complexes as stalks. Let $\Shv_{\Ncal}$ denote sheaves
with nilpotent singular support. For the real quotient
$H_\xi(\R)\backslash H/N_H$ this amounts to weak constructibility along the
right Cartan over each real flag orbit. Let $\Gamma$ act on
$N_H\backslash H/N_H$, presented as the quotient of $(H/N_H)^2$ by the diagonal
$H$, by conjugating and interchanging the two flags. The superscript $\Gamma$
on this stack means homotopy fixed points. In particular, a fixed point
includes a descent datum on the torsor, which accounts for the sum over $\Theta$.

We take the positive roots of $G$ to be the coroots of the positive
roots of $H$ and take $B$ to contain their root subgroups. In
Section~\ref{sec:even-kernels} we specify the change from the negative
Borel used for the affine equivalence. For the geometric dual extension
write $\tau$ for a pinned odd lift, so
$\tau g\tau^{-1}=\theta(g)$ and $\tau^2=(2\rho_G^\vee)(-1)$, where
$2\rho_G^\vee$ is the sum of the positive coroots of $G$. With
$r_G=(2\rho_G^\vee)(i)$, the lift $a_1=r_G^{-1}\tau$ has square one.
Let $\eta=\Ad(a_1)|_G$. For $a=g a_1$ one has $a^2=g\eta(g)$.
Thus the two presentations of the parameter stack are
\begin{equation}\label{eq:intro-stack}
 \Lcal_\eta=[G\tau/G]\dprod_{[G/G]}[B/B]
   =\big[\{(a,F):a\in G\tau,\ F\in\Bcal_G,\ a^2\in F\}/G\big],
\end{equation}
where $\Bcal_G$ is the flag variety of $G$ and the incidence is derived.
The arrows in the fiber product are the square and the Grothendieck--Springer
map. Changing from $a_1$ to the pinned lift changes the square formula to
$(g\tau)^2=g\theta(g)r_G^2$. The distinction matters for the signs in the
proof. The marked parameter is the image of $a^2$ in the Cartan of $F$.

The square has a topological interpretation. A local system on a M\"obius
strip with the prescribed component on its core has an odd holonomy $a$.
The oriented boundary goes around the core twice. A flat Borel reduction
on that boundary is just the flag in \eqref{eq:intro-stack}. The circle
rotating the boundary has closing gauge $a^2$. Let $u$ be its positive
class in degree two and let $P=\C[u,u^{-1}]$. For a presentable stable
category $\Dcal$ write $\Dcal_\per=\Dcal\otimes_\C\Mod(P)$. On the
spectral side we use the Tate construction of
\cite[Definitions~A.7--A.8]{BCHN25}. Equivalently one takes circle
invariants on bounded coherent objects, inverts $u$ there, and then takes
the ind-completion.

Let $R=\OO(T)=\C[X_*(T_H)]$ and $Z=R^W$, where $W$ is the Weyl group.
The two $R$-actions to be compared come from right monodromy of the
enhanced flag and from the map $p:\Lcal_\eta\to T$ given by the marked
square. Let $\Hcal$ be the finite universal monodromic Hecke category,
with convolution of kernels on pairs of enhanced flags. Its spectral
kernel stack is
$\mathfrak Z=[B/B]\dprod_{[G/G]}[B/B]$ with the two flags ordered
as output and input. For either spectral stack $V$ write
\[
 \Tcal(V)=\Ind\left(\Coh(V)^{S^1}
                  \otimes_{\Perf(\C[u])}\Perf(P)\right).
\]
In particular $\Tcal(\mathfrak Z)$ acts on
$\Tcal(\Lcal_\eta)$ by matching its input flag with the marked flag,
retaining the odd element and forgetting the intervening flag.

\begin{theorem}\label{thm:intro}
For every connected quasi-split reductive group $H_0$ over $\R$, with the
geometric dual extension specified above, there are a $P$-linear
monoidal equivalence $\Phi_G:\Hcal_\per\simeq\Tcal(\mathfrak Z)$
and $R\otimes P$-linear equivalences of presentable stable categories
\begin{equation}\label{eq:intro-comparison}
\begin{aligned}
 \Shv_{\Ncal}\big((N_H\backslash H/N_H)^\Gamma\big)_\per
  &\simeq \bigoplus_{\xi\in\Theta}
       \Shv_{\Ncal}\big(H_\xi(\R)\backslash H/N_H\big)_\per \\
  &\simeq \Tcal(\Lcal_\eta).
\end{aligned}
\end{equation}
Writing $F$ for the second equivalence, we have natural equivalences
\[
 F(K\star M)\simeq\Phi_G(K)\star F(M)
 \qquad(K\in\Hcal_\per,\ M\in\textstyle\bigoplus_{\xi\in\Theta}
        \Shv_{\Ncal}(H_\xi(\R)\backslash H/N_H)_\per)
\]
compatible with all substitutions, the unit and adjunctions.
For each $\xi$ the second equivalence takes the regular object of the
closed enhanced real orbit to the spectral object induced from the compact
derived Levi of a minimal real parabolic, as in \eqref{eq:parabolic-seed}.
It identifies the two marked endomorphism rings of these objects.
\end{theorem}

We prove this statement in Theorem~\ref{thm:final}. For $H_0$ of adjoint type
this is the equivalence asked for in \cite[Conjecture~4.5]{BCHN25}, with the
convention of \cite[\S4.2]{BCHN25}. The statement for other isogeny types
specifies the extension as part of the data. There is no regularity assumption
on the boundary value. The comparison of \cite[Conjecture~4.5]{BCHN25} leaves the
Hecke compatibility aside. Here we choose the two functors together,
including their compatibility on maps of kernels. In particular the
endomorphisms of the unit act by the specified monodromy even on
the singular locus.

\subsection{Two categories at one parameter}

Fixing a parameter can mean either imposing a scalar on all morphisms of the
family or imposing an equation on the space on which the sheaves live.
The circle action makes the difference visible. A line on which the closing
turn acts by a nonconstant character may acquire an equivariant structure
after the equation is imposed.

For a derived commutative $R$-algebra $S$, extending either category
along $R\otimes P\to S\otimes P$ gives equivalent categories over $S$. We denote this extension by
a subscript $S$ and write $\C_t$ for the residue field at $t\in T$.
Theorem~\ref{thm:base-change} gives the comparisons on formal
neighborhoods as well. To describe the fiber one needs one more
operation. Let $V_t=\Lcal_\eta\dprod_T\{t\}$ and $j_t:V_t\to\Lcal_\eta$.
The first two degrees of the algebra of $\{t\}\dprod_T\{t\}$ give
a connecting map
$\C_t\to(\mathfrak n_t/\mathfrak n_t^2)[2]$, where $\mathfrak n_t$
is the ideal of $t$. Pairing it with $v\in T_tT$ and letting it
act by the two projections of $V_t\dprod_{\Lcal_\eta}V_t$ gives
$\chi_v:\id\to\id[2]$ on $\Tcal(V_t)$. Let $d_v=u^{-1}\chi_v$.

\begin{theorem}\label{thm:intro-fiber}
Under the hypotheses of Theorem~\ref{thm:intro}, for every $t\in T$
the functor induced by pullback identifies the fiber with the full
subcategory
\[
  \Tcal(\Lcal_\eta)_{\C_t}\ \simeq\
    \{E\in\Tcal(V_t):E[d_v^{-1}]=0\ \text{for all }v\in T_tT\}.
\]
Here inverting an operator means taking its telescope. It suffices
to test the vectors of any basis, and the successive fibers of the
basis operators on $E$ compute $j_t^*j_{t*}E$.

If $V_t$ is nonempty, this subcategory is the whole of
$\Tcal(V_t)$ exactly when $\langle t\rangle$ is Zariski dense in
$T$. The characters $\lambda\in X^*(T)$ with $\lambda(t)=1$ give
pairwise orthogonal copies of the specialized category in $\Tcal(V_t)$
by tensoring with the corresponding lines of the marked flag.
\end{theorem}

Lemma~\ref{lem:fiber-operators} and Theorem~\ref{thm:fiber-support}
give the operator test, including a cofinal sequence of thickenings.
Theorem~\ref{thm:whole-fiber} proves the density criterion. The reason
for the extra copies is visible on $T\times BT$. On the weight
$\lambda$ line the turn at $h$ is the scalar $\lambda(h)$. Fixing
$h=t$ can make this scalar identically one even when it varies
nontrivially in every neighborhood of $t$. For a split torus of rank one at $t=1$, the
support operator vanishes on the weight-zero lines and acts invertibly
on the others, as Proposition~\ref{prop:extra-weights} shows.

There can also be continuous families of extra objects. A frame
of the flag varies in a torus bundle over each symmetric flag quotient.
Theorem~\ref{thm:framed-fiber} describes the geometric fiber by
weakly torus-equivariant differential modules on these bundles,
with the trivial character of the closing turn. In this description
specialization is characterized by generalized eigenvalue zero for the
vertical Euler operators. We compare the two support conditions without
choosing an identification of the individual operators. For $z\in W$ with $z\theta(z)=1$
let $\mathfrak a_z$ be the Lie algebra of $T^{z\theta}$.
Theorem~\ref{thm:all-euler} computes the set of simultaneous
eigenvalues as
\[
       \bigcup_{\substack{z\theta(z)=1\\ t\in (T^{z\theta})^\circ}}
       \ \bigcup_{\substack{\lambda\in X^*(T)\\ \lambda(t)=1}}
                  (d\lambda+\mathfrak a_z^\perp).
\]
The annihilator measures the directions in which the stabilizer
of a flag cannot change its frame.

\subsection{From a single translate to an endomorphism algebra}

The monoidal equivalence of Dhillon and Taylor
\cite[Theorem~1.1]{DT26} relates the affine universal monodromic Hecke
category to ind-coherent sheaves on the Steinberg stack. We will use the
part of this comparison generated by the simple averaging kernels. The
first question is which objects these kernels should act on. On a real
flag variety there is a unique closed orbit. Over a minimal real parabolic
its fiber is the flag variety of a Levi with compact derived group. This
observation suggests looking on the dual side for a coefficient on the
opposite flags of that Levi. The coefficient must remember the pure inner
label, even if the isomorphism type of the real group does not.

Two issues arise when the derived Levi is nontrivial. First, its simple
averages must kill the chosen coefficient. We show that a sign on each
simple coroot gives precisely this vanishing. Second, even where no other
root has value one, the marked square is singular along the Levi roots.
We will therefore compare maps over the torus of the closed orbit itself.
The argument is most useful for a twist of positive semisimple real rank
with no real Borel.

Fix such a label, or more generally any $\xi\in\Theta$. Write $X_{\rm a}$
for the real closed object and $X_{\rm s}$ for the corresponding spectral
object. Let $I$ be the absolute type of a minimal real parabolic of
$H_\xi$, let $w_I$ be the longest element of its Levi Weyl group, and
let $\delta=w_I\theta$. The real structure of a maximally split Cartan
in the chosen frame is $\delta$. The space on which we calculate maps is
\[
 Y=T/(1-\delta)T,\qquad A=\OO(Y),\qquad N:Y\to T,\quad [t]\mapsto t\delta(t).
\]
The image of $N$ is contained in every root divisor of the Levi. Thus an
argument on the regular locus of $T$ alone can miss the entire summand.
On $Y$ the closed coefficient is a free module of rank one over $A$.
We work with both actions of $A$ on maps back to the closed object, one
at the initial flag and one at the final flag.

For a kernel $K$ let $M_X(K)=H^0\RHom(KX,X)$ with $X=X_{\rm a}$ or
$X_{\rm s}$. The computation of $\RHom(\Delta_w X,X)$ for a standard
kernel $\Delta_w$ is summarized in Theorem~\ref{thm:input}. To pass from
these complexes to the algebra of endomorphisms one must determine, for
example, the maps
\[
 M_X(K)\otimes_A M_X(L)\longrightarrow M_X(KL),\qquad
 f\otimes g\longmapsto f\circ K(g).
\]
A filtration of $KL$ by standard kernels gives the possible constituents
of the target. It leaves open how those constituents are extended across
a divisor and how the displayed product meets the extension.

Let $W$ be the absolute Weyl group. For each $w\in W$ choose a reduced
expression $\mathbf w=(s_1,\ldots,s_k)$. Instead of using $\Delta_w$ as
a generator we use the whole sequence of simple averages
$\Xi_{\mathbf w}=\Xi_{s_1}\cdots\Xi_{s_k}$, including the empty sequence
for the identity. On the dual side a simple average is pullback after
direct image along the map forgetting the corresponding step of the
flag. Let $U_X=\bigoplus_{w\in W}\Xi_{\mathbf w}X$ and
$B_X=H^0\REnd(U_X)$. Our two main steps can be stated in terms of these
algebras.

\begin{theorem}\label{thm:intro-algebras}
For every $\xi\in\Theta$ there is an isomorphism of ordinary algebras
$B_{X_{\rm a}}\simeq B_{X_{\rm s}}$ preserving the word idempotents and
the marked ring $A$ at the empty word. Moreover there are equivalences of
associative algebras
\[
 \REnd(U_{X_{\rm a}})\simeq B_{X_{\rm a}},\qquad
 \REnd(U_{X_{\rm s}})\simeq B_{X_{\rm s}}\otimes P
\]
over $\C$ and $P$, respectively, with zero differential on the right.
\end{theorem}

Theorem~\ref{thm:intro-algebras} separates the problem into two questions.
Which maps extend when the parameter crosses a root divisor? Can the
periodic mapping complexes be recovered from those maps and their products?
The ordinary concentration and generation are proved in
Corollary~\ref{cor:words}. The algebra isomorphism is
Theorem~\ref{thm:alg}, and the periodic formality assertion is
Theorem~\ref{thm:formality}. Recovering the two underlying categories
from these algebras uses maps from a compact generator. For the module
comparison we will need the stronger Theorem~\ref{thm:simultaneous}.

\subsection{Residues and composition}

The first task is to produce the same list of possible coefficients on
both sides. Section~\ref{sec:real} computes the contribution of each
real cell, including its orientation. Section~\ref{sec:positions} treats
the corresponding positions of two flags and identifies the averaging
kernels. Section~\ref{sec:seeds} constructs the spectral objects.
To distinguish their labels, we keep track of three positions at once,
one for the kernel and one for each endpoint. The calculation of the
resulting maps is in Section~\ref{sec:returns}.

Theorem~\ref{thm:input} summarizes these calculations. One can start
there to see how the standard coefficients determine the comparison
in families. For a word $K$ the module $M_X(K)$ is projective over $A$ for each of its
two actions. Over the fraction field these actions separate the module
into summands indexed by the relative Weyl group $\Omega$. In a summand
indexed by $d$ the action at the input is given by the action at the
output after a signed change of coordinates $\varphi_d$. The signs are
the real orientation characters of the changing flags. When two of these
graphs meet in codimension one, their indices differ by a restricted
reflection. We show that the integral extension where they meet is
determined by a single residue.

For a simple restricted reflection $r$, choose a reduced absolute word
of length $m$ and let $B$ denote its product of averages. The standard
term of largest length gives the exact sequence
\[
 0\longrightarrow D(B)\longrightarrow M_X(B)
       \longrightarrow A_{\varphi_r}\longrightarrow0 ,
\]
where $D(B)$ is the intersection with the rational identity summand.
The two actions split this sequence away from the fixed locus of $r$.
At a generic point of a fixed divisor, with local equation $h$, the
identity projection of a lift of the last generator has at most a
simple pole. Its residue lies in the simultaneous kernel of the maps
obtained by deleting one letter. Section~\ref{sec:one} identifies the
dual of this kernel with the top cohomology of the intersection of two
opposite open cells in a partial flag variety, with coefficients in a
rank-one local system. The dimension is at most one. A factorization
$r=v^{-1}w_Ov$ along complex ascents then supplies a map on which the
residue can be read in a quasi-split Levi. The middle system $O$ has
at most two simple roots even when $m$ is arbitrarily large.

In Section~\ref{sec:product} the same nonzero residue fixes the ambiguity
in a braid relation. The two reduced products give a priori two
identifications of a free line. Their ratio is a Laurent unit, and the
square relations reduce the possibilities to $1$ and $-1$. A minus sign
would give an integral projection separating the two graphs at a divisor
where the residue is nonzero. Once the products agree, we transport each
pair of summands to a simple reflection and intersect the resulting
lattices at height one. The projectivity from Section~\ref{sec:words}
then gives the comparison also at the intersections of divisors.

\subsection{Higher operations and completion}

An isomorphism of the two ordinary algebras still leaves a question about
the module action. For instance, if $K$ and $L$ are kernels and $M$ is a
module object, the comparison has to respect the maps on $(KL)M$ and
$K(LM)$ and the identification of their composites. A separate choice
of quasi-isomorphism for each endomorphism algebra gives no such data.
Periodicity creates a further problem. A higher multiplication of arity four
in a minimal model has degree $-2$
and may have nonzero values even when the odd cohomology vanishes.
For a single algebra the obstruction classes lie in ordinary
Hochschild cohomology. For the action we must also specify all maps from
a product of kernels, possibly ending in a module object, to a generator.
The inputs to a succession of such maps form an ordered tree. We filter
the complex of their higher operations by the number of inputs at each
vertex. The unary calculation is a bar resolution. The other vertices
give the faces of an associahedron, which bounds the number of slots
that can affect a fixed obstruction degree.

Here is the form of the resulting criterion that we shall use. Take finitely
many kernel and module generators, including the unit. Form the complexes of
maps from each ordered product of generators to a generator of the appropriate
type, with substitution of maps. Suppose their cohomology is $\mathscr B\otimes P$,
where $\mathscr B$ is in degree zero. Require each space of $\mathscr B$ to be
finite over a common finitely generated central algebra $Z$, and each product
to be represented in the additive idempotent completion of the generators.
Fix the comparison on the subsystem of the unit. If at every maximal ideal
$\mi$ of $Z$ there is a coherent map to
$\widehat{\mathscr B}_\mi\otimes P$ inducing completion and respecting this
choice, then the system is formal relative to the unit. We state and prove
the criterion with the precise normalization in Theorem~\ref{thm:tree-descent}.

The relevant closed points of $\Spec Z$ in our application are semisimple
conjugacy classes of the square. For a semisimple odd element $s_0$ the
quotient of flags in the local calculation is
\[
 [\Bcal_G^{s_0^2}/Z_G(s_0)] .
\]
We identify the torsion projection of the spectral generator with a
sum of periodized intersection complexes on these quotients. The
ordinary formality of equivariant intersection complexes on symmetric
varieties is the subject of the Soergel--Lunts theorem
\cite[Theorem~III.7.9]{SVW18}. We give the argument for the mapping
algebras used here from equivariant purity \cite{V14} and mixed Hodge
modules on stacks \cite{T25}. The endomorphisms after periodization
involve a product of Ext groups. Keeping this product gives the completed
algebra needed in the descent argument. No compatibility between choices
of local formality isomorphisms at different closed points is required.
The only earlier use of these local models is the construction of the
sign extension in Lemma~\ref{lem:sign-sc}. That construction uses just
the slice at square one, independently of the formality argument.
For the action we use the same calculation on chains of flags in
Section~\ref{sec:complete-convolution}. The single-flag diagonal
retains the commutative algebra of parameters. With this diagonal fixed,
Theorem~\ref{thm:simultaneous} gives a comparison of all products and
maps. Section~\ref{sec:assembly} extends it from the generators to
\eqref{eq:intro-comparison}. Section~\ref{sec:specialization} compares
specialization of the resulting categories with the geometry of a fixed
marked square.

\section{Pure inner forms, enhanced flags and parameters}\label{sec:real}

\subsection{The two categories and the closed objects}

Let $B_H=T_H N_H$ be a real Borel of $H_0$, let $(B,T)$ be the dual Borel pair,
and let $\theta$ be the pinned involution of $G$. Write $W$ for the common Weyl
group and $S$ for the set of simple reflections. We distinguish roots of $H$ from
roots of $G$. If $\beta$ is a root of $H$, the root of $G$ is
$\beta^\vee\in X_*(T_H)=X^*(T)$. Write $e^\mu$ for the function on $T$ with
character $\mu$. Let $R=\C[X_*(T_H)]=\OO(T)$ and $Z=R^W$.

Let $\Theta=H^1(\R,H_0)$. For $\xi\in\Theta$ let $H_\xi$ be the corresponding
pure inner form. On the automorphic side use
\[
 \Acal_\xi=\Shv_{\Ncal}(H_\xi(\R)\backslash H/N_H).
\]
The group of real points includes all its components. We allow arbitrary stalk
complexes. The subscript is the nilpotent singular support condition, equivalently
weak constructibility along the right Cartan over each real flag orbit. We use the
compact enhancement $H/(N_H T_H^{>0})$, where $T_H^{>0}$ is the positive real
part of the complex torus in polar decomposition. Its quotient torus
$T_H^c=T_H/T_H^{>0}$ has real dimension $b=\dim T_H$. This change removes
contractible fibers. We write the right frame action as a left action
by $t\cdot x=xt^{-1}$. Thus $e^\lambda\in R$ acts by monodromy
on $x\lambda(\exp(-2\pi i s))$, $0\le s\le1$. We use this convention
also on the quotient of the frame torus on an orbit. It agrees with
the positive loop on the relative coordinate $t_{\rm out}^{-1}t_{\rm in}$
of the identity kernel. Indeed a positive loop in the integrated input
frame acts simultaneously on this coordinate and on the input object.
Taking derived coinvariants identifies its action on the kernel with
the inverse action on the input object.

On the dual side let $\tau$ be the pinned lift in the geometric dual extension,
let $r_G=(2\rho_G^\vee)(i)$ and let $\tau^2=r_G^2$. Let
$\widetilde G=\{(g,F):g\in F,\ F\in\Bcal_G\}$, where $\Bcal_G$ is the variety of
Borel subgroups. We use the actual odd square in forming
\[
 V_G=\big[(G\tau\dprod_G\widetilde G)/G\big],\qquad
 \Tcal(V_G)=\Ind\left(\Coh(V_G)^{S^1}
             \otimes_{\Perf(\C[u])}\Perf(P)\right).
\]
The map to $T$ records $a^2$ modulo the unipotent radical of $F$. The circle
action is rotation of the oriented boundary, with closing gauge $a^2$. In this
convention a compact object comes from bounded coherent equivariant complexes by
inverting $u$ and taking retracts.

The order of these operations matters even at a point with trivial rotation.
Every bounded equivariant complex of finite-dimensional vector spaces is
built by truncation from the trivial representation. This generator $\C$
has endomorphism algebra $C^*(BS^1;\C)\simeq\C[u]$, so the construction
above gives $\Mod(P)$. The invariants of the category of all
complexes are modules over the chain algebra $A=C_*(S^1;\C)$. The free
module $A$ generates under colimits and $\Ext^2_A(A,A)=H^2(A)=0$ in
cohomological grading. Hence $u$ acts by zero on that generator. Inverting
$u$ by a colimit-preserving localization of this latter category kills
the generator and therefore the entire category.

Choose a minimal real parabolic in $H_\xi$ with maximally split Cartan and a
complex Borel in it containing that Cartan. Let $I\subset S$ be the type of the
parabolic. The derived group of its real Levi is compact. Write $\Phi_I$ for the
roots of this Levi in the root system $\Phi$ of $H$, $W_I$ for its Weyl group,
and $w_I$ for its longest element. In the marking of the chosen Borel, Galois
acts on the root datum by $\delta=w_I\theta$. It acts by $-1$ on $\Phi_I$.
Let
\begin{equation}\label{eq:mark}
 Y=T/(1-\delta)T,\qquad A=\OO(Y)=\C[M],\qquad
 M=X_*(T_H)^\delta,\qquad N([t])=t\delta(t).
\end{equation}
Here $(1-\delta)T$ is the image of $t\mapsto t\delta(t)^{-1}$. The map $R\to A$
is $N^*$, and $N^*e^\lambda=e^{\lambda+\delta\lambda}$. In particular $A$ is
finite over $Z$, since the image on lattices contains $2M$ and $R$ is finite
over $Z$. We use the subgroup
\[
 \Omega=\{d\in W^\theta:d\Phi_I^+=\Phi_I^+\}.
\]
The action on the compact root system gives $W^\delta=\Omega\ltimes W_I$.
Indeed commuting with $\delta$ preserves the roots on which $\delta$ acts
by $-1$. Adjustment by $W_I$ makes their positive system invariant. The result
commutes with $w_I$ and therefore with $\theta$. Conversely both indicated
subgroups commute with $\delta$. On $Y$ we use the signed changes of frame
\begin{equation}\label{eq:action}
 [t]\longmapsto [d^{-1}(t)r_G/d^{-1}(r_G)] \qquad(d\in\Omega).
\end{equation}
We denote the induced pullbacks on functions by $\varphi_d$, using the order
$\varphi_d\varphi_e=\varphi_{de}$. Thus input multiplication by $a$ on a
return in position $d$ equals output multiplication by $\varphi_d(a)$.
These actions are faithful because a generic element of the maximally split
subspace has stabilizer $W_I$ in $W$. The translation by $r_G$ in the formula
is essential at roots of unity.

In particular $N$ is equivariant for the signed changes on $Y$ and
the usual changes of frame on $T$. In fact the translation factor
$c_d=r_G/d^{-1}(r_G)$ belongs to $T[2]$, since $r_G^2$ is central.
It is fixed by $\theta$, and it is trivial on the roots of the Levi
because $d$ preserves the positive Levi system. Hence $w_I(c_d)=c_d$
and $c_d\delta(c_d)=1$. Applying $N$ in \eqref{eq:action} therefore
gives $d^{-1}N([t])$. In particular the two restrictions of $Z$ to
a graph of $\varphi_d$ agree.

Let $X_{\rm a}$ be extension from the closed enhanced real flag orbit of the
regular coefficient system in degree zero. The coefficient torus of this orbit
is $T_H^c/D$, where $D$ is the full compact image of the real Cartan. Its
fundamental group is $M$ in the norm marking. To define $X_{\rm s}$, first take
the dual Levi $L_I$. On its open set of opposite flags take the regular line
on the coefficient torus, with stabilizer character $\chi_\xi$
belonging to the compact derived form.
Here the flag pair is $(F,aFa^{-1})$, the stabilizer on the torus is $T^\delta$,
and $\chi_\xi$ is trivial on $(T^\delta)^\circ$. It takes the value $-1$ on
$\gamma^\vee(-1)$ for each simple root $\gamma$ of $G$ in $I$. We use the
origin specified in Lemma~\ref{lem:labels}. Let $e_\xi$ be its clean
extension, meaning that extension by zero and direct image agree on this
coefficient. In $V_G$ use the correspondence
\begin{equation}\label{eq:parabolic-seed}
 V_{L_I}\xleftarrow{q} V_{P_I}\xrightarrow{k} V_G,\qquad
 X_{\rm s}=k_*q^*e_\xi .
\end{equation}
The middle stack requires the odd element to preserve the $I$-parabolic of
the flag and imposes the square equation inside that parabolic. The map $q$
passes to its Levi and $k$ remembers the full pair in $G$. The lift in the
Levi is $\tau_{L_I}=(r_G/r_{L_I})^{-1}\tau$.

We use left actions. In a convention with input-first right convolution one
transposes the kernel, hence replaces the position by its inverse. Let
$\Hcal$ be the finite universal monodromic Hecke category, in the compact
enhancement with unit the regular local system on the diagonal shifted by $b$.
Write $\Delta_w,\nabla_w$ for the shriek and star extensions of the regular
system on the cell of $w$, shifted by $b+\ell(w)$. The kernel $\nabla_{w^{-1}}$
is inverse to $\Delta_w$. Let $\Xi_s$ denote simple averaging and let
$\Xi_{\mathbf s}=\Xi_{s_1}\cdots\Xi_{s_n}$ for a word $\mathbf s=(s_1,\ldots,s_n)$.
The empty word is $\one$. Convolution is written by juxtaposition. We use
\[
 F_X(K)=\RHom(KX,X),\qquad M_X(K)=H^0 F_X(K)
\]
for $X=X_{\rm a}$ in the ordinary category and $X=X_{\rm s}$ in the periodic
category. The two actions of $A$ on these coefficients are postcomposition and
precomposition with $K(a)$.

\subsection{Which characters label the compact Levi?}

We first identify the labels without using a categorical comparison. For
a simple reflection $s$ let $\gamma_s$ be its root on $G$. In particular
$\gamma_s^\vee$ is a root of $H$. We use pinned representatives $n_w$
in either group. They multiply along reduced words and
$n_s^2=\gamma_s^\vee(-1)$ in $G$. Cancelling successive letters in a
reduced word gives
\begin{equation}\label{eq:tits}
 n_w n_{w^{-1}}=
 \prod_{\gamma>0,\ w^{-1}\gamma<0}\gamma^\vee(-1)
 = r_G/w(r_G).
\end{equation}
Indeed each cancellation contributes the coroot for the simple letter
conjugated by the preceding prefix. These are exactly the inversions of
$w^{-1}$, whose coroots sum to $\rho_G^\vee-w\rho_G^\vee$.
The same calculation applies in a Levi and on the other root datum.

\begin{lemma}\label{lem:labels}
Let $I$ be $\theta$-stable and assume that $\delta=w_I\theta$ acts by $-1$
on $\Phi_I$. The pure labels with minimal parabolic of type $I$ correspond
bijectively, with the origin below, to
\begin{equation}\label{eq:sign}
 \{\chi\in X^*(\pi_0(T^\delta)):
           \chi(\gamma_s^\vee(-1))=-1\text{ for all }s\in I\}.
\end{equation}
For $I=\varnothing$ this is the entire character group.
\end{lemma}

\begin{proof}
Let $M_0$ be the standard real Levi of type $I$ in $H_0$. A reduction of
a pure torsor to the corresponding parabolic specifies a real parabolic
in the twist, modulo real conjugacy. Its class is determined by the Levi
torsor because the twisted unipotent radical has a filtration by real
vector groups, with vanishing first Galois cohomology. A parabolic is
minimal precisely when its Levi has compact derived group. In that case
all minimal parabolics are conjugate and the compact derived group is
transitive on the complex flags of the Levi. For a compact derived form the
conjugation takes each flag to an
opposite one. This holds at the flag of a compact Cartan because the
conjugation interchanges the positive and negative root spaces. It
then holds on its entire orbit. Consequently one can classify Levi
torsors with a flag opposite its conjugate and retain the compact
derived forms. Forgetting this flag loses no information on those
classes, by the transitivity just noted.

Let $\sigma$ be the quasi-split conjugation, equal in a real pinning to
split conjugation followed by $\theta$. In the complex Levi let
$r_M=(2\rho_M^\vee)(i)$ and $z_*=r_M^{-1}n_{w_I}$. The equality
$\sigma(r_M)=r_M^{-1}$ and \eqref{eq:tits} give $z_*\sigma(z_*)=1$.
Conjugation twisted by $z_*$ exchanges the standard and opposite flags
and has action $\delta$ on the Cartan lattice. This pair fixes our origin.
Indeed, by simultaneous conjugacy we may carry any ordered pair of opposite
flags to this pair. Its conjugation is then represented by $t z_*$,
$t\in T_H$, since two elements carrying the pair to its interchange
differ by the common Cartan. The equation on $t$ is the torus cocycle
equation for $\sigma_*=\Ad(z_*)\sigma$. Changes of frame are exactly
torus coboundaries.

Let $\Lambda=X_*(T_H)=X^*(T)$. The exponential sequence for the torus
identifies the classes with
\[
 H^1(\R,(T_H,\sigma_*))=
 \ker(1+\delta:\Lambda\to\Lambda)/(1-\delta)\Lambda
 = X^*(\pi_0(T^\delta)).
\]
Indeed the connecting homomorphism in the exponential sequence
identifies $H^1$ of the torus with $H^2(\Gamma,2\pi i\Lambda)$
because the additive Lie algebra has no positive Galois cohomology.
The action on $2\pi i\Lambda$ is $-\delta$. Its invariants are
$\ker(1+\delta)$ and the group norm has image $(1-\delta)\Lambda$,
giving the first equality. An anti-invariant
$\mu$ gives the cocycle $\mu(-1)$, as is seen by lifting it to $\pi i\mu$.
For the second equality the characters of $T^\delta$ form
$\Lambda/(1-\delta)\Lambda$. Its torsion subgroup is the kernel of the norm
to the torsion-free group $\Lambda^\delta$, since the norm is injective
on rational coinvariants.

To test compactness choose pinned root vectors $E_s,F_s$ in the Levi,
with $[E_s,F_s]$ the simple coroot. First work in the simply connected
cover of the derived Levi with its lifted pinning. There the simple
coroots form a basis of the cocharacter lattice. In particular each
pinned rank-one map from $\mathrm{SL}_2$ is injective, since its
restriction to the diagonal torus is a primitive coroot and its kernel
is central.

Fix $s\in I$. The hypothesis on $\delta$ gives
$w_I\theta(\gamma_s^\vee)=-\gamma_s^\vee$ on the roots of $H$.
Let $v=sw_I=w_I\theta(s)$. The reduced expressions give
$n_{w_I}=n_s n_v=n_v n_{\theta(s)}$, so
$n_{w_I}n_{\theta(s)}n_{w_I}^{-1}=n_s$. Write
$\Ad(n_{w_I})E_{\theta(s)}=cF_s$. The coroot changes sign, so the
bracket relation gives $\Ad(n_{w_I})F_{\theta(s)}=c^{-1}E_s$.
Using $n_s=\exp(E_s)\exp(-F_s)\exp(E_s)$, the preceding equality
of representatives in the pinned rank-one subgroup reads
\[
 \begin{pmatrix}1&0\\ c&1\end{pmatrix}
 \begin{pmatrix}1&-c^{-1}\\0&1\end{pmatrix}
 \begin{pmatrix}1&0\\ c&1\end{pmatrix}
 =\begin{pmatrix}0&-c^{-1}\\ c&0\end{pmatrix}
 =\begin{pmatrix}0&1\\ -1&0\end{pmatrix}.
\]
Thus $c=-1$. The central isogeny identifies the pinned root spaces,
so the equality $\Ad(n_{w_I})E_{\theta(s)}=-F_s$ descends to the
given Levi even when its simple coroot is divisible.
The factor $r_M^{-1}$ contributes a further $-1$. Hence the twisted
conjugation for $\mu(-1)z_*$ sends
$E_s$ to $(-1)^{\langle\gamma_s^\vee,\mu\rangle}F_s$.
If a sign is positive, the fixed rank-one real algebra contains the split
direction $E_s+F_s$. If all signs are negative, the conjugation agrees
on the Chevalley generators with compact conjugation. The signs just
computed are exactly the evaluations in \eqref{eq:sign}. This also proves
the assertion for a torus, where there is no compactness test.
\end{proof}

\subsection{The real orbit calculation}

The regular local systems used below have infinite-dimensional stalks. To
justify restriction to a fiber of the compact frame torus we need a
noncharacteristic deformation result without a finite-rank hypothesis.

\begin{lemma}\label{lem:non-characteristic}
Let $D$ be a complex of sheaves on a manifold $Y$ and let $U_s$, $s\in\R$,
be increasing opens with $U_t=\bigcup_{s<t}U_s$. Assume that
$\overline{U_t\setminus U_s}\cap\supp D$ is compact for $s\le t$. If
\[
 (\RR\Gamma_{Y\setminus U_t}D)_y=0
 \quad\text{for }s\le t,\qquad
 y\in\bigcap_{r>s}\overline{U_r\setminus U_s},
\]
then restriction from $\bigcup_s U_s$ to any $U_t$ induces an isomorphism
on derived sections of $D$.
\end{lemma}
\begin{proof}
\cite[version~1, Theorems~2.3 and~4.1]{RS18}.
\end{proof}

\begin{lemma}\label{lem:parameter-constant}
Let $p:Y\times I\to Y$ be the projection from the product of a smooth
manifold with an open box. For an arbitrary complex of sheaves $D$ on the
product the following conditions are equivalent.
\begin{enumerate}
\item Every covector in the singular support of $D$ has zero $I$-component.
\item The counit $p^*p_*D\to D$ is an isomorphism.
\end{enumerate}
If $Y$ has a finite filtration by locally closed strata, the second
condition holds whenever it holds for the ordinary restrictions to all
the strata times $I$.
\end{lemma}
\begin{proof}
For a pullback, a test function with nonzero vertical derivative can be
made into one of the vertical coordinates, keeping the projection to
$Y$ fixed. Sections with support on the corresponding closed half-space
have zero stalk at the boundary. Indeed on a small product the restriction
to the open half has the same sections as on the whole product. For this
last assertion the unit $A\to p_*p^*A$ is an isomorphism for every $A$.
For a closed compact box this follows on stalks by proper base change
and contractibility. Exhausting an open box by compact subboxes with
nested interiors gives the same conclusion by taking limits of sections.
This also proves full faithfulness of $p^*$.

Conversely, first consider one interval with coordinate $v$. Let $U$
be a relatively compact coordinate ball in $Y$ and $[a,c]\subset I$,
$a<b<c$. To compare sections on $U\times(a,c)$ and $U\times(a,b)$
choose a smooth function $0\le h\le1$ compactly supported in $U$.
Move the upper endpoint through the graphs
\[
 v=b+s(c-b)h(y),\qquad 0\le s\le1,
\]
keeping it fixed before and after this range. The opens below these
graphs and above $a$ have relatively compact differences and satisfy
the union condition of Lemma~\ref{lem:non-characteristic}. The limiting
boundary in that lemma lies on the moving graph. For a later open it
lies either inside the open or still on its upper boundary. There
the function $v-b-s(c-b)h(y)$ for the relevant graph has vertical
derivative one, so the local cohomology vanishes by the first condition.
The lemma proves invariance of sections under this change. Take an
increasing sequence of such functions equal to one on successively
larger compact subsets exhausting $U$. The union of the final opens
is $U\times(a,c)$ and descent for this union proves the desired
restriction isomorphism. Replacing $v$ by $-v$ gives the same result
for the lower endpoint. By exhaustion the interval may be all of $I$.
For a box apply this argument one coordinate at a time, with all
other variables as parameters. Thus restricting from $U\times I$ to
$U$ times any smaller box induces an isomorphism. Taking the colimit
over these product neighborhoods proves the counit assertion on stalks.

Finally extension by zero from a stratum times $I$ commutes with
pullback by $p$, as is seen on stalks. The essential image of $p^*$
is closed under cones by full faithfulness. The open--closed triangles
of the filtration give the last assertion.
\end{proof}

On $H/N_H$ a cotangent vector is represented in a moving frame by an
element of $\mathfrak n_H^\perp=\mathfrak b_H$, using the real part of
a nondegenerate invariant form. Its pairing with the frame directions
vanishes precisely when its Cartan projection is zero, equivalently
when it is nilpotent. Equivariance adds the equation annihilating the
real orbit directions. On boxes in a trivialization of the frame bundle,
Lemma~\ref{lem:parameter-constant} therefore gives the description of
$\Acal_\xi$ by local systems on enhanced orbits. In one direction
use local sections of the real orbit map to obtain local constancy
also along the orbit. In the other use the last assertion of the
lemma on the orbit filtration. This argument applies to the positive
real part of the frame as well, justifying the compact enhancement.

Here and below a regular local system on a torus means the one having the
group algebra of its fundamental group as fiber, with translations as
monodromy. Working with this system allows every character to vary at once.

\begin{lemma}\label{lem:real-geometry}
For the full real points of a connected reductive group over $\R$ the
complex flag variety
has finitely many orbits and a unique closed orbit. Each other orbit is
upper in a simple projection with the following fibers over one partial
orbit. In a complex ascent the lower fiber is a point and the upper fiber
is an affine line. In a real ascent the lower fiber is $\R\mathbb P^1$
and the two complementary discs belong to one or two upper orbits.
In the compact imaginary case the entire projective line belongs
to one orbit. For a maximally split Cartan the Weyl group represented
by real normalizers is the full fixed subgroup of its absolute Weyl group.
\end{lemma}
\begin{proof}
\cite[version~2, \S4, Lemmas~4.12, 4.14(2) and 6.9]{IY25}.
\end{proof}

For an orbit $O$ choose a stable Cartan in a flag of $O$. Let $\epsilon$
denote its marked Galois involution and let $D_O$ be the full compact image
of its real points in $T_H^c$. The kernel of the projection of the real flag
stabilizer to $D_O$ is an extension of a positive torus by a real unipotent
group. Both are contractible. On $T_H^c$ conjugation acts as $-\epsilon$
on the lattice. Thus $D_O$ is the kernel of the compact norm, and
\begin{equation}\label{eq:real-coeff}
 T_H^c/D_O\simeq ((T_H^c)^\epsilon)^\circ,\qquad
 \Lambda\xrightarrow{1+\epsilon}\Lambda^\epsilon\longrightarrow
 \pi_0(D_O)\longrightarrow 0 .
\end{equation}
The second formula is the homotopy sequence of the quotient map. In
particular the right monodromy need not exhaust the coefficient ring.
The equivariant local systems on the enhanced orbit are modules over
$\C[\Lambda^\epsilon]$, since the quotient torus has contractible
universal cover. Let $P_O$ be extension by zero of its regular system.

\begin{lemma}\label{lem:real-generate}
The objects $\Delta_w X_{\rm a}$ for $w\in W$ compactly generate
$\Acal_\xi$. One has $\REnd(X_{\rm a})=A$ in degree zero.
\end{lemma}
\begin{proof}
The regular modules generate on the strata. Their extensions by zero are
compact because costalks commute with sums. We verify this after pullback
by the smooth atlas of the quotient given by the enhanced flags. Smooth
base change for a locally closed inclusion identifies this pullback of a
costalk with the costalk on the atlas. The pullback is conservative and
commutes with sums. Locally on the atlas there is a finite subanalytic
triangulation adapted to the strata, with the frame directions
trivialized over small balls. Sections with support in a stratum at
a point are computed by the relative cochains of its star and the
complement of the stratum in that star. Equivalently these are finite
complexes of link cochains. This uses finite limits of complexes of
stalks, which commute with sums even for infinite-dimensional stalks.

Successive open--closed triangles now give generation by the $P_O$.
Restriction of each $P_O$ to a stratum is zero or regular, so the
restrictions of every compact object are perfect. Over the real minimal
parabolics the full flag fibers are single orbits of the compact derived
Levi. Their union is closed by properness, hence is the closed orbit $C$
of Lemma~\ref{lem:real-geometry}. Its $\epsilon$ is $\delta$. Fully faithful
closed extension and \eqref{eq:real-coeff} give the assertion on endomorphisms.

Suppose that the regular standard for a lower orbit $O$ has been obtained.
We compute the restriction of $\Delta_s P_O$ to an upper orbit $O'$ of
Lemma~\ref{lem:real-geometry}. In the complex case each output determines
a unique lower flag. In the real case the elliptic stabilizer of a nonreal
point acts transitively on the lower real projective line. Thus the pairs
over each actual upper orbit form a single orbit. Let $D_p\subset D_O$
be the compact image of its stabilizer in the first frame. In the complex
case $D_p=D_O$. Indeed the image of the lower stabilizer in
the affine group of the complementary line contains its translations.
This follows on Lie algebras by taking a vector in the simple root
space and adding its real conjugate. The latter belongs to the
unipotent radical of the partial parabolic and acts trivially on the
line. These translations have trivial Cartan image, so adjusting an
element to fix the upper point does not change that image.
In the real case $D_p^\circ=D_O^\circ$. Indeed a connected
compact subgroup of the stabilizer of a real point acts trivially on
the projective line, since the real affine group has no nontrivial
connected compact subgroup. Take the identity component of a maximal
compact of the lower stabilizer to obtain the assertion.

The two frame actions of this stabilizer are related by $s$. Consequently
the coefficient calculation is pullback and integration along
\[
 T_H^c/D_O \longleftarrow (T_H^c/D_p)\times T_H^c
 \xrightarrow{\ ([t],k)\mapsto[s(t)k]\ } T_H^c/D_{O'} .
\]
Here the first frame is the input. The relation between the frames
of the pair of flags identifies the stabilizer image at the output
with $s(D_p)\subset D_{O'}$, so the second arrow is well defined.
The first arrow forgets $k$ and is the finite covering on the first
factor. Under a covering of degree $[D_O:D_p]$ the regular module
restricts to a free module of that rank, by a choice of coset
representatives for the smaller lattice. The kernel is regular
in $k$. For a surjection of compact tori the direct image of the regular
system is regular up to orientation and the negative fiber dimension
shift. Indeed factor through the quotient by the connected kernel. For
that quotient the Koszul complex on $x_i-1$ for a basis of the kernel
lattice has cohomology only in top degree, the group algebra of the
quotient. The remaining finite covering induces the regular module from
the sublattice. Here the lower flag fiber and the frame fiber are compact.
Thus on each upper orbit we obtain a nonzero sum of shifted regular systems.

The functor $\Delta_s$ is invertible, so the result is compact. Its lower
restriction is perfect, hence can be removed by an open--closed triangle
using $P_O$. More precisely the result is supported over the given
partial orbit, with zero ordinary restrictions outside its inverse image.
We first view it as extension by zero from this inverse image and then
apply the triangle for its closed lower orbit. The upper orbits are
disjoint open components there. Taking summands gives each $P_{O'}$ up to shift. Induction on
dimension gives all the standards. Finally the compact Hecke kernels are
generated by their cell standards by the same stratum argument. Thus all
iterated translates belong to the thick subcategory generated by the
displayed finite family.
\end{proof}

\begin{lemma}\label{lem:real-return}
Let $i_C$ be the inclusion of the enhanced closed orbit. Then
\[
 i_C^*\Delta_w X_{\rm a}\simeq
 \begin{cases}
 X_{\rm a}|_C[-\ell(v)] & w=dv,\ d\in\Omega,\ v\in W_I,\\
 0 & w\notin W^\delta.
 \end{cases}
\]
In the first line input multiplication by $e^\mu$ becomes multiplication
by $\varphi_d(e^\mu)$ in the output frame.
\end{lemma}

\begin{proof}
Fix the output flag $B_0$ over a real minimal parabolic $P_0$. In the
partial flag variety the rational Bruhat cells through $P_0$ are indexed
by the real normalizers modulo the Levi Weyl group. The Cartan is maximally
split, so Lemma~\ref{lem:real-geometry} identifies this quotient with
$\Omega$. For $d\in\Omega$ the root groups of the cell are the positive
roots sent negative by $d^{-1}$. They are outside the Levi, and $\delta$
permutes them. Exponential coordinates identify the real cell with
$\R^{\ell(d)}$. Since $d$ preserves the Levi positive system, the full
cell over it in position $dv$ is the product with the Levi Schubert cell
for $v$. Every flag in this fiber is closed. This gives
\[
 C\cap (B_0 w B_0/B_0)=\R^{\ell(d)}\times\C^{\ell(v)}
\]
in the indicated positions and the empty set in the others. Indeed a
parabolic double coset with representative $d$ has $W_I d W_I=d W_I$.

Choose a real normalizer representative of $d$ and use the unipotent
coordinates on the first factor and compact Iwasawa frames on the second.
The two compact frames differ by the $w$-transport and a free variable
$k\in T_H^c$. The input and output frames of the stabilizer form the
graph of $w$ on $D_C$. The map on the lattices in the coefficient integral is
\[
 M\oplus\Lambda\longrightarrow M,\qquad
 (\mu,\lambda)\longmapsto d\mu+(1+\delta)\lambda .
\]
Here $v$ fixes $M$ pointwise. The kernel is the graph of
$-d^{-1}(1+\delta)$ over $\Lambda$. The Koszul calculation of
Lemma~\ref{lem:real-generate} therefore contributes $[-b]$ and transports
the regular module by $d$. The remaining compactly supported cohomology
is in degree $\ell(d)+2\ell(v)$. Subtracting the shift $b+\ell(w)$ gives
$\ell(v)$ as asserted.

We still have to keep the orientation of the real cell. Let
$\mathcal I(d)=\{\gamma>0:d\gamma<0\}$ in the roots of $G$. Then
\begin{equation}\label{eq:frame-sign}
 h_d=\rho_G^\vee-d^{-1}\rho_G^\vee
     =\sum_{\gamma\in\mathcal I(d)}\gamma^\vee,\qquad
 c_d=r_G/d^{-1}(r_G)=h_d(-1),\qquad
 e^\mu(c_d)=(-1)^{\langle\mu,h_d\rangle}.
\end{equation}
The set $\mathcal I(d)$ is $\delta$-stable, so $\delta(c_d)=c_d=c_d^{-1}$.
An input loop $\mu$ lifts under the compact norm to the half loop
$\mu(\exp(-\pi i t))$, $0\le t\le1$. Its endpoint in the output frame
is $(d\mu)(-1)$. The complexification of the real tangent has weights
$-d\gamma^\vee$ for $\gamma\in\mathcal I(d)$. The determinant at this
endpoint is $(-1)^{-\langle\mu,h_d\rangle}$. The compact Levi cell is
complex oriented and translations of a torus preserve orientation.
Consequently input $e^\mu$ acts by $e^\mu(c_d)e^{d\mu}$, exactly
\eqref{eq:action}. In particular this calculation retains the signs even
when the map of lattices in \eqref{eq:real-coeff} has proper image.
\end{proof}

\section{Flag positions and the periodic Hecke category}\label{sec:positions}

A position is the relative position of two Borel subgroups. On the odd
stack the second flag is determined by the first flag and the odd
element. On the even stack it is an independent flag. In either case,
the condition on the flags is derived. We first explain how to remove the
smaller positions when computing a map. We will then calculate what remains
at a single position.

\subsection{Restriction to an open set}

The subcategory supported on a closed set means the thick subcategory
generated by equivariant bounded coherent representatives with that support.
In a presentable category we also close under colimits. In particular we
impose support before inverting $u$.

\begin{lemma}\label{lem:localization}
Let $V$ be a finite-type derived quotient by a reductive group of a
quasi-projective derived scheme with bounded coherent structure sheaf.
Let a circle action preserve the coherent $t$-structure, and let $U\subset V$
be an invariant open with closed complement $Z_0$. Restriction on compact
Tate objects induces a fully faithful functor from the quotient by the
subcategory supported on $Z_0$ to the compact Tate category of $U$.
Consequently if a compact source is left orthogonal to that subcategory,
or a compact target is right orthogonal to it, restriction computes the
mapping complex between them.
\end{lemma}

\begin{proof}
Let $\mathcal I$ be the classical ideal of $Z_0$. First let $F$ be an
equivariant coherent sheaf in the heart, and $G_0$ a bounded equivariant
coherent complex. The subsheaves $\mathcal I^n F$ are equivariant. Indeed
the heart has discrete isomorphism spaces and the full turn acts as the
identity on $F$ and on each invariant subsheaf. The inclusions have cones
supported on $Z_0$. We claim that
\begin{equation}\label{eq:ideal}
 \colim_n\RHom_V(\mathcal I^n F,G_0)
     \simeq\RHom_U(F|_U,G_0|_U).
\end{equation}
Here we first forget the circle. To reduce to the classical truncation,
apply the right adjoint of its closed direct image to $G_0$. This is a
bounded below quasi-coherent complex, computed locally by Hom from the
classical structure sheaf. It commutes with open restriction since that
sheaf is almost perfect and one needs only finitely many terms of a
finite-type resolution in each degree against a bounded target.

On a noetherian affine chart resolve this new target by a bounded below
complex of injectives. An injective module is the sum of its
$\mathcal I$-torsion part and a torsion-free part relative to $\mathcal I$,
both injective, by the decomposition into injective hulls of residue fields
of primes. A map from $\mathcal I^n F$ to the first part vanishes on
$\mathcal I^{n+k}F$ for some $k$ by finite generation. For the second part,
restriction from $F$ to $\mathcal I^n F$ on Hom is an isomorphism by
injectivity and absence of supported submodules. Moreover an injective
with no supported submodule is the derived direct image of its restriction
to the open, by the local cohomology triangle. This proves \eqref{eq:ideal}
on the chart. The calculation is natural. A finite affine cover with
affine intersections and exact invariants of the reductive group give
\eqref{eq:ideal} on the quotient.

The complexes on the left have a common lower bound. In the cellular
tower for circle invariants the $2j$-cell contributes a copy shifted by
$[-2j]$. Hence in any fixed degree only finitely many stages affect the
answer, uniformly in $n$. We may pass to circle invariants and then invert
$u$ in \eqref{eq:ideal}. This formula computes Hom in the quotient as well.
For clarity, the functor of $G_0$ defined by the left hand side kills
supported objects and hence factors through the quotient. The inclusions
$\mathcal I^nF\to F$ give a natural map from this functor to maps out of
$F$ in the quotient, since they become invertible there. Evaluating the
factored functor on the class of $\id_F$ gives an inverse by functoriality,
using the inclusions once more. This works for all shifts. Finite Postnikov
towers of the source and passage to retracts give the full faithfulness.
If either orthogonality condition holds, the same quotient map preserves
Hom by the defining localization triangle, proving the last assertion.
\end{proof}

\subsection{The contribution of one position}

Let $V^{\rm ev}=[B/B]\dprod_{[G/G]}[B/B]$ and $V^{\rm odd}=V_G$.
The even stack requires a single element to fix both flags. For the odd
stack introduce the second flag $F'=aF$. The equations become $aF=F'$
and $aF'=F$. Eliminating $F'$ gives the derived equation $a^2F=F$.
In either description impose the equations on a single orbit of pairs
of relative position $z$. Denote the resulting stack by $S_z$. The
order of these operations matters. Restricting the solutions by a
derived fiber product with the orbit introduces extra normal directions.

\begin{lemma}\label{lem:intrinsic}
Let $J_z=B\cap{}^z B=T U_z$. In the odd case the possible positions are
$z\theta(z)=1$, and then $a_z=r_G^{-1}n_z\tau$ has square one. In the
even case all positions occur and we let $a_z=1$. In the two cases let
$\epsilon=z\theta$ and $\epsilon=1$, respectively. Then
\[
 S_z=[J_z a_z/J_z]\longrightarrow [Ta_z/T]
       \simeq Y_\epsilon\times B D_\epsilon,\qquad
 D_\epsilon=T^\epsilon,\qquad Y_\epsilon=T/(1-\epsilon)T .
\]
The last isomorphism uses a splitting of the quotient of tori. The
closing gauge on the torus is $t\epsilon(t)$ in the odd case and $t$
in the even case.
\end{lemma}

\begin{proof}
Interchange inverts the position and odd translation applies $\theta$.
For $z\theta(z)=1$, use $\theta(n_z)=n_{z^{-1}}$ and \eqref{eq:tits} to get
$a_z^2=r_G^{-1}z(r_G)^{-1}(r_G/z(r_G))r_G^2=1$.
This element interchanges the two Borels $B$ and $ {}^z B$. The even
identity fixes the pair. The orbit map of $G$ to the orbit of this pair
is smooth with stabilizer $J_z$, so the transport equation on the
orbit has ordinary smooth fiber $J_z a_z$. Conjugating by a change of
frame gives the quotient in the statement. On dividing out $U_z$ the
action is $t\mapsto h t\epsilon(h)^{-1}$. Its stabilizer and orbit space
give the two factors after choosing a section of $T\to Y_\epsilon$.
Such a section exists since the quotient of the character lattice by
its saturated sublattice of invariants is free. It selects one object
above each point of $Y_\epsilon$, and its automorphism group is the
constant group $D_\epsilon$, including all components. Projection
of the transport to the torus gives the displayed gauges.
\end{proof}

\begin{lemma}\label{lem:turn}
On a torus $Y$ let $m$ be a character and let the turn on coherent
complexes be multiplication by $m$. Its small circle invariants are the
bounded coherent modules on
$\OO(Y)[\varepsilon]$, $|\varepsilon|=-1$, $d\varepsilon=1-m$.
For $m=1$ the self-Ext algebra of the augmentation is $\OO(Y)[u]$
with the circle operator $u$ of degree two.
\end{lemma}
\begin{proof}
\cite[version~1, Remark~A.2 and Example~A.13]{BCHN25}.
\end{proof}

\begin{lemma}\label{lem:torus-weight}
Pullback in Lemma~\ref{lem:intrinsic} gives
\begin{equation}\label{eq:position-ring}
 \Tcal(S_z)\simeq
 \prod_{\chi\in X^*(\pi_0(D_\epsilon))}
       \Mod(\OO(Y_\epsilon)\otimes P).
\end{equation}
The factor indexed by $\chi$ is generated by the pullback of a line of
character $\chi$. In particular the even case has one factor with ring
$R\otimes P$.
\end{lemma}

\begin{proof}
First consider the torus quotient. A bounded coherent complex uses
finitely many characters of $D_\epsilon$. On the part of character
$\chi$ the multiplier is evaluation of $\chi$ on the closing gauge.
The gauge surjects onto $D_\epsilon^\circ$ by the lattice norm calculation.
If $\chi$ is nontrivial there, $1-m$ cuts out a smooth hypersurface.
In logarithmic coordinates its differential at a zero is the negative
of the nonzero weight of $m$. This argument allows a disconnected
hypersurface if the weight is divisible.
The algebra in Lemma~\ref{lem:turn} is then quasi-isomorphic to its
ordinary ring. Its free module generates bounded coherent modules by
regularity and has zero self-Ext in degree two. Inverting $u$ kills it.
If $\chi$ is trivial on $D_\epsilon^\circ$, bounded truncations and
regularity of $Y_\epsilon$ give generation by the augmentation.
Inverting $u$ in its endomorphisms gives \eqref{eq:position-ring} on the torus.

We next account for $U_z$. Choose a strictly dominant cocharacter $v$
and let $\nu=v+\epsilon v$. The roots of $U_z$ are positive in both
frames and are permuted by $\epsilon$. They pair positively with $\nu$.
Before taking invariants sort the torus lines by their weight under
$\nu$. Maps between their pullbacks of weights $k,l$ are obtained by
taking torus invariants in the cochains of $U_z$ on functions of
$J_z a_z$ with the difference character. To see the weight bound directly,
use normalized algebraic group cochains. Each positive cochain degree
introduces an augmentation ideal of $\OO(U_z)$ in each argument. In
exponential coordinates its monomials have strictly negative weight.
The same holds for nonconstant radical monomials on $J_z a_z$. Thus
$l<k$ gives zero, and $l=k$ leaves only functions of the torus in degree
zero. This proves full faithfulness in each weight.

These lines generate the ordinary bounded coherent category. Indeed on
the smooth affine atlas a finite set of generators of an equivariant
module is contained in a finite dimensional invariant space. Iterating
on kernels gives a resolution by free equivariant bundles. One can stop
and take a retract after more than $\dim J_z+\dim U_z$ steps. The
connecting extension then vanishes, since ordinary sheaf Ext vanishes
above $\dim J_z$ and rational unipotent cohomology vanishes above
$\dim U_z$. The latter bound follows by filtering the unipotent group
by additive groups, each computed by its two-term Lie algebra complex
in characteristic zero. Each finite dimensional representation of
$J_z$ has a filtration by characters, since $J_z$ is connected solvable.

Each object therefore belongs to a finite interval of weights. The
vanishing just proved gives a functorial filtration on this interval
by the full weight subcategories. Indeed a triangle with higher weights
as subobject and lower weights as quotient is functorial by orthogonality.
Such triangles are closed under cones and retracts and contain each
generator. Repeating the separation gives the filtration. Rotation
preserves the pullback subcategories, so uniqueness gives the same
filtration for invariant objects. After inverting $u$, only characters
trivial on $D_\epsilon^\circ$ survive. They all have weight zero because
$\nu$ lands in that connected group. Full faithfulness in this one weight
proves the claim.
\end{proof}

\begin{lemma}\label{lem:minor}
Let $\overline S_z$ denote the reduced closure in the classical truncation
of the corresponding incidence stack. The free lines of
\eqref{eq:position-ring} extend to equivariant lines on $\overline S_z$.
There is an equivariant section $h$ of a line $L$ on $\overline S_z$
whose nonzero locus is $S_z$. For an extended line $F$ its right extension
to this closure in the ind-category is
\begin{equation}\label{eq:minor}
 \colim_{n\ge0} F\otimes L^n ,
\end{equation}
where the transition maps multiply by $h$.
\end{lemma}
\begin{proof}
Extend $\chi$ to a character of $T$ and take the corresponding line of
the first flag. The first mark belongs to $D_\epsilon^\circ$ on the
stratum and hence on its reduced closure. The turn is consequently the
identity. On a heart object this gives a unique circle structure with the
given underlying object. Indeed the spaces of isomorphisms in the
heart are discrete, so the closing turn is the only condition.

Let $\lambda=2\rho_G$ and take the highest line of weight $\lambda$ over
the second flag. Fix the first flag to be $B$. On the Schubert closure
of $z$ all these lines lie in the span of the $B$-translates of the
extremal vector of weight $z\lambda$. Projection to that weight is a
$B$-equivariant quotient. It is nonzero on the cell and vanishes on the
boundary, since for $x<z$ the difference $x\lambda-z\lambda$ is a nonzero
sum of positive roots by the reflection formula along a Bruhat chain.
Varying the first flag gives the section of weights $(z\lambda,-\lambda)$.
The two marks in the even case are related by $z^{-1}$, so its turn is
one. In the odd case the turn has character $z\lambda-\theta\lambda$
on the first mark, trivial on $D_\epsilon^\circ$ since $\theta\lambda=\lambda$.
This proves equivariance of the section. In rank zero take $h=1$.

In a trivialization of $L$, \eqref{eq:minor} is ordinary localization at
$h$. Maps from a bounded coherent complex commute with this colimit
in every degree by a bounded above resolution with finite terms. A finite
affine cover and exact reductive invariants give the same assertion on
the quotient. The targets are uniformly bounded, so the finite-skeleton
argument of Lemma~\ref{lem:localization} applies before inverting $u$.
This identifies maps into \eqref{eq:minor} with maps on the open and
proves the right adjunction.
\end{proof}

\begin{proposition}\label{prop:positions}
In the even and odd cases, remove the positions strictly below $z$
in Bruhat order. Direct image from $S_z$ into this open is fully faithful
after Tate localization. Its image is the supported category there.
For any lower ideal of positions the compact supported category is
generated, up to retracts, by the lines of Lemma~\ref{lem:minor} on
the corresponding reduced closures, pushed into the incidence stack.
The quotient for adding one position is \eqref{eq:position-ring} after
idempotent completion.
\end{proposition}
\begin{proof}
Let $N_0=\mathfrak g/(\mathfrak b+{}^z\mathfrak b)$ be the normal space
to the orbit in the pair space. The invariant pairing identifies
$N_0^\vee$ with $\mathfrak n\cap{}^z\mathfrak n=\Lie U_z$. Thus
$N_0$ has strictly negative weights for $\nu$ in
Lemma~\ref{lem:torus-weight}. Write $O$ for the orbit in the
open pair space $Z'$ obtained by deleting the smaller orbits, and let $V'$
be the incidence over $Z'$. Factor the inclusion as
\[
 S_z\xrightarrow{\,b\,}D=V'\dprod_{[Z'/G]}[O/G]
                  \xrightarrow{\,a\,}V'.
\]
Here $b$ is classical truncation. We calculate the maps between
$a_*b_*F$ and $a_*b_*F'$ for two surviving lines. We can first forget
the circle, since the map induced by direct image is equivariant.

For the first adjunction, $\LL a^*a_*b_*F$ has a finite filtration
with terms $b_*(F\otimes\bigwedge^i N_0^\vee)[i]$. Indeed the kernel
of this operation comes by base change from the derived self-intersection
of $O$ in $Z'$. The orbit is closed and smooth in $Z'$. A Koszul
resolution for its ideal gives the indicated cohomology sheaves on
the diagonal of $O\times O$. Base change the truncation filtration
of this kernel, keeping the two actions of the orbit algebra. This
argument does not require a splitting of the self-intersection.

For the second adjunction consider the equation $g x=x$ on the orbit,
with the interchange of the two flags included in the odd case.
Both sides belong to $O$. The equations tangent to $O$ are transverse
because varying $g$ moves $g x$ in every tangent direction of $O$.
In local coordinates adapted to $O$ the remaining normal equations
are zero. The cohomology algebra of $\OO_D$ is thus the exterior
algebra on $N_0^\vee[1]$ over $\OO_{S_z}$. Its degree $-1$ term
identifies intrinsically with the conormal of the orbit at the common
value of the two maps. At a pair of flags the normal coordinate
in the diagonal ideal is locally the difference of the two normal
coordinates. Both vanish identically on the orbit, while the
tangential differences form a regular sequence by transversality.
The Koszul complex thus reduces locally to the exterior algebra
with zero differential on these normal generators. For any vector bundle $E$ on $S_z$ this gives
\[
 H^{-2j}(\LL b^*b_*E)=E\otimes\operatorname{Sym}^j N_0^\vee,
 \qquad H^{-2j-1}(\LL b^*b_*E)=0\qquad(j\geq0).
\]
In fact the Tor spectral sequence for the augmentation of $\OO_D$
has these terms on its second page. For each exterior generator $e$
adjoin a polynomial variable $v$ of degree $-2$ with $dv=e$.
This resolves the augmentation since $d(v^m)=m v^{m-1}e$.
After augmentation the differential is zero. All total degrees are
even, so there are no further differentials, and in each total degree
only one filtration index occurs. Equivalently the normalized relative
bar calculation in the local exterior model uses only finitely many
lengths in a given degree. The Tor description identifies the answer
under a change of normal coordinates.

Apply the two adjunctions and map to $F'$. The two filtrations give
coefficients
\[
 F^\vee\otimes F'\otimes
 \bigwedge^i N_0\otimes\operatorname{Sym}^j N_0
\]
in degrees $i+2j$. Every term with $i+j>0$ has strictly negative
$\nu$-weights, including after tensoring with the functions and
unipotent cochains of Lemma~\ref{lem:torus-weight}. The exterior
filtration is finite and the other filtration computes maps in each
degree by a finite truncation, since $F'$ lies in the heart. Only
$i=j=0$ remains. Its map is induced by the two adjunction counits
and hence is inverse to the map on Hom induced by direct image.
Taking circle invariants and inverting $u$ proves full faithfulness
on generators, and therefore on the category.

For the assertion about supports, take bounded truncations before
inverting $u$. A coherent heart object with a given closed support is
annihilated by a power of its reduced ideal. Filtering by that ideal,
and then successively by the ideals of the finitely many components,
gives subquotients pushed from their reduced closures. All subquotients
still have turn one. In the open just considered this gives generation
by the intrinsic stratum. On a reduced closure the restriction quotient
embeds fully faithfully by Lemma~\ref{lem:localization}, and the lines
of Lemma~\ref{lem:minor} restrict to generators. Hence they generate
together with boundary objects. Induction on the lower ideal gives
the assertion on the full incidence stack. In particular we can use
the subcategory generated by actually supported representatives when
forming these quotients, even after taking retracts.
\end{proof}

\subsection{Averaging kernels on two flags}\label{sec:even-kernels}

A tilting kernel has a finite
filtration by standards and one by costandards, with free Cartan coefficients
or their direct summands. A filtration in a stable category means a finite tower
of exact triangles.

This calculation depends only on the complex group. Let
$X_B=[B/B]$, $X_J=[P_J/P_J]$ for the standard parabolic of type $J$, and
$X_G=[G/G]$. All three quotients are by conjugation. Let
\[
 \mathfrak Z=X_B\dprod_{X_G}X_B,\qquad
 \mathfrak Z_J=X_B\dprod_{X_J}X_B,\qquad
 C_J=(j_J)_*\OO_{\mathfrak Z_J},
\]
where $j_J$ is the map to $\mathfrak Z$. The condition defining $\mathfrak Z_J$
is that the two flags refine a common partial flag. The first flag is the
output. We write $C_s$ for $C_{\{s\}}$.

There are two points to check in using an affine Hecke equivalence here.
First, the simple kernels have to give the actual flag projections with
their adjunctions. Second, the equivariance used in taking Tate objects
has to be the one for boundary rotation. We identify the kernels before
introducing the circle. We will then need equivariant structures only on
a collection of objects with no higher or lower Ext between them.

\begin{lemma}\label{lem:even-incidence}
The incidence spaces $\mathfrak Z_J$ are classical and flat over either
Cartan. The kernel $C_J$ acts by pullback after direct image for the
projection forgetting the refinement of type $J$. This functor is
self-adjoint. Its counit is restriction to equal flags and its
comultiplication is pullback to three flags with a common partial flag.
\end{lemma}

\begin{proof}
On the atlas before quotienting by $G$, the space of two flags with the
same partial flag is smooth. The incidence is the derived fixed locus of
a variable element of $G$ acting on this space. On each orbit of pairs,
the ordinary incidence is a bundle with fiber the common stabilizer of
the two flags. Thus its dimension on every orbit is $\dim G$. The fixed
point equations are locally the pullbacks of the equations of a smooth
diagonal, and the dimension just computed is the expected dimension.
They form a regular sequence. On each orbit the common stabilizer is a
torus times a unipotent group as a variety, and projection onto the
Cartan of either flag induces an isomorphism on the torus factor. All
Cartan fibers therefore have dimension $\dim G-\dim T$. Flatness follows
from the complete intersection property and smoothness of $T$.

Let $p:X_B\to X_J$ be the projection. It is proper, with perfect relative
cotangent complex of virtual rank zero. The determinant of the cotangent
complex of $[D/D]$ is canonically trivial for a smooth group $D$.
Indeed, right translation identifies the cotangent bundle of $D$ with
the coadjoint bundle and the gauge term contributes the inverse
determinant of the same bundle. Relative duality gives $p^!\simeq p^*$.
These statements hold after derived base change. In particular they
hold on the odd incidence, formed by base change along the square map.
The kernel formula for $p^*p_*$ is proper base change on the two-flag
diagram. Its adjunction maps are the diagonal restriction and insertion
of a middle flag for $p^*\dashv p_*$. The other adjunction is
$p_*\dashv p^!$. Combining the two gives self-adjunction.
\end{proof}

Here are the inputs about the ordinary affine category. We state them
with the negative dual Borel, as in the cited equivalence. The affine
category uses the pro-unipotent Iwahori on both sides and arbitrary
monodromy along the residual tori. Its subcategory on positive loops
is the finite category $\Hcal$, by evaluation at zero. Indeed the
kernel of evaluation is contractible and contained in the two
pro-unipotent Iwahori subgroups. We write $\Xi$ for the finite big
Whittaker tilting and $\mathcal Z(V)$ for the central sheaf of a
representation $V$ of $G$. For a dominant weight $\lambda$ let
$W_\lambda=\nabla_{t_\lambda}$, where $t_\lambda$ is translation
by $\lambda$ in the extended affine Weyl group
$W_{\rm aff}=W\ltimes\Lambda$, with $\Lambda=X_*(T_H)=X^*(T)$.
Let $W_{-\lambda}=W_\lambda^{-1}$.

\begin{theorem}\label{thm:even-dt}
For a complex connected reductive group the ordinary affine equivalence
identifies compact objects with $\Coh(\mathfrak Z)$, monoidally.
It sends $\mathcal Z(V)$ to the corresponding bundle on the diagonal.
It identifies the action on the right-averaged Iwahori--Whittaker
module with kernel action on $X_B$, carrying the image of the unit
to $\OO_{X_B}$. On the module, the right averages of $W_\lambda$ are
the lines $\OO(\lambda)$, and the identification on the unit
is $R$-linear. In the central descent
construction for $H\to H/Z(H_{\rm der})$, forgetting descent on the
affine side corresponds to pulling back to the dual central cover.
\end{theorem}

\begin{proof}
\cite[Theorems~1.1 and~3.2, Proposition~3.3 and the proof of
Theorem~1.1 in \S8]{DT26}, with \cite[Propositions~8.3.1(b)
and~10.5.2 and \S\S17.1--17.3]{DT25}.
\end{proof}

\begin{theorem}\label{thm:even-taylor}
For $H$ semisimple adjoint, $\Xi$ has one copy of each finite standard
and of each finite costandard in its two filtrations. The finite
Whittaker functor $\RHom(\Xi,-)$ is monoidal with values in
$R$-bimodules. The comonad of Whittaker averaging and its left adjoint
on the affine category is convolution with $\Xi$. For a representation
$V$ with a costandard filtration and any extended affine Weyl element $x$,
$\Xi\,\mathcal Z(V)\nabla_x$ has a costandard filtration.
\end{theorem}

\begin{proof}
\cite[Propositions~3.5 and~3.13]{Tay25},
\cite[Lemmas~12.1.4--12.1.5 and \S12.2]{DT25}
and \cite[version~1, \S9, p.~26 and Theorem~4(b), p.~27]{Tay26}.
\end{proof}

We use complex coefficients. In the integral formulations one can
extend scalars on the compact generators. For standards the Hom
calculation reduces by the finite cell filtration to cochains on
finite links with regular torus coefficients. On the coherent side use
finite-type resolutions in each degree, a finite affine cover of the
incidence and the algebraic group cochains for descent. In any fixed
degree only finitely many cochain degrees enter against a bounded
target, so flat scalar extension gives the same Hom. The base-changed standards
generate. On the coherent side filter the pair space by orbits.
On a single orbit the incidence is $[J_w/J_w]$ with
$J_w=B\cap{}^wB$ smooth solvable. The group $J_w$ as a variety is a
torus times an affine space. Its equivariant coherent sheaves are
generated by free sheaves with character coefficients. Indeed, take
finite-dimensional invariant spaces of generators and iterate on
kernels. The equivariant Ext groups vanish above the sum of the
dimension of this smooth affine variety and the dimension of its
unipotent radical, by the Lie algebra cochain complex. A sufficiently
long truncation therefore contains the given module as a retract.
The character lines extend from a flag to each reduced closure.
The ordinary restriction quotient argument of
Lemma~\ref{lem:localization} now proves generation by base-changed
objects on all orbit closures. For the last filtration assertion every irreducible
complex representation is obtained from the integral costandard module
of the same highest weight.

Let $p_1,p_2:\mathfrak Z\to X_B$ be the output and input projections.
We use the following consequence of Theorem~\ref{thm:even-dt}. If $K$
is the coherent kernel of a compact affine object, right averaging
takes it to
\[
 (p_1)_*(K\otimes p_2^*\OO_{X_B})=(p_1)_*K .
\]
Indeed averaging is the action on the image of the unit. The formula
therefore holds on maps as well as objects. Its left adjoint on
perfect complexes of $X_B$ is $p_1^*$, by ordinary adjunction.
This calculation with the right module suffices to identify the
coalgebra used on either side. In detail the adjunction on the
right gives the endofunctor $K\mapsto K\star\Xi$. On three flags
$(F_1,F_2,F_3)$ the comultiplication at the unit kernel is induced
by $\OO_{X_B}\to(p_1)_*p_1^*\OO_{X_B}$, so it inserts the free
middle flag $F_2$ between $F_1$ and $F_3$. The counit on the
unit kernel restricts to equal flags. This calculation gives
the counit and comultiplication of the object $\Xi$. Tensoring
these two maps on the right with any object of a left module
then gives its left comonad. We use the same finite Whittaker
tensor map for the two actions, as in the bimodule adjunction
of \cite[version~2, Lemma~2.1]{DT26}.

\begin{lemma}\label{lem:even-heart}
Suppose $H$ is semisimple adjoint. Under the ordinary equivalence,
$\Xi$ goes to $\OO_{\mathfrak Z}$, with counit the restriction to
the diagonal. Every finite standard $\Delta_w$ goes to a sheaf flat
over the output Cartan.
\end{lemma}

\begin{proof}
Whittaker averaging on the right corresponds to the output projection
$p_1$. Its left adjoint on compact objects corresponds to $p_1^*$,
which has finite Tor dimension since $X_B$ is smooth. Apply the comonad
of Theorem~\ref{thm:even-taylor} to the unit. The result is
$p_1^*(p_1)_*\one=\OO_{\mathfrak Z}$ with the asserted counit. Using
this kernel on the left forgets the output flag instead of the input
flag. In particular $\Xi$ is self-adjoint by Lemma~\ref{lem:even-incidence}.

Write $a:X_B\to T$ for the Cartan map. The functor $a^*$ embeds
$\Perf(T)$ fully faithfully. Indeed, in the computation of
$\RR\Gamma([B/B],\OO)$ the functions in the unipotent coordinates
and all positive-degree unipotent cochains have strictly negative
weights for a cocharacter contracting the radical. Taking torus
invariants leaves just $R$ in degree zero. Hence the unit scalars
on the kernel side are detected by action on $\OO_{X_B}$.
The $R$-linearity in Theorem~\ref{thm:even-dt} identifies these
scalars with the given monodromies. Applying unit scalars on the
left and right gives the two ordered Cartan actions.

Let $N$ be a finite $R$-module and tensor $\Delta_w$ over its output
Cartan with $N$, writing the result as $\Delta_w(N)$. To detect the
coherent degrees of its image, test against
\[
 E=W_{-\lambda}\,\Xi\,\mathcal Z(V)\,W_{-\mu}
\]
for $\lambda,\mu$ sufficiently strictly dominant. Its image is
$\OO_{\mathfrak Z}(-\lambda,-\mu)\otimes V$. To see this, write
$K\,\Xi\,L$ as the relative external product of the two averages.
Indeed convolution with $\OO_{\mathfrak Z}$ forgets the two middle
flags independently. The output average of $W_{-\lambda}$ gives
$\OO(-\lambda)$ by Theorem~\ref{thm:even-dt}. For the input, the
other average of $W_{-\mu}$ is the dual of the output average of
$W_\mu$. This follows by relative duality for the projections,
since the adjoint kernel is the transposed relative dual and
$W_\mu^{-1}=W_{-\mu}$. The dual Borel convention makes the
positive twists ample.

Move $W_{-\mu}$ across the mapping complex. Since $t_{-\mu}$ is
longest in $t_{-\mu}W$, one has
$\ell(wt_\mu)=\ell(t_\mu)-\ell(w)$. Indeed each finite positive
root inverted on the right of $t_{-\mu}$ removes one affine
inversion, as in \cite[\S5.4]{DT25}. Thus
$\nabla_{t_\mu}=\nabla_{w^{-1}}\nabla_{wt_\mu}$ and
$\Delta_w\nabla_{t_\mu}=\nabla_{wt_\mu}$. We obtain
\[
 \RHom(E,\Delta_w(N))=
 \RHom(W_{-\lambda}\,\Xi\,\mathcal Z(V),\nabla_{wt_\mu}(N)).
\]
Taking the convolution dual reverses the order of the factors.
Self-adjunction of $\Xi$, centrality of $\mathcal Z(V^\vee)$ and
$W_{-\lambda}^\vee=W_\lambda$ give
\[
 (W_{-\lambda}\,\Xi\,\mathcal Z(V))^\vee
 \simeq \mathcal Z(V^\vee)\,\Xi\,W_\lambda
 \simeq \Xi\,\mathcal Z(V^\vee)\nabla_{t_\lambda}.
\]
The translation in the last factor comes from the twist on the output
flag. It need not lie in the subgroup generated by affine reflections.
Every $\lambda\in\Lambda$ defines an element $t_\lambda\in W_{\rm aff}$,
so the filtration statement applies to this very factor. To apply
Theorem~\ref{thm:even-taylor} with $x=t_\lambda$, decompose $V^\vee$
over $\C$ into irreducibles. Each summand is the complex fiber of
the integral costandard representation of its highest weight. On each
such representation the cited filtration extends to $\C$ by flatness,
since every costandard piece is the direct image of the universal system
on a cell, computed on finite links. Taking the sum gives the costandard
filtration of the displayed dual.
Dualizing gives a standard filtration of the first argument.
Standard--costandard adjunction gives only degree zero, also for $N$
by taking a finite free resolution over $R$.

For a bounded coherent complex, a sufficiently positive twist kills
higher cohomology of its individual cohomology sheaves over the affine
base $G$ and generates each of them by sections. A nonzero space of
sections contains a finite-dimensional $G$-submodule, detected by
some $V$ since $G$ is reductive. The test therefore gives a sheaf for
every $N$. Taking first $N=R$ and then all $N=R/\mathfrak a$ shows
that the sheaf has zero higher Tor over the output Cartan.
\end{proof}

\begin{lemma}\label{lem:par-tilt}
For every $J$, the preimage of $C_J$ in the ordinary affine category
is the finite big tilting $\Xi_J$ for the Levi with its full torus,
extended from the positions $W_J$. Its two filtrations have one copy
each of the standards and costandards indexed by $W_J$. The map
$\Xi\to\Xi_J$ given by restriction of support corresponds to
$\OO_{\mathfrak Z}\to C_J$. The counit and comultiplication of
$\Xi_J$ are restriction to the diagonal and insertion of the
intermediate refinement. Under the quotient $H\to H/Z(H_{\rm der})$
the direct image of $\Xi_J$ with these two maps is the corresponding
parabolic tilting with its counit and comultiplication.
\end{lemma}

\begin{proof}
First suppose $H$ is adjoint. In the enhanced flag manifold
$H/N_H$ the closed subspace of positions $W_J$ is
$P_{H,J}/N_H=L_{H,J}/N_{H,J}$, where $N_{H,J}$ is the unipotent
radical of the Borel of the Levi. The restriction of $\Xi$ here is
the big tilting of this Levi. To see the representing property, use
the opposite cell in \cite[Definitions~3.2--3.3]{Tay25}. On this
cell the representing sheaf is obtained from a nondegenerate
additive character of the opposite unipotent by pulling back the
sheaf representing vanishing cycles and extending from the identity
frame, with shift $-b$. The intersection with the closed subspace
is the opposite cell of the Levi. The restricted character is
nondegenerate on its simple root groups, and the frame and shift are
unchanged. Closed adjunction against objects on the subspace gives
the assertion. This identification respects the Whittaker tensor
map. In \cite[(3.1)--(3.3)]{Tay25} it is given by addition of the two
characters, integration over the middle torus and multiplication
on the opposite cell. For objects supported on the Levi the three
operations restrict to these same operations on its opposite cell.

The restriction map has a kernel filtered by $\Delta_w$ with
$w\notin W_J$, by the open--closed triangle and the standard
filtration. The target is filtered by the remaining standards.
Lemma~\ref{lem:even-heart} therefore gives a quotient of
$\OO_{\mathfrak Z}$ flat over the Cartan. Over the generic point
of the output Cartan the components are copies of the classifying
stack of the torus indexed by $W$. The markings of $\Delta_w$ give
the graph of $w$, and this generic term is nonzero since $\Delta_w$
is invertible. Thus the quotient selects precisely $W_J$ there.
On these components a nonzero quotient of the structure line is
the whole line. The geometric restriction to $C_J$ is another
quotient with that generic kernel and flat target by
Lemma~\ref{lem:even-incidence}. The two kernels agree, since the
kernel of a quotient with torsion-free target is the inverse image
of its generic kernel. This identifies the restriction map, hence
also its further restriction to the diagonal.

A torus factor just tensors the construction with the regular torus
module. For a general $H$, let $H'=H/Z(H_{\rm der})$ and $G'\to G$
be the dual central cover. The first is a product of an adjoint
group with a torus. On the finite cells the forgetful functor of
Theorem~\ref{thm:even-dt} is direct image along the finite covering
$H/N_H\to H'/N_{H'}$. It sends a regular local system to the regular
local system for the larger lattice, by induction of the regular
module. It commutes with restriction and extension on each cell.
In particular it is conservative and detects exactness. On the
spectral side the pullback is faithfully flat, since the holonomy
lifts by a finite \'etale cover and changing the gauge group adds a
gerbe with finite band. Parabolic incidence pulls back to the same
incidence for $G'$, with unchanged flags.

The full averaging counit and kernel for $H$ still correspond by
the averaging adjunction in Theorem~\ref{thm:even-dt}. Equivalently,
the finite module and its inducing adjunction in
\cite[\S2 and Lemma~4.3]{DT26} give the comonad with kernel $\Xi$.
The restriction of $\Xi$ has the same description on the opposite
cell as above. Its standard and costandard filtrations can also be
checked after finite direct image. In detail, ordinary restrictions
and extraordinary restrictions to the cells become shifted regular
modules. The coefficient before direct image is a finite module
whose scalar extension to the larger Laurent ring is free of rank
one. Faithfully flat descent and the trivial Picard group of a
Laurent ring make it free of rank one. The two Cousin filtrations
give the result. The quotient argument now descends as well.
Indeed, after pullback the quotient has the computed support and
flat target, so its kernel in $\OO_{\mathfrak Z}$ is the ideal of
$\mathfrak Z_J$ by the same generic test.

Finally the comultiplication on the full averaging kernel is induced
by the unit of the averaging adjunction. It corresponds to pullback
from two to three flags by Theorem~\ref{thm:even-dt}. In the
representing description its composite with restriction on the two
factors represents the tensor map on objects of the Levi. The
opposite-cell computation above identifies this map with the Levi
tensor map. Geometrically, requiring the first and second, and then
the second and third, flags to have the same partial flag requires
one common partial flag. Hence the composite factors through the
quotient $C_J$ and is pullback to three refinements. This proves
the assertion on comultiplication, including its normalization.
The finite direct image considered above is monoidal. In a
chain of enhanced flags the kernel of the central quotient
changes consecutive frames by a common central translation.
Fixing the lift of one frame then fixes the neighboring lift for
a prescribed lift of the pair. This identifies pushforward of
convolution with convolution of pushforwards by base change.
Alternatively the monoidal identification follows by forgetting
descent in Theorem~\ref{thm:even-dt}. The corresponding pullback on
the coherent side keeps the same flag diagrams, so it preserves
both restriction to equal flags and insertion of the middle flag.
\end{proof}

The negative Borel in Theorem~\ref{thm:even-dt} made the positive
twists ample in the test of Lemma~\ref{lem:even-heart}. To return
to the positive Borel fixed in the introduction, let $\kappa$ be
a Chevalley involution acting by inversion on $T$. Use the
isomorphism of ordinary kernel stacks induced by
\[
 (g,F_1,F_2)\longmapsto(\kappa(g^{-1}),\kappa F_1,\kappa F_2).
\]
This map takes conjugation by $h$ to conjugation by $\kappa(h)$.
It leaves the two Cartan markings unchanged, because the two
inversions cancel on each torus. The same formula on longer
chains commutes with forgetting and repeating flags, so it
preserves convolution and the indicated maps. We make this change
before giving the kernels their circle structures.

The point at which the change is made matters. If the source already
carries loop rotation, the gauge closing a positive turn is $g$. Its
image under the map on gauges is $\kappa(g)$, whereas the positive
closing gauge of the image loop is $\kappa(g^{-1})$. These gauges
are inverse. Thus this geometric map intertwines rotation with inverse
rotation. On $H^2(BS^1,\C)$ it sends $u$ to $-u$, since inversion
takes the universal line to its dual. Preservation of the two Cartan
markings alone gives no period-linear identification of the two
rotation conventions.

\begin{proposition}\label{prop:hecke}
The simple tiltings are self-adjoint. There are triangles
\begin{equation}\label{eq:xi}
 \Delta_s\longrightarrow\Xi_s\xrightarrow{\varepsilon_s}\one\longrightarrow,
 \qquad
 \one\xrightarrow{\eta_s}\Xi_s\longrightarrow\nabla_s\longrightarrow .
\end{equation}
Here $\varepsilon_s\eta_s$ is a unit times the root equation
$1-e^{\beta^\vee}$ for $s=s_\beta$. One has $\Delta_x\Delta_y=\Delta_{xy}$ when
$\ell(xy)=\ell(x)+\ell(y)$, $\Xi_s\Delta_s\simeq\Xi_s$, and products of simple tiltings are
tilting. Furthermore
$\RHom_{\Hcal}(\Delta_z,\nabla_w)=0$ for $z\ne w$, with value $R$ in
degree zero for $z=w$. If $s,i\in S$ and $sz=zi$ with $\ell(sz)>\ell(z)$, then
$\Xi_s\Delta_z\simeq\Delta_z\Xi_i$ after localization at each maximal ideal
of $Z$. The identification can be taken to preserve the counits.
\end{proposition}

\begin{proof}
The standard filtration in Lemma~\ref{lem:par-tilt} for $J=\{s\}$
has quotient $\one$ and kernel $\Delta_s$. Its last map is the counit
of Lemma~\ref{lem:even-incidence}. Taking right adjoints gives the
costandard triangle with $\eta_s$ the mate of the counit. We used
$\Delta_s^{-1}=\nabla_s$ here. This identity and the length-additive
multiplication of standards follow from the cell multiplication and
inverse formulas of \cite[Proposition~3.1.1]{DT25}. Orthogonality of
a standard against a costandard is extension by zero against direct
image, followed on a common cell by evaluation on a regular module.

For the scalar in the triangles, $\RHom(\one,\Xi_s)$ is free on
$\eta_s$ in degree zero, by the second triangle and orthogonality.
The stalk of $\nabla_s$ at the identity cell is the regular system
modulo $1-e^{\beta^\vee}$ in the normalization of the unit.
Indeed the transverse punctured disk has monodromy $\beta^\vee$ in
the frame torus, by the transition function between the two affine
charts in the rank-one flag. Its cochains are the two-term complex
$R\xrightarrow{1-e^{\beta^\vee}}R$, with the extra standard shift
by one. The open--closed triangle and
$\RHom(\one,\nabla_s)=0$ give
$\Ext^1(\one,\Delta_s)=R/(1-e^{\beta^\vee})$.
Applying $\RHom(\one,-)$ to the first triangle identifies the same
module with the cokernel of multiplication by $\varepsilon_s\eta_s$.
Equality of the annihilator ideals gives the formula up to a unit.

For absorption we calculate the fiber of
$C_s C_s\xrightarrow{C_s\varepsilon_s} C_s$. The middle flag inserts
the algebra $p_*\OO_{X_B}$ for $p:X_B\to X_{\{s\}}$, by derived
base change. On a central cover of the rank-one Levi by
$\mathrm{SL}_2$ times a torus, let $z_m$ denote the eigenvalue on
the middle line. This algebra has basis $1,z_m$. Indeed over
$\mathrm{SL}_2\times\bP^1$ the incidence divisor is
$\det(v,gv)=0$ in the line coordinate $[v]$. Its resolution has
terms $\OO(-2)\to\OO$, whose direct images give a rank-two bundle
in degree zero. For noncentral $g$ a cyclic vector identifies the
scheme of eigenlines with the roots of
$z_m^2-\operatorname{tr}(g)z_m+1$, including a double root.
The determinant of the proposed basis cannot vanish only on the
central locus, which has codimension three. The same description
applies over the parabolic since the lines depend only on the Levi
element. Divide $z_m$ by the eigenvalue on the input line to obtain
a function $k$ invariant under the central kernel. Thus $1,k$ are a
basis on the two-flag incidence by faithful flatness. In this basis
the displayed counit is evaluation at $k=1$. Its kernel is free on
$k-1$. Transport through the ordinary equivalence gives
$\Xi_s\Delta_s\simeq\Xi_s$. Using the output line gives the other
absorption identity.

For a standard $\Delta_w$, if $sw>w$, use the first triangle to
filter $\Xi_s\Delta_w$ by $\Delta_{sw}$ and $\Delta_w$. If $sw<w$,
write $\Delta_w=\Delta_s\Delta_{sw}$ and use absorption. Induction
gives standard filtrations of all words. Taking adjoints gives
costandard filtrations.

For the last identity conjugate the standard triangle for $\Xi_i$ by
$\Delta_z$. The outer terms become $\Delta_s$ and $\one$. Its class generates
$\Ext^1(\one,\Delta_s)=R/(1-e^{\beta^\vee})$ because conjugation is an
equivalence and transports the scalar action by $z$.
Over $Z_\mi$ the ring $R\otimes_Z Z_\mi$ is semilocal since $R$ is finite
over $Z$. A unit modulo the root equation lifts to a unit there, by prescribing
nonzero residues also at the finitely many maximal ideals off that equation.
Rescaling the $\Delta_s$ term thus identifies the two triangles over $Z_\mi$.
\end{proof}

\begin{lemma}\label{lem:even-words}
The ordinary equivalence restricted to the finite kernels admits a
monoidal lift to circle-equivariant coherent kernels on $\mathfrak Z$.
It uses the trivial circle on the finite category and actual rotation
on the Steinberg stack. After extension of scalars to $P$ it is
fully faithful.
\end{lemma}

\begin{proof}
By Proposition~\ref{prop:hecke}, filtering the source by standards
and the target by costandards shows that maps between averaging words
are concentrated in degree zero and finite free over $R$ on each side.
The same argument includes arbitrary parabolic tiltings as additional
objects, as well as sums and summands. The words alone
generate the finite compact category as a thick subcategory. In fact a reduced word for $w$
has one top standard $\Delta_w$ and all its other terms have smaller
length. Induction on length recovers the standards, which generate by
the cell filtration and the regular module on each cell.

In fact every $\Xi_J$ is a retract of a finite sum of words.
To see why, adjoin the $\Xi_J$ to the additive category of words.
Mapping complexes in this larger category are still concentrated in
degree zero. Its bounded homotopy category therefore realizes fully
faithfully in the finite category, by the truncation argument below.
By generation, $\Xi_J$ is a retract of a bounded complex of sums
of words. Represent both maps of the retraction by chain maps in
the larger category. Since $\Xi_J$ is a complex in degree zero,
their composite is the identity already in that degree. The term
in degree zero of the complex of words gives the claimed retraction.
Thus all products of the parabolic tiltings are covered by the same
mapping calculation.

Give the kernels $C_J$ their structure sheaf equivariance for rotation.
This is the circle acting on the loop diagram of two flags, with the
common holonomy as closing gauge. The convolution diagram of several
flags gives the corresponding equivariant structures on products.
For two words with ordinary mapping complex $D$ the equivariant
mapping complex is $D^{hS^1}$. Since $D$ is concentrated in degree
zero, the circle action on it is trivial with unique coherent
trivialization fixing the fiber. Indeed the automorphisms of a vector
space form a discrete group and $BS^1$ is simply connected.
Consequently $D^{hS^1}=H^0(D)\otimes\C[u]$, and all ordinary maps
lift uniquely in degree zero. The same calculation applies in every
arity to maps of products. Thus the tensor constraints, the maps of
adjunctions and their identities lift as well. In particular no
choice of equivariance on the whole affine category enters here.

For completeness, the additive category of words and summands presents
the finite compact category by taking bounded complexes and splitting
idempotents. Indeed the nonpositive truncations of the ordinary mapping
complexes are closed under composition and identify by quasi-isomorphisms
with both the original complexes and their degree-zero cohomology.
The realization on bounded complexes is then fully faithful by finite
cones and essentially surjective by generation. On the equivariant side
the spaces of maps between lifted words are discrete, so the lifted
additive functor extends by finite totalizations and retracts.
Applying this construction separately in each variable extends the
monoidal constraints. After inverting $u$ the mapping formula on words
is the ordinary formula tensored with $P$. Finite cones and retracts
give full faithfulness on the entire periodized compact category.
\end{proof}

\begin{lemma}\label{lem:even-standards}
The images of $\Delta_w$ and $\nabla_w$ are supported on positions
$\leq w$. On removing the strict boundary their restrictions are
direct images of the unshifted structure line of $[J_w/J_w]$,
where $J_w=B\cap{}^wB$. The former is left orthogonal to objects
supported on the strict boundary, and the latter is right orthogonal
to them.
\end{lemma}

\begin{proof}
Use a reduced expression $w=s_1\cdots s_l$. The product
$C_{s_1}\cdots C_{s_l}$ is the direct image of the structure sheaf of
the derived loop stack of the corresponding chains of flags modulo $G$.
Indeed the loop functor preserves fiber products and the successive
kernels are the structure sheaves of the loop correspondences.
The endpoint position is at most $w$. Over position $w$ each step
has to be nontrivial and the intermediate flags are uniquely determined.
This is an isomorphism of varieties by the length-additive Bruhat cell
multiplication formula, hence remains one on derived loops.
The resulting loop stack on this open is $[J_w/J_w]$. In the products
of the fibers or of the cofibers in \eqref{eq:xi} every term with
a deleted letter vanishes there, since its endpoint length is $<l$.
The all-averaging term has degree zero in both products. Thus both
restrictions are the indicated line, also with their equivariant
structures.

For any lower ideal these restrictions generate its successive
quotients by Proposition~\ref{prop:positions} in the even case.
By induction the supported compacts are generated by the images
of the standards in the ideal, and equally by the costandards.
More explicitly, after quotient by the preceding support the new
line generates up to summands. The inverse image of its thick
closure is the thick closure of a lift together with the preceding
support, by the Verdier quotient property. Now use the costandards
on the strict boundary for the first orthogonality and the standards
there for the second. Both follow from Lemma~\ref{lem:even-words}
and Proposition~\ref{prop:hecke}.
\end{proof}

\begin{theorem}\label{thm:even-kernels}
There is a monoidal equivalence
$\Phi_G^{\rm ref}:\Hcal_\per\xrightarrow{\sim}\Tcal(\mathfrak Z)$ preserving
the two ordered Cartan actions and the positive period. Under this
equivalence $\Xi_J$ acts on $\Tcal(V_G)$ by $p_J^*p_{J*}$ for the
projection forgetting the refinement of type $J$.
\end{theorem}

\begin{proof}
Full faithfulness on compacts is Lemma~\ref{lem:even-words}.
Generation for the full ideal in Lemma~\ref{lem:even-standards}
gives essential surjectivity after taking retracts. Ind-completion
gives the equivalence. The two markings come from the unit scalars
computed in Lemma~\ref{lem:even-heart}, with descent for general $H$
as in Lemma~\ref{lem:par-tilt}. The equivariant lift uses the same
class $u$ throughout.

To see the action, form $\mathfrak Z\dprod_{X_B}V_G$ using the
input flag and the boundary map. Pull back the external product of
a kernel and an odd object, then push to $V_G$ by the output flag.
This preserves bounded coherence. Indeed the first operation uses
the diagonal of the smooth stack $X_B$ and so has finite Tor
dimension, and the second map is proper. On multiple flags the
projection formula and proper base change give composition by
forgetting intermediate flags. The common holonomy on all these
flags is $a^2$, so the diagrams are equivariant for the original
boundary circle. The action thus descends to the balanced tensor
product over $\Perf(\C[u])$, then to its localization and
Ind-completion. Lemmas~\ref{lem:par-tilt} and
\ref{lem:even-incidence} give the formula and the adjunction maps.
\end{proof}

\section{Spectral generators for pure inner forms}\label{sec:seeds}

We now let a finite kernel act on $\Tcal(V_G)$ through
$\Phi_G^{\rm ref}$ of Theorem~\ref{thm:even-kernels}. Thus
$\Delta_w$ and $\Xi_s$ in this section denote the images of
these kernels. None of our calculations assumes an equivalence
of the two module categories.

We construct the spectral object in two steps. In the minimal Levi the
sign character has an extension for which both open adjunctions hold.
We then impose stability of the parabolic in $G$. The point of using
the entire Levi torus is to retain the norm marking throughout.

\subsection{Induction from a stable parabolic}

\begin{proposition}\label{prop:stable}
Let $J$ be $\theta$-stable and let $L_J$ be the dual Levi. Use the full
Cartan and the odd lift $(r_G/r_{L_J})^{-1}\tau$. For a $\theta$-fixed
cocharacter zero on $J$ and strictly positive on the radical of $P_J$,
the functor $k_{J*}q_J^*$ of \eqref{eq:parabolic-seed} is fully faithful on
the weight-zero subcategory. It preserves compact objects and intertwines
the $J$-parabolic averaging functors and their adjunctions. These
identifications respect composition and the boundary circle.
\end{proposition}
\begin{proof}
Write $P_J=L_J U$ and let $\lambda$ denote the chosen cocharacter.
Such a cocharacter can be obtained by summing the fundamental coweights
outside $J$, clearing denominators and adding its $\theta$-translate.
Fix the first Borel. On the stable locus the odd element is $u a_L$,
with $u\in U$ and $a_L$ an odd Levi element. Its square belongs to the
Borel precisely when the Levi square belongs to the Levi Borel. This is
also a derived identity, since the Borel is the inverse image of its
Levi Borel. Thus $q_J$ has the entire smooth $U$-coordinate over the
Levi atlas, with the $U$-gauge still acting. Flat pullback and closed
direct image preserve bounded coherence.

Here is the normal calculation for $k_J$. On the open cell
$U^- L_J U$ write $x_i$ for the opposite radical coordinates. These
functions have strictly positive $\lambda$-weights. The Koszul
variables $\eta_j$ for the negative non-Levi directions of the
square equation also have positive weights, and the Levi variables
$\zeta_a$ have weight zero. Near the stable locus the differentials are
\[
 d\eta_j=\sum_i a_{ji}x_i,\qquad
 d\zeta_a=g_a+\sum_i b_{ai}x_i,
\]
where $g_a$ are the Levi equations. Indeed restriction to $x=0$ gives
the parabolic computation just made. One can take homogeneous coefficients
by the torus grading. These coordinates are obtained by using the big
cell at the base flag for the image of that flag under the square,
which contains the locus in question.

Let $\mathscr R$ be this Koszul algebra. To resolve the quotient by
$(x_i,\eta_j)$ first adjoin $p_i$ of degree $-1$ with $dp_i=x_i$.
Then replace $\eta_j$ by $\eta'_j=\eta_j-\sum_i a_{ji}p_i$ and
$\zeta_a$ by $\zeta'_a=\zeta_a-\sum_i b_{ai}p_i$. Their differentials
are $0$ and $g_a$. Adjoin $u_j$ of degree $-2$ with $du_j=\eta'_j$.
Cancelling the two sets of contractible pairs leaves the Levi algebra
tensored with $\OO(U)$. In particular we may tensor this resolution
over the Levi algebra, acting through the $\zeta'_a$, with a bounded
above semifree resolution of the Levi source in weight zero.

For the weight calculation it matters that the new variables
$p_i,u_j$ have the same positive weights as $x_i,\eta_j$,
respectively. The corrected variables $\zeta'_a$ still have
weight zero. Thus the terms in the resolution containing none
of $p_i,u_j$ use only the Levi resolution and coefficients on $U$.
In Hom into a second pulled back object, every generator involving a
$p_i$ or $u_j$ contributes a strictly negative weight. The functions
of $U$ have nonpositive weights with constants in weight zero.
In each degree only finitely many resolution terms occur because
the target is bounded. Taking the $U$-gauge into account adds only
negative weights in positive normalized cochain degrees, as in
Lemma~\ref{lem:torus-weight}. This argument applies to the cohomology
of the intrinsic Hom before taking gauge invariants, so no choice of
a $U$-equivariant system of coordinates is needed. The weight-zero map
is exactly the original Levi Hom, which descends under the remaining
Levi Borel. This proves full faithfulness.

For $s\in J$ a change of refinement in a common $s$-partial flag
does not change the $J$-parabolic. On the stable locus the choices of
refinement are precisely those of the Levi. The defining derived
squares for forgetting and restoring the refinement are Cartesian,
as is seen by imposing the square equation in the common parabolic.
Proper base change and flat pullback identify the two pull--push
operations. Applying the same squares to the diagonal and to triples
identifies the units, counits and their composites. All constructions
use the same closing gauge or its Levi projection. Taking circle
invariants and inverting $u$ preserves the comparisons. In the weight-zero
category every invariant compact is obtained from bounded invariant
objects of weight zero up to retracts, since the central weight
decomposition is preserved by the circle.
\end{proof}

\subsection{The sign character in the Levi}

We prove the extension assertion first on an ordinary flag variety. The
following argument will let us check cleanness on the simple projections
without an induction over the singularities of orbit closures.

\begin{lemma}\label{lem:detect-support}
Let an algebraic group $K$ act on the flag variety $\Bcal$ through a
subgroup of the flag group, with finitely many orbits. Let $M$ be a
bounded equivariant constructible complex vanishing on the dense orbit.
If $(f_s)_* M=0$ for all simple projections $f_s$, then $M=0$.
\end{lemma}
\begin{proof}
Otherwise choose an orbit $D$ of maximal dimension among those with
nonzero stalk. Its closure is proper. For some $s$ one has
$f_s^{-1}f_s(\overline D)\ne\overline D$. Indeed the inverse image of
$\overline D$ in the flag group would otherwise be stable on the right
under all minimal parabolics, which generate the group. For this $s$ the
generic fiber on $D$ is zero dimensional. A one-dimensional fiber would
contain an open subset of a projective line, and equivariance would give
the entire inverse image of $f_s(D)$ in $\overline D$, hence also its
closure. It follows that $\dim f_s(D)=\dim D$. Any other orbit with
nonzero stalk meeting a fiber over $f_s(D)$ surjects onto $f_s(D)$
and has dimension at most $\dim D$. Thus on such a fiber there are
only finitely many nonzero stalks, at least one of which comes from $D$.
Proper base change gives their direct sum as the stalk of $(f_s)_*M$,
a contradiction.
\end{proof}

Let $L_s$ denote for the moment the simply connected cover of the
derived group of $L=L_I$, and $T_s$ its Cartan. The subscript in $L_s,T_s$
here denotes the semisimple factor. Write $a_*$ for the opposite lift
of square one from Lemma~\ref{lem:intrinsic} in $L_s$. Its action on
$T_s$ is inversion. Let $K=Z_{L_s}(a_*)$ and let $j_0$ include the
locus of flags $F$ opposite $a_* F$ in $\Bcal_{L_s}$. This is one $K$-orbit.
Indeed after framing the pair, the possible odd elements are $t a_*$,
and conjugation by $h\in T_s$ changes $t$ by $h^2$. Its stabilizer is
$T_s[2]$. The quotient therefore has the form $B(T_s[2])$.

\begin{lemma}\label{lem:sign-orbit}
Let $\mathcal E$ be the equivariant local system on this open orbit with
character $-1$ on every $\gamma_i^\vee(-1)$ for $i\in I$. Then
$j_{0!}\mathcal E\to j_{0*}\mathcal E$ is an isomorphism, and both
extensions have zero direct image along every simple projection.
\end{lemma}
\begin{proof}
The simple coroots are a basis of the cocharacter lattice of $T_s$,
so they specify the character uniquely. On the simple flag line through
the base point the automorphism $\Ad(a_*)$ interchanges the two root
groups of the pinned $\mathrm{SL}_2$. It acts there by conjugation by an
antidiagonal matrix. Its connected centralizer in that $\mathrm{SL}_2$
is a torus. In an eigenbasis this torus acts by $x\mapsto t^2x$ on the
projective line. The base flag is in the open orbit $\C^\times$ since
it is interchanged with the opposite point. The two remaining points
are fixed by the torus and cannot belong to the open $K$-orbit, whose
stabilizers are finite. By $K$-equivariance this describes every fiber
meeting the open orbit.

A loop around zero lifts under $t\mapsto t^2$ to a path ending at
$\gamma_i^\vee(-1)$. The monodromy is $-1$. The circle cochain complex
has differential $-1-1$, an isomorphism, so ordinary and compactly
supported cohomology on this punctured line vanish. Proper base change
gives $(f_i)_*j_{0!}\mathcal E=0$ and duality gives
$(f_i)_*j_{0*}\mathcal E=0$. The cone of the extension map has zero
restriction to the open. The symmetric subgroup $K$ has finitely many
flag orbits, by the finite-orbit theorem for symmetric pairs
\cite[\S4]{IY25}. Lemma~\ref{lem:detect-support} kills the cone.
After the dimension shift this common extension is the intersection
complex, by the image description of intermediate extension.
\end{proof}

\begin{lemma}\label{lem:sign-sc}
In the odd parameter category of $L_s$ the free sign line on the
opposite open has a compact extension representing both adjunctions to
open restriction. Its direct image under each simple projection is zero.
\end{lemma}
\begin{proof}
We use the local description proved in Section~\ref{sec:local}.
We specify exactly the part needed here. The proof of
Lemmas~\ref{lem:semisimple}, \ref{lem:slice} and~\ref{lem:untwist}
uses only the square map and the flag projections. It applies before
choosing any extension. Over the central character of the identity,
the objects supported on the semisimple odd class of $a_*$ form the
periodic category of $D$-modules on $[\Bcal_{L_s}/K]$. The closing
twist is trivial since $a_*^2=1$. On the opposite open the same
description is the category on $B(T_s[2])$. There are no formal
directions there since the stabilizer is finite. Thus the character
line corresponds to the periodized $\mathcal E$, with the common
shift for the chosen inverse image convention. Restriction and proper
direct image correspond to the same operations on these quotients.

Take the common extension of Lemma~\ref{lem:sign-orbit} under this
identification. The Riemann--Hilbert comparison and the adjunction
argument after Theorem~\ref{thm:rh} give both adjunctions for arbitrary
targets on the slice. The line on the open is compact since $T_s[2]$
is finite, and restriction preserves sums, so its left extension is
compact there. Its simple direct images vanish. The other semisimple
classes are orthogonal and have empty opposite open. This gives both
adjunctions in the whole subcategory supported over the identity.

Write $E$ for this extension and $j$ for the opposite open in the
odd parameter stack. Let $\mi=(f_1,\ldots,f_c)$ be the maximal ideal
of the identity central character. The right adjoint $\Gamma_\mi$
to inclusion of the supported category preserves sums by the Koszul
formula of Lemma~\ref{lem:torsion-end}. Thus $E$ stays compact in the
ambient category. We will need the adjunction in the other direction
as well. Each $f_i$ acts nilpotently on $E$. Indeed $E$ is a retract
of a finite construction from bounded equivariant coherent objects
supported on this fiber. On a coherent sheaf this follows from its
ideal filtration. On an extension of two objects killed by $f_i^p$
and $f_i^q$, multiplication by $f_i^q$ factors through the first
object, so $f_i^{p+q}$ acts by zero. This also treats bounded
truncations, cones and retracts.

For arbitrary $M$ the cone of $\Gamma_\mi M\to M$ is the finite
\v Cech complex with terms $M[(f_{i_1}\cdots f_{i_k})^{-1}]$,
$k\geq1$. On maps in either direction between $E$ and any such term,
multiplication by $f_{i_1}$ is both nilpotent and invertible. These
mapping complexes are therefore zero. On $j$ the square is one, so
all these localizations restrict to zero. The two comparisons in
the ambient category are now
\begin{align*}
 \RHom(E,M)&\simeq\RHom(E,\Gamma_\mi M)
             \simeq\RHom(j^*E,j^*M),\\
 \RHom(M,E)&\simeq\RHom(\Gamma_\mi M,E)
             \simeq\RHom(j^*M,j^*E).
\end{align*}
In each line the second equivalence is the adjunction on the supported
category. If $c=0$ the \v Cech complex is empty and the same proof
applies. Each simple projection preserves the central character.
Its direct image of $E$ thus lies in the supported category where
we have already proved that it is zero.
\end{proof}

\begin{lemma}\label{lem:central-factor}
Let $C=Z(L)^\circ$ with its induced involution. On the product cover
$L_s\times C$, the product of the extension in Lemma~\ref{lem:sign-sc}
and any surviving free line of the odd torus $C$ is a compact two-sided
extension of its open line. All its simple direct images vanish.
\end{lemma}
\begin{proof}
The odd parameter stack upstairs is the product of the two stacks with
diagonal boundary rotation. Let $Q$ be the chosen regular line of the
torus, and $Q'$ any other surviving line. For invariant coherent
complexes $E,E'$ on the first factor the maps from $E\boxtimes Q$
to $E'\boxtimes Q'$ vanish if the characters differ. If they agree,
the maps are the maps from $E$ to $E'$ tensored over $\C$ with
$\OO(C/(1-\theta)C)$. Indeed before invariants this follows from the
torus quotient, where the two identical characters cancel. The action
on this last ring is trivial. The mapping complexes before invariants
are bounded below, so the finite-skeleton calculation of
Lemma~\ref{lem:localization} commutes with this tensor product in each
degree. We then invert the single common $u$. This calculation extends
to retracts and finite cones. In particular exterior product by $Q$
defines an exact functor on compact Tate objects.

On every reduced position closure for the product one can choose the
extensions of Lemma~\ref{lem:minor} to be such exterior products. By
Proposition~\ref{prop:positions} they suffice to test both adjunctions
on compacts. The preceding map calculation reduces these tests to
Lemma~\ref{lem:sign-sc}. The adjunctions extend to arbitrary objects
because restriction preserves compact objects and sums, and the two objects
representing the adjunctions on the open and the product are compact.
For the right adjunction use that mapping out of a colimit is a limit.
The simple projections act on the first factor, so their direct images
vanish by the same lemma.
\end{proof}

\begin{proposition}\label{prop:clean}
In $L=L_I$ let $j$ be the opposite open and let $F_0$ be its regular
line of character $\chi_\xi$ from \eqref{eq:sign}. There is a compact
object $e_\xi$ with $j^*e_\xi=F_0$ such that for every $M$ restriction gives
\begin{align*}
 \RHom(e_\xi,M)&\simeq\RHom(F_0,j^*M),\\
 \RHom(M,e_\xi)&\simeq\RHom(j^*M,F_0).
\end{align*}
All simple direct images of $e_\xi$ in $L$ vanish, and
$\REnd(e_\xi)\simeq A\otimes P$. On the simply connected semisimple
cover the character is that of Lemma~\ref{lem:sign-orbit}.
\end{proposition}
\begin{proof}
Let $D$ be the finite central kernel of $L_s\times C\to L$.
Its projection to $Z(L_s)$ is injective since $C$ embeds in $L$.
The involution $w_I\theta$ inverts $T_s$ and $w_I$ fixes the center.
Consequently $\theta(d)=d^{-1}$ for $d\in D$. The positive coroot sum
maps to the positive coroot sum, so the isogeny extends to the pinned
odd lifts with their actual squares.

Write $\pi$ for the induced map of parameter stacks and $\pi_o$ for its
restriction to the opposite opens. On the incidence atlas, with the
common flag variety, lifting the odd element is a $D$-torsor. The square
acts on the flag independently of the lift. This identifies also the
derived equations by base change. Gauge by $d$ translates a lift by
$d^2$, whereas deck translation by $d$ multiplies it by $d$. Dividing
first by the ineffective gauge subgroup $D[2]$ shows that $\pi$ factors
as a $BD[2]$-gerbe followed by a finite \'etale $D/D^2$-torsor.
On the gerbe the trivial-character projection is both adjoint to
pullback on the left and on the right. For the torsor the two adjunctions
are given by the finite sum and the trace pairing. They preserve bounded
coherence, commute with the closing square and therefore descend to
the compact Tate categories. The same description works on the open
and on partial flags.

The pullback $\pi_o^*F_0$ has the prescribed signs on $T_s[2]$
by \eqref{eq:sign}, and a character trivial on the connected central
stabilizer. Its line on the quotient torus can be trivialized since the
Laurent polynomial ring is factorial. Let $\widetilde E$ be its extension
from Lemma~\ref{lem:central-factor}. For example, one adjunction gives
\[
 \RHom(M,\pi_*\widetilde E)
 \simeq\RHom(\pi^*M,\widetilde E)
 \simeq\RHom(\pi_o^*j^*M,\pi_o^*F_0)
 \simeq\RHom(j^*M,\pi_{o*}\pi_o^*F_0).
\]
In the other direction the same two adjunctions give
\[
 \RHom(\pi_*\widetilde E,M)\simeq
 \RHom(\widetilde E,\pi^*M)\simeq
 \RHom(\pi_o^*F_0,\pi_o^*j^*M)\simeq
 \RHom(\pi_{o*}\pi_o^*F_0,j^*M).
\]
Both maps are restriction, since the units and traces commute with
restriction. Let $m=|D/D^2|$. On the gerbe the pullback of $F_0$
is in the trivial $D[2]$-character, so its adjunction composite is
the identity. On a trivializing open of the torsor the unit is the
diagonal map into $m$ copies and the trace is their sum. Consequently
the unit $\iota$ and trace $\mathrm{tr}$ for $\pi_o$ satisfy
$\mathrm{tr}\,\iota=m\id_{F_0}$. The endomorphism
$m^{-1}\iota\,\mathrm{tr}$ of $\pi_{o*}\pi_o^*F_0$ is an idempotent
with image $F_0$.

Apply the first restriction formula to $M=\pi_*\widetilde E$.
It identifies the two endomorphism algebras, so this idempotent
lifts to $\pi_*\widetilde E$. Let $e_\xi$ be its image. Compact
objects are closed under retracts. Taking the corresponding summands
in the two restriction formulas gives exactly the two asserted
adjunctions. For the simple projection $p_i$ and its lift
$\widetilde p_i$, let $\pi_i$ be the map on partial flags. Then
$(p_i)_*\pi_*\widetilde E=(\pi_i)_*(\widetilde p_i)_*\widetilde E=0$
by Lemma~\ref{lem:central-factor}. The summand has the same vanishing.
Finally restriction identifies $\REnd(e_\xi)$ with $\REnd(F_0)$,
which is $A\otimes P$ by Lemma~\ref{lem:torus-weight}.
\end{proof}

\begin{lemma}\label{lem:seed}
The object $X_{\rm s}=k_*q^*e_\xi$ is compact, supported in positions
$\le w_I$, and killed by $\Xi_i$ for $i\in I$. In the quotient at $w_I$
it gives exactly the free line of character $\chi_\xi$ with norm $N$.
\end{lemma}
\begin{proof}
A cocharacter as in Proposition~\ref{prop:stable} for $J=I$ belongs
to $(T^\delta)^\circ$. It acts trivially on $F_0$. By the two
adjunctions of Proposition~\ref{prop:clean} no other weight can occur
on $e_\xi$, since the corresponding summand would have zero restriction
and hence zero identity. Apply Proposition~\ref{prop:stable} and the
vanishing of the simple direct images. The two flags over a stable
parabolic have relative position in $W_I$. At the maximum they are
opposite in the Levi. In the atlas used for Proposition~\ref{prop:stable}
the intersection group is $T U$, and restriction gives the pullback
of the Levi line. In fact $\tau_L=(r_G/r_L)^{-1}\tau$, so
$r_L^{-1}\tau_L=r_G^{-1}\tau$. Since $r_G/r_L$ is central in the Levi, the two lifts satisfy
$r_L^{-1}n_{w_I}\tau_L=r_G^{-1}n_{w_I}\tau$.
This identifies the marking and proves the last assertion.
\end{proof}

\subsection{How the generators reach the other positions}

For a position $z$ write $D_z=T^{z\theta}$ and let $C_{z,\chi}$ be the
direct image of the line of Lemma~\ref{lem:minor} for a character of
$\pi_0(D_z)$. Write $p_s$ for the projection forgetting the $s$-step of
the flag. In the second flag it forgets the $\theta(s)$-step. We describe
the coefficient that $p_s^*p_{s*}$ produces on the largest position in
one such fiber. All the positions in this subsection are odd.

\begin{lemma}\label{lem:panel}
Let $s$ be a left descent of $w$ and let $v$ be the minimum of
$W_s w W_{\theta(s)}$, where $W_s=\{1,s\}$. The objects
$p_s^*p_{s*}C_{v,\lambda}$ are supported in positions $\le w$.
As $\lambda$ varies their images in the quotient at $w$ generate
\begin{enumerate}
\item every character factor if $sw\ne w\theta(s)$,
\item precisely the factors with $\chi(\gamma_s^\vee(-1))=1$ otherwise.
\end{enumerate}
In the first case the correspondence identifies the two torus quotients
by a change of frame, and the image of each free line is a free line.
\end{lemma}
\begin{proof}
The other descent is $\theta(s)$ on the right since $\theta(w)=w^{-1}$.
The double coset has four elements with minimum $sw\theta(s)$ in the
first case, and two with minimum $sw$ in the second. Both minima are
twisted involutions. The full pair variety maps smoothly to the partial
pair variety with fiber $\bP^1\times\bP^1$. The inverse image of the
partial orbit has dense full position $w$, so the inverse image of its
closure is the closure of $w$. This proves the support assertion.

Remove the strict boundary of the partial orbit. Let $S_p$ denote its
intrinsic transport stack and $r_v,r_w$ the maps from the two extreme
positions. Let $F_\lambda$ be the line at $v$. The coefficient at $w$ is
\begin{equation}\label{eq:panel}
 r_w^* r_{v*} F_\lambda .
\end{equation}
Here is the base change in this formula. Let $O_p$ be the partial
orbit and $\widetilde O_p$ its inverse image in the space of
full pairs. The map of pair spaces is smooth, so this inverse
image is also the derived inverse image. The equation which
identifies a pair with its translate in reversed order is a
homotopy equalizer. Such a limit commutes with fiber products.
Consequently the derived base change of the full transport stack
along the inclusion of $S_p$ is the intrinsic transport stack on
$\widetilde O_p$. The map out of the minimum factors through
$S_p$. Pulling its direct image back along $p_s$ and restricting
to the maximum, open in $\widetilde O_p$, gives the closed direct
image of \eqref{eq:panel}. Proposition~\ref{prop:positions}
identifies its coefficient.

In the four-element case, at the minimum the partial stabilizer adds
the two negative root spaces for $\gamma_s$ and $v\theta(\gamma_s)$
to the respective Borels before intersecting. They are distinct and
neither occurs in the other Borel, by minimality. Both intersection
groups are connected and generated by the common torus and common
root groups. Thus the stabilizer does not change and $r_v$ is an
isomorphism. For the maximum the change of frames by
$s,\theta(s)$ takes the involution $v\theta$ of $T$ to
$w\theta=s(v\theta)s$. Hence $s$ identifies the two fixed
tori, including their component groups. On the quotient tori
the same map is followed by the translation comparing the
chosen lifts. The pullback of a character line is therefore a
line with the transported stabilizer character, and each
character occurs.

In the two-element case $w\theta(\gamma_s)=-\gamma_s$ and
$v\theta(\gamma_s)=\gamma_s$. The partial stabilizer has common
rank-one Levi for $\pm\gamma_s$. Its two projective lines are identified
by the graph of the minimum orbit, whose stabilizer is a Borel in that
Levi. In this identification odd transport interchanges the two lines
and acts by a projective transformation exchanging the two distinct
points of a maximal pair. In coordinates placing the points at zero
and infinity this transformation is $x\mapsto c/x$, $c\ne0$. Its two
fixed points are the minimum refinements. The equation $x^2=c$ is
\'etale, so there is no higher derived fiber. The pullback
\eqref{eq:panel} is the sum over the two refinements, locally on the
torus atlas.

Let $D=D_w$, $D'=D_v$ and $K_0=\ker(\gamma_s|_D)$. The action on the
two refinements is by $\gamma_s(d)=\pm1$, with kernel $K_0$. This
kernel is central in the common Levi, so conjugating either fixed flag
to the standard one preserves its inclusion into $D'$. Both fibers
have the same $K_0$-character $\lambda|_{K_0}$. The two involutions agree
off the coroot direction, where the sign changes from negative to
positive at $v$. Thus
\[
 (D')^\circ=D^\circ\gamma_s^\vee(\bG_m),\qquad
 K_0\cap(D')^\circ=D^\circ\langle\gamma_s^\vee(-1)\rangle .
\]
The second equality follows by evaluating $\gamma_s$ on the first
and using $\gamma_s\gamma_s^\vee(t)=t^2$. A character of $\pi_0(D)$
restricts to a character extending from $K_0$ to $\pi_0(D')$ exactly
under the sign condition of the lemma, by extension of characters of
finite abelian groups. If the two points are interchanged the resulting
representation is induced from $K_0$. If both points are fixed we get
two copies of the same character. Hence each allowed factor occurs
with positive constant rank and the others vanish. Even if the two
refinements are permuted over the base, each nonzero character summand
is a vector bundle of positive rank on an affine torus. It generates
there, since the trace divided by the rank splits the unit in the
tensor product with its dual, and the dual is finite projective.
\end{proof}

\begin{proposition}\label{prop:odd-generation}
The translates $\Delta_w X_{\rm s}$ over all pure labels and $w\in W$
compactly generate $\Tcal(V_G)$.
\end{proposition}
\begin{proof}
Take the thick subcategory generated by these objects. It is stable
under simple averaging since the cell standards generate the compact
kernel category. Induct over a linear extension of Bruhat order.
Assume that the preceding supported category is contained in this
subcategory. By Lemma~\ref{lem:panel} the only possibly missing character
at $w$ has
\[
 w\theta(\gamma_s)=-\gamma_s,\qquad
 \chi(\gamma_s^\vee(-1))=-1
 \quad\text{for every left descent }s\text{ of }w .
\]
Let $I$ be this descent set. The involution $w\theta$ acts as $-1$ on
its root span. For $s\notin I$, $w\theta(\gamma_s)$ is positive since
$s$ is not a left descent and $w\theta$ is an involution. It is outside
the span of $I$, so $w_I$ preserves its positivity. On the simple roots
in $I$ the product $w_I w\theta$ also gives positive roots. Thus
$w_I w\theta$ preserves the positive system, forcing $w=w_I$ and then
$\theta I=I$. Lemma~\ref{lem:labels} gives the required label and
Lemma~\ref{lem:seed} gives the missing free line. This also covers the
first position, where $I$ is empty. The image therefore generates the
quotient up to retracts. Since the kernel was already included, the
Verdier quotient by our thick subcategory kills every object at this
stage. Proposition~\ref{prop:positions} completes the induction.
\end{proof}

\subsection{Maps between spectral translates}\label{sec:returns}

In this subsection write $X_\xi$ for $X_{\rm s}$ of label $\xi$. To calculate
$\RHom(\Delta_w X_\xi,X_\zeta)$ one must impose three positions on a common
odd element $a$ and two flags $F_o,F_i$. In output-first order these are
\[
 \pos(F_o,F_i)=w,\qquad
 \pos(F_i,aF_i)=w_I,\qquad
 \pos(F_o,aF_o)=w_J,
\]
where $I$ is the minimal type of $\xi$ and $J$ that of $\zeta$. We first explain
why the equalities can be imposed simultaneously. We then determine when they
have a solution and compute the contribution of the derived intersection.
This last step is needed even when the classical intersection is smooth.

Write $\mathbb D$ for coherent duality with the dualizing complex. We use it on
compact objects. The parameter and kernel stacks have quasi-smooth atlases, so
duality on bounded coherent complexes is involutive. It carries circle descent
maps to their inverse transposes, since pullback by an isomorphism preserves the
dualizing complex. It therefore gives duality also after inversion of $u$ and
passage to retracts. On a smooth quotient of the form $[C a_0/C]$, with $a_0$
normalizing $C$ and $C$ acting by conjugation, the dualizing complex is a
trivial line in degree zero. Indeed right translations identify the tangent
bundle with the adjoint representation, and its determinant cancels that of the
infinitesimal action. The cancellation is equivariant for the closing gauge.

\begin{lemma}\label{lem:open-lines}
Let $d\in W$. Each of $\mathbb D\Delta_d$, $\mathbb D X_\xi$ and $X_\zeta$ can be written
as a filtered colimit of the form
\begin{equation}\label{eq:open-lines}
 \colim_{n\geq 0} i_*(F\otimes L^n),
 \qquad F\otimes L^n\xrightarrow{\ h\ } F\otimes L^{n+1}.
\end{equation}
Here $i$ is a closed inclusion of a classical support, $F,L$ are lines, and
the nonvanishing locus of the section $h$ of $L$ is the exact position in
the corresponding variable. The three lines there are the structure sheaf
of the kernel position, the dual of the input character line, and the output
character line. In particular $X_\xi$ is both left and right orthogonal to
objects supported strictly below $w_I$.
\end{lemma}

\begin{proof}
We first explain why the calculation of Lemma~\ref{lem:minor} still applies
after the closed direct image $i_*$. By adjunction an ambient bounded
coherent test $H$ becomes $\LL i^*H$ on the support. This complex may
be unbounded below, but it is bounded above with a resolution by finitely
many free cells in each degree locally. Against the heart objects
$F\otimes L^n$ only a finite part of this resolution contributes in each
degree, independently of $n$. Thus localization at $h$ and the
finite-skeleton argument of that lemma compute maps into
\eqref{eq:open-lines} by restricting $\LL i^*H$ to the nonvanishing
locus. It follows that \eqref{eq:open-lines} is right orthogonal
to the boundary, and the map from its first term becomes an equivalence
modulo the boundary, since the transition cones are supported there.
These two properties identify the right extension uniquely. Indeed in
the ind-category the quotient by the localizing subcategory generated by
the compact boundary objects identifies its right adjoint image with their
right orthogonal.

For the kernel, use the reduced closure of the exact position in
$V^{\rm ev}$. Its top is $[C/C]$ with $C=B\cap{}^dB$.
By Lemma~\ref{lem:even-standards} the standard has top line $\OO$ and is
left orthogonal to the strict boundary. Its dual is right orthogonal with
the same top line. Lemma~\ref{lem:localization} identifies these top
restrictions in the quotient, so \eqref{eq:open-lines} gives the dual.

For the other variables, first use the opposite open in the minimal Levi.
By Proposition~\ref{prop:clean} the compact extension and its dual are both
right extensions, the latter by dualizing the left extension adjunction.
Their top lines are dual to one another by the determinant calculation
above. Use \eqref{eq:open-lines} on the reduced closure of this open and
apply $k_*q^*$ of \eqref{eq:parabolic-seed}. The functor commutes with
duality on compact objects. Indeed $k$ is proper, and $q$ is smooth with
relative tangent complex consisting of the radical Lie algebra in two
successive degrees, once for the radical coordinate and once for the gauge.
The two determinants carry the same Levi action and cancel. Pullback along
$q$ is flat and $k$ is a closed immersion. Thus the new terms are again
closed direct images of lines in the heart. The new open is exactly the
given position, since the two flags share the parabolic and are opposite
in its Levi. The colimit calculation with ambient tests now gives right
orthogonality for both $X_\xi$ and its dual. Dualizing the latter gives
left orthogonality for $X_\xi$.
\end{proof}

Let $S_c,S_i,S_o$ be the three closed supports from Lemma~\ref{lem:open-lines},
with the same indices for the lines and sections in \eqref{eq:open-lines}.
Retain all derived fiber products in
\begin{equation}\label{eq:triple-support}
 D'=S_c\dprod_{[B/B]} S_i,\qquad
 T'=D'\dprod_{V_G} S_o,\qquad g:T'\longrightarrow S_o .
\end{equation}
Here $D'\to V_G$ remembers $a$ and the output flag. Let $T^*$ be the open
where $h=h_c h_i h_o$ is invertible. We use pullbacks of the lines to the
intersection without further notation.

\begin{lemma}\label{lem:triple-local}
Let $W'$ be the product of the pullbacks of $\mathbb D_{S_c}F_c$ and
$\mathbb D_{S_i}F_i$ to $T'$. Its restriction $W_*$ to $T^*$ is a line in degree zero.
Let $S_o^*$ be the output open and let
$D_*=W_*^\vee\otimes g^*(F_o|_{S_o^*}\otimes\omega_{S_o^*}^{-1})$,
where $\omega$ denotes the dualizing complex. The mapping complex
$\RHom(\Delta_d X_\xi,X_\zeta)$ is obtained from
\begin{equation}\label{eq:triple-dual}
 \RR\Gamma(T^*,\omega_{T^*}\otimes D_*)
\end{equation}
by taking circle invariants and inverting $u$. In particular it vanishes
when the three exact positions have empty intersection.
\end{lemma}

\begin{proof}
On compact objects the expression
$\RHom((\mathbb D K)(\mathbb D X),Y)$ is covariant and exact in all
three variables. Extend it by colimits separately, then evaluate it on
the three colimits of Lemma~\ref{lem:open-lines}. This computes the
desired complex since their values are compact. In particular we never
apply duality to an infinite direct limit.

The diagonal sequence of indices is cofinal. Let $L=L_c\otimes L_i\otimes L_o$.
Before circle invariants, the term of index $n$ is
\begin{equation}\label{eq:triple-stage}
 \RHom_{S_o}(g_*(W'\otimes L^{-n}),F_o)
 \simeq \RHom_{T'}(W',g^!F_o\otimes L^n).
\end{equation}
Indeed duality commutes with the closed direct images in the first two
variables. Convolution first tensors their duals over the input $[B/B]$
and forgets the input flag. Adjunction with the output inclusion pulls
this direct image back to $S_o$, giving $T'$ by proper base change.
The projection formula moves the output twist to the source, and $g$ is
proper since the forgotten flag is projective. Under the last adjunction
the transition is multiplication by $h$ on the target.

We justify localization on $T'$, which may have unbounded structure sheaf.
Factor $g$ as a derived closed immersion into the bundle of input flags over
$S_o$ followed by the smooth proper projection. For the projection the right
adjoint is pullback tensored with the relative canonical bundle shifted by
the flag dimension. For the immersion it is locally coinduction, that is,
derived Hom from the algebra of the closed substack. This algebra is connective
and pseudo-coherent over the chart. Its classical support is closed and each
cohomology sheaf is finite, as follows from the finite-type derived pullbacks
in \eqref{eq:triple-support}. Thus $g^!F_o$ is bounded below, and $W'$ is
bounded above and pseudo-coherent.

On an affine chart, Hom from such a source to a bounded below target commutes with localization in
each degree. For a bounded-above pseudo-coherent source $M$, a target $N\in D^{\geq b}$, and a
fixed degree $j$, choose a finite-cell approximation $F\to M$ whose cone lies in $D^{\leq b-j-2}$.
Then
\[
 \RHom(\cone(F\to M),N)\in D^{\geq j+2}.
\]
Thus $H^j\RHom(M,N)=H^j\RHom(F,N)$. Flat localization preserves these bounds, and the finite-cell
computation commutes with localization. This proves the needed degreewise compatibility without
assuming that $M$ is perfect. This argumentapplies first to coinduction and then to the right side of
\eqref{eq:triple-stage}. It glues as in Lemma~\ref{lem:open-lines}.
Over the smooth output open the result of coinduction and smooth duality
is $\omega_{T^*}\otimes g^*(F_o|_{S_o^*}\otimes\omega_{S_o^*}^{-1})$.
The other two opens are smooth of stack dimension zero, so $W_*$ is a
line in degree zero. This proves \eqref{eq:triple-dual}.

All operations use the same closing gauge. The left side of
\eqref{eq:triple-stage} has a common lower bound in $n$, since the
source before proper projection has a uniform upper bound and the projection
has bounded cohomological dimension. Thus the finite-skeleton argument of
Lemma~\ref{lem:open-lines} applies again. Inverting $u$ commutes with the
colimit, as required.
\end{proof}

\begin{lemma}\label{lem:triple-type}
Suppose $d$ is shortest in $W_JdW_I$. If $T^*$ is nonempty, then $I=J$
and $d\in\Omega$.
\end{lemma}

\begin{proof}
Choose a classical point. Order its flags as $(B,{}^dB)$, with parabolics
$P_J,{}^dP_I$. Both parabolics are preserved by the odd element. Thus their
double coset is preserved by $\theta$, and uniqueness of its shortest
element gives $\theta(d)=d$.

The image of $P_J\cap{}^dP_I$ in $L_J$ contains $B\cap L_J$, since
$d^{-1}\Phi_J^+$ is positive by left minimality. The odd element preserves
the image and sends this Borel to its opposite. Hence the image is all
of $L_J$. For each positive root of the output Levi its negative root
space must therefore occur in $\Lie({}^dP_I)$. Since the positive root is
positive also in the second frame, it follows that
$d^{-1}\Phi_J^+\subset\Phi_I^+$. Interchanging the flags and using right
minimality gives equality. This argument is unchanged by passage to dual
roots.

It remains to distinguish conjugate Levi subgroups from parabolic types.
In $H_0$ the pinned Tits representative of $d$ is real, since
$\theta(d)=d$. It carries the standard Levi of type $I$ to that of type
$J$. Conjugate the compact-derived Levi cocycle for $\xi$ of
Lemma~\ref{lem:labels} by this representative. Its class in $H^1(\R,H_0)$
is unchanged. The standard $J$-parabolic in this twist is minimal real,
because its Levi again has compact derived group. Minimal real parabolics
of a given real group are conjugate by real points, so their absolute
types are equal. Thus $I=J$, and the two conditions on $d$ say exactly
that $d\in\Omega$.
\end{proof}

For the rest of the calculation let $I=J$, $d\in\Omega$. Let
$P_0=P_I$, $P_1={}^dP_I$ and $L_0=L_I$. The two parabolics have common
Levi $L_0$, and the flags $B,{}^dB$ induce the same Borel $B_0$ of $L_0$.
Let $U$ be the intersection of the two unipotent radicals and let
\[
 Q=P_0\cap P_1=L_0\ltimes U,\qquad
 C=B\cap{}^dB=B_0\ltimes U,\qquad C_0=T\ltimes U.
\]
For these parabolics and their intersection use the superscript $-$ for
the corresponding odd coset, for example $P_0^-=P_0\tau$. Let
$a_{w_I}=r_G^{-1}n_{w_I}\tau$, as in Lemma~\ref{lem:intrinsic}.

\begin{lemma}\label{lem:triple-chart}
The exact intersection and its classical truncation are
\begin{equation}\label{eq:triple-chart}
 T^*=[\mathscr X^{\op}/C],\qquad
 \mathscr X=(P_0^-\dprod_{G\tau}P_1^-)\dprod_{P_0\dprod_G P_1} C,\qquad
 t_0T^*=[C_0a_{w_I}/C_0].
\end{equation}
The two maps to the middle base are squaring and inclusion of the common
even element. The superscript $\op$ means opposition in $L_0$.
\end{lemma}

\begin{proof}
After fixing the two flags, the even element ranges over $C$ and the
remaining change of frame is conjugation by $C$. At the first endpoint
the condition is $a\in P_0^-$ with $a^2\in B$, imposed inside $P_0$.
This incidence is smooth on the indicated open. In right translation
coordinates the derivative of squaring is $1+\Ad(a)$, and the image of
$\Lie(B_0)$ under this map in $\Lie(L_0)/\Lie(B_0)$ is surjective by
opposition. The radical is already in $B$. This proves transversality,
so this is the reduced open used in \eqref{eq:triple-support}. The same
holds at the other endpoint. To keep track of the derived equations,
let $B_0'=B$ and $B_1'={}^d B$, temporarily denoting the two full
Borels by primes. Before taking the quotient by $C$, the first
pullback in \eqref{eq:triple-support} replaces $B_1'$ by $C$
in $P_1^-\dprod_{P_1}B_1'$. The second pullback therefore gives
\[
 (C\dprod_{P_1}P_1^-)
     \dprod_{B_0'\dprod_G G\tau}
                 (B_0'\dprod_{P_0}P_0^-).
\]
The common map to $B_0'$ factors through $C$. Computing this
limit first on the two odd elements and then on the squares gives
$(P_0^-\dprod_{G\tau}P_1^-)\dprod_{P_0\dprod_G P_1}C$,
as claimed. In particular the matching of the two squares is
itself over a derived intersection.

Classically $a$ belongs to $Q^-$ and both Levi projections agree. The
unipotent radical of $B_0$ acts simply transitively on the Borels opposite
to $B_0$. Use it to move the image of $B_0$ to the standard opposite.
Since the square fixes $B_0$, the Levi transport now interchanges the two
Borels. It belongs to $Ta_{w_I}$. Its radical coordinate in $U$ is free,
and the remaining gauge group is $C_0$. This proves the last formula.
\end{proof}

We next show why replacing the derived intersection by the classical one
is valid in \eqref{eq:triple-dual}. Choose a $\theta$-fixed cocharacter
$\lambda$ defining $P_0$, zero on the Levi roots and strictly positive
on the radical roots. Such a cocharacter is obtained by taking an integral
multiple of the sum of the fundamental coweights outside $I$. Let
\[
 \nu=\lambda+d\lambda,\qquad
 E=\mathfrak g/(\pp_0+\pp_1),\qquad \pp_j=\Lie(P_j).
\]
Here $\nu$ is fixed by $\delta$, is central in $L_0$, and has strictly
positive weights on $\Lie(U)$ and strictly negative weights on $E$.
If $I$ is the full set, $U$ is trivial and $E=0$.

\begin{lemma}\label{lem:triple-normal}
On the affine classical chart $Y_0=t_0(\mathscr X^{\op})$ the derived
chart has a $\nu$-equivariant model
\begin{equation}\label{eq:triple-normal}
 \OO_{Y_0}\otimes\operatorname{Sym}
       \big(E_o^\vee[1]\oplus E_e^\vee[2]\big).
\end{equation}
Here $E_o,E_e$ are copies of $E$ for the odd and even intersections.
The first generators are closed. The differential of the second is
linear in the first.
\end{lemma}

\begin{proof}
For a root outside the common Levi record the signs of its pairings with
$\lambda$ and $d\lambda$. None of these pairings is zero. Each of the four
sets is closed under addition of roots and lies in a positive system, so
it defines a unipotent subgroup $U_{\pm\pm}$. We have $U_{++}=U$ and
$\Lie(U_{--})\simeq E$. The multiplication chart
\[
 U_{--}\times U_{+-}\times U_{-+}\times Q\longrightarrow G
\]
is \'etale along $(1,1,1,Q)$, since right translation identifies its
derivative there with the direct sum of these root spaces and $\Lie(Q)$.
The axis $U_{+-}\times Q$ gives $P_0$ near $Q$, and $U_{-+}\times Q$
gives $P_1$. These charts agree with the respective formal neighborhoods
along the entire intersection, by formal \'etaleness. Right multiplication
by $\tau$ gives the odd charts, with the same $\nu$-action.

In exponential coordinates the Koszul resolution for the two axes
eliminates both mixed-sign sets of coordinates. Each common equation in
$U_{--}$ leaves a closed generator of degree $-1$. Thus the even and
odd fiber products have models
$\OO_Q\otimes\operatorname{Sym}(E_e^\vee[1])$ and
$\OO_{Q^-}\otimes\operatorname{Sym}(E_o^\vee[1])$, respectively.
This calculation on the formal charts suffices since their cohomology
sheaves are killed by the ideal of the classical intersection. In these
models squaring on the degree-zero rings is ordinary squaring. In degree
$-1$ it is the map on excess conormals, dual to $1+\Ad(a)$ on $E$, by
the derivative in Lemma~\ref{lem:triple-chart}. To see that these two
maps suffice, maps out of the smooth affine algebra $\OO(Q)$ are
determined up to homotopy by their degree-zero reduction. Indeed the
successive lifting and uniqueness obstructions are positive Ext groups
from its projective cotangent module. A map on the remaining free
degree $-1$ generators is determined up to homotopy by their cohomology
classes. These choices can be made $\nu$-equivariantly since torus
invariants are exact.

The map to the algebra of $C$ kills the degree $-1$ generators.
Resolve that augmentation over the even exterior algebra by adjoining a
degree $-2$ variable $z$ for each generator $e$ with $dz=e$. This is a
resolution since $d(z^n)=n z^{n-1}e$ in characteristic zero. Pullback to
the odd algebra replaces $e$ by its linear image. The remaining base
change $Q^-\dprod_Q C$ is transverse on the opposition open by the same
Levi derivative calculation as in Lemma~\ref{lem:triple-chart}.
It gives $Y_0$, isomorphic as a variety to
$R_u(B_0)\times C_0a_{w_I}$ by the choice of opposite Borel there.
This proves \eqref{eq:triple-normal}.
\end{proof}

The extra generators can survive in arbitrarily low degrees. Take split
$H_0=PGL_2$, so $G=SL_2$, with $I=\varnothing$ and $d=1$. Both parabolics
are $B$ and $E=\mathfrak g/\Lie(B)$ is the negative root line. At
$a_1=r_G^{-1}\tau$, the pinned action is trivial and the root has value
$-1$ on $r_G^{-1}$. Thus $1+\Ad(a_1)$ vanishes on $E$. The fiber of the
model \eqref{eq:triple-normal} over this point of $Y_0$ is
$\C[z]\otimes\bigwedge(e)$, with $|e|=-1$, $|z|=-2$ and $dz=0$.
In particular $z^n$ survives in degree $-2n$ for every $n$.
The following argument works after dualizing and taking invariants.
The splittings on the chart need only be equivariant for the torus
defined by $\nu$. The map on the quotient stack is the intrinsic trace.

\begin{lemma}\label{lem:dual}
Let $R'$ be a connective commutative dg algebra, with cohomological grading, and
$R'_n=\tau_{\geq-n}R'$. For $D\in D^+(R')$ the counits give
\begin{equation}\label{eq:dualcolim}
 \colim_n\RHom_{R'}(R'_n,D)\xrightarrow{\sim}D.
\end{equation}
If $A_0=H^0(R')$ is smooth, a section $A_0\to R'$ is chosen, and the negative cohomology of $R'$
is degreewise finite over $A_0$, then
\[
 D_{R'}=\RHom_{A_0}(R',\omega_{A_0})\in D^+(R'),\qquad
 \RHom_{R'}(R'_n,D_{R'})\simeq\RHom_{A_0}(R'_n,\omega_{A_0}).
\]
The latter equivalence respects transitions. The trace from the classical truncation is dual to
the augmentation $R'\to A_0$.
\end{lemma}

\begin{proof}
Choose $b$ with $D\in D^{\geq b}$. For $I_n=\fib(R'\to R'_n)$,
\[
 I_n\in D^{\leq-n-1},\qquad
 \RHom_{R'}(I_n,D)\in D^{\geq b+n+1}.
\]
Applying $\RHom_{R'}(-,D)$ to the truncation triangle proves that \eqref{eq:dualcolim} is an
isomorphism in each fixed degree for sufficiently large $n$. Filtered colimits commute with
cohomology. The second formula is the restriction--coinduction adjunction, functorial in $n$. For
$n=0$ the counit sends $s$ to $r\mapsto\epsilon(r)s$, which is exactly the dual of the
augmentation.
\end{proof}

\begin{lemma}\label{lem:triple-trace}
For $j:t_0T^*\to T^*$ the trace induces an equivalence
\[
 \RR\Gamma(t_0T^*,\omega_{t_0T^*}\otimes j^*D_*)
 \longrightarrow
 \RR\Gamma(T^*,\omega_{T^*}\otimes D_*).
\]
\end{lemma}

\begin{proof}
First forget rotation. In the notation of Lemma~\ref{lem:triple-normal} let $A_0=\OO(Y_0)$, let
$R'$ be the algebra of the derived chart and let $i_n:\Spec R'_n\to\Spec R'$ denote the
truncation. Apply Lemma~\ref{lem:dual} in $D_{\mathrm{qc}}^+$ on this chart. The chosen projection
to $Y_0$ has identity classical truncation and supplies the section of $R'\to A_0$. The model
\eqref{eq:triple-normal} is finite free over $A_0$ in each degree. Ambient duality in
\eqref{eq:triple-stage}, followed by extraordinary pullback to the smooth atlas, gives a
bounded-below object $D_{\mathrm{amb}}$. At each finite truncation, transitivity of right adjoints
and finite coherent duality identify
\[
 i_n^!D_{\mathrm{amb}}\simeq\RHom_{A_0}(R'_n,\omega_{A_0})
\]
with their trace transitions. Indeed, one can compute the dualizing complex of $\Spec R'_n$ either
by its finite map to the smooth $Y_0$ or by the closed immersion and smooth projection in
\eqref{eq:triple-stage} followed by passage to the smooth atlas. For $n\le m$ both traces come
from the counit for $\Spec R'_n\to\Spec R'_m$, hence correspond to precomposition by $R'_m\to
R'_n$. Thus
\[
 D_{\mathrm{amb}}
 \simeq\colim_n i_{n*}i_n^!D_{\mathrm{amb}}
 \simeq\RHom_{A_0}(R',\omega_{A_0}).
\]
This identifies the two duality constructions and their actual trace maps. The local section need
only be $\nu$-equivariant. The map that descends is the intrinsic geometric trace.

For the quotient we use the model of Lemma~\ref{lem:triple-normal},
\[
 T^*=[\Spec R'/C],\quad C=B_0\ltimes U,\quad
 R'=A_0\otimes\operatorname{Sym}(E_o^\vee[1]\oplus E_e^\vee[2]).
\]
Let $J=\ker(R'\to A_0)$. The cone of the affine trace is
$\RHom_{A_0}(J,\omega_{A_0})$. For the quotient atlas $a:\Spec R'\to T^*$, ordinary pullback gives
\begin{equation}\label{eq:det}
 a^*\omega_{T^*}
 \simeq\RHom_{A_0}(R',\omega_{A_0})
       \otimes\det(\Lie C)[-\dim C].
\end{equation}
The determinant factor follows from
$a^!=a^*(-)\otimes\det(\Lie C^\vee)[\dim C]$.

The classical space is
\[
 Y_0\simeq R_u(B_0)\times T\times U.
\]
The first two factors are fixed by $\nu$ and the weights on $\Lie U$ are positive. The tangent
representation of $Y_0$ has the same $\nu$-weights and dimension as $\Lie C$. Therefore
$\omega_{A_0}\otimes\det(\Lie C)[-\dim C]$
is a degree-zero line of weight zero. The additional line $D_*$ has $\nu$-weight zero as well. In
the chosen frame the kernel line is trivial, and the endpoint lines come from characters trivial
on the connected fixed torus containing $\nu$.

The weights on $E_o,E_e$ are strictly negative, and those on $A_0$ are nonpositive. Every
nonconstant dual monomial in $J^\vee$ therefore has strictly negative weight, even after
multiplication by a function in $A_0$. Each degree of the chosen model is finite free over $A_0$,
so its termwise dual computes the bounded-below derived dual. Hence every cohomology module of the
intrinsic trace cone, pulled to the atlas and tensored with $D_*$, has strictly negative
$\nu$-weights.

Let $\mathcal K$ be the cone of $j_*\omega_{t_0T^*}\to\omega_{T^*}$ tensored with $D_*$. The
weight statement concerns the cohomology of this intrinsic $C$-equivariant cone. The cdga
splitting chosen for the calculation need not itself be $C$-equivariant. Let $U_C=R_u(C)$. The
weights on $\Lie U_C$ are nonnegative, hence those on $\bigwedge^p(\Lie U_C)^\vee$ are
nonpositive. Its Chevalley--Eilenberg cochains with the preceding coefficient modules still have
strictly negative weights and zero $T$-invariants. The spectral sequence
\[
 H^p\!\left(C,H^q\Gamma(\Spec R',a^*\mathcal K)\right)
 \Longrightarrow H^{p+q}\RR\Gamma(T^*,\mathcal K)
\]
therefore vanishes for the trace cone $\mathcal K$. It converges because the coefficients are
bounded below and the unipotent Lie cochain complex has finite length. Exactness of $T$-invariants
and the projection formula for $j$ now give the asserted equivalence.

Truncation and trace commute with the closing gauge by functoriality of the direct image
adjunction. The trace is intrinsically rotation-equivariant, and forgetting rotation is
conservative. Thus the equivalence retains this structure and survives the subsequent invariants
and localization. The order of the proof is finite-truncation duality, quotient determinant
cancellation, and then group invariants. Counting weights in the un-dualized derived algebra would
not give this argument.\end{proof}

The last issue is whether $d$ can interchange the characters labelling
two real forms. The following calculation works for every isogeny type.

\begin{lemma}\label{lem:triple-inertia}
The action of $\Omega$ on $\pi_0(T^\delta)$ is trivial.
\end{lemma}

\begin{proof}
Use a $W$- and $\delta$-invariant inner product on the real root space
of $G$. Let $\Psi_+$ and $\Psi_-$ be the roots fixed and negated by
$\delta$, respectively. The latter are the Levi roots. Choose positive
systems in these two subsystems, using the given Levi positive system,
and let $\rho_+,\rho_-$ be their half sums. Every reflection in
$\Psi_+$ fixes the negative eigenspace pointwise. Multiplying $d$ by
an element of $W(\Psi_+)$, we can therefore arrange that it preserves
both positive systems. It then fixes $\rho_-+c\rho_+$ for every real $c$.
For generic $c$ the roots perpendicular to this vector form the subsystem
$\Psi$ perpendicular to both half sums. Its Weyl group is the stabilizer
of the vector, as one sees by moving the vector to the closed fundamental
chamber. Hence the adjusted element belongs to $W(\Psi)^\delta$.

There is no root in $\Psi$ belonging to either eigenspace, by regularity
of each half sum in its own subsystem. Thus $\delta$ exchanges the
irreducible components of $\Psi$ in pairs. In fact on a stable component
a generic fixed vector would be regular since there is no anti-invariant
root. The associated positive system would be stable and its highest
root fixed, a contradiction. It follows that $W(\Psi)^\delta$ is generated
by pairs $s_\gamma s_{\delta\gamma}$ from exchanged components.
For $x\in X_*(T)$ with $\delta x=-x$ the reflections commute and
\[
 (s_\gamma s_{\delta\gamma}-1)x
   =(1-\delta)(-\langle\gamma,x\rangle\gamma^\vee).
\]
The reflections used for the initial adjustment fix $x$. Finally,
$x\mapsto x(-1)$ identifies
$\ker(1+\delta)/(1-\delta)X_*(T)$ with $\pi_0(T^\delta)$.
Indeed lifting a fixed torus point to $v\in\Lie(T)$ by the exponential
gives the anti-invariant lattice element
$(v-\delta v)/(2\pi i)$. Changing the lift adds a coboundary, and the
kernel consists exactly of exponentials of fixed vectors. This proves
the claim.
\end{proof}

\begin{proposition}\label{prop:spectral-return}
For a fixed label $\xi$ of type $I$, with $\delta=w_I\theta$, one has
\[
 \RHom(\Delta_w X_\xi,X_\xi)\simeq
 \begin{cases}
 (A_{\varphi_d}\otimes P)[\ell(v)]& w=dv,\ d\in\Omega,\ v\in W_I,\\
 0 & w\notin W^\delta .
 \end{cases}
\]
In particular $\REnd(X_\xi)\simeq A\otimes P$ with the marking of
\eqref{eq:mark}. For $\xi\ne\zeta$ the localizing subcategories generated
by their respective standard translates are mutually orthogonal.
\end{proposition}

\begin{proof}
Let $J$ be the type of $\zeta$. Remove successive left descents in $J$
and right descents in $I$ to obtain $w=v_o d v_i$, with $d$ shortest in
$W_JwW_I$, $v_o\in W_J$ and $v_i\in W_I$. At each step the length drops
by one, so the factorization is length additive. Lemma~\ref{lem:seed}
and the counit triangle \eqref{eq:xi} give
$\Delta_s X_\xi\simeq X_\xi[-1]$ for $s\in I$. On the output side the
inverse standard for $s\in J$ acts by $[1]$. Moving the output factors
by adjunction therefore gives
\[
 \RHom(\Delta_w X_\xi,X_\zeta)
   \simeq\RHom(\Delta_d X_\xi,X_\zeta)[\ell(v_i)+\ell(v_o)] .
\]
By Lemmas~\ref{lem:triple-local} and~\ref{lem:triple-type} this is zero
unless $I=J$ and $d\in\Omega$. In that case $d$ normalizes $W_I$ and
preserves its simple system. We can take $v_o=1$, $v_i=v=d^{-1}w$.

The chart of Lemma~\ref{lem:triple-chart}, the normal calculation of
Lemma~\ref{lem:triple-normal} and the trace of Lemma~\ref{lem:triple-trace} reduce
\eqref{eq:triple-dual} to the sections of the ratio of output and
input lines on $[C_0a_{w_I}/C_0]$. In this quotient every nonconstant
radical monomial and every cochain of positive unipotent degree has
strictly negative $\nu$-weight. Keeping weight zero therefore computes
the same sections on $[Ta_{w_I}/T]$. Here $s\in T$ acts on the
coordinate $t$ by $t\mapsto s\delta(s)^{-1}t$. Its orbits are the
fibers over $Y$, and the stabilizer is $T^\delta$. The ratio character
is $\chi_\zeta/(\chi_\xi\circ d^{-1})$. By
Lemma~\ref{lem:triple-inertia} and the bijection of Lemma~\ref{lem:labels}
it is trivial precisely for equal labels. Exact torus invariants give
zero for a nontrivial stabilizer character. In the other case the line
descends to $Y$ and is free, since its Laurent coordinate ring is
factorial. This proves concentration in degree zero before rotation.
A complex concentrated in degree zero has discrete automorphism space,
so taking circle invariants and inverting $u$ tensors the result with $P$.

It remains to compute both actions on the line. In the first frame the
parameter is $[t]$. The Tits lift $n_d$ is fixed by $\theta$ and commutes
with $n_{w_I}$, because $dw_I=w_Id$ and both products are length additive.
Thus in the input frame
\[
 n_d^{-1}(t a_{w_I})n_d=d^{-1}(t)\frac{r_G}{d^{-1}(r_G)}a_{w_I}.
\]
The two multiplications are consequently related by \eqref{eq:action}.
Indeed maps on the endpoint lines act on \eqref{eq:triple-dual} by
pullback in the two frames, by naturality of the adjunctions in
\eqref{eq:triple-stage}. For $d=1$ restriction gives ordinary
multiplication on the endomorphisms of the top line by
Lemmas~\ref{lem:open-lines} and~\ref{lem:localization} and the full
faithfulness at a single position in Proposition~\ref{prop:positions}. Thus the
identification for the unit is an algebra identification.

Finally, for distinct labels the vanishing just proved extends by
triangles and retracts to every kernel generated by the standards.
The inverse of each simple standard belongs to this subcategory by
\eqref{eq:xi}. Hence moving any output standard to the input by its
inverse gives vanishing between all standard translates. Compactness
extends the assertion to sums and then colimits in the target. Maps
out of a colimit are a limit, giving orthogonality in both directions.
\end{proof}

\section{Standard coefficients and products of simple averages}\label{sec:words}

We now pass from single cells to iterated averages. Fix a pure label
$\xi$ and retain $\delta=w_I\theta$, $A=\OO(T/(1-\delta)T)$ and
$\Omega=\{d\in W^\theta:d\Phi_I^+=\Phi_I^+\}$. We call $w$ a returning
position if $F_X(\Delta_w)=\RHom(\Delta_wX,X)$ is nonzero. The next
formula assigns a single copy of the coefficient ring to each returning
position. The shifts occur only in the compact Levi.

\begin{theorem}\label{thm:input}
For the above data the following statements hold.
\begin{enumerate}
\item The periodic finite Hecke category is monoidally equivalent to the coherent
Tate category of $[B/B]\dprod_{[G/G]}[B/B]$. The two actions of $R$ are the two
Cartan markings. The kernel $\Xi_s$ acts on the spectral side by
$p_s^*p_{s*}$ for the projection forgetting the $s$-step, with the usual
adjunction maps.
\item The objects $X_{\rm a}$ and $X_{\rm s}$ are compact. Their endomorphism algebras are $A$
and $A\otimes P$, respectively. For $i\in I$ one has $\Xi_i X_{\rm s}=0$.
The standard translates generate $\Acal_\xi$ on the real side. The spectral
translates for all $\xi$ generate $\Tcal(V_G)$ and the subcategories generated
by distinct labels are mutually orthogonal.
\item For $d\in\Omega$, $v\in W_I$, one has
\[
 F_{X_{\rm a}}(\Delta_{dv})\simeq A_{\varphi_d}[\ell(v)],\qquad
 F_{X_{\rm s}}(\Delta_{dv})\simeq (A_{\varphi_d}\otimes P)[\ell(v)].
\]
The subscript on $A$ twists the right action. For $w\notin W^\delta$
both $F_{X_{\rm a}}(\Delta_w)$ and $F_{X_{\rm s}}(\Delta_w)$ vanish.
The displayed generators of the lines need not be canonical.
\end{enumerate}
\end{theorem}

\begin{proof}
Theorem~\ref{thm:even-kernels} gives the kernel comparison.
Lemma~\ref{lem:real-generate} gives real generation, and the adjunction
for the closed immersion applied to Lemma~\ref{lem:real-return} gives
the first mapping formula. For the second, use
Proposition~\ref{prop:spectral-return}, which also gives orthogonality.
Taking $d=v=1$ gives the endomorphism calculation with its product.
Lemma~\ref{lem:seed} and Proposition~\ref{prop:odd-generation} give
vanishing of the compact simple averages and spectral generation.
\end{proof}

\subsection{A filtration by right parabolic cosets}

\begin{lemma}\label{lem:kill}
For $i\in I$ one has $\Xi_i X=0$ on both sides.
\end{lemma}

\begin{proof}
The spectral assertion is part of Theorem~\ref{thm:input}. On the real side
every flag over the same minimal parabolic as a closed flag is again closed.
Consequently $\Delta_i X_{\rm a}$ is supported on the closed orbit. The
compactly supported cell integral in the compact Levi is over a complex line,
and the standard shift in the flag direction is one. Its orientation is
trivial, and $i$ acts trivially on $M$. Thus
$\Delta_i X_{\rm a}\simeq X_{\rm a}[-1]$ by Lemma~\ref{lem:real-return}.
Write $X=X_{\rm a}$. The first triangle
of \eqref{eq:xi} becomes $X[-1]\to\Xi_iX\to X\xrightarrow{a} X$ with $a\in A$.
Applying $\RHom(X,-)$ gives $H^1\RHom(X,\Xi_iX)=A/aA$. Applying
$\RHom(-,X)$ gives $H^1\RHom(\Xi_iX,X)=0$, since $A$ and $A[1]$ have no
positive cohomology. Self-adjointness forces $a$ to be a unit. This proves
the lemma in the ordinary category, before any identification of degrees.
\end{proof}

Let $W^I$ denote the minimal representatives for $W/W_I$. We call a kernel
$\Xi_{\mathbf s}$ a word, and allow direct sums of words. We will work locally
over $Z$ in constructing filtrations. All maps between the original kernels
that we localize are obtained by scalar extension. Indeed $Z$ acts centrally,
and localization is flat. For a finite tower of kernels it suffices to
localize the mapping complexes between its terms.

\begin{lemma}\label{lem:parfil}
Over each $Z_\mi$ a word $K$ admits a filtration with terms
\begin{equation}\label{eq:parfil}
 \Delta_z\Xi_{\mathbf i},\qquad z\in W^I,\quad \mathbf i\text{ a word in }I.
\end{equation}
The only terms contributing to $F_X(K)$ are the terms $\Delta_d$ with
$d\in\Omega$ and empty $\mathbf i$. They contribute a single copy of
$A_{\varphi_d}$ to $M_X(K)$, localized over $Z_\mi$.
In particular the ordinary complex has cohomology in degree zero alone,
and the periodic complex has only even cohomology. Both degree-zero
modules are finite projective over $A$ for each of its two actions.
\end{lemma}

\begin{proof}
Start with the empty word and multiply on the left. Suppose a term is
$\Delta_z\Xi_{\mathbf i}$ and the new letter is $s$. If $sz\in W^I$ and
$\ell(sz)>\ell(z)$, the first triangle in \eqref{eq:xi} supplies the terms
$\Delta_{sz}\Xi_{\mathbf i}$ and $\Delta_z\Xi_{\mathbf i}$. If $sz$ is
shorter, it belongs to $W^I$ and $\Delta_z=\Delta_s\Delta_{sz}$ up to
isomorphism. Absorb $\Delta_s$ and use the preceding case at $sz$. In the
remaining case $sz=zi$ with $i\in I$ simple and $\ell(sz)>\ell(z)$.
Indeed $z$ sends $\Phi_I^+$ to positive roots, and $s$ can change the sign
only of its simple root. If this root occurs in $z\Phi_I^+$ it is simple
there as well. Proposition~\ref{prop:hecke} replaces the term by
$\Delta_z\Xi_i\Xi_{\mathbf i}$.

A nonempty $\mathbf i$ kills $X$ by Lemma~\ref{lem:kill}. The remaining
terms are governed by $W^\delta\cap W^I=\Omega$ and
Theorem~\ref{thm:input}. The long exact sequences therefore split into
short exact sequences on degree zero, split as modules for either single
action. This proves the claimed local assertions. Finiteness follows also
from any standard filtration over $Z$ and Theorem~\ref{thm:input}.
Localization at the maximal ideals of $Z$ detects vanishing and covers
all local rings of $A$, which proves the projectivity assertion.
\end{proof}

Fix one reduced expression $\mathbf w$ for each $w\in W$, including the
empty expression, and let
\begin{equation}\label{eq:gens}
 U_X=\bigoplus_{w\in W}\Xi_{\mathbf w}X,\qquad
 B_X=H^0\REnd(U_X).
\end{equation}
For a word $L$ let $L^\vee$ be the reversed word with the adjunctions of
Proposition~\ref{prop:hecke}.

\begin{corollary}\label{cor:words}
The object $U_X$ is a compact generator of the summand with label $\xi$.
The algebras $B_X$ are finite over $Z$, and
\[
 H^\bullet\REnd(U_{X_{\rm a}})=B_{X_{\rm a}},\qquad
 H^\bullet\REnd(U_{X_{\rm s}})=B_{X_{\rm s}}\otimes P .
\]
\end{corollary}

\begin{proof}
The standard filtration of $\Xi_{\mathbf w}$ has one top term $\Delta_w$,
with all other terms in smaller length. To see this, in the induction of
Lemma~\ref{lem:parfil} use $I=\varnothing$. The unique way of attaining
length $\ell(w)$ is to take every increasing step. This filtration exists
before localization. It expresses $\Delta_wX$ in the thick subcategory
generated by $U_X$ by induction on length. Conversely all the summands of
$U_X$ are finite extensions of compact standard translates. Now apply
Theorem~\ref{thm:input} for generation and use
\begin{equation}\label{eq:adj}
 \RHom(KX,LX)=F_X(L^\vee K)
\end{equation}
with Lemma~\ref{lem:parfil} for the mapping complexes. The $Z$-action
commutes with all maps since the two invariant monodromies on each kernel
coincide.
\end{proof}

\subsection{Separation by monodromy}

Let $Q=\Frac(A)$ and let $t=N(y)$ at the generic point $y$ of $Y$. For
$\beta\notin\Phi_I$ one has $\beta^\vee+\delta\beta^\vee\ne0$. Indeed the
positive roots outside $\Phi_I$ restrict to nonzero positive roots of the
maximal split torus, and $\delta$ preserves these restrictions. The stabilizer
of $t$ in $W$ is $W_I$. To check this, an element fixing the generic point
fixes the norm subtorus pointwise, hence fixes its rational tangent space.
The latter contains a point of the closed Weyl chamber on exactly the walls
in $I$, by averaging a point in the relative interior of that face with its
$\theta$-translate. Its stabilizer is $W_I$. Conversely every root in $\Phi_I$
is identically trivial on the norm subtorus.

We use the following convention for scalar extension. An endomorphism of the
seed acts at the input of $KX$ by applying $K$. Thus a calculation of kernels
over their right Cartan at $t$ can be applied to $X$ with its input action
extended to $Q$. On $F_X(K)$ this means extending the right action of $A$.
For words the result agrees with extension by the left action. In fact the
successive quotients of Lemma~\ref{lem:parfil} are graphs of automorphisms of
$A$, and either extension makes every nonzero scalar of the other action
invertible. One may realize both extensions by first inverting the nonzero
elements of the image of $Z$ in $A$, which suffices since $A$ is finite and
integral over that image. No specialization in a direction normal to $N(Y)$
is used in this argument.

\begin{lemma}\label{lem:paths}
For a word $K$, after extending coefficients as above, there is a decomposition
of $KX$ into copies of $\Delta_zX$, $z\in W^I$, induced by maps between
kernels. It is the same decomposition for both seeds. The matrix of a map of
words in these decompositions is block diagonal in $z$, with scalar entries
in $Q$ independent of the seed. The assertions also hold with initial
object $\Delta_{z_0}X$ for any $z_0\in W^I$.
\end{lemma}

\begin{proof}
Work first in the ordinary Hecke category localized at the prime of $R$
given by $t$ on the input side. On $\Delta_z$ the output point is $zt$.
If $sz\in W^I$, the value of $1-e^{\beta^\vee}$ there is nonzero for
$s=s_\beta$. The composite $\varepsilon_s\eta_s$ in
\eqref{eq:xi} is then a unit, so $\Xi_s\Delta_z$ is the sum of $\Delta_z$
and $\Delta_s\Delta_z$. The natural map
$c_s:\Delta_s\to\Xi_s\to\nabla_s$ is an isomorphism at this step.
Indeed the inclusion of the fiber of $\varepsilon_s$ followed by projection
modulo the image of $\eta_s$ is an isomorphism when the composite is a unit.
In an ascent the second summand is $\Delta_{sz}$. In a descent use $c_s$
and $\nabla_s\Delta_s=\one$ to obtain the same answer. If $sz=zi$,
Proposition~\ref{prop:hecke} gives $\Delta_z\Xi_i$, which acts by zero
on $X$. The same proof of the proposition works at the prime of $Z$ below
$t$. In this last case one can discard the whole branch, since all further
letters act on the left. Proceed from the rightmost letter to the leftmost.

Each projection or inclusion for a surviving branch is given by a localized
map of kernels. For distinct $z,z'\in W^I$, the points $zt$ and $z't$ are
distinct. The two Cartan actions on a standard are related by its Weyl
element, so the Hom between such standards vanishes upon localization.
For $z=z'$ the endomorphisms are the localized scalars since $\Delta_z$ is
invertible. Applying the two module actions evaluates those scalars by the
same map $R\to Q$. This proves the matrix assertion, including the case of
the indicated initial standard.
\end{proof}

Write $M_X(K)_Q=Q\otimes_A M_X(K)$. By Lemma~\ref{lem:paths} its summand
where input $a$ acts by $\varphi_d(a)$ is a direct sum of copies of
$M_X(\Delta_d)_Q$. We refer to this as the $d$-summand. The decomposition
into these summands is intrinsic since the actions on $Y$ are faithful. We
use a \emph{lattice} to mean the original finite projective module inside its
extension to $Q$. A submodule is saturated if its quotient is torsion-free.

\begin{lemma}\label{lem:unit-lattice}
For either seed, the lattice in the identity summand is
\[
 D_X(K)=\im\big(\Hom_{\Hcal}(K,\one)\otimes_R A
          \longrightarrow M_X(K)\big),\qquad
 f\otimes a\longmapsto a f_X .
\]
It is locally a direct summand as a left $A$-module. The two maps in this
formula have the same kernel and identify the identity lattices naturally
for all maps of words.
\end{lemma}

\begin{proof}
Over $Q$ this follows from Lemma~\ref{lem:paths}. Only a branch ending in
$\Delta_1$ can contribute to a map of kernels to $\one$. Each projection
onto such a branch is available, and the change of scalars on its coefficient
is independent of the seed. The kernels therefore agree before localization
as well, since the target modules are torsion-free.

For saturation, take the tower of Lemma~\ref{lem:parfil} over a local ring of
$Z$. The terms $\Delta_z\Xi_{\mathbf i}$ have standard filtrations, since
$z$ is minimal on the right. Thus applying $\Hom_{\Hcal}(-,\one)$ gives short
exact sequences by standard--costandard orthogonality. Their terms are free
over the localized Cartan. The map in the statement preserves the resulting
filtrations. Each occurrence of an empty Levi word at $z=1$ gives the identity
map $A\to A$ on the corresponding quotients. Lift a generator at each such
occurrence in the source filtration. Their images form a partial basis of the
target by triangularity, because the target filtration is split for its left
action and each of these entries is a unit. Their number is the rank of the
identity summand, by \eqref{eq:parfil} and the distinctness of the generic
characters. The span is already saturated. Hence it is the full intersection
of the identity summand with $M_X(K)$, and it equals the image shown.
\end{proof}

We denote the resulting common functor on words by $D$. We now give it a
model which also evaluates complexes of words on the real side. Let
$i_I$ be inclusion of the closed union of Hecke cells of $W_I$. Its
restriction $i_I^*$ takes values in the full-torus Hecke category of the
Levi. Let $X_L$ denote the real closed object for that Levi, and let
\begin{equation}\label{eq:leviD}
 \mathcal D_I(K)=\RHom\big((i_I^*K)X_L,X_L\big)
\end{equation}
in the ordinary real category. For a word, the complex in
\eqref{eq:leviD} is concentrated in degree zero and has $H^0=D(K)$.
In fact $i_I^*$ kills $\Delta_z\Xi_{\mathbf i}$ for $z\ne1$, since all
its standard terms have positions in $zW_I$. For $z=1$ the assertion
follows from Lemma~\ref{lem:kill} for the Levi. The map from
$\Hom_{\Hcal}(K,\one)\otimes_R A$ now surjects by the same lifting argument
as in Lemma~\ref{lem:unit-lattice}. Its kernel agrees generically with
the preceding kernel by the projections in Lemma~\ref{lem:paths}, using
$i_I^*\Delta_z=0$ for $z\in W^I\setminus\{1\}$. A discarded branch with
rightmost Levi averaging still acts by zero, since $i_I^*$ commutes with
right convolution by the Levi. This last fact follows by keeping the
partial flag fixed during the last convolution and using proper base change.
Torsion-freeness gives equality of the kernels over $A$.

\begin{lemma}\label{lem:d-fiber}
Let $y\in Y(\C)$, and let $\ell_y$ be the corresponding one-dimensional
local system on $T_H^c/D$. There is a local system $\mathcal L_y$ of rank
one on the enhanced flags in the standard $I$-parabolic such that, for every
compact kernel $K$,
\[
 \mathcal D_I(K)\dten_A\C_y
   \simeq\RHom_{\Hcal}\big(K,i_{I*}\mathcal L_y[b+2\ell(w_I)]\big).
\]
Here the kernel on the right is allowed arbitrary Cartan coefficients.
\end{lemma}

\begin{proof}
Use the Levi $L_H$ of the complex parabolic on the real side, with maximal
compact subgroup $U$ containing $T_H^c$ and the compact derived group of
the real Levi. By Iwasawa decomposition its enhanced flag manifold is $U$.
The projection $\pi:U\to T_H^c/D$ is a group homomorphism. Indeed the
derived compact subgroup is contained in the compact image of the real
Levi, and after quotienting by it only the indicated quotient of the compact
torus remains. The stabilizer on the enhanced orbit is contractible. Its
Lie group is the positive split part of the central real torus. Thus the
equivariant category is the category of local systems on $T_H^c/D$ and
$X_L$ corresponds to the free module over $A$.

The residue field has a finite free Koszul resolution over $A$. Applying it
to the second argument of \eqref{eq:leviD} replaces $X_L$ there by $\ell_y$.
For any complex of $A$-modules $C$, the dual of
$C\dten_A\C_y$ over $\C$ computes $\RHom_A(C,\C_y)$. We calculate this
fiber of $(i_I^*K)X_L$ at the identity frame. Use the input frame $g$ and
the output frame $h$ in $U$ and let $u_0=g^{-1}h$. In this presentation
the kernel is its restriction $K_I$ to relative frames with the input fixed.
Equivariance under the Levi's unipotent subgroup adds no condition on Hom
between equivariant objects, since it is contractible. At $h=1$ the input
is $u_0^{-1}$. Integrating over relative frames and applying the coefficient
specialization therefore gives
\[
 \RR\Gamma(U,K_I\otimes\pi^*\ell_y^{-1}).
\]
More explicitly, the pullback of the regular system at $g=hu_0^{-1}$ is
the regular system at $h$ with the additional inverse monodromy along
$\pi(u_0)$. Tensoring the free coefficient with $\C_y$ gives the displayed
twist. The degree $b$ of the torus integral is included in the normalization
of kernels, as one sees by taking $K=\one$.

The manifold $U$ is compact oriented of real dimension $b+2\ell(w_I)$.
The adjunction for its map to a point identifies the dual of this integral
with the maps from $K_I$ to $\pi^*\ell_y[b+2\ell(w_I)]$. This formula uses
the dualizing complex of $U$ and is valid also for infinite stalks of $K_I$.
Take $\mathcal L_y=\pi^*\ell_y$ in this frame and apply
$i_I^*\dashv i_{I*}$. Transposing both frame conventions replaces both
monodromies by their inverses and gives the same formula in that convention.
\end{proof}

\subsection{Central completion of the real Hecke action}\label{subsec:central-completion}

We record the finite-level calculation needed for the exchanged adjacent pair in
Lemma~\ref{lem:adjacent-pole}. For this calculation take the quasi-split adjoint group
$PU(2,1)$, to which Lemma~\ref{lem:small-cover} reduces that case. Let
\[
 A=\C[z^{\pm1}],\qquad R=\mathcal O(T_{SL_3}),\qquad
 Z=R^W=\C[c_1,c_2],
\]
where $c_1,c_2$ are the fundamental trace functions. The norm on the closed orbit is
$\operatorname{diag}(z,1,z^{-1})$, so both $c_i$ restrict to $z+1+z^{-1}$. Define
\[
 f_i=c_i-3,\quad \mathfrak m=(f_1,f_2),\quad
 J_n=(f_1^n,f_2^n),\quad Z_n=Z/J_n,
\]
\[
 x=z-1,\qquad h_+=z+z^{-1}-2=\frac{x^2}{1+x},\qquad S=\C[[x]].
\]
The equation $z^2-(h_++2)z+1=0$ and the identity $z^{-1}=h_++2-z$ show that $A$ is finite over
$Z$. Let $\widehat Z$ denote the completion at $\mathfrak m$. The $J_n$ are cofinal
with the powers of $\mathfrak m$, since $\mathfrak m^{2n-1}\subseteq J_n\subseteq\mathfrak m^n$.
Since $J_nA=(h_+^n)$ and the
$h_+$-adic and $x$-adic topologies agree,
\begin{equation}\label{eq:base}
 \widehat Z\otimes_Z A\simeq S.
\end{equation}
For an object $M$ with its central $Z$-action, define
\[
 \cpl M=\{M\dten_Z Z_n\}_{n\geq1}.
\]
These are derived quotients, implemented by finite Koszul complexes in the original category
allowing arbitrary stalks. We initially take pro-objects in this ambient homotopy category. Below
we identify the completed objects actually used with objects of the completed finite-coefficient
category. In particular, the non-flat closed coefficient must not be replaced prematurely by its
degree-zero quotient.

\begin{lemma}\label{lem:hom}
Suppose $M,N$ belong to the ambient $Z$-linear stable category and
$D=\RHom(M,N)\in D^b_{\mathrm{fg}}(Z)$. Take the ordinary pro-category of its homotopy category.
Then
\begin{equation}\label{eq:hom}
 H^k(D)\otimes_Z\widehat Z
 \xrightarrow{\ \sim\ }
 \Hom_{\Pro}(\cpl M,\cpl N[k])
\end{equation}
for every $k$. This isomorphism is natural in both variables and preserves precomposition and
postcomposition.
\end{lemma}

\begin{proof}
Resolve $Z_n$ by $K_n=K_Z(f_1^n,f_2^n)$ in degrees $[-2,0]$. Perfectness of $Z_n,Z_m$ gives the
natural finite tensor--Hom identity
\[
 \RHom(M\dten_Z Z_n,N\dten_Z Z_m)
 \simeq\RHom_Z(Z_n,D\dten_Z Z_m).
\]
The transition $K_N\to K_n$ sends its $i$th degree $-1$ generator to $f_i^{N-n}$ times that
generator. Thus
\[
 \colim_n K_n^\vee
 \simeq\bigotimes_{i=1}^2\fib\bigl(Z\longrightarrow Z[f_i^{-1}]\bigr).
\]
For fixed $m$, $V_m=D\dten_Z Z_m$ is supported at $\mathfrak m$, so localizing it at either $f_i$
gives zero. Consequently
\begin{equation}\label{eq:fixedtarget}
 \colim_n\RHom_Z(Z_n,V_m)
 \simeq \RR\Gamma_{\mathfrak m}(V_m)\xrightarrow{\sim}V_m.
\end{equation}
The last map is the local-cohomology counit. Equivalently, the composite is induced by
precomposition with the quotient maps $Z\to Z_n$.

The definition of morphisms in the ordinary pro-category now gives
\begin{align*}
 \Hom_{\Pro}(\cpl M,\cpl N[k])
 &=\varprojlim_m\colim_n\Hom(M\dten_Z Z_n,N\dten_Z Z_m[k])\\
 &=\varprojlim_m H^k(D\dten_Z Z_m).
\end{align*}
Since $Z$ is regular, $D$ has a bounded finite projective resolution. Finite-layer cohomology is
finite-dimensional, hence satisfies the Mittag--Leffler condition. Completion of that finite
projective complex and flatness of $\widehat Z$ identify the last expression with
$H^k(D)\otimes_Z\widehat Z$.

Every map used above is induced by finite tensor--Hom adjunction, quotient maps, and the
completion map. This establishes the claimed naturality. In the application $D=E[0]$ for a finite
module $E$, one can simply use $H^0(E\dten_Z Z_m)=E/J_mE$ and take its inverse limit.
\end{proof}

The ordinary finite Hecke action is centrally $Z$-linear. Indeed, on the spectral kernels both
invariant marks are the same invariant holonomy pulled back from $[G/G]$. In the ordinary
equivalence of Theorem~\ref{thm:even-dt} the left and right unit scalars are the two ordered
Cartan actions by the proof of Lemma~\ref{lem:even-heart}. Its adjoint hypothesis holds here
because the complexification of $PU(2,1)$ is $PGL_3$. This is the common action
used in the scalar extension preceding Lemma~\ref{lem:paths}. The action on a module object is
induced from the scalar on the Hecke unit. The argument uses only the kernel comparison, before
any comparison of real modules. A central scalar can therefore be moved through the matching
correspondence. Complete the kernel and the module over this common center.

\begin{lemma}\label{lem:idempotent}
Multiplication induces a pro-isomorphism
\[
 \{Z_n\dten_Z Z_n\}_n\xrightarrow{\sim}\{Z_n\}_n.
\]
For the finite kernels and module objects in question it yields
\begin{equation}\label{eq:conv}
 (\cpl K)\star(\cpl M)\xrightarrow{\sim}\cpl(K\star M),
\end{equation}
naturally in their morphisms, and compatibly with the original convolution maps, unit, and counit.
\end{lemma}

\begin{proof}
Represent $Z_n\dten_Z Z_n$ by $K_n\otimes_Z Z_n$. Its differential is zero, and multiplication is
projection onto exterior degree zero. On a summand of positive exterior degree, the transition
from $N$ to $n$ multiplies by at least one $f_i^{N-n}$. For $N\geq2n$ that factor vanishes in
$Z_n$. Thus the kernel of multiplication is pro-zero.

The finite-level projection formula and central linearity give
\[
 (K\dten_Z Z_n)\star(M\dten_Z Z_m)
 \simeq(K\star M)\dten_Z(Z_n\dten_Z Z_m).
\]
Restrict to the cofinal diagonal $n=m$ and use the preceding calculation. The maps are induced by
multiplication of the quotient algebras, so their compatibility with the original operations
follows from those same multiplication maps. No tensor product is interchanged with an arbitrary
inverse limit.
\end{proof}

\section{Residues at a restricted root}\label{sec:one}

Fix a pure inner label. We first treat words for which there are just
two possible returns, the identity and a simple restricted reflection $r$.
The question is whether the projections to those two summands, defined
over the fraction field, preserve the module over $A$. The answer can
change along a divisor. To compare the two sides it will suffice to bound
one vector space and to find one map out of it that detects a nonzero
vector. Lemma~\ref{lem:deletions} gives the vector space,
Proposition~\ref{prop:one-bound} bounds its dimension, and
Lemma~\ref{lem:nosplit} provides the detection. We combine these facts
in Proposition~\ref{prop:r-lattice}.

\subsection{The relative Weyl group}

Write $\mathfrak a=M\otimes_\Z\R$ and use the chamber cut out on $\mathfrak a$
by the positive absolute roots. A simple restricted root $\alpha$ is the
restriction of a simple root outside $I$. The simple roots in one
$\theta$-orbit there have the same restriction, since $W_I$ acts trivially
on $\mathfrak a$. These give all the simple restricted roots. Indeed the
fixed space consists of those vectors annihilating $\Phi_I$ and invariant
under $\theta$. On the semisimple part the resulting chamber coordinates
are the pairings with one simple root in each such orbit.
We write $\alpha(M)=n_\alpha\Z$ with $n_\alpha>0$. For adjoint $H$,
$n_\alpha=1$ because the sum of the fundamental coweights over the
orbit belongs to $M$ and pairs to one. We keep track of this index
also for other isogeny types.

\begin{lemma}\label{lem:omega}
For each simple restricted root let $J$ be $I$ together with its orbit of
simple roots, let $w_J$ be the longest element of $W_J$, and let
$r=r_\alpha=w_Jw_I$. These $r$ are the simple reflections of a Coxeter
system for $\Omega$. In a reduced expression in these reflections, the
absolute lengths add. In particular $r$ inverts exactly
$\Phi_J^+\setminus\Phi_I^+$.
\end{lemma}

\begin{proof}
In the real Levi of type $J$ the restricted roots span a line. A representative
of the restricted reflection can be obtained from a nonzero vector $E$ of
the restricted root space and its opposite under a Cartan involution.
Indeed the bracket of $E$ with its Cartan conjugate belongs to the split
part of the centralizer and is proportional to the vector dual to $\alpha$
by invariance of the Killing form. After rescaling, the resulting
$\mathfrak{sl}_2$ gives the reflection on $\mathfrak a$. The representative
normalizes the centralizer of the split torus. Adjust its action there by
conjugacy of maximal tori in the compact derived group, then by $W_I$ to
preserve the compact positive roots. The resulting element of $W_J$ commutes
with $\delta$ and sends all positive roots in $\Phi_J\setminus\Phi_I$ to
negative roots, by their restrictions. Multiplication by $w_I$ on the right
thus gives $w_J$. This proves the claimed formula and inversion set.

The reflections so obtained cross the walls of the chosen chamber, and their
conjugates cross the walls of every chamber reached. Successive crossings
reach every chamber. An element of $\Omega$ stabilizing the chosen chamber
preserves every positive root outside $I$ up to permutation, and preserves
$\Phi_I^+$ as well, hence is the identity. This realizes $\Omega$ as the
reflection group of the restricted roots with the indicated simple system.
In a reduced gallery the crossed hyperplanes are distinct. Each separates
the initial and final chambers and changes the signs of precisely the
absolute roots restricting to that line. Counting them proves length
additivity.
\end{proof}

Fix one $J$ and $r$ for the rest of this section. Let $p,q$ be the
multiplicities of $\alpha,2\alpha$, respectively, with $q=0$ in the
reduced case, and let $m=p+q=\ell(r)$. We use the following part of the
rank-one classification.

\begin{proposition}\label{prop:ranklist}
Up to compact factors, center and isogeny, the noncompact factor of a real
reductive Levi of semisimple real rank one has Lie algebra and multiplicities
as follows.
\[
\begin{array}{c|cc|c}
 &p&q&\text{range}\\ \hline
 \mathfrak{so}(n,1)& n-1&0& n\geq 2\\
 \mathfrak{su}(n,1)& 2(n-1)&1& n\geq 2\\
 \mathfrak{sp}(n,1)& 4(n-1)&3& n\geq 2\\
 \mathfrak f_{4(-20)}&8&7&
\end{array}
\]
\end{proposition}
\begin{proof}
See \cite[Table~4.0 and the following remark]{GI08}.
\end{proof}

Let $c$ be the vector in $\mathfrak a$ characterized by
$r\mu=\mu-\alpha(\mu)c$. Thus $\alpha(c)=2$. We distinguish a divisor
$E_r$ contained in the fixed locus of $r$.

\begin{lemma}\label{lem:fixed}
One has $c\in M$ and $n_\alpha=1$ or $2$. The action and the two divisors
are given by
\begin{align}
 \varphi_r(e^\mu)&=(-1)^{p\alpha(\mu)}e^{r\mu},\qquad
 E_r=\{e^c=(-1)^p\},\label{eq:wall}\\
 Y^r&=\{((-1)^p e^c)^{n_\alpha}=1\}.\label{eq:fixed}
\end{align}
Both divisors are reduced. When $q>0$ one has $n_\alpha=1$.
When $q=0$ and $p$ is even every positive noncompact root $\beta$
in $J$ satisfies $\beta^\vee+\delta\beta^\vee=c$. When $q=0$ and
$p$ is odd there is a unique positive fixed root, its coroot is $c$,
and $\beta^\vee+\delta\beta^\vee=c$ for the other positive noncompact
roots in $J$.
\end{lemma}

\begin{proof}
On the span of the absolute roots of $J$ the fixed subspace is a
line. Use dual invariant inner products on roots and coroots. A fixed
positive root $\gamma$ of restriction $2\alpha$ has
$\alpha(\gamma^\vee)=1$ and $c=2\gamma^\vee$. When $q>0$ such a root
exists, since $q$ is odd and $\delta$ permutes the $q$ roots of this
restriction. This proves the assertion in that case.

For $q=0$ use the orthogonal model in Proposition~\ref{prop:ranklist}.
Choose one hyperbolic plane and compact orthogonal two-planes for the
Cartan. The involution fixes the first coordinate and negates all
others. In the usual orthonormal coordinates the positive noncompact
roots are $e_1\pm e_j$ for $j>1$ and, exactly for $p$ odd, the short
root $e_1$. Their coroots are $e_1\pm e_j$ and $2e_1$ respectively,
using the dual coordinates. The vector $c$ is $2e_1$, the sum of
each exchanged pair of coroots or the coroot of the short root.
This calculation includes the two-plane root system $D_2$ and the
single short root for $p=1$. Compact factors are orthogonal to this
calculation. In all cases $c$ belongs to the fixed coroot lattice,
so $n_\alpha$ divides two.

The sum of the positive roots inverted by $r$ restricts to
$(p+2q)\alpha$. Evaluating the translation in \eqref{eq:action}
therefore gives \eqref{eq:wall}. The differences of a character and
its transform generate the ideal of \eqref{eq:fixed}, since the
possible exponents $\alpha(\mu)$ form $n_\alpha\Z$. A nonconstant
character of a complex torus has nonzero differential everywhere.
This proves reducedness even if the character is a multiple in the
lattice.
\end{proof}

\subsection{The possible difference between two extensions}

Choose a reduced word $\mathbf r=(s_1,\ldots,s_m)$ for $r$ and let
$B=\Xi_{\mathbf r}$. Write $B_{\hat j}$ for the word obtained by deleting
letter $j$, and let $a_j:B_{\hat j}\to B$ insert $\eta_{s_j}$.
The canonical top map $\iota:\Delta_{s_1}\cdots\Delta_{s_m}\to B$
is the product of the inclusions in \eqref{eq:xi}. Choose a frame for
this standard and use the resulting map from $\Delta_r$ on both sides.

\begin{lemma}\label{lem:top}
There is an exact sequence of bimodules
\begin{equation}\label{eq:ext}
 0\longrightarrow D(B)\longrightarrow M_X(B)
    \xrightarrow{\iota^*} M_X(\Delta_r)\longrightarrow0 .
\end{equation}
For each $j$, $M_X(B_{\hat j})=D(B_{\hat j})$.
\end{lemma}

\begin{proof}
In $W_J$ the only right-minimal returns are $1,r$. In the induction of
Lemma~\ref{lem:parfil}, every suffix of the given word is right minimal,
since $r\in W^I$. The unique branch of length $m$ is obtained by taking
the first term of every standard triangle. It is the first subobject in
the tower and its map is $\iota$. Every other term has minimal representative
of length less than $m$. Thus the remainder of the tower has only identity
returns, and the short exact sequences of Lemma~\ref{lem:parfil} give
surjectivity onto the top. The kernel is saturated and generically is
the identity summand. Lemma~\ref{lem:unit-lattice} identifies it with $D(B)$.
Deleting a letter leaves no term of length $m$.
\end{proof}

Let $h$ be the local equation at a prime divisor in $Y^r$. A rational
splitting of \eqref{eq:ext} is specified by the two actions of $A$, by
separating the characters $1$ and $\varphi_r$. Denote the projection to
the first summand by $\pi_1$. At the local ring of this divisor,
$h\pi_1$ takes the lattice to $D(B)$. Indeed for
$a-\varphi_r(a)$ generating the local ideal, the operator
\[
 (a-\varphi_r(a))\pi_1(x)=x a-\varphi_r(a)x
\]
takes values in the identity lattice. The image of $h\pi_1$ modulo $h$
depends only on the top coefficient. It belongs to the kernel of all the
maps $D(a_j)$ modulo $h$, since the shorter words have only the identity
summand. The same holds for the difference of two such residues under any
integral identification of their top lines. We next bound this common kernel.

\begin{lemma}\label{lem:deletions}
For every $y\in Y(\C)$,
\begin{equation}\label{eq:deletions}
 \bigcap_{j=1}^m\ker\big(D(a_j)\otimes_A\C_y\big)
  \simeq H^0\big(\mathcal D_I(\nabla_r)\dten_A\C_y\big).
\end{equation}
\end{lemma}

\begin{proof}
Represent $\nabla_r$ by multiplying the two-term complexes
$[\one\xrightarrow{\eta_{s_j}}\Xi_{s_j}]$ in degrees $-1,0$.
Their total complex ends in $\bigoplus_j B_{\hat j}\to B$. The components
of this differential are the $a_j$ up to sign. Under the contravariant
functor $\mathcal D_I$, each word contributes a projective module in
degree zero by \eqref{eq:leviD}. The same holds after specialization.
The spectral sequence of the finite filtration by columns therefore has a
single row, starting in degree zero at $D(B)\otimes_A\C_y$. Its kernel in
that degree gives \eqref{eq:deletions}.
\end{proof}

\subsection{Two open cells on the partial flag variety}

Let $H_J$ denote the complex Levi of type $J$ on the real side, let
$P_I^J\subset H_J$ be its parabolic of type $I$, and write
$\mathscr F=H_J/P_I^J$. Let $o$ be its base point, let $\mathscr U_-$
be the opposite unipotent cell through $o$, and let $\mathscr U_+$
be the open $B_H\cap H_J$-cell. Write $\mathscr U=\mathscr U_-\cap\mathscr U_+$.

\begin{lemma}\label{lem:rich}
For every $y$ the vector space on the right of \eqref{eq:deletions}
is dual to $H^m(\mathscr U,\mathcal L)$ for a rank-one local system
$\mathcal L$ on $\mathscr U$.
\end{lemma}

\begin{proof}
Let $C_y=i_{I*}\mathcal L_y[b+2\ell(w_I)]$ as in Lemma~\ref{lem:d-fiber}.
All the kernels in this calculation are supported on the $J$-parabolic.
We may work with $H_J$, since extension from this closed union of cells is
fully faithful and convolution of these kernels stays in the same partial
flag. Invertibility of the standard and $r^{-1}=r$ give
\[
 \RHom_{\Hcal}(\nabla_r,C_y)\simeq
 \RHom_{\Hcal}(\one,\Delta_r C_y).
\]
We calculate the kernel on the right, keeping the initial flag fixed. The
possible final flags lie over $\mathscr U_+$, since
$P_I^J r P_I^J=P_I^J r (B_H\cap H_J)$. Indeed $r$ normalizes the Levi
of $P_I^J$ and its Levi Borel, so one can move the right Levi factor to
the left of $r$. For a final flag represented by $l\dot r b_0$ with
$l\in P_I^J$, $b_0\in B_H\cap H_J$, the intermediate flag is represented
by $l$. It is unique, since the intersection of $P_I^J$ with
$\dot r(B_H\cap H_J)\dot r^{-1}$ is contained in the initial Borel. These
statements describe an isomorphism of the open convolution variety with
the inverse image of $\mathscr U_+$ on ordinary flags.

The intermediate enhancement integrates a regular torus system tensored
with a character. It has one-dimensional cohomology in degree $b$, as
follows from the Koszul complex of the $b$ circle generators on their
group algebra. The standard is a shriek extension. Composition of direct
images with proper supports therefore gives the shriek extension from the
inverse image of $\mathscr U_+$ of a rank-one system with shift
\[
 (b+m)+(b+2\ell(w_I))-b=b+2\ell(w_I)+m .
\]
Over $\mathscr U_-$ trivialize the full flag projection using the opposite
unipotent subgroup, and choose a disk in the Levi flag fiber and a disk
in its enhancement about the identity frame. Locally in these disks the
system comes from $\mathscr U$. Mapping from the regular system of the
unit evaluates the costalk along the base flag at the identity frame and
subtracts its shift $b$. The costalk in the Levi flag direction subtracts
$2\ell(w_I)$. We obtain $i_o^!j_!\mathcal L^\vee[m]$ for
$j:\mathscr U\to\mathscr U_-$ and the dual $\mathcal L$ of the resulting
system. Verdier duality identifies its degree zero with the dual of
$H^0 i_o^*\RR j_*\mathcal L[m]$.

In exponential coordinates the positive real ray of the split torus
contracts $\mathscr U_-$ to $o$ with positive weights, preserving
$\mathscr U$. Each punctured weighted ball in this intersection is a
product of its link with an open interval of radii. Inclusion into the full
intersection is a homotopy equivalence, also for the given local system.
This gives the required cohomology.
\end{proof}

For $k\geq1$ let $Q_k(x)=\sum_{j=1}^k x_j^2$. We need the open intersection
as a complex variety, including its divisor in the nonreduced case.

\begin{proposition}\label{prop:fw}
For the nonreduced real rank-one groups in Proposition~\ref{prop:ranklist}
choose the normalization of the split generator $H_\alpha$ by
$\alpha(H_\alpha)=1$. There are linear coordinates $(X,Z_0)$ on the
opposite nilpotent algebra with dimensions $p,q$ and a representative
$\dot r$ such that the split factor of the real Gauss decomposition of
$\dot r\exp(X+Z_0)$ at $(X,Z_0)\ne(0,0)$ is
\[
 \exp\big(\tfrac12\log(|X|^4+|Z_0|^2)\,H_\alpha\big).
\]
\end{proposition}
\begin{proof}
\cite[version~2, \S2, Lemma~2.4(ii)--(iii)]{FW20}.
\end{proof}

\begin{lemma}\label{lem:cells}
There are coordinates on $\mathscr U_-$ in which
\[
 \mathscr U =
 \begin{cases}
 \{x\in\C^p:Q_p(x)\ne0\},& q=0,\\
 \{(x,z)\in\C^p\times\C^q:Q_p(x)^2+Q_q(z)\ne0\},& q>0 .
 \end{cases}
\]
\end{lemma}

\begin{proof}
Centers, compact factors and central isogenies do not change the partial flag
variety. If $q=0$, use the isotropic-line variety for the form
$2ab+Q_p(x)$ of the orthogonal group in Proposition~\ref{prop:ranklist}.
On the chart $a=1$ one has $b=-Q_p(x)/2$ and the second open condition
is $b\ne0$. This model includes $p=1,2$.

Suppose $q>0$. Let $\mathfrak n$ be the complex nilpotent radical of $P_I^J$,
let $\overline{\mathfrak p}$ be the opposite parabolic algebra, and let
$\mathrm{pr}$ be projection to $\mathfrak n$ along $\overline{\mathfrak p}$.
Consider the regular function on the group
\[
 D(g)=\det\big(\mathrm{pr}\,\Ad(g)|_{\mathfrak n}\big).
\]
Its nonvanishing is invariant on the left by the opposite parabolic
and on the right by $P_I^J$, since these preserve the quotient and the
domain respectively. At a Weyl representative the projection is invertible
exactly when all positive radical roots go to positive radical roots. Such
an element stabilizes the parabolic, so belongs to $W_I$ in $W_J$.
The double coset decomposition proves that $D(g)\ne0$ is precisely the
open Gauss cell. Consequently the second open condition for the opposite
cell is $D(\dot r\exp(X+Z_0))\ne0$, taking $\dot r$ to exchange the
two parabolics.

In the real Gauss decomposition the two unipotent factors have determinant
one on the respective spaces, and the compact factor has determinant of
absolute value one. The split factor has determinant $\exp((p+2q)t_0)$
for $\exp(t_0 H_\alpha)$. Proposition~\ref{prop:fw} therefore gives on
real coordinates
\[
 D(\dot r\exp(X+Z_0))^2=(|X|^4+|Z_0|^2)^{p+2q}.
\]
The left side is polynomial since the exponential in a nilpotent radical
is polynomial in the adjoint representation. The real coordinates are
Zariski dense in their complexification. The equality of polynomials with
the norms squared replaced by $Q_p,Q_q$ proves the claim.
\end{proof}

\begin{lemma}\label{lem:quadratic}
Let $V_k=\{Q_k\ne0\}\subset\C^k$. For any rank-one local system $\mathcal L$
on $V_k$ one has $H^i(V_k,\mathcal L)=0$ for $i>k$ and
$\dim H^k(V_k,\mathcal L)\leq1$. If $k\geq3$, then $\mathcal L$ is pulled
back by $Q_k$ from a system with monodromy $\lambda$ on $\C^\times$, and
$H^k$ has dimension one exactly when $\lambda=(-1)^k$.
\end{lemma}

\begin{proof}
For $k=1,2$ the spaces are $\C^\times$ and $(\C^\times)^2$, respectively,
so the circle complex and its tensor square give the bound. Suppose $k\geq3$.
The map $Q_k$ on $V_k$ is a bundle, trivialized by a choice of square
root on the base. In the fiber over one write $x=a+ib$. The equations
$a\cdot b=0$ and $|a|^2=1+|b|^2$ identify this fiber with the tangent bundle
of the unit sphere via $(a,b)\mapsto(a/|a|,b)$. Monodromy acts by the
antipodal map, of degree $(-1)^k$ on the sphere. The fiber is simply
connected, so the system comes from the base. Its contribution
in total degree $k$ is the first cohomology of the circle with monodromy
$\lambda(-1)^k$ on the degree $k-1$ group of the fiber. There is no higher
degree. This proves the assertions.
\end{proof}

\begin{proposition}\label{prop:one-bound}
For every rank-one local system $\mathcal L$ on $\mathscr U$ one has
$\dim H^m(\mathscr U,\mathcal L)\leq1$. Consequently the common kernel of
the deletion maps in \eqref{eq:deletions} has dimension at most one, also
over the residue field at any prime divisor of $Y$.
\end{proposition}

\begin{proof}
Lemmas~\ref{lem:cells} and~\ref{lem:quadratic} give the reduced case. For
$q>0$, $p$ is even and at least two. Consider
\[
 \rho:\mathscr U\to V_{q+1},\qquad (x,z)\mapsto(t,z)=(Q_p(x),z).
\]
Every rank-one system on $\mathscr U$ is pulled back from $V_{q+1}$.
Here is a verification which includes $q=1$. In a complex affine space
the first homology of a reduced hypersurface complement is freely generated
by meridians of its irreducible components. Indeed a bounding two-chain for
a loop in the ambient space can be made transverse to the smooth parts
and disjoint from their intersections and singular loci. Deleting small
disks expresses the class as a sum of meridians. The winding numbers of
the defining irreducible factors show independence. For $q=1$ the factors
$t\pm iz$ pull back to the irreducible factors $Q_p(x)\pm iz$. For $q\geq3$
the polynomial $Q_p(x)^2+Q_q(z)$ is irreducible, since already over $\C(x)$
its quadratic part in $z$ has rank at least three and cannot be a product
of linear forms. In every case $\rho$ maps a meridian at a smooth point
with $x\ne0$ to a meridian with multiplicity one. This proves the assertion
on $H_1$ and hence on character systems. Write $\mathcal L=\rho^*L$.

Let $D_0=\{t=0\}\cap V_{q+1}=V_q$ and let $j_0$ include its complement.
The ordinary higher direct images of the constant system under $\rho$ are
\[
 R^0\rho_*\C=\C,\qquad R^{p-1}\rho_*\C=j_{0!}\C,
 \qquad R^i\rho_*\C=0\quad (i\ne0,p-1).
\]
To check this locally take product polydisks in $(t,z)$ contained in
$V_{q+1}$. Away from $t=0$ the fiber calculation of
Lemma~\ref{lem:quadratic} applies with trivial top monodromy, since $p$
is even. At $t=0$ the inverse image under $Q_p$ of a disk centered at
zero contracts by real dilation. Thus the positive-degree sheaf has zero
stalk there, which identifies it with the indicated extension by zero.

The projection formula for the local system and the Leray spectral sequence
show that $H^{p+q}(\mathscr U,\mathcal L)$ is a subquotient of
$H^{q+1}(V_{q+1},j_{0!}j_0^*L)$. Indeed $p+q>q+1$, so the row of
degree zero contributes nothing by Lemma~\ref{lem:quadratic}. Use the
exact sequence
\begin{align*}
 H^q(V_{q+1},L)&\longrightarrow H^q(D_0,L|_{D_0})
 \longrightarrow H^{q+1}(V_{q+1},j_{0!}j_0^*L)\\
 &\longrightarrow H^{q+1}(V_{q+1},L)\longrightarrow0 .
\end{align*}
If $q\geq3$, the two outer groups adjacent to the middle term require
opposite monodromies $(-1)^q$ and $(-1)^{q+1}$ for the very same
quadratic character. At most one is nonzero and its dimension is at most
one. If $q=1$, use the coordinates $t+iz,t-iz$ on $V_2$. The circle
complex shows that $H^2(V_2,L)$ is zero unless $L$ is trivial. When it
is zero, $H^1(D_0,L|_{D_0})$ alone suffices for the bound. For trivial
$L$ the restriction $H^1(V_2,\C)\to H^1(D_0,\C)$ is surjective, since
$t+iz$ restricts to $iz$. Exactness identifies the middle group with
$H^2(V_2,\C)$, of dimension one.

Lemmas~\ref{lem:deletions} and~\ref{lem:rich} now give the estimate for
the deletion kernel at closed points. All the matrices are maps between
finite projective $A$-modules. The locus where the kernel has dimension
at least two is closed by the minors of the combined map. If nonempty it
would contain a closed point. This proves the residue-field assertion.
\end{proof}

\subsection{A factorization in the absolute Weyl group}

We next identify a map on which the possible residue is visible. The
factorization below uses complex ascents. For a position $x$ with
$x\theta(x)=1$, a simple reflection $s$ is a complex ascent if
$x\theta(\beta_s)$ is positive and different from $\beta_s$. Then
$sx\theta(s)$ has length $\ell(x)+2$ and the double coset
$W_s x W_{\theta(s)}$ has four elements. Here $\beta_s$ denotes the
simple root of $H$ at $s$.

\begin{lemma}\label{lem:block}
There are $v\in W_J$ and a set $O\subset J$ with
\begin{equation}\label{eq:factor}
 r=v^{-1}w_O v,\qquad m=2\ell(v)+\ell(w_O),
 \qquad \delta'=v\delta v^{-1}=x\theta,\quad x=vw_I\theta(v^{-1}).
\end{equation}
In a reduced word of $v$, read from right to left, each step starting at
$w_I$ is a complex ascent. The involution $\delta'$ carries
$\Phi_J^+\setminus\Phi_O^+$ to negative roots and preserves $\Phi_O^+$.
The root system on $O$ and its involution are
\[
\begin{array}{c|c|c}
 &\Phi_O&\delta'|_O\\ \hline
 q=0,\ p\text{ odd}& A_1 &1\\
 q=0,\ p\text{ even}& A_1\times A_1&\text{interchange}\\
 q>0&A_2&\text{interchange}.
\end{array}
\]
\end{lemma}

\begin{proof}
Use the span of the roots of $J$ with a Weyl-invariant and $\delta$-invariant
inner product. On this span the fixed space of $\delta$ is one-dimensional.
A root of positive restriction is either fixed or in a pair of distinct
positive roots interchanged by $\delta$. There is at most one fixed positive
root, since the absolute root system is reduced. We select a subsystem $\Psi$
containing the fixed line and consisting only of roots of nonzero restriction.

For $q=0$ and $p$ odd, take the fixed root and its negative. If $q=0$ and
$p$ is even, in the orthogonal model of Proposition~\ref{prop:ranklist} the
noncompact factor has absolute roots $\pm e_i\pm e_j$ and split direction
$e_1$. This follows by using one hyperbolic plane and orthogonal compact
two-planes for the Cartan. The involution fixes $e_1$ and negates the other
coordinates. The roots $e_1-e_2,e_1+e_2$ and their negatives are all the
roots in their plane, also in dimension four. Take this subsystem.

For $q>0$, $q$ is odd and $p$ is even. There is a unique fixed positive
root $\gamma$, of restriction $2\alpha$. It is a sum of two roots
$\beta,\beta'$ of restriction $\alpha$. To see this, grade the positive
nilpotent algebra by restriction in units of $\alpha$. Its simple root
generators have degrees zero and one. The span of brackets
of two degree-one vectors is stable under the degree-zero algebra by Jacobi.
Thus every degree-two vector belongs to this span, by induction on bracket
length. Taking the $\gamma$ weight gives the required pair.
The two roots have opposite projections to the negative eigenspace of
$\delta$, and equal projections to the fixed line. Hence $\beta'=\delta\beta$.
They have equal length. To see why their difference cannot be a root,
let $\vartheta$ be a Cartan involution and $B_{\rm Kil}$ the Killing
form on the semisimple part. The form
$(u,v)=-B_{\rm Kil}(u,\vartheta v)$ on the real degree-one space is positive
definite and invariant under the compact centralizer. Its complexification
pairs the opposite compact weights of $\beta$ and $\beta'$ perfectly.
Indeed the split weight has already been fixed, so each compact weight
determines the absolute root and the two spaces are lines. If
$\beta'-\beta$ were a root, its root vector $Z_0$ would belong to the
complexified compact centralizer. For a nonzero $\beta$-vector $u$, the
root string rule gives $[Z_0,u]\ne0$ of weight $\beta'$. Invariance gives
$2([Z_0,u],u)=0$, contradicting the perfect pairing.
It follows from the root string through $\beta'$ that the Cartan integer
is $-1$. The plane therefore contains an $A_2$ system, with no further
roots since none of the nonreduced cases in Proposition~\ref{prop:ranklist}
has a $G_2$ root subsystem. Let $\Psi$ be this $A_2$.

In all three cases choose a vector $\nu$ in the orthogonal complement of
$\Psi$ avoiding every other root hyperplane. Such a vector exists because
we included all roots in the span of $\Psi$. It satisfies $\delta\nu=-\nu$.
Since every compact root is nonzero on $\nu$, act simultaneously on
$\nu,\Psi$ by an element of $W_I$ so that $\nu$ is positive on
$\Phi_I^+$. This operation commutes with $\delta$. Choose $v$ taking
$\nu$ into the closed positive chamber and sending $\Psi^+$ to the positive
system of the vanishing simple set $O$ there. In particular
$v\Phi_I^+\subset\Phi_J^+$. The inversions of $v$ are precisely the
positive roots negative on $\nu$. Among the positive noncompact roots
outside $\Psi$ exactly one of each interchanged pair occurs. When this
root is crossed, its mate is still positive, since the inversion set of
the suffix already used is contained in that of $v$. This is exactly
the complex ascent condition. The sign of $\delta'$ off $\Phi_O$ follows
from $\delta\nu=-\nu$.

Finally $v^{-1}w_Ov$ fixes $\nu$ and acts as the restricted reflection on
the fixed line, as is seen in each of the three selected systems. It
commutes with $\delta$, preserves the compact positive system by the sign
of $\nu$, and therefore equals $r$ by Lemma~\ref{lem:omega}. Counting
the inverted pairs and the positive roots in $\Psi$ gives the length in
\eqref{eq:factor}.
\end{proof}

\subsection{Restriction along complex ascents}

We explain how to compute the two-sided coefficient of the middle of
\eqref{eq:factor}. First one can do the computation inside the full-torus
Levi of type $J$.

By Proposition~\ref{prop:stable} we can work in the $J$-Levi. Its seed has weight zero. On its
top stratum the cocharacter belongs to $(T^\delta)^\circ$, and extension
from the opposite stratum of the $I$-Levi preserves this weight.
The two successive parabolic embeddings give \eqref{eq:parabolic-seed}
in $G$. Indeed the inverse image of the stable $I$-parabolic under passage
to the $J$-Levi is the stable $I$-parabolic in $G$. The radical coordinates
are the two successive radical coordinates and both of their gauge actions
are retained. Flat base change for $q_J$ and the product
$(r_G/r_{L_J})(r_{L_J}/r_{L_I})=r_G/r_{L_I}$ give the assertion. On the
real side a partial flag for the real parabolic of type $J$ has stabilizer
the full group of its real points. Over its closed orbit the full flags
give the associated bundle with enhanced Levi flags as fiber. The radical
acts trivially on the fiber and is contractible. Thus extension from this
orbit is fully faithful on the Levi category, takes the Levi seed to
$X_{\rm a}$ and commutes with the $J$-kernels, which preserve the partial
flag. We may therefore use just this Levi for the next argument.

Apply Lemma~\ref{lem:intrinsic} and Proposition~\ref{prop:positions}
in the dual Levi $G'=L_J$, with its own pinned lift $\tau'$. For a
complex ascent $z\to sz\theta(s)$ the two full positions have a common
partial orbit. We need the following assertion on its minimum.

\begin{lemma}\label{lem:lower}
For a complex ascent $z\to z'=sz\theta(s)$, remove the strict boundary of
the common partial orbit from the partial pair space and use its inverse
image for full pairs. Direct image $p_{s*}$ is fully faithful on objects
supported on the minimum $z$ in this open.
\end{lemma}

\begin{proof}
The minimum full orbit maps isomorphically to the partial orbit. At the
pair $(B',n_z B'n_z^{-1})$, enlarging the two Borels to the corresponding
minimal parabolics adds negative root spaces of the two distinct roots
$\beta_s$ and $z\theta(\beta_s)$ in dual notation. Neither added root
space belongs to the other Borel, and the intersection stays $J_z$.
Both intersections are connected by the root subgroup description using
the common torus. The intrinsic parameter stacks are therefore isomorphic.

We verify full faithfulness of direct image from this intrinsic stack on
the partial side. Let $\mathfrak p,\mathfrak p'$ be the two partial
parabolics and $\mathfrak g'=\Lie(G')$. The normal representation is
$N_0=\mathfrak g'/(\mathfrak p+\mathfrak p')$, a quotient of the full
normal representation. Let $\lambda$ be strictly dominant and take
$\lambda+z\theta(\lambda)$, which is fixed by $z\theta$ and is strictly
positive on the common positive roots. Thus $N_0$ has strictly negative
weights. The two character lines at the torus have weight zero.

Here are the normal terms for the partial incidence. First impose that the
pair belongs to the partial orbit by derived base change from the smooth
pair space. The Koszul resolution of this regular immersion, restricted
to the orbit, has exterior terms $\bigwedge^i N_0^\vee$ in degrees $-i$.
On that base change both arguments of the equality are in the orbit.
The remaining equality along the orbit is transverse by transitivity.
The normal equations are zero, so locally the base change is exterior on
$N_0^\vee$ in degree $-1$ over the intrinsic stack. The augmentation has
sheaf Ext $\mathrm{Sym}^j N_0$ in degree $2j$, by resolving the exterior
generators. This description of the generators is the normal bundle
description and so glues on overlaps. The two filtrations of ambient Hom
therefore have normal factors
$\bigwedge^i N_0\otimes\mathrm{Sym}^j N_0$. If $i+j>0$, their weights
are strictly negative. Functions on $J_z a_z$ and the cochains of the
unipotent radical of $J_z$ have only nonpositive weights. Taking torus
invariants kills all these terms. The exterior filtration is finite, the
symmetric one is bounded below with finitely many terms in each degree,
and the unipotent cochains have finite length. Only the intrinsic Hom
remains. The map realizing it is direct image, so the calculation respects
the circle and passes to Tate objects. Proposition~\ref{prop:positions}
and composition of the two direct images now prove the lemma.
\end{proof}

Say that a compact object supported on positions $\leq z$ is a left
extension at $z$ if it has no maps in any degree to supported compact objects
on positions $<z$. A right extension has the reversed orthogonality. In
each case maps in that direction can be computed off the boundary by
Lemma~\ref{lem:localization}. In particular if a second closed support
avoids $z$, then the same orthogonality holds for objects on that support.
After deleting $<z$ the two supports are disjoint. Maps between bounded
coherent objects on disjoint supports vanish already before taking invariants.

\begin{lemma}\label{lem:ascent}
In the spectral category of $G'$, $\Delta_vX_{\rm s}$ is a left extension
and $\nabla_v X_{\rm s}$ is a right extension at the position $x$ in
\eqref{eq:factor}. The product $c_v$ of the maps $c_s$ on the chosen word
identifies their top lines. The induced change of coordinates from $Y$ to
$T/(1-\delta')T$ is $[t]\mapsto[v(t)]$.
\end{lemma}

\begin{proof}
At $w_I$ both orthogonalities follow from Lemma~\ref{lem:open-lines}.
The coefficient there is the single free line of Lemma~\ref{lem:seed}.

Suppose $z\to z'=sz\theta(s)$ is the next ascent, and let $L$ be the
current left extension. Write $p=p_s$. Both $L$ and $p^*p_*L$ are
supported on positions $\leq z'$, since the inverse image of the partial
orbit closure has maximum $z'$. Both are left orthogonal to the inverse
image of the strict partial boundary. For $L$ this follows from disjointness
after deleting $<z$. For $p^*p_*L$ use self-adjointness and the fact that
the averaging preserves the inverse image of the boundary. For any $C$
supported on positions $<z'$, compute the map
\[
 \RHom(L,C)\longrightarrow\RHom(p^*p_*L,C)
                  =\RHom(p_*L,p_*C)
\]
after removing that inverse image, by Lemma~\ref{lem:localization}.
The only full position remaining on the support of $C$ is $z$, since the
two intermediate positions of the four-element coset are interchanged
by twisted inversion. The displayed map is direct image under $p$ and is
an isomorphism by Lemma~\ref{lem:lower}. The fiber triangle of the counit
gives $\RHom(\Delta_sL,C)=0$. For a right extension $R_0$, use the other
adjunction $p_*\dashv p^!=p^*$. The map
$\RHom(C,R_0)\to\RHom(C,p^*p_*R_0)$ is an isomorphism by the same
direct-image calculation. The unit triangle then gives
$\RHom(C,\nabla_sR_0)=0$.

On the maximum $z'$ both triangles identify the new object with the
restriction of the averaging. Its coefficient is the transported free line
by Lemma~\ref{lem:panel}. The map $c_s$ induces the identity
in these identifications. Given the top isomorphism at the preceding step,
applying the averaging transports it to the new top. This proves the two
extension statements and the assertion on $c_v$ by induction.

Finally let $r'=r_{G'}$ and let $h=r'/v(r')$, of square one.
The length equality $\ell(x)=\ell(w_I)+2\ell(v)$ and the Tits relation
$n_v n_{v^{-1}}=h$ give
\[
 n_v a_{w_I} n_v^{-1}
 =v(r')^{-1}n_v n_{w_I} n_{\theta(v)}^{-1}\tau'
 =h\,a_x h .
\]
Indeed $n_{\theta(v)}^{-1}=n_{\theta(v^{-1})}\theta(h)$.
Consequently the terminal torus coordinate is $v(t)h\delta'(h)$, which
represents $[v(t)]$ because $h^2=1$. The character on the stabilizer is
transported by $v$. This computation fixes the marking including the
choice of the odd lift.
\end{proof}

\begin{lemma}\label{lem:real-ascent}
On the real side the same two products are respectively shriek and star
extensions of the same system on the orbit obtained from the closed orbit
by the indicated complex ascents. Their restrictions are identified by
$c_v$. The new system is the regular system in the marking $v$, shifted by
$\ell(v)$.
\end{lemma}

\begin{proof}
For one step forget the simple flag and its conjugate. The minimum pair
maps isomorphically to its partial orbit by the stabilizer calculation of
Lemma~\ref{lem:lower}. This isomorphism respects real conjugation.
Over its given real partial orbit there is a unique minimum flag in each
fiber. The remaining flags form one orbit. Indeed the two projective
lines of refinements are interchanged by conjugation. In the four-element
case the two root subgroups translating the two affine complements are
independent in the stabilizer of the partial pair. Their real points
act on the first affine line by all complex translations. Equivalently
the two positive roots at the minimum are distinct, are interchanged by
conjugation, and their root spaces project onto the two translation spaces.
The unipotent group with these two quotients surjects on real points
by the exponential map. Real flags in the fiber are therefore the minimum
and this single open orbit.

In the convolution by $\Delta_s$ from a shriek extension, the minimum input
is unique for each open output, and there is no input on the diagonal.
The remaining integral is along the intermediate torus. The regular system
gives the change of marking by $s$ and its cohomology degree $b$ cancels the
torus shift. There is one further shift $[1]$ from $\Delta_s$. There is
no real cell orientation in this integral, since the ordinary input flag
is a single point. Composition of shriek images proves the claimed
extension property.

For the star extension use $\Delta_s\dashv\nabla_s$. If a test object
supported on the boundary of the new orbit is acted on by $\Delta_s$, its
restriction to the old orbit is zero. Indeed the possible inputs for an
old output are precisely the flags in the new open orbit over its partial
flag. Adjunction thus gives the right orthogonality characterizing the
star extension. Support lies in the new closure by the partial projection.
Over the chosen partial orbit the closure of the old orbit meets
each fiber only at its minimum. Indeed on this orbit the minimum
is a section of the separated projection and hence is relatively closed.
For an open output the old star extension thus contributes only at
that minimum, away from the diagonal. There the shriek and star kernels
agree and the old extensions already agree. This identifies the
restriction of $c_s$ and completes the induction.
\end{proof}

\subsection{The coefficient on the opposite partial orbit}

The subset $O$ of \eqref{eq:factor} is stable under $\delta'$.
It need not be stable under $\theta$. We first separate a fact about
the two-flag kernels from the choice of either involution.

Write $P_O\subset G'$ for the standard parabolic with Levi $L_O$. For
$D=G',L_O$ let $X_D=[B_D/B_D]$ for its standard Borel and let
$Z_D=X_D\dprod_{[D/D]}X_D$. In this comparison write $\Phi_D$ for
the equivalence $\Phi_D^{\rm ref}$ of Theorem~\ref{thm:even-kernels}.
For the finite Hecke category of $L_O$,
the inclusion $\iota_O$ on the constructible side retains the full
torus and allows only pairs of flags with the same partial flag of
type $O$. Consider the maps
\[
 Z_{L_O}\xleftarrow{h}
 Z_{P_O}=X_{G'}\dprod_{[P_O/P_O]}X_{G'}
 \xrightarrow{j} Z_{G'} .
\]
Here $h$ is Levi projection and $j$ forgets the equality of the partial
flags. Quotients in this diagram are conjugation quotients.

\begin{lemma}\label{lem:even-levi}
The identifications
\begin{equation}\label{eq:even-levi}
 \Phi_{G'}(\iota_O C)\simeq j_*h^*\Phi_{L_O}(C)
\end{equation}
are natural in the finite kernels $C$ and respect convolution and the
unit. In particular they identify the maps of the two triangles
\eqref{eq:xi}, including their adjunction normalizations.
\end{lemma}

\begin{proof}
There are Cartesian descriptions
\[
 X_{G'}=[P_O/P_O]\dprod_{[L_O/L_O]}X_{L_O},\qquad
 Z_{P_O}=[P_O/P_O]\dprod_{[L_O/L_O]}Z_{L_O}.
\]
A refinement of a fixed parabolic is a Borel of its Levi quotient,
and the condition on holonomy in the refinement is the condition
on the Levi image. The projection to the Levi is smooth, as seen
by retaining both the radical coordinate and its gauge group.
Three flags with equal consecutive partial flags have a single
common partial flag. Proper base change and the projection formula
therefore make $j_*h^*$ monoidal. Repetition of a flag gives the
unit comparison. These are loop diagrams, hence equivariant.

By Lemma~\ref{lem:par-tilt} the two functors in \eqref{eq:even-levi}
identify the simple averaging objects and their restriction maps
from the big tilting of $L_O$. This gives the comparison on objects
for words by taking products. We check naturality on all ordinary
word maps, since a correspondence between the individual objects
alone would not suffice.

In either group apply $\RHom(\Xi,-)$ before periodization. On the
coherent side this is $\RR\Gamma(Z_D,-)$ with its two Cartan actions.
The tensor map is induced by pullback to three flags, because the
representing comultiplication is the one in Lemma~\ref{lem:par-tilt}.
On the constructible side, restriction of the big tilting to the Levi
identifies the two functors on Levi objects, with this tensor map,
by the opposite-cell calculation in that lemma. On the coherent side
the corresponding identification is
\[
 \RR\Gamma(Z_{G'},j_*h^*K)=\RR\Gamma(Z_{P_O},h^*K)
              =\RR\Gamma(Z_{L_O},K).
\]
For the second equality choose a cocharacter central in $L_O$ and
strictly positive on the radical of $P_O$. For the kernels in question
the central cocharacter acts trivially on $K$, as it does on every
structure sheaf in a flag word. The functions on the radical have
nonpositive weights, with only constants of weight zero. The
positive-degree normalized radical cochains have strictly negative
weights. Taking invariants therefore gives precisely the Levi
sections. The comparison is pullback, so it commutes with the
three-flag maps.

The two resulting identifications on a simple factor agree on the
restriction from the big tilting, by transitivity of restriction.
They agree everywhere. Indeed after extending the output scalars to
$\Frac(R)$, a simple kernel has two distinct graph components, and
the restriction section has value one on each. Multiplication by the
two Cartans separates them. The section module before localization
is torsion-free, by the standard and costandard filtrations.
For the tensor maps use \cite[Proposition~3.5]{Tay25} and, in
general isogeny type, the monoidal functor of
\cite[version~2, \S2, Iwahori--Whittaker category]{DT26}. To spell
out the passage to bimodules, let $\mathcal C$ be the quotient of
the simply connected Cartan quotient by the finite central kernel,
as in that construction. The map $T\times_{\mathcal C}T\to T\times T$
is finite, by the finite diagonal of $\mathcal C$. The space of triples is
\[
 (T\times_{\mathcal C}T)\dprod_T(T\times_{\mathcal C}T).
\]
Its two factors use the input and output maps to the common torus,
respectively. Taking sections of the external tensor product on this
affine fiber product gives the tensor product of the two bimodules over
$R$. Forgetting the middle point leaves these sections unchanged as a
module for the two outside Cartans. This proves the tensor assertion
after forgetting descent, so the identifications agree on words.

Finally this test is faithful on word maps. Over $\Frac(R)$ each
word splits into standards by the two triangles \eqref{eq:xi},
since every root equation on every graph is invertible. The big
tilting contains each standard there, by its filtration and the
distinct graph characters. Hence maps are detected by maps from
the big tilting. Before localization the word Hom modules are free
over $R$, so a map zero generically is zero. This proves naturality.
The argument of Lemma~\ref{lem:even-words} extends the identification
to complexes, summands and the periodized category. The adjunction
maps correspond, since the diagonals, triple projections and
relative duality of Lemma~\ref{lem:even-incidence} are preserved
under these same base changes.
\end{proof}

For a kernel $C$ in the finite Hecke category of $O$ with its full torus
let $C^+=\Delta_{v^{-1}} C\Delta_v$. Adjunction gives
\begin{equation}\label{eq:middle}
 F_X(C^+)=\RHom(C\Delta_v X,\nabla_v X).
\end{equation}
Both sides can now be calculated in the Levi of $O$ with its new involution.
We give the identification including the coefficient at $C=\one$.

\begin{lemma}\label{lem:middle}
Let $H'_0$ be the quasi-split group with the full-torus root datum of $O$
and pinned action $\delta'$. Under $[t]\mapsto[v(t)]$, the diagram
\eqref{eq:middle} for words $C$, their standard top terms, and the maps
between them is the corresponding closed-orbit diagram of $H'_0$. On the
spectral side the closed line has the transported component character.
The map $\Delta_{v^{-1}}\Delta_v X\to X$ adjoint to $c_v$ corresponds
to the identity.
\end{lemma}

\begin{proof}
In the $J$-Levi consider the two partial flags of types $O$ and $\theta(O)$.
By Lemma~\ref{lem:block} the two parabolics at $x$ are opposite with
common Levi of type $O$. Namely, in the standard frame the positive roots
off $O$ go to the negative roots off $O$, and the simple roots in $O$
are permuted. Thus this partial orbit is open. Among its full refinements
the orbit of position $x$ is the minimum, since the two induced Levi
Borels agree. The complement of this partial open avoids $x$. All the
$O$-kernels preserve that complement, including their adjoints. Thus
$C\Delta_v X$ is left orthogonal to it. On the spectral side use
Lemma~\ref{lem:ascent} and Lemma~\ref{lem:localization}. On the real side
use Lemma~\ref{lem:real-ascent} and open adjunction. We can consequently
calculate \eqref{eq:middle} by restriction to the partial open. On the
real side use the particular real partial orbit reached in the lemma.
Real orbits in this partial open are open and closed in it, since the
complex homogeneous orbit map induces a submersion on real points at
each real lift.

The real stabilizer of a pair of opposite parabolics is the real group
of their common Levi. The real structure on the Cartan has action
$\delta'$, and it preserves a Levi Borel. Thus this is a quasi-split
real Levi. The fiber over the real partial orbit consists of its enhanced
flags, with the same full torus. By Lemma~\ref{lem:real-ascent} both
objects are now the same closed Levi object shifted by $\ell(v)$, a shift
which cancels in \eqref{eq:middle}.

On the dual side write $L_O$ for the common Levi. The stabilizer of the
partial pair is $L_O$, and the odd elements interchanging the pair form
$L_Oa_x$. Taking the derived equality for the remaining two Levi flags
and eliminating the second one gives
\[
 \big[(L_Oa_x\dprod_{L_O}\widetilde L_O)/L_O\big].
\]
Indeed the equality on the partial orbit is transverse by transitivity,
so this is derived base change along the two refinement flags. The
automorphism of $L_O$ induced by $a_x$ has action $\delta'$ on the
torus and sends each pinned simple root vector to the negative of its
permuted vector. For the latter assertion the Tits representative $n_x$
takes a pinned vector at $\theta(i)$ to the pinned one at $\delta'(i)$
when $x\theta(\beta_i)=\beta_{\delta'(i)}$ is simple. This follows from
the length-additive identity $n_x n_{\theta(i)}=n_{\delta'(i)}n_x$.
To see that this fixes the scalar, first work in the simply connected
cover of the derived group. If the two pinned root vectors differ after
transport by a factor $c$, the opposite vectors differ by $c^{-1}$.
The transported Tits element is then the product of the coroot at $c$
and $n_{\delta'(i)}$, by the rank-one formula. The coroot in this cover
is primitive, so $c=1$. Descending gives the assertion in $G'$.
Conjugation by $r_{G'}^{-1}$ supplies the minus sign. Hence $a_x$
identifies with $r_{L_O}^{-1}\tau_O$ for the
geometric extension of this quasi-split Levi. Both elements square to one,
so the identification preserves the square map and the boundary rotation.

In this description the minimum full orbit is the closed Borel position of
the Levi. Proposition~\ref{prop:positions} identifies the restrictions of
both extensions with the direct image of the indicated free line there.
The maps on the top lines are the marking isomorphisms in
Lemma~\ref{lem:ascent}. Write $V^\circ$ for the spectral partial open
with its full refinement. The map $V^\circ\to X_{G'}$ followed by Levi
projection is the marking of the remaining flag by the square in $L_O$.
By the two fiber products in Lemma~\ref{lem:even-levi} one has
\[
 V^\circ\dprod_{X_{G'}} Z_{P_O}
       \simeq V^\circ\dprod_{X_{L_O}} Z_{L_O}.
\]
Both projections land in the same partial open, since changing the
refinement does not change the partial pair. Proper base change for $j$
and the projection formula now identify the action of
$j_*h^*\Phi_{L_O}(C)$ with the Levi action of $\Phi_{L_O}(C)$.
The real identification follows by keeping the common partial flag
in the constructible convolution. These identifications are natural in
the kernel, so apply also to the counits, their fibers and the maps to
the star extensions. Finally the adjoint of the map for $C=\one$ is
$c_v$, which is the identity in the top identifications on the open.
\end{proof}

\subsection{Detection of the residue}

The middle Levi has relative rank one. We have to answer two questions there.
Does the top line admit a lift with zero identity component? If we match the
extension classes, does the same choice of generators also match composition?
A single calculation with full averaging answers both questions. We give it
with the central torus retained, since passing to an adjoint group can change
the number of components of a divisor.

For this calculation alone write $\theta$ for the pinned action of the middle
Levi, $w=w_O$ for its longest element and $\varphi$ for its signed action on
the marked ring $A$. Use the following function $h$ on the marked torus.
In the last two rows $\beta'=\theta\beta$.
\begin{equation}\label{eq:small-h}
\begin{array}{c|c|c}
 O & z & h\\ \hline
 A_1 & e^{\beta^\vee} & 1+z\\
 A_1\times A_1 & e^{\beta^\vee+(\beta')^\vee} & 1-z\\
 A_2 & e^{\beta^\vee+(\beta')^\vee} & 1-z^2
\end{array}
\end{equation}
In each case $\varphi(z)=z^{-1}$ and $\varphi$ is the identity modulo $h$.
Indeed, on an invariant cocharacter $\lambda$ the difference $\lambda-w\lambda$
is $\beta(\lambda)$ times the exponent of the nonconstant term in $h$.
The sign in \eqref{eq:action} is $(-1)^{\beta(\lambda)}$ in the first row
and $1$ in the other two, by pairing this difference with $\rho_G^\vee$.

Use $C_O$ for full averaging on either side, writing the same symbol for
the tilting $\Xi_O$ of Lemma~\ref{lem:par-tilt} and its spectral kernel.
Denote its counit by $\varepsilon$ and its comultiplication by $\delta_C$.
For either closed object let
\[
 E_X=M_X(C_O),\qquad
 F G=F\circ C_O(G)\circ(\delta_C)_X,\qquad e=\varepsilon_X .
\]
The two counit laws make $e$ the unit and the two actions of $A$ multiplication
on the left and on the right by $Ae$. There is an exact sequence
\begin{equation}\label{eq:two-strands}
 0\longrightarrow Ae\longrightarrow E_X\longrightarrow
 M_X(\Delta_w)\longrightarrow0 .
\end{equation}
Indeed $1,w$ are the only fixed positions, each occurring once. Apply
Theorem~\ref{thm:input} to the standard filtration starting with $\Delta_w$.
The counit generates the identity term by its restriction to that cell.

Choose $F$ lifting a generator of the top line and write over $Q=\Frac(A)$
\[
 F=\gamma e+g,\qquad ga=\varphi(a)g,\qquad g^2=d e .
\]
The last equality holds since only the identity summand centralizes $Q$.
The rational algebra can be formed by inverting the nonzero elements of
$A^\varphi$, which are central by the two graph actions and torsion-freeness.
The pole of $\gamma$ measures precisely the obstruction to lifting the
chosen generator by a pure $w$-term. Changing the lift adds an element of
$A$ to $\gamma$ and leaves $g$ unchanged.

\begin{lemma}\label{lem:small-cover}
For the central quotient $H\to H/Z(H_{\rm der})$ write $A'$ for the new
marked ring. On each side the map on coefficients extends to an isomorphism
of left modules $A'\otimes_A E_X\simeq E_{X'}$. It preserves the unit,
the two old actions and products of old coefficients. In particular one can
test the pole of $\gamma$ and the valuation of $d$ after this extension.
On the spectral side any component character on the stable Borel gives the
same algebra as the trivial character.
\end{lemma}

\begin{proof}
Here $H'$ denotes the quotient group. The map on marked rings is induced
by the inclusion of a sublattice of finite
index, hence finite faithfully flat and \'etale. We first explain the map on
the real side. Let $D$ be the central kernel of the quotient $H\to H'$.
If $U,U'$ are the compact enhanced flags, the map
\[
 [H(\R)\backslash U]\longrightarrow[H'(\R)\backslash U']
\]
is the finite cover obtained by enlarging $H(\R)$ to the inverse image of
$H'(\R)$ in $H(\C)$. In fact $D$ acts freely on $U$ with quotient $U'$,
and the extra cosets inject into $D$ by $g\mapsto g^{-1}\bar g$ for the
real structure. The Borel flag varieties agree. A closed real flag in the
target has a real lift as a flag because the real structures on the two
flag varieties agree. On the closed orbit the map on coefficient tori
induces the inclusion of the two invariant lattices. Direct image of the
regular system is the regular system, and pullback of the latter is the
original system with coefficients extended to $A'$.

For clarity, direct image of an action is the action of the direct images.
The correspondence retaining an input in $U$ and an output in $U'$ is
$[H(\R)\backslash(U\times U')]$. It is the base change of the primed
action correspondence along the input cover. Pulling the complex pair
cover back to it restores the output in $U$, since a choice of the input
has fixed the simultaneous central translation. These two Cartesian
squares give the assertion by base change and projection formula. They also
apply to three flags. The full kernel and its coalgebra maps go to their
primed counterparts by the central identification in
Lemma~\ref{lem:par-tilt}. Adjunction against the pullback of the closed
object now gives the asserted scalar extension and direct image preserves
composition.

On the spectral side write $\pi:G'\to G$ for the dual cover, with kernel
$D'$. Let $a$ denote an odd element and let $\rho$ forget an odd-stable
Borel over $[G\tau/G]$. We first remove the component character. For
$t\in T^\theta$, a lift $t'$ gives a class
$[t'/\theta(t')]\in D'/(1-\theta)D'$. Its kernel consists of the images
of fixed lifts. To obtain an injection on components one can first replace
$G'$ by $G_{\rm sc}\times Z(G)^\circ$ mapping by the simply connected
cover on the derived factor and by squaring on the center, and use its
kernel in this construction. The semisimple fixed torus upstairs is connected
because the fundamental weights are permuted. Squares of fixed central
points lie in the connected norm torus. Thus the kernel is precisely
$(T^\theta)^\circ$, by surjectivity on fixed Lie algebras.

Extend the given character to the finite abelian quotient just constructed.
The associated line on the odd coset, formed from the torsor of lifts of
$a$, is equivariant under conjugation. Changing a gauge lift by $b$ changes
its action by $b/\theta(b)$, invisible to this character. Its boundary
turn is trivial since the lift $(a')^2$ centralizes $a'$. It therefore gives
an equivariant line on the odd base. On the stable Borel its restriction
is the required line, up to a line from the marked torus, which is free.
Indeed one can take lifts inside the Borel and the torsor there is pulled
back from the torus quotient by the unipotent radical. Tensoring by this
line commutes with all changes of flag. It suffices to work with the
structure sheaf.

Forgetting the flag in $V_G$ sends the closed object to
$\mathcal M=\RR\rho_*\OO$. The adjunction for full averaging identifies the
coefficient product with composition on $\mathcal M$. This follows by
sending $F:p^*p_*X\to X$ to $p_*F$ after the unit on $p_*X$, where $p$
forgets the square-stable flag. The comultiplication inserts exactly this
unit. Under the cover $\pi$, flat base change pulls $\mathcal M$ back to
$\mathcal M'$ since the flags do not change. The calculation below shows
$\mathcal M'$ is a vector bundle, hence so is $\mathcal M$. On either
affine atlas ordinary endomorphisms followed by reductive invariants are
concentrated in degree zero. The connected circle then acts trivially on
this complex and the Tate degree-zero algebra is unchanged.

Write the primed ordinary algebra as the direct sum of character spaces
for deck translations by $D'$ on the odd atlas. The invariant part is the
unprimed algebra by descent and surjectivity of $\pi$. For
$b\in D'\cap(1-\theta)T'$ write $b=t'/\theta(t')$. The image $t$ of $t'$
is fixed. The fixed adjoint torus is connected because its character lattice
has the permuted simple basis. The fixed connected torus upstairs surjects
onto it by the differential. Dividing $t'$ by such a fixed lift makes $t'$
central, without changing $b$. Translation by $b$ is then a gauge action
fixing the flags, hence trivial on the endomorphisms. The effective deck
quotient $D'/(D'\cap(1-\theta)T')$ is the kernel of the marked isogeny.
Every character of this quotient occurs as a Laurent unit of $A'$.
Multiplication on the left by that unit identifies the invariant part
with the corresponding character space. This proves the asserted base
change. Finally the two generic characters remain distinct on $A$,
so their projections and the square of the pure term are preserved.
\end{proof}

\begin{lemma}\label{lem:small-spectral}
For the spectral object $\gamma$ has a simple pole along each component of
$h=0$ and no other poles. The element $h\varphi(h)d$ is a unit in $A$.
\end{lemma}

\begin{proof}
We compute first on the cover of Lemma~\ref{lem:small-cover}. The torus
factor contributes the algebra of its marked torus, as follows by taking
invariants on its twisted conjugation quotient. Suppress this factor.
For the three semisimple groups $SL_2$, $SL_2\times SL_2$, $SL_3$, let
$x$ be the eigenvalue coordinate of the odd-stable flag described below.
In the three rows of \eqref{eq:small-h} it satisfies, respectively,
\[
 x^2=-z,\qquad x^2=z,\qquad x=z .
\]
In the first case the pinned lift commutes with $SL_2$. Use the eigenvalue
of its matrix factor on the chosen line. In our marking,
\[
 r_G=\operatorname{diag}(i,-i),\quad
 t=\operatorname{diag}(y,y^{-1}),\quad
 tr_G^{-1}=\operatorname{diag}(-iy,iy^{-1}).
\]
Thus $x=-iy$ gives $x^2=-y^2=-z$. In thesecond case an element $(g_1,g_2)\tau$ preserves a pair of
lines precisely
when the first is stable by $g_1g_2$ and the second is its image by $g_2$.
Use the eigenvalue of $g_1g_2$ there. The two factors of $i$ change this
eigenvalue by a sign in the marked coordinate. In both cases the fundamental
weight, or sum of fundamental weights, generates the invariant lattice.
Write $A'=\C[x^{\pm1}]$, $c_0=x+x^{-1}$ and $S_0=\C[c_0]$. In all cases
$\varphi(x)=x^{-1}$.

Here is the third case in detail. Let
\[
 J_0=\begin{pmatrix}0&0&1\\0&-1&0\\1&0&0\end{pmatrix},\qquad
 M_0=gJ_0,\qquad k_0=M_0M_0^{-T}.
\]
The pinned action is $g\mapsto J_0g^{-T}J_0$, so conjugation in the odd
coset acts by congruence on $M_0$. At an upper triangular representative
with diagonal $(a,b,f)$ let $x=a/f$. This is the invariant character
$\beta^\vee+(\beta')^\vee$, and $r_G=\operatorname{diag}(-1,1,-1)$ leaves it
unchanged. We have $c_0=\operatorname{tr}(k_0)-1$. In fact $k_0$ is similar
to $k_0^{-T}$ and has determinant one. At distinct eigenvalues its eigenspaces
have eigenvalues $1,x,x^{-1}$. Since $k_0M_0=M_0k_0^{-T}$, the last two
eigenlines pair with each other and the first is nonisotropic. An odd-stable
flag is specified by a $k_0$-eigenline $L$ with $L\subset M_0L^\perp$,
where $L^\perp$ denotes the annihilator in the dual vector space. Indeed
the plane has to be $M_0L^\perp$ and applying the dual flag operation again
gives $k_0L$. Thus the two generic flags have distinct coordinates $x,x^{-1}$,
and every fiber has dimension at most one. Indeed for a nonscalar $k_0$
the projectivized eigenspaces have dimension at most one and for scalar
$k_0$ one has $k_0=1$ and a smooth conic of isotropic lines.

In all three cases the invariant algebra on the odd atlas is $S_0$.
For $SL_2$ take trace, and for the exchanged factors take trace of the product.
In the third case the generic matrices in an eigenbasis of $k_0$ have
only the middle diagonal entry and the two extreme antidiagonal entries
nonzero. The extreme ratio is fixed by the ordering of $x,x^{-1}$ and a
determinant-one diagonal change of basis normalizes their common scale.
Thus in all cases restriction to the triangular representatives embeds
the invariants in $\C[x^{\pm1}]^{x\mapsto x^{-1}}$ by density, and $c_0$
extends by the formulas above.

Let $U$ be the odd atlas. The stable flag incidence maps properly to
$D_0=\Spec_U(\OO_U\otimes_{S_0}A')$. This quadratic cover is integral
because the incidence is irreducible, reaches both sheets and the cover
is flat with reduced generic fiber. The map is birational by the description
of the two flags. The only possible singularities have $x=\pm1$ and
$dc_0=0$. In the first two cases the matrix or product is then scalar,
a locus of codimension three. In the last case differentiation along
$\dot M_0=XM_0$ gives
$dc_0(X)=\operatorname{tr}((k_0-k_0^{-1})X)$. Vanishing for traceless $X$
means $k_0=k_0^{-1}$ since a scalar difference vanishes on a $1$-eigenvector.
The form is then symmetric or is a sum of a symmetric line and a skew plane.
Each locus has dimension five, since the determinant-one stabilizers have
dimension three. Thus the hypersurface $D_0$ is regular in codimension one
and normal. Proper birational pushforward gives
$H^0\mathcal M'=\OO_U\otimes_{S_0}A'$.

For completeness there is no higher direct image. Positive-dimensional
fibers lie over the same codimension-three sets. For the third case,
a plane of eigenvectors with eigenvalue other than $\pm1$ is excluded
by the reciprocal spectrum. A two-dimensional $1$-eigenspace cannot be
totally isotropic for a nondegenerate form in dimension three. A
two-dimensional $(-1)$-eigenspace forces the indicated skew block.
As the fibers have dimension at most one, only $H^1$ remains to check.
The stable incidence is smooth of the same dimension as $U$. Its tangent
determinant is the product of those of the Borel algebra and its quotient
in the full Lie algebra, by right translation in the Borel fibers. Thus
relative duality gives $(\mathcal M')^\vee\simeq\mathcal M'$. A coherent
module supported in codimension at least three on $U$ has zero sheaf
$\Ext^j(-,\OO_U)$ for $j<3$, by depth. Dualizing the truncation triangle,
the degree-one term of the dual vanishes since $H^0$ is locally free and
$\Ext^2(H^1,\OO_U)=0$. This proves the claim.

Taking invariants of the endomorphism bundle yields
$E_{X'}=\End_{S_0}(A')$ with both actions given by multiplication on
$A'$. The operators $1$ and $D=(1-\varphi)/(x-x^{-1})$ form a left basis.
Indeed the values on $1,x$ determine an $S_0$-linear operator, and
$D(1)=0$, $D(x)=1$. For $F=D$ the two rational terms are
$\gamma=(x-x^{-1})^{-1}$ and $g=-\gamma\varphi$. This denominator is
associated to $h$ in every row and $d=\gamma\varphi(\gamma)$. The conclusions
are independent of the lift and frame in \eqref{eq:two-strands}, and descend
by Lemma~\ref{lem:small-cover}.
\end{proof}

\subsection{The real calculation in the middle Levi}

We next compute the real poles. The single simple root requires care because
the norm also becomes singular on a second divisor where there is no pole.

\begin{lemma}\label{lem:fixed-real-small}
For one fixed simple root on the real side, the poles of $\gamma$ are
simple and exactly on $1+z=0$. Moreover $(1+z)\varphi(1+z)d$ is a unit.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:small-cover} take the split adjoint group $PGL_2$.
Let $t$ be the character for the fundamental coweight, so $z=t^2$ and
$A=\C[t^{\pm1}]$. Write $X=X_{\rm a}$, $S_1=\Delta_sX$ and $T_1=\Xi_s$.
In the real projective line inside the complex projective line the two
local sides are exchanged by the negative component of the diagonal
stabilizer. The complementary disks therefore form one orbit. The upper
stabilizer acts transitively on the compact enhancement torus with
contractible kernel, and its coefficient category is vector spaces. A
single side gives a contractible normal half-interval. A generator of the
closed coefficient lattice ends at the negative diagonal component, so
the link of an upper vector space $V$ is $\overline A\otimes V$ with
$\overline A=A/(z-1)$, the two sheets interchanged by $t$.

The closed restriction of $S_1$ is the regular $A$ in degree zero.
Indeed with output real the remaining real input flags form an affine
line, and the regular frame integral and this real dimension cancel
$b+1$. For a nonreal output, represent the enhanced input by a vector
$v=e^{i\lambda}(\cos\psi,\sin\psi)$, up to sign, with $\lambda,\psi$
both taken modulo $\pi$. These are the compact frames from the $SL_2$
cover modulo its center. Take output vector $v'=(1,i)$ up to positive
rescaling. The input coefficient circle has coordinate $e^{4i\lambda}$,
since the real stabilizer further divides the enhancement coordinate
$e^{2i\lambda}$ by $\{\pm1\}$. The relative frame of two distinct lines
is the phase of $\det(v,v')^2=-e^{2i(\psi+\lambda)}$, as follows by
sending $v$ to the first coordinate vector. Thus the map from the
integration torus to the two coefficient circles has lattice matrix
$\left(\begin{smallmatrix}2&0\\1&1\end{smallmatrix}\right)$, up to
inversion of the second circle. Its image has index two. Restriction
of the regular system is free of rank two over the source group ring,
so the cohomology is two-dimensional in degree two alone by the circle
complex in each variable. Here $b+1=2$. Hence the upper restriction
is $V=\C^2$ in degree zero.

The gluing map is $a:A\to\overline A\otimes V$. Write $v_+,v_-$ for
the two components of $a(1)$ at $t=1,-1$. They are a basis of $V$.
Indeed maps of gluing diagrams are the fiber of the difference of the
maps on the link. Since $\Ext^1(S_1,S_1)=0$ by invertibility of $\Delta_s$,
the map
\[
 A\oplus\End(V)\longrightarrow V\oplus V,\qquad
 (p,L)\longmapsto(p(1)v_+-Lv_+,p(-1)v_--Lv_-)
\]
is surjective. A zero vector would force a zero component, and proportional
nonzero vectors would give image dimension at most three. Maps from $X$
to $S_1$ are consequently computed by $[A\xrightarrow{a}\overline A\otimes V]$
in degrees zero and one. Its kernel is $(z-1)A$ and its cokernel is
$\overline A$. A generator $f:S_1\to X$ identifies the closed restrictions,
so a generator $l:X\to S_1$ can be chosen with $fl=z-1$.

Let $\eta$ be the mate of the counit for $T_1$. Self-adjunction sends
$G:T_1X\to X$ to $\widehat G=T_1(G)(\delta_C)_X\eta_X$, so that
$\varepsilon_X\widehat G=G\eta_X$. Apply $\Hom(X,-)$ to
$S_1\to T_1X\to X$. Its long exact sequence and the preceding cokernel
calculation show that the image of $G\mapsto G\eta_X$ is $(z-1)A$.
Here the annihilator of the cokernel is the image ideal, since
$\Ext^1(X,T_1X)=0$ by adjunction. As $\varepsilon_X\eta_X$ is associated
to $1-z^2$, the identity projection
$G\mapsto G\eta_X/(\varepsilon_X\eta_X)$ has precisely the asserted poles.

Consider the pairing $(F,G)\mapsto(FG)\eta_X/(z-1)$. It is perfect between
the two underlying one-sided modules. Indeed in the first variable use
$e$ and a lift of $f$. In the adjoint second variable use the inclusion
of $l$ and a lift under the counit of $z-1$. These are bases by the two
exact sequences just used. Before division the composition matrix has
first row $(0,z-1)$ and second row $(z-1,*)$, and every entry is divisible
by $z-1$. This proves perfection. Away from $1+z=0$ the pairing differs
by a unit from projection of the product to the identity coordinate. In
the basis $e,g$ this has diagonal entries $1,d$, so $d$ is a unit there.
At a pole use the identity
\begin{equation}\label{eq:rankquadratic}
 F^2-(\gamma+\varphi(\gamma))F
       =(d-\gamma\varphi(\gamma))e .
\end{equation}
Both coefficients are integral by \eqref{eq:two-strands}, since $e,F$
are a left basis. Here $z=t^2$ and $\varphi(t)=-t^{-1}$ by
\eqref{eq:action}. Thus each prime $(t-i)$ and $(t+i)$ is preserved.
The coefficient $\gamma$ has a simple pole at both points,
so $\gamma\varphi(\gamma)$ has valuation $-2$ at each. Adding the integral
coefficient of $e$ cannot change that valuation. Thus $d$ has a double
pole at both points.
\end{proof}

\begin{proposition}\label{prop:small-iy}
For a quasi-split adjoint group at unipotent monodromy, the enhanced real
Soergel functor is fully faithful on completed free-monodromic tiltings.
Convolution by a Hecke tilting preserves these tiltings and acts by tensor
product with its Soergel bimodule. When the closed stabilizer is connected
the algebra of coefficients for this functor is
$\widehat A^{W^\theta}\otimes_{\widehat R^W}\widehat R$, with completed
closed object $\widehat A$ and full Hecke tilting bimodule
$\widehat R\otimes_{\widehat R^W}\widehat R$ for the indecomposable
tilting of full support. The hats denote completion at the identity.
\end{proposition}
\begin{proof}
\cite[version~2, Propositions~6.4, 8.4 and~8.7, Lemma~9.3,
Corollary~9.9, Theorem~9.21 and Corollary~9.22]{IY25}.
\end{proof}

\begin{lemma}\label{lem:paired-regular}
For either exchanged pair on the real side the pure square $d$ is a unit
on the complement of $h=0$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:small-cover} we may take the adjoint semisimple factor.
For the orthogonal pair the positive roots take the same value $z$
on the norm. For the adjacent pair their values are $z,z,z^2$.
Thus $h\ne0$ is precisely the open where all roots are nontrivial on
the norm. We claim that $\Delta_wX$ is supported there on the closed
orbit. Indeed on a real orbit with marked Galois involution
$\delta_1=u\theta$ the monodromy lies in
$(T^{\delta_1})^\circ$ by the norm description of its coefficient torus.
The monodromy of $\Delta_wX$ lies in $w(T^\theta)^\circ=(T^\theta)^\circ$.
A point in both tori is fixed by $u$. At a root-regular point the Weyl
stabilizer is trivial here, by the distinct eigenvalues in $SL_3$ or each
$SL_2$. Thus $u=1$, which means that the Borel is real. The assertion
applies to complexes as well, since disjoint closed supports are separated
by their ideals after localization. The restriction to that orbit is a
regular system in degree zero by the real cell calculation for
Theorem~\ref{thm:input}. Consequently a generator of its return maps is an
isomorphism on this open. The full kernel there is the sum of the Weyl
graphs. Its comultiplication has coefficient one on each factorization
in the sheet coordinates, since it inserts the intermediate flag. The pure
term $g$ is the generator on the graph of $w$. Its square is therefore a
unit there.
\end{proof}

\begin{lemma}\label{lem:orthogonal-pole}
For the exchanged orthogonal pair on the real side no generator of the
top line admits a pure lift at a component of $1-z=0$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:small-cover} we may use the adjoint semisimple
factor, whose real group is $PGL_2(\C)$. Apply complex
conjugation to the second flag. Simultaneous equivariance then gives
the two-flag Hecke category of one factor, with the closed object the
diagonal unit up to its common shift. Indeed fixing the first enhanced
flag leaves its unipotent and positive torus stabilizer, and the second
enhanced flag is the usual relative frame. The two averages vary the
two flags separately, giving left and right convolution by $\Xi_s$.
By adjunction $E_X$ as a bimodule is $\End(\Xi_s)$ with the two actions
at the two ends. The marked lattice of the closed orbit is the diagonal
of the two cocharacter lattices, so $z$ becomes the single coroot monomial,
up to simultaneous inversion. An endomorphism preserves the triangle
$\Delta_s\to\Xi_s\to\one$ by $\Hom(\Delta_s,\one)=0$. The two scalars on
its terms must be equal modulo $1-z$ because the connecting class generates
a copy of $R/(1-z)$. Indeed application of $\Hom(\one,-)$ gives this
annihilator from $\varepsilon_s\eta_s$ and the generator $\eta_s$.
Conversely any such pair lifts to a map of triangles, uniquely since
$\Hom(\one,\Delta_s)=0$ by the same calculation. These are the two
graph coordinates. Restriction in \eqref{eq:two-strands} factors through
the projection to the nonidentity coordinate because it does so over
$Q$ and its target is torsion-free. That projection is surjective,
as is the restriction, so the induced map between their free lines is
an isomorphism. A pair supported on just the nonidentity graph has
coordinate in $(1-z)$. Its restriction cannot generate the top line at
any component of this divisor.
\end{proof}

We now apply the central completion of \S\ref{subsec:central-completion} to the exchanged adjacent
pair on the real side. Work on the adjoint factor $PU(2,1)$ of Lemma~\ref{lem:small-cover}, so
$I=\varnothing$. Let $X=X_{\rm a}$ be the closed regular object, $C=C_O$ the full average and
$E=E_X$ the coefficient in \eqref{eq:two-strands}. Here $x=z-1$ denotes the local coordinate at
$1$ and $h_+=z+z^{-1}-2$ is the central parameter, distinct from the equation $h$ of
\eqref{eq:small-h}. On $X$ both $f_i$ act as $h_+$. Its derived quotient is therefore
\[
 K_A(h_+^n,h_+^n)\cong K_A(h_+^n)\otimes\Lambda(\eta),\qquad|\eta|=-1,
\]
where $\eta=e_2-e_1$. The transition on $\eta$ is multiplication by $h_+^{N-n}$. Since $h_+$ is a
non-zero-divisor, $K_A(h_+^n)\to A/(h_+^n)$ is a quasi-isomorphism. After this augmentation the
extra summand is killed by transitions with $N\geq2n$. It follows that
\[
 \cpl X\simeq\{X\otimes_A A/(h_+^n)\}_n
 \simeq\{X\otimes_A A/(x^n)\}_n.
\]
This is the free completed regular system on the closed orbit. Its membership in the completed
monodromic category, including the constancy and boundedness conditions in that definition,
follows from the local calculation of \cite[version~2, \S2.3, Lemma~2.7]{IY25}. The fixed
normalization shift is applied simultaneously to the objects in the Hom. Indeed the closed flag
orbit has real dimension three and the quotient coefficient torus has dimension one. Thus the
perversity of \cite[version~2, (3.6)]{IY25} is $\lfloor(3+1)/2\rfloor=2$. The closed tilting in
that convention is $(\cpl X)[2]$, since our $X$ starts in degree zero. The Hecke standard already
carries the shift $2+\ell(w)$ in this rank.

For a Hecke standard or costandard, the regular coefficient is $R$. In the present $SL_3$ case $R$
is finite free over $Z$: start with the polynomial ring in three variables, free over its
symmetric polynomials, invert their product, and specialize the product to $1$. Moreover the fiber
of $T\to T/W$ over $[1]$ has support $\{1\}$. Thus $J_nR$-completion is the usual augmentation
completion, and the derived quotients of $R$ have no extra Tor. The completion of every Hecke
standard and costandard is the usual completed free-monodromic one.

The standard and costandard filtrations of $C$ are finite. Their images under this single
completion functor identify $\cpl C$ as a completed Hecke tilting. Uniform boundedness follows
from the fixed Koszul length, the fixed stratum dimensions, and the finite filtrations. Constancy
follows from the orbit calculation and preservation under the extension functors and finite
triangles of \cite[version~2, \S2.3]{IY25}. We can verify constancy directly before passing to the
ordinary pro-category. Let $\pi$ forget the compact frame and let $V=\pi_!C$. This is bounded
constructible with finite stalks by the standard filtration. On a cell the regular system is
integrated by the Koszul complex for the circle generators of the frame, with only the top class
on the free torus quotient. The remaining torus contributes finite-dimensional cohomology. For
every test object $N$ the adjunction
\[
 \Hom(V,N)=\Hom(C,\pi^!N)
\]
identifies precomposition by $\pi_!(f_i)$ with postcomposition by $f_i$ on $\pi^!N$. The latter is
zero because the frame monodromy is trivial there. Taking $N=V$ and the identity shows
$\pi_!(f_i)=0$.

Now compare the constant system $V$ with $\{V\dten_Z Z_n\}_n$ using the Koszul resolutions. The
cone of the inclusion of exterior degree zero has two filtered pieces of positive exterior degree.
For $N>n$ the transition on each piece contains a positive power of some $f_i$, so it vanishes. A
composite of two transitions on the cone therefore vanishes, since the first factors through the
lower piece and the second kills that piece. Applying Hom into each fixed test object in all
degrees and taking the filtered colimit proves constancy by the pro-category Yoneda criterion.
The convolution in \cite[version~2, \S\S6.1--6.2]{IY25} is the pro-extension of the same
finite-coefficient convolution.
Lemma~\ref{lem:idempotent} identifies $\cpl(C\star X)$ with the convolution of these actual
objects.

By the standard filtration and Theorem~\ref{thm:input},
\[
 \RHom(C\star X,X)=E[0],
\]
where \eqref{eq:two-strands} makes $E$ finite over $A$, hence over $Z$. Lemma~\ref{lem:hom} and
\eqref{eq:base}--\eqref{eq:conv} give
\begin{equation}\label{eq:bimodule}
 E\otimes_A S\xrightarrow{\sim}
 \Hom\bigl((\cpl C)\star(\cpl X),\cpl X\bigr).
\end{equation}
The finite-coefficient category is full in the ambient category, so its ordinary pro-category
embeds fully faithfully in the ambient pro-category. The completed category of \cite{IY25} is
itself a full subcategory of that pro-category. The object identifications above and
\eqref{eq:conv} therefore compute the Hom in \eqref{eq:bimodule} in precisely the required
completed category, without a separate assertion about every finite quotient of $C\star X$.

The output action is postcomposition with a multiplication map on $X$. The input action is
precomposition with $C$ applied to such a map. Naturality and \eqref{eq:conv} identify both
actions in \eqref{eq:bimodule}. They extend continuously to $S$, since the shared central
parameter $h_+$ defines the topology at both ends. In the right-convolution convention of
\cite[version~2, \S6]{IY25}, the transposition $(F_o,F_i)\mapsto(F_i,F_o)$ reads $C\star X$ as
$X\star C^\top$. It reverses the order of a word, preserves the full average, and takes $C(m)$ to
$m\star\id_{C^\top}$ for a multiplication map $m$ on $X$. Thus our left action is still
postcomposition on the target and our right action is precomposition on the source. The conversion
from two right marks to a bimodule already inverts the first mark in
\cite[version~2, (8.3)]{IY25}. Changing the convention for the orientation of frame loops
simultaneously inverts the coordinates on $R$ and $A$. It interchanges $c_1,c_2$ and sends $z$ to
$z^{-1}$, preserving $J_n$ and $h_+$. This proof only concerns $X,C,C\star X$ and does not assert
an equivalence of the entire universal and
completed categories.

\begin{lemma}\label{lem:adjacent-pole}
For the exchanged adjacent pair on the real side no generator of the top
line admits a pure lift at either $z=1$ or $z=-1$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:small-cover} we may work with $PU(2,1)$. The invariant
cocharacter $\beta^\vee+(\beta')^\vee$ is primitive, so $A=\C[z^{\pm1}]$.
The even norm in $SL_3$ is $\operatorname{diag}(z,1,z^{-1})$. We treat
$z=1$ and $z=-1$ separately.

At $z=1$ the stabilizer of the closed flag is connected. Its preimage
in $SU(2,1)$ has a connected real unipotent radical and torus
$\operatorname{diag}(a,\bar a/a,\bar a^{-1})$ for $a\in\C^\times$ in a
Witt basis. The map to the adjoint real points is onto, since the
central kernel has order three and its first Galois cohomology is killed
by two. The stabilizer therefore remains connected in the quotient.
Set
\[
 \varphi(z)=z^{-1},\qquad S_0=S^\varphi=\C[[h_+]],\qquad\delta_z=z-z^{-1}.
\]
Indeed $\delta_z$ is a formal coordinate with $\varphi(\delta_z)=-\delta_z$ and
$\delta_z^2=h_+(h_++4)$. Thus $S=\C[[\delta_z]]$ and $S^\varphi=\C[[\delta_z^2]]=\C[[h_+]]$, since
$h_+(h_++4)$ has invertible linear coefficient as a series in $h_+$. The identity
$2z=h_++2+\delta_z$ changes the basis $1,\delta_z$ to $1,z$. It follows that $S$ is
free of rank two over $S_0$, with basis $1,z$.

The completed average has top standard restriction of rank one, and therefore contains the
full-support indecomposable tilting as a summand \cite[version~2, Proposition~3.14]{IY25}. Both
fundamental trace functions restrict to $z+1+z^{-1}$, so the image of $\widehat R^W$ in $S$ is
$S_0$. Proposition~\ref{prop:small-iy} applies by connectedness. It sends the completed closed
object and its translate by the full-support indecomposable tilting to $S$ and $\widehat
R\otimes_{\widehat R^W}S$, with a common shift. The identity
\[
 S\otimes_{\widehat Z}\widehat R
 \simeq S\otimes_{S_0}(S_0\otimes_{\widehat Z}\widehat R)
\]
exhibits the translated module as an extension of scalars. Full faithfulness and tensor adjunction
identify
the corresponding direct summand of \eqref{eq:bimodule} with
\[
 E_0\simeq
 \Hom_{S_0\otimes_{\widehat R^W}\widehat R}
      (\widehat R\otimes_{\widehat R^W}S,S)
 \simeq\End_{S_0}(S)
\]
as a bimodule. Its two actions are postcomposition and precomposition with multiplication. This
summand has left rank two; \eqref{eq:two-strands} gives the same left rank for $E\otimes_A S$. Its
complementary summand is torsion-free of rank zero, hence vanishes. We obtain
\begin{equation}\label{eq:end}
 E\otimes_A S\simeq\End_{S_0}(S).
\end{equation}

Define the $S_0$-linear operator
\[
 D(f)=\frac{f-\varphi(f)}{z-z^{-1}}.
\]
It preserves $S$ because the numerator is divisible by $z-1$ and $\delta_z$ is $z-1$ times a unit.
Since $D(1)=0$ and $D(z)=1$, evaluation on $1,z$ proves
\begin{equation}\label{eq:Drelations}
 \End_{S_0}(S)=S\cdot1\oplus S\cdot D,\qquad
 Dm_z-m_{z^{-1}}D=1.
\end{equation}
In this formula $m_z$ is multiplication by $z$. Indeed a map with values $a,b$ on
$1,z$ equals $a\cdot1+(b-az)D$, and the numerator of
$(Dm_z-m_{z^{-1}}D)(f)$ is $(z-z^{-1})f$. The quotient by the multiplication operators is
$S_\varphi$.

We must also identify the submodule $Se$ in \eqref{eq:two-strands}. Its two $A$-actions agree. An
operator in \eqref{eq:Drelations} commuting with $m_z$ has zero $D$-coefficient, so the image of
$e$ has the form $c\cdot1$. The quotient by $Se$ is left free by \eqref{eq:two-strands}; hence
$Se$ is saturated, forcing $c\in S^\times$. Thus the original diagonal submodule is exactly
$S\cdot1$, and a generator of the original top line maps to $u[D]$ for a unit $u$.

Every lift of that top generator is $b+uD$, with $b\in S$. A pure $\varphi$-lift would satisfy
\[
 (b+uD)m_z=m_{z^{-1}}(b+uD).
\]
By \eqref{eq:Drelations} this says $\delta_z b+u=0$, which is impossible. Equivalently, its
identity-graph coefficient in the fraction field is
\[
 b+\frac{u}{\delta_z},
\]
and it has a simple pole at $z=1$. A pure lift over $A_{(z-1)}$ would remain one after extension
to $S$. This proves the assertion at $z=1$.

One can also read the obstruction as an extension class. For $A^e=A\otimes_\C
A=\C[l^{\pm1},r^{\pm1}]$,
\[
 A_\varphi=A^e/(r-l^{-1}),\qquad A=A^e/(r-l).
\]
The length-one resolution of the first quotient gives
\begin{equation}\label{eq:adjacent-extension}
 \Ext^1_{A^e}(A_\varphi,A)\simeq A/(z-z^{-1}).
\end{equation}
For a lift $F$ of a chosen quotient generator, write
\[
 F\cdot z-z^{-1}\cdot F=c_F e.
\]
Applying $\Hom_{A^e}(-,A)$ to multiplication by $r-l^{-1}$ gives multiplication by
$z-z^{-1}$ on $A$. The relation $F\cdot z-z^{-1}\cdot F$ therefore represents the extension
in this resolution. Changing $F$ by $ae$ changes $c_F$ by $\delta_z a$. In the normalization
$e=1,F=D$, equation
\eqref{eq:Drelations} gives $c_F=1$. Here $D$ and $1$ are normalized generators after completion,
and $[D]$ is the chosen generator of the quotient. Completing the left coefficient in the finite
resolution of \eqref{eq:adjacent-extension} yields the class $1$ in $S/(\delta_z)$.

With the fixed generators of \eqref{eq:two-strands} this class is a unit multiple of $1$, because
the generator changes above are units. Nonvanishing is the invariant assertion. This calculation
uses a completed finite resolution; it does not identify the algebraic tensor product $S\otimes_\C
S$ with a completed tensor product.
At $z=-1$ let $s$ change the line of a full flag and $t$ change its
plane. The map $\Delta_sX\to\nabla_sX$ is invertible here since the
simple root value is $-1$. We may work over the local ring of the
even invariant algebra at the image of $z=-1$, where this equation is
invertible on the seed. Consider
\[
 \Delta_s\Xi_t\Delta_s\longrightarrow\Xi_s\Xi_t\Xi_s .
\]
Its restriction to $\Delta_{sts}$ is the chosen top inclusion. By
adjunction the coefficient on the left is
$\Hom(\Xi_t\Delta_sX,\nabla_sX)$. The complex ascent changes an isotropic
line in its orthogonal plane to a positive line in the same degenerate
plane. Over the open base of positive lines the stabilizer is
$(U(1)\times U(1,1))/U(1)_{\rm diag}\simeq U(1,1)$, and the planes
through the line are the projective line in its orthogonal complement.
The degenerate planes form the closed real circle there. Hence the
coefficient is the ordinary fixed-root coefficient of this stabilizer.
In detail the standard is extension by zero from the open base and the
costandard is direct image. Both restrict to the same closed regular
system with the shift of a complex ascent. The $t$-correspondence fixes
the line, so open adjunction cancels the two shifts. Label the line and
plane roots by $\beta,\beta'$ respectively. The marking on the closed
circle is transported by $s$. In the coroot lattice this gives
\[
 s(\beta^\vee+(\beta')^\vee)
 =-\beta^\vee+((\beta')^\vee+\beta^\vee)=(\beta')^\vee .
\]
The complex ascent integrates only the intermediate enhancement over
the minimum flag, as in Lemma~\ref{lem:real-ascent}, and contributes no
orientation character. Thus the coroot parameter for the fixed root is
$z$ up to inversion. Lemma~\ref{lem:fixed-real-small} excludes a pure
lift at $z=-1$. More explicitly, the invariant used to localize
here is $z+z^{-1}$, and $z+z^{-1}+2=(z+1)^2/z$. Thus the only prime
of $A$ above this closed point is $(z+1)$. In $A_{(z+1)}$ both
$1-z$ and $1-z^{-1}$ are units, and the two possible equations
$1+z$ and $1+z^{-1}$ generate the same maximal ideal.

To see why this excludes a lift for the full average, extend its top
inclusion to a map $\Xi_s\Xi_t\Xi_s\to C_O$. This is possible since the
remaining terms of the source are standard-filtered and $C_O$ is
costandard-filtered. Precomposing by this map and then by the displayed
map would preserve a pure lift and its top, a contradiction.
\end{proof}

\begin{lemma}\label{lem:paired-real-small}
For both exchanged pairs on the real side $\gamma$ has a simple pole
along each component of $h=0$ and no other poles, and $h\varphi(h)d$
is a Laurent unit.
\end{lemma}
\begin{proof}
In both paired cases $a-\varphi(a)$ times the identity projection is
integral for every $a\in A$, by \eqref{eq:two-strands}. The fixed divisors
are simple, as seen using the primitive variable $x$ of
Lemma~\ref{lem:small-spectral}. An integral projection would give a pure
lift by subtracting the identity component. Lemmas~\ref{lem:orthogonal-pole}
and~\ref{lem:adjacent-pole} exclude such lifts. Thus each pole is simple.
Equation~\eqref{eq:rankquadratic} gives the double pole of $d$ there,
and Lemma~\ref{lem:paired-regular} gives invertibility elsewhere.
\end{proof}

\begin{lemma}\label{lem:unit-residue}
In the notation of \eqref{eq:small-h}, let $U\in (A^\varphi)^\times$ and
$\bar u\in A/(h)$ satisfy $\bar u^2=U\bmod h$. There is a Laurent unit $u\in A^\times$
such that $u\bmod h=\bar u$ and $u\varphi(u)=U$.
\end{lemma}
\begin{proof}
The exponent of the nonconstant term of $h$ is primitive or twice a primitive
vector in $M$. For the first two rows of \eqref{eq:small-h} its pairing with
$\beta$ is $2$. In the last row the exponent of $z$ pairs to $1$. Choose a
primitive vector $\zeta$ on this line and extend it to a basis of $M$.
On each component of the divisor the variable $e^\zeta$ is constant, and the
other variables give a Laurent polynomial ring there. In particular the unit
$\bar u$ is a Laurent monomial times a scalar on each component.

If there is one component this already gives a lift to a unit. If there are
two, the exponents of the remaining variables in $\bar u$ agree on the two
components because their doubles are the exponents of $U$. Let $\mu$ be a
lift of these exponents. The exponent of $U$ differs from $2\mu$ by a multiple
of $\zeta$. Apply $1+w$ and use invariance of $U$ and $w\zeta=-\zeta$.
The exponent of $U$ is $\mu+w\mu$. Since $(1-w)M\subset 2\Z\zeta$ in this
case, $U/e^{2\mu}$ has the same value at the two opposite values of $e^\zeta$.
Thus $\bar u/e^\mu$ has equal or opposite constant values. A scalar multiple
of $e^\mu$ in the first case, or of $e^{\mu+\zeta}$ in the second, gives a
unit lift $u$.

In either case $u\varphi(u)/U$ is an invariant Laurent unit restricting to
one on the divisor. Its exponent lies both in $M^w$ and in $\Z\zeta$.
These meet in zero. The constant is then one, proving the norm identity.
\end{proof}

\begin{theorem}\label{thm:qs}
For a quasi-split group whose simple roots form one orbit, take the regular
closed object on the real side and the stable Borel line with any character
of $\pi_0(T^\theta)$ on the spectral side. There is an
isomorphism of algebras $E_{X_{\rm a}}\simeq E_{X_{\rm s}}$ fixing $A$
and the unit. It identifies the top lines in \eqref{eq:two-strands}.
With this identification the coefficients on any reduced word of $w$
agree, including pullbacks of maps to the unit and restriction to the top.
Over the open where the norm is root-regular the top generators are
isomorphisms of the translated objects with the closed objects. Their
squares agree for any common choice of the cancellation of $\Delta_w^2$
on this open.
\end{theorem}

\begin{proof}
Write $F_j=\gamma_j e+g_j$ on the two sides, where $j={\rm a},{\rm s}$.
By Lemmas~\ref{lem:small-spectral}, \ref{lem:fixed-real-small}
and~\ref{lem:paired-real-small}, $U_j=h\varphi(h)d_j$ is a Laurent unit.
Since $g_j^2=d_j e$ is nonzero, associativity gives
$\varphi(d_j)=d_j$. The units $U_j$ are invariant, so their exponents
belong to the fixed sublattice $M^w$. Moreover
\[
 U_j\equiv(h\gamma_j)^2\pmod h
\]
by \eqref{eq:rankquadratic} and the triviality of $\varphi$ modulo $h$.
In particular the two residues $h\gamma_j$ are units modulo $h$.

Apply Lemma~\ref{lem:unit-residue} with
$U=U_{\rm a}/U_{\rm s}$ and $\bar u=(h\gamma_{\rm a})/(h\gamma_{\rm s})\bmod h$.
Rescale $F_{\rm s}$ by $u$. The two identity terms now differ by an integral
multiple of $e$, which we subtract, so that $\gamma_{\rm a}=\gamma_{\rm s}$.
The norm identity gives $d_{\rm a}=d_{\rm s}$ after the same rescaling.
The map fixing $Qe$ and matching $g_{\rm a},g_{\rm s}$ now respects
multiplication and carries one integral basis to the other.

For a reduced word $C$ of $w$ extend the top map $\Delta_w\to C_O$
to $C\to C_O$ by standard--costandard orthogonality. Pulling back a lift
from \eqref{eq:two-strands} gives a lift in $M_X(C)$. Together with the
identity lattice of Lemma~\ref{lem:unit-lattice} it generates by
Lemma~\ref{lem:top} with empty compact type. The rational maps on the
identity terms are common because they are given by the same counit
and maps of kernels. This proves the claimed integral identification.

Finally on the root-regular open the comultiplication on full averaging
is insertion of an intermediate sheet. In particular its component from
the identity to the two successive $w$-graphs is a kernel isomorphism.
The pure term $g_j$ is precisely the map on the $w$-graph, and the
identity component of its square is $d_j$, a unit there. Thus composing
the map with its translate gives an isomorphism. Translating once more
and using that $\Delta_w^2$ is isomorphic to the unit gives the inverse
on the other side as well. The equality of squares holds for this
cancellation and therefore for any other, since the change is by the
same scalar of the kernel category on both sides.
\end{proof}

Let $C=\Xi_{\mathbf o}$ for a reduced word $\mathbf o$ of $w_O$. We use
$C^+=\Delta_{v^{-1}}C\Delta_v$ and the corresponding factorization
$\mathbf r=\mathbf v^{-1}\mathbf o\mathbf v$ in the definition of $B$.
Here $\mathbf v^{-1}$ denotes the reversed word, with standards still
taken for its letters.

\begin{lemma}\label{lem:nosplit}
The comparison of Theorem~\ref{thm:qs} and Lemma~\ref{lem:middle} gives
integral isomorphisms of the two degree-zero modules for $C^+$ and for
$\Delta_r$, compatible with restriction to the top. The latter restriction
$M_X(C^+)\to M_X(\Delta_r)$ is surjective. At each component of $E_r$
no element of the pure $r$-summand in the lattice of $C^+$ maps to a generator
of the top line over the local ring of that component.
\end{lemma}

\begin{proof}
In the middle Levi the right-minimal condition is empty and the returning
Weyl group has order two. In the standard filtration of $C$ the longest
element occurs once as first term. Thus the surjectivity follows from
Theorem~\ref{thm:input} for that quasi-split group, since the remaining
returns are copies of its unshifted identity coefficient. Lemma~\ref{lem:middle}
transports that map to the indicated top map. The closed real object there
is the regular system of a quasi-split group. The transported spectral line
has character trivial on the identity component, exactly as required in
Theorem~\ref{thm:qs}. This proves the comparison assertion.

For the full average the identity lattice is generated by the counit.
The obstruction to a pure lift is the simple pole proved in
Lemmas~\ref{lem:small-spectral}, \ref{lem:fixed-real-small} and
\ref{lem:paired-real-small}. Under the marking of Lemma~\ref{lem:middle},
$h=0$ is exactly $E_r$. Indeed before changing frame by $v$ the exponent
$c$ is $\beta^\vee$ for a fixed root,
$\beta^\vee+(\delta\beta)^\vee$ for an orthogonal pair, and
$2(\beta+\delta\beta)^\vee$ for an adjacent pair. These follow by applying
$v^{-1}w_Ov$ to $\mu\in M$ and pairing with the selected roots. The signs
are those in \eqref{eq:small-h}.

Finally there is a map $C_O\to C$ inducing the identity in a chosen frame
at $w_O$. Indeed the costandard filtration of $C$ ends in
$\nabla_{w_O}$ with costandard-filtered kernel. The map from $C_O$
to this quotient with the prescribed top lifts by standard--costandard
orthogonality. Precomposition preserves the two generic summands and
the top restriction. A pure lift for $C$ would therefore give one for
$C_O$. This proves the last assertion.
\end{proof}

\begin{lemma}\label{lem:additional}
Suppose $n_\alpha=2$ and $m>1$. At every component of
$Y^r\setminus E_r$ the two rational projections in \eqref{eq:ext}
preserve the lattice.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:fixed} we have $q=0$. For $p$ even, the additional
components have $e^c=-1$. Thus every root of $J$ outside $I$ has
value $-1$ on the norm. The decomposition of Lemma~\ref{lem:paths}
for the word $B$ already holds at this prime on the input. Indeed
the only splittings used are at non-Levi roots, and all their
equations are units. More explicitly one can localize at the inverse
image of this prime in $R^{W_J}$. The singular root system in $J$ on
the whole norm image over this prime is exactly $\Phi_I$. The geometric
fiber in $T$ is a single Weyl orbit as a set, so the rank is constant,
and a Levi subsystem contains all roots in its rational span. Since
$A$ is finite over $R^{W_J}$, the indicated equations are units on
this semilocal norm image. The path splitting therefore applies to
both lattice actions, and in particular gives the projections in the
lemma.

Suppose $p$ is odd, so $p=m\geq3$. The additional equation is $e^c=1$.
At every closed point $y$ of this locus all the roots of $J$ take
value one on $N(y)$ by Lemma~\ref{lem:fixed}. We claim that the
system in Lemma~\ref{lem:rich} is constant. Let $U_I\subset U_J$
denote maximal compact subgroups of the two complex Levis, as in
Lemma~\ref{lem:d-fiber}. On the common compact torus the character of
$\mathcal L_y$ is $\lambda\mapsto e^\lambda(N(y))$, up to the simultaneous
inversion of the frame convention. In particular it is trivial on the
coroot lattice of $J$. The maps
\[
 X_*(T_H)\longrightarrow\pi_1(U_I)\longrightarrow\pi_1(U_J)
\]
are the quotients by the corresponding coroot lattices, by the homotopy
sequences of the flag bundles with the simple Schubert spheres as
generators of $\pi_2$. Hence the system extends to a multiplicative
rank-one system $\mathcal M$ on $U_J$. Multiplicativity follows since
group multiplication induces addition on fundamental groups.

Use the compact frames of Lemma~\ref{lem:rich}. For an intermediate
frame $l\in U_I$ and final frame $h_0\in U_J$ the coefficient of the
first step can be written
$\mathcal M_l=\mathcal M_{h_0}\otimes\mathcal M_{l^{-1}h_0}^{-1}$.
The latter inverse factor tensors the regular system of the standard
on its enhanced cell by a rank-one character. On the cell, a product
of affine space with the compact torus, this is again the regular system,
by rescaling its group-ring basis. The untwisted fiber integral of that
regular system is the constant line in degree $b$. Indeed the
intermediate frames of the unique intermediate flag are a torus torsor.
The remaining torus acts on the top coinvariants of the regular system
by translations, which are the identity there and preserve orientation.
Thus the final line is the restriction of $\mathcal M$, up to a constant
one-dimensional factor. On the trivialization over $\mathscr U_-$ used
in Lemma~\ref{lem:rich}, the chosen slice with fixed Levi flag and frame
extends over the full affine cell. The restriction to this slice is
constant, proving the claim.

It follows that $H^p(\mathscr U,\mathcal L)=H^p(V_p,\C)=0$ by
Lemma~\ref{lem:quadratic}, since $p$ is odd. By \eqref{eq:deletions}
the common kernel of the deletion maps vanishes at these closed points
and thus also at the generic points of the additional components.
The residue of $h\pi_1$ must vanish there. Hence the projection to
the identity summand is integral, and so is its complement.
\end{proof}

\subsection{Equality of the two lattices}

We return to the original restricted reflection $r$ and its absolute word
$B$. The two calculations above have different roles. The map from the
middle Levi tests whether a residue vanishes. The dimension bound for
the two open cells then turns agreement under that test into equality
of the residues themselves.

\begin{proposition}\label{prop:r-lattice}
Identify $M_{X_{\rm a}}(\Delta_r)$ with $M_{X_{\rm s}}(\Delta_r)$ by
Lemma~\ref{lem:nosplit}, and the identity coefficients by
Lemma~\ref{lem:unit-lattice}. The resulting rational comparison, which
preserves the two actions of $A$, identifies the two lattices $M_X(B)$.
\end{proposition}

\begin{proof}
Write $j:C^+\to B$ for the inclusions of the standard terms on both
outside words. The composite from $\Delta_r$ is $\iota$. We first check
that over $Q$ restriction by $j$ commutes with the comparisons. On the
$r$-summand this follows from top restriction, an isomorphism there. For
the identity summand use its generators from Lemma~\ref{lem:unit-lattice}.
The composite with $j$ of any map $B\to\one$ is a map of kernels
$\Delta_{v^{-1}}C\Delta_v\to\one$. Its adjoint is a map
$C\Delta_v\to\nabla_v$. On the input at the generic norm, $c_v$ is an
isomorphism, since none of the roots crossed by $v$ is in $\Phi_I$.
Consequently this map is $c_v$ following a map $C\Delta_v\to\Delta_v$,
hence comes from a map $C\to\one$ by cancellation of $\Delta_v$. All
these operations take place in the localized Hecke category, using the
change of input point by $v$ under cancellation. Lemma~\ref{lem:middle}
identifies the resulting map with this last map on the closed object.
Theorem~\ref{thm:qs} therefore gives equality on the identity summand as
well.

We test the lattices at height one. Away from $Y^r$ the projections to the
two summands are integral, using an $a$ with $a-\varphi_r(a)$ invertible.
The comparison then follows from \eqref{eq:ext}. On $Y^r\setminus E_r$
use Lemma~\ref{lem:additional} for $m>1$. For $m=1$ we have $v=1$ and
$B=C^+$, so on these components one uses the integral comparison of
Lemma~\ref{lem:nosplit} and the rational compatibility with $j^*$.

At a component of $E_r$
use the local equation $h$ of that component and denote its residue field
by $k_0$. Choose a common generator of the top line and integral lifts
$x_{\rm a},x_{\rm s}$ in \eqref{eq:ext}. Write
\[
 \rho_{\rm a}=\overline{h\pi_1 x_{\rm a}},\qquad
 \rho_{\rm s}=\overline{h\pi_1 x_{\rm s}}
       \quad\text{in }D(B)\otimes_A k_0 .
\]
Both vectors lie in the same deletion kernel of dimension at most one,
by Proposition~\ref{prop:one-bound}. Under $j^*$ they have the same
image in the identity lattice of $C^+$ modulo $h$. To see this, first
use the rational compatibility just proved. The two restrictions of the
lifts have the same top and are integral in the common lattice for $C^+$.
Their difference is therefore an integral identity term. Multiplication
by $h$ makes that difference zero modulo $h$.

This common image is nonzero. Otherwise $\pi_1 j^*x_{\rm a}$ itself would
be integral, since the identity lattice of $C^+$ is saturated. Subtracting
it from $j^*x_{\rm a}$ would give a pure lift of the top generator,
contrary to Lemma~\ref{lem:nosplit}. Thus $j^*$ is injective on the common
deletion kernel, and $\rho_{\rm a}=\rho_{\rm s}$. It follows that
$\pi_1 x_{\rm a}-\pi_1 x_{\rm s}$ is integral. Their other components
already agree by top restriction. The two lifts consequently generate
the same lattice together with $D(B)$.

Finally a finite projective module over $A$ is the intersection of its
localizations at the height-one primes inside its rational vector space.
For free modules this is the factorization of denominators in a Laurent
polynomial ring, and the assertion passes to direct summands.
Lemma~\ref{lem:parfil} now proves the proposition.
\end{proof}

For a word $K$ let $M_X(K)_{\{1,r\}}$ be the intersection of its lattice
with its two indicated generic summands. The generic comparison on these
summands uses the identity and the map on the $r$-line of
Lemma~\ref{lem:nosplit} on the copies in Lemma~\ref{lem:paths}. It is
independent of the path splittings because the matrices changing those
splittings are common scalar matrices in each position.

\begin{corollary}\label{cor:pair}
For every word $K$ in the entire group the comparison identifies
$M_X(K)_{\{1,r\}}$ on the two sides. The quotient
$M_X(K)/M_X(K)_{\{1,r\}}$ is locally free over the left $A$.
These comparisons are natural for maps of kernels.
\end{corollary}

\begin{proof}
We prove that the intersection is generated by the images under maps
$K\to\one$ and $K\to B$ of the coefficients of $\one$ and $B$. Such
images lie in the intersection by their two actions of $A$.
Work over a local ring of $Z$ and take a tower from
Lemma~\ref{lem:parfil}, written $0=K_0\to K_1\to\cdots\to K_l=K$.
For each occurrence $K_j/K_{j-1}=\Delta_d$ with $d=1,r$ and empty
Levi word let $B_d=\one,B$, respectively. Here a quotient denotes
the cofiber in the tower. The top inclusion
$\Delta_d\to B_d$ extends to $K/K_{j-1}\to B_d$. Indeed the other
terms have standard filtrations and $B_d$ has a costandard filtration,
so each required $\Ext^1$ vanishes. Compose with $K\to K/K_{j-1}$
and pull back an integral lift of a generator of $M_X(\Delta_d)$.
The result vanishes on $K_{j-1}$ and has the chosen unit coefficient
on $K_j/K_{j-1}$. These vectors for all such $j$ form a partial basis by
the split left-module filtration. Their number is the generic dimension
of the indicated summands. Their span is saturated, so it equals the
intersection. Apply Proposition~\ref{prop:r-lattice} and
Lemma~\ref{lem:unit-lattice} to the sources. Naturality over $Q$ follows
from Lemma~\ref{lem:paths}, and implies naturality on the lattices.
\end{proof}

\section{Composition and braid relations over the parameter torus}\label{sec:product}

The preceding comparison fixes a map on the line for each simple
restricted reflection. A product of reflections can represent the same
element in several ways. We must first prove that the maps obtained from
two such products agree. Even then, a map on each rational summand need
not preserve the integral module of a word. We treat these two questions
in order. The first uses the nonzero residue of a simple reflection.
The second uses the full comparison for a pair of graphs.

\subsection{Products of the one-dimensional coefficients}

For $d\in\Omega$ let $L_{X,d}=M_X(\Delta_d)$. To compare multiplication
we keep track of the freedom in identifying standard products. The
endomorphism ring of a standard in the ordinary Hecke category is $R$.
At the generic input norm $t$ of Section~\ref{sec:words}, there are
isomorphisms of kernels
\begin{equation}\label{eq:cancel}
 \kappa_{d,e}:\Delta_{de}\xrightarrow{\sim}\Delta_d\Delta_e
       \qquad(d,e\in\Omega).
\end{equation}
Here and below the letter $e$ in a pair of Weyl elements is an arbitrary
element, and $1$ denotes the identity. To construct \eqref{eq:cancel} read
the letters of $d$ from right to left after $e$. Each intermediate
representative sends $\Phi_I^+$ to positive roots, since $e$ permutes
$\Phi_I^+$ and every suffix of $d$ preserves positivity on it. In each
absolute descent use the isomorphism $c_s$ of
Lemma~\ref{lem:paths} and cancel the inverse. This proves
\eqref{eq:cancel}. If lengths add, choose the ordinary product
isomorphism before localization. For any two choices the ratio is an
invertible scalar of the localized input Cartan, the same for both
module categories.

An element $f_d$ of $L_{X,d}$ is a map $\Delta_d X\to X$. The product
on the rational lines is
\begin{equation}\label{eq:graphprod}
 f_d*f_e=f_d\circ\Delta_d(f_e)\circ(\kappa_{d,e})_X .
\end{equation}
It is semilinear in the second entry by $\varphi_d$. The action on $Y$
sends the norm to its ordinary Weyl translate. Indeed
$r_G/d^{-1}(r_G)$ has square one and is fixed by $\delta$, by the
inversion-set identity \eqref{eq:frame-sign}.
All cancellations with generic input are therefore also available
after transport by an element of $\Omega$.

We describe the meaning of an inverse at a prime without assuming a
strict action of $A$ on the whole category. For $0\ne f\in L_{X,d}$
let
\[
 \mathfrak b(f)=
 \{fg:g\in H^0\RHom(X,\Delta_dX)\}\subset A.
\]
This is an ideal by precomposition. We say that $f$ is invertible at
the output prime $\pp$ if $\mathfrak b(f)\not\subset\pp$. We call
$\varphi_d^{-1}\pp$ its input prime. For later use let
$\operatorname{Inv}(d)=\{\beta\in\Phi^+:d\beta<0\}$. A regularity
condition on $\operatorname{Inv}(d)$ at the input is equivalent to
one on $\operatorname{Inv}(d^{-1})$ at the output by the norm formula.

\begin{lemma}\label{lem:fractions}
If $fg=b_1\notin\pp$, then $gf=\Delta_d(a_1)$ with
$a_1=\varphi_d^{-1}(b_1)$. One can choose $g$ so that in addition
$gc=\Delta_d(\varphi_d^{-1}(c))g$ for all $c\in A$. For a kernel $K$
the map
\begin{equation}\label{eq:outer-removal}
 M_X(K)_{\varphi_d^{-1}\pp}\longrightarrow M_X(\Delta_d K)_\pp,
 \qquad x\longmapsto f\circ\Delta_d(x)
\end{equation}
is then a semilinear isomorphism. Precomposition
$M_X(K)\to M_X(K\Delta_d)$ by $K(f)$ is an isomorphism after any
output localization at which right multiplication by $b_1$ on the
source and by $a_1$ on the target are invertible.
\end{lemma}

\begin{proof}
Since $\Delta_d$ is invertible, $gf=\Delta_d(a_1)$ for a unique
$a_1$. We have $b_1 f=f\Delta_d(a_1)=\varphi_d(a_1)f$, which gives
the formula by freeness of $L_{X,d}$. Replacing $g$ by $gfg$ replaces
$b_1$ by $b_1^2$, still outside $\pp$. Moreover
\[
 (gfg)c=g b_1c=g c f g
     =g f\Delta_d(\varphi_d^{-1}(c))g
     =\Delta_d(\varphi_d^{-1}(c))(gfg).
\]
With this choice, the map $z\mapsto\Delta_d^{-1}(g z)$ is semilinear
in the opposite direction in \eqref{eq:outer-removal}, using the inverse
equivalence to cancel the outer functor on both objects. The composites
in the two orders are multiplication by $a_1$ and $b_1$ respectively.
For precomposition, the reverse map uses $K(g)$ and the composites are
exactly the right multiplications stated in the lemma.
\end{proof}

\begin{lemma}\label{lem:square}
For a relative simple reflection $r$ choose a generator $f_r$ of
$L_{X_{\rm a},r}$ and the corresponding generator of $L_{X_{\rm s},r}$
by Lemma~\ref{lem:nosplit}. The two values $f_r*f_r$ are the same in
$Q$. Moreover $f_r$ on each side is invertible at every prime at which
the functions $N^*(1-e^{\beta^\vee})$ are units for the positive roots
inverted by $r$.
\end{lemma}

\begin{proof}
Use the factorization of Lemma~\ref{lem:block}. Write
$S_v=\Delta_v$, $T_v=\Delta_{v^{-1}}$, $D_o=\Delta_{w_O}$.
The mate of $f_r$ is a map
\[
 b_X:D_oS_vX\longrightarrow T_v^R X,\qquad T_v^R=\nabla_v .
\]
When the roots of $r$ are invertible in the stated sense,
$c_v:S_vX\to T_v^R X$ is invertible by the simple triangles. The same
is true in the generic calculation in the kernel category. Let
$g_X=c_v^{-1}b_X$. Under the restriction of Lemma~\ref{lem:middle} this
is the top map for the quasi-split group with simple set $O$.

For that group the even mark is regular for all its roots, since their
positive pullbacks by $v$ are in the inversion set of $r$. By Theorem~\ref{thm:qs},
the translated top map is invertible on this open. This conclusion
retains every sheet of the norm, since the marked variable was used in
\eqref{eq:two-strands} throughout the calculation.

We explain how this calculation gives an inverse in the sense of
Lemma~\ref{lem:fractions}. Let $\mathfrak q$ be the inverse image in
$Z_J=R^{W_J}$ of the output prime of $A$. Every point of the norm
subtorus over $\mathfrak q$, after extending the residue field to its
algebraic closure, has singular root system in $J$ exactly $\Phi_I$.
Indeed this holds for the given prime by assumption. The geometric
fibers of $T\to T/W_J$ are single $W_J$-orbits as sets, so the singular
rank is constant there. All points of the norm subtorus already have
$\Phi_I$ among their singular roots, and a standard Levi system contains
every root in its span. This proves the assertion for the whole fiber.
In the finite algebra $A\otimes_{Z_J}(Z_J)_{\mathfrak q}$ every root
equation outside $\Phi_I$ in $J$ is therefore a unit.

Localize Hom groups in the $J$-Levi at $\mathfrak q$. The transformation
$c_v$ on the closed object is invertible there. Indeed, after the
preceding letters the root equation on the next input acts by the
corresponding equation of an inversion of $v$ on $X$. Its inverse in
the localized endomorphisms of $X$ acts also on each translate. The
splitting of the simple triangle then gives the inverse to that step
of $c_v$. The two objects $S_v X$ and $D_o S_v X$ are left orthogonal
to the partial complement in Lemma~\ref{lem:middle}, since the
$O$-kernels and their adjoints preserve that complement. Restriction
is fully faithful on this pair, also after localization, by
Lemma~\ref{lem:localization} on the spectral side and open adjunction
on the real side. On the open the chosen map $b_X$ corresponds to a
generator of the quasi-split line. All the $O$-root equations there
are units on the relevant norm image, by the preceding fiber calculation
in the new marking. The regular calculation gives an inverse to $g_X$
on that open. Concretely one can first localize the middle category at
the product of the $O$-root equations, over both root signs, which is
invariant under $W_O$. This element already acts invertibly on the two
objects over $(Z_J)_{\mathfrak q}$. Further localization does not change
any maps between them. On the spectral side localization by the invariant
function computes restriction over the principal open by
\eqref{eq:ideal}, or by taking the telescope of its powers.

It follows that $g_X$, and hence $b_X$, are isomorphisms in the localized
category. The adjunction for $T_v$ is an equivalence, so $f_r$ is also
invertible. Clearing the central denominator gives a map in the opposite
direction with composite a scalar outside the specified prime. Applying
the stable Levi embedding to this equality gives the same assertion in
the original group.

For the square it suffices to work generically. Let
$\epsilon:S_vT_v\to\one$ be $c_vT_v$ followed by the counit
$T_v^R T_v\to\one$. In the product
$T_vD_o S_v T_v D_o S_v$ cancel the middle $S_vT_v$ by $\epsilon$.
This is an isomorphism at the indicated generic marks. Naturality of
$c_v$ and the formula for a mate give
\[
 S_v(f_r)=g_X\circ\epsilon_{D_oS_v X}.
\]
Thus after the cancellation the mate of the composite in
\eqref{eq:graphprod}, before cancelling $D_o^2$, is
$b_X\circ D_o(g_X)$. After identifying $T_v^R X$ with $S_vX$ it is
$g_X\circ D_o(g_X)$. Restriction takes this to the product for the
middle Levi. By Theorem~\ref{thm:qs} the two products agree, including
the map of kernels cancelling $D_o^2$. The remaining identification
$T_vS_v\to\one$ is adjoint to $c_v$, so corresponds to the identity
by Lemma~\ref{lem:middle}. This proves equality for this choice of
\eqref{eq:cancel}. Changing that isomorphism multiplies both answers
by the same scalar.
\end{proof}

\begin{lemma}\label{lem:primitive-product}
In a reduced relative expression $d=r_1\cdots r_k$, composition of
generators of the $L_{X,r_j}$ gives a generator of $L_{X,d}$. It is
invertible at every output prime where the norm is regular on
$\operatorname{Inv}(d^{-1})$.
\end{lemma}

\begin{proof}
Absolute lengths add by Lemma~\ref{lem:omega}, so the composite uses
no denominators. At each step the excluded functions of
Lemma~\ref{lem:square} are characters minus one pulled back to the output
by the preceding changes of frame. For an absolute root $\beta$ their
exponents, before these changes, are
$\beta^\vee+\delta\beta^\vee$. Under the invariant inner product this
is a nonzero multiple of the vector dual to its restricted root. Thus
the exponents of two different steps span distinct lines by the
reduced-gallery assertion of Lemma~\ref{lem:omega}. Two equations of
characters on independent lines have intersection of codimension two
or are disjoint, by taking the homomorphism to the corresponding
two-dimensional torus.

Localize at a height-one prime of the output. At most one step is not
known to be invertible. Each invertible outer factor can be removed by
\eqref{eq:outer-removal}. To remove an invertible inner factor $f_r$
following a prefix $d'$, use the precomposition assertion of
Lemma~\ref{lem:fractions} with $K=\Delta_{d'}$. In that lemma right
multiplication by $b_1$ on $L_{X,d'}$ and by $a_1$ on $L_{X,d'r}$
act by the same unit $\varphi_{d'}(b_1)=\varphi_{d'r}(a_1)$.
These operations leave either the identity line or a single chosen
generator. Hence the product is primitive at every height-one prime.
Its ratio to a basis of the free line $L_{X,d}$ is an element of $A$
with no prime divisor and so is a unit.

Finally, if the input mark is regular on $\operatorname{Inv}(d)$,
all steps are invertible. Indeed each crossed root, transported back
by the suffix, belongs to $\operatorname{Inv}(d)$ by absolute length
additivity. For two successive factors $f_a,\Delta_a(f_b)$ take
reverse maps $g_a,g_b$ with the required nonvanishing composites.
Their composite in reverse order satisfies
\[
 f_a\Delta_a(f_b)\Delta_a(g_b)g_a
       =\varphi_a(f_b g_b) f_a g_a .
\]
It is a unit at the output prime. Induction proves the last assertion.
\end{proof}

We now check the braid relations. This is necessary even if all the
individual lines are free. A discrepancy in a braid would give different
multiplications on a sum of the same bimodules.

Let $\mathcal E_d$ be the set of $Q$-linear isomorphisms from
$L_{X_{\rm a},d}\otimes_AQ$ to $L_{X_{\rm s},d}\otimes_AQ$.
All products \eqref{eq:graphprod} on nonzero elements are nonzero,
since each element is generically invertible by
Lemma~\ref{lem:primitive-product}. The disjoint union of the $\mathcal E_d$
is a group with product defined by
\[
 (\sigma_d\sigma_e)(f_d*f_e)=\sigma_d(f_d)*\sigma_e(f_e).
\]
Semilinearity is the same on both sides, so the formula determines a
linear isomorphism and is independent of generators. A change of
$\kappa_{d,e}$ cancels out. The two kernel identifications of a triple
product also differ by a common invertible scalar, so the product is
associative. The identity fiber is $Q^\times$ acting by multiplication.
For an element over $d$, multiplication by it on the fiber over $d^{-1}$
is a bijection to the identity fiber, on either side. This provides
inverses. Conjugation on $Q^\times$ by a lift of $d$ is $\varphi_d$.
Write $\sigma_r$ for the element defined in Lemma~\ref{lem:nosplit}.
Lemma~\ref{lem:square} says $\sigma_r^2=1$.

\begin{lemma}\label{lem:braid}
The elements $\sigma_r$ satisfy all relative braid relations.
\end{lemma}

\begin{proof}
Let $r,s$ be distinct relative simple reflections with $rs$ of order $l$.
The two alternating words of length $l$ represent the same element of
$\Omega$. Their ratio is
$\lambda=(\sigma_r\sigma_s)^l\in Q^\times$, since both lifts have
square one. Lemma~\ref{lem:primitive-product} applied to both expressions
shows that $\lambda\in A^\times$. Indeed in comparing their standard
products we use an isomorphism of ordinary kernels before localization.
Conjugation by either lift sends the alternating power to its inverse.
Write $\lambda=c_0 e^\mu$ for $c_0\in\C^\times$, $\mu\in M$. The
identities $\varphi_r(\lambda)=\varphi_s(\lambda)=\lambda^{-1}$ imply
$r\mu=s\mu=-\mu$. The two negative eigenspaces are distinct lines,
so $\mu=0$ and $\lambda=\pm1$.

We exclude the minus sign. Write the braid in the form $wr=r'w$, with
$w$ of relative length $l-1$ and $r'$ simple. Let $J,J'$ denote the
respective parabolic sets for $r,r'$. Both products are length additive.
Thus $w$ sends the simple restricted root of $r$ to the positive simple
root of $r'$. It carries $\Phi_J^+$ onto $\Phi_{J'}^+$, since the
noncompact roots in these systems are characterized by their restrictions
and $w$ permutes $\Phi_I^+$. It therefore takes the corresponding simple
systems to each other. Let $B'$ be the word obtained from the particular
word $B$ of Proposition~\ref{prop:r-lattice} by this permutation.
Over a localization of $Z$ at any prime we have
\begin{equation}\label{eq:conj}
 \Delta_w B \simeq B'\Delta_w .
\end{equation}
Indeed commute each letter by Proposition~\ref{prop:hecke}. This also
identifies the included top standards up to an invertible scalar and
preserves counits. The semilocal lifting proof there works at any prime.

Choose a component of $E_r$. We check that $w$ carries it to a
component of $E_{r'}$ even with the signed action. Write $c,c'$ for
the two vectors of Lemma~\ref{lem:fixed}. The equality of the two
positive systems under $w$ gives $wc=c'$ and the same multiplicities
$p,q$. The half-sum of the positive roots of $H$ pairs with both
vectors by $p+2q$. Indeed its difference from the half-sum in the
respective Levi annihilates the Levi coroots, and the compact roots
vanish on the split line. Thus the sign in \eqref{eq:action} on $e^c$
is one, and $\varphi_w(e^c-(-1)^p)=e^{c'}-(-1)^p$.

Let the output local ring be at this component of $E_{r'}$. For the
input ring use its inverse image under $\varphi_w$. All crossed roots
of $w$ are regular there, because
$wr$ and $r'w$ are reduced and no inversion of $w$ is on the wall in
question. Choose $f_w$ by the indicated alternating expression on both
sides. Using Lemma~\ref{lem:primitive-product}, we obtain two
isomorphisms onto the same localized Hom module,
\[
 \begin{array}{rcl}
 M_X(B)&\longrightarrow&M_X(\Delta_w B),\\
 b&\longmapsto&f_w\circ\Delta_w(b),\\[2pt]
 M_X(B')&\longrightarrow&M_X(B'\Delta_w),\\
 b'&\longmapsto&b'\circ B'(f_w).
 \end{array}
\]
Here we use \eqref{eq:conj} to identify the targets. The first map
is \eqref{eq:outer-removal}, semilinear for $\varphi_w$. For the second
map let $f_w g=b_1$ be a unit at the output and
$g f_w=\Delta_w(a_1)$ as in Lemma~\ref{lem:fractions}. Right multiplication
by $b_1$ on the localized $M_X(B')$ is invertible, since it acts on the
filtration quotients by $b_1$ or $\varphi_{r'}(b_1)$ and these agree
modulo the chosen prime. Likewise $a_1$ acts invertibly on $M_X(B)$
at the input prime, fixed by $r$. The first isomorphism preserves the
right action and \eqref{eq:conj} commutes with it, so $a_1$ acts
invertibly on the second target. Lemma~\ref{lem:fractions} now proves
the asserted isomorphism by precomposition.

Use the integral comparison for $B$ on the first line and that for $B'$
on the second. The latter is available for every word by
Corollary~\ref{cor:pair}. Generically the two resulting comparisons agree
on the entire $w$-summand. Indeed it is spanned by maps obtained from
kernel maps $B\to\one$ and $f_w$. Under \eqref{eq:conj}, their images
come from maps $B'\to\one$ by right cancellation of $\Delta_w$.
Naturality of those maps with respect to $f_w$ gives the same comparison.
On the remaining summand the ratio is the braid discrepancy, or its
inverse according to the order of comparison. This follows by restricting
to the top standards in \eqref{eq:conj}, which gives precisely
$\sigma_w\sigma_r$ and $\sigma_{r'}\sigma_w$ with the indicated
alternating choice for $\sigma_w$. Common kernel scalars cancel.

If $\lambda=-1$, the resulting integral automorphism, transported back
to the localized $M_X(B)$, acts by $1$ on its identity summand and
$-1$ on its $r$-summand. Subtracting this automorphism from the identity
and dividing by two gives an integral projection to the latter. It would
take a top lift to a pure lift. This contradicts the nonzero residue in
the proof of Proposition~\ref{prop:r-lattice}. Hence $\lambda=1$.
\end{proof}

\subsection{The rational comparison and composition}

Lemmas~\ref{lem:square} and~\ref{lem:braid} now define a group
homomorphism $d\mapsto\sigma_d$ splitting $\mathcal E\to\Omega$.
By Lemma~\ref{lem:primitive-product} its values preserve the integral
lines. Define for each word the isomorphism
\begin{equation}\label{eq:gamma}
 \gamma_K:M_{X_{\rm a}}(K)_Q\xrightarrow{\sim}M_{X_{\rm s}}(K)_Q
\end{equation}
by applying $\sigma_d$ to the copies of the $d$-line in
Lemma~\ref{lem:paths}. The scalar matrix assertion of that lemma gives
independence of the decompositions and naturality for maps of words.
The identity comparison agrees with Lemma~\ref{lem:unit-lattice}.
On the pair $\{1,r\}$ it agrees with Corollary~\ref{cor:pair}.

\begin{lemma}\label{lem:mult}
The maps \eqref{eq:gamma} preserve the pairings
\begin{equation}\label{eq:pairing}
 M_X(K)_Q\otimes_Q M_X(L)_Q\longrightarrow M_X(KL)_Q,\qquad
 f\otimes g\longmapsto f\circ K(g),
\end{equation}
where the tensor product uses the right action on the first module.
They preserve composition of all degree-zero maps between word
translates under \eqref{eq:adj}.
\end{lemma}

\begin{proof}
By the path decomposition we may take $f=f_d\circ h_X$ and
$g=f_e\circ k_X$, with $h:K\to\Delta_d$ and $k:L\to\Delta_e$ localized
maps of kernels. Naturality gives
\[
 f\circ K(g)=(f_d*f_e)\circ
      \big(\kappa_{d,e}^{-1}(h\otimes k)\big)_X .
\]
To specify the localization in this formula, take $h\otimes k$ to be
the composite
\[
 KL \xrightarrow{K(k)} K\Delta_e
       \xrightarrow{h\Delta_e} \Delta_d\Delta_e .
\]
A denominator of $k$ is evaluated at the original input $t$. Only
after this first arrow do we invert the denominators of $h$.
A right scalar $a$ on $K$ here acts on the output of $\Delta_e$,
hence by the right scalar $e^{-1}a$ on the composite. Its value is
$a(et)$, nonzero since $e$ preserves the norm subtorus and $t$ is
its generic point. Thus we never invert $a$ on the other branches
of $L$. Naturality for these fractions follows by clearing the two
denominators successively in this order. The map to $\Delta_{de}$
is consequently a localized kernel map, with common scalar entries
on the two sides by Lemma~\ref{lem:paths}. The first assertion now
follows from the definition of the product of the $\sigma_d$.

For maps $KX\to LX\to J_0X$, their adjoints
are $a:L^\vee KX\to X$ and $b:J_0^\vee LX\to X$. The adjoint of the
composite is
\[
 J_0^\vee KX\longrightarrow J_0^\vee L L^\vee KX
       \xrightarrow{J_0^\vee L(a)}J_0^\vee LX\xrightarrow{b}X ,
\]
where the first arrow inserts coevaluation. This is the pairing
\eqref{eq:pairing} followed on the coefficient functor by a kernel map.
The maps corresponding to the identities are evaluations and hence
are preserved as well.
\end{proof}

\subsection{The lattices of arbitrary words}

We spell out the transport argument, since a prime divisor of $Y$ can
map to a locus of much higher codimension in $T$. In particular ordinary
root-regularity in $G$ cannot be imposed in this part of the proof.

Fix a height-one prime $\pp$ of $A$. A line of restricted roots will
be relevant at $\pp$ if either some norm root equation outside $I$ on
this line vanishes modulo $\pp$, or the signed reflection in this line
fixes the point $\Spec\kappa(\pp)\to Y$. There is at most one relevant
line. In the first case use the exponent
$\beta^\vee+\delta\beta^\vee$. In the second use a nontrivial difference
of exponents $\mu-r\mu$ in the fixed point equations. Both are along
the dual of the line in question. Equations of characters equal to
nonzero constants on independent lines could not contain the same
divisor.

If two input characters $\varphi_d,\varphi_e:A\to\kappa(\pp)$ agree,
the signed action of $ed^{-1}$ fixes the point. The rank of $1-ed^{-1}$
on $M$ is at most one, since its image provides that many independent
character equations. A nonidentity such element is a reflection in a
restricted root. Indeed it is an orthogonal transformation of finite
order with fixed hyperplane. If that hyperplane were not a wall, it would
contain a point in a chamber interior, whose stabilizer is trivial by
Lemma~\ref{lem:omega}. Thus if a relevant line exists with reflection
$s_0$, partition $\Omega$ into pairs $\{d,s_0d\}$. Otherwise use
singletons. We keep these pairs even when their two signed characters
remain distinct in the residue field.

\begin{lemma}\label{lem:separate}
Over $A_\pp$ the lattice $M_X(K)_\pp$ is the direct sum of its
intersections with the rational summands indexed by these parts. A right
scalar $a$ acts invertibly on such an intersection if
$\varphi_e(a)\notin\pp$ for every index $e$ in the part.
\end{lemma}

\begin{proof}
Choose a single $a_0\in A$ separating the residue characters in different
parts. This is possible by taking a complex linear combination of finitely
many separating functions and avoiding a finite union of proper linear
subspaces. Right multiplication by $a_0$ is annihilated by
$\prod_{e\in\Omega}(T_0-\varphi_e(a_0))$, as can be checked over $Q$
by torsion-freeness. The products for distinct parts are relatively prime
over $A_\pp$ because their pairwise root differences are units. The
Chinese remainder idempotents give the claimed decomposition. On a
single part the product for $a$ over its indices annihilates the right
operator for $a$. Its constant term is a unit under the hypothesis,
giving the inverse as a polynomial in that operator.
\end{proof}

For $z\in\Omega$ write $B_z=\Xi_{\mathbf z}$ for a reduced absolute
word, with its inclusion $\Delta_z\to B_z$. We will use the following
elementary consequence of the simple triangles. Over the input Cartan
where the inversion roots of $z$ are regular, this inclusion has a
retraction. To construct it, begin at the input, project the last letter
to the standard summand using the inverse of $\varepsilon_s\eta_s$,
then project the next one on the summand already obtained. At that
stage the rightmost standards carry the input Cartan to the new
intermediate Cartan by their Weyl product. Thus precisely the successive
inversion equations have been inverted. Beginning at the output gives
the analogous assertion with the inversions of $z^{-1}$. In either
description the retraction becomes an ordinary kernel map after
multiplication by a product of powers of those exterior Cartan equations.
Only this one standard branch needs to split.

\begin{proposition}\label{prop:integral}
For every word $K$, $\gamma_K$ identifies the two $A$-lattices in
\eqref{eq:gamma} over all of $Y$.
\end{proposition}

\begin{proof}
We check one part of Lemma~\ref{lem:separate} at a time. Suppose first
there is a relevant line. Let $\alpha_0$ be its positive indivisible root
and choose the representative $d$ of the part with $d^{-1}\alpha_0>0$.
Choose $a\in\Omega$ carrying $\alpha_0$ to a positive simple root
$\alpha_1$. Such a chamber is obtained adjacent to a general point of
the wall on its positive side. Let
\[
 r=a s_0 a^{-1},\qquad b_0=d^{-1}a^{-1},\qquad \pp'=\varphi_a(\pp).
\]
Then $a d b_0=1$, $a s_0 d b_0=r$, and $b_0\alpha_1=d^{-1}\alpha_0>0$.
Thus the indicated multiplication carries our part to $\{1,r\}$.

We list the units used in this transport. For the object $X$ choose
generators $f_a,f_{b_0}$ corresponding under $\sigma_a,\sigma_{b_0}$.
The output prime for $f_a$ is $\pp'$, with input prime $\pp$.
The output primes for $f_{b_0}$ are
$\varphi_e^{-1}\pp$ for $e=d,s_0d$, with input primes
$\pp',\varphi_r^{-1}\pp'$. At $\pp'$ the only possible relevant line
is that of $\alpha_1$, by transport of the norm equations and conjugation
of the signed action. The second input prime has the same possible line.
The inversions of $a^{-1}$ do not include this line, since
$a^{-1}\alpha_1=\alpha_0>0$. The inversions of $b_0$ do not include
it either. Lemma~\ref{lem:primitive-product} therefore supplies the
inverses of $f_a,f_{b_0}$ at the indicated primes. The retractions
$B_a\to\Delta_a$ on the left and $B_{b_0}\to\Delta_{b_0}$ on the right
use only units at their respective exterior primes.

Take $x$ in the real lattice at $\pp$ in this part. Multiplying by a
left scalar outside $\pp$ we may take it integral over $A$. Form the map
\begin{equation}\label{eq:transport}
 \Delta_a K\Delta_{b_0}X
    \xrightarrow{\Delta_a K(f_{b_0})}\Delta_a KX
    \xrightarrow{\Delta_a(x)}\Delta_a X\xrightarrow{f_a}X .
\end{equation}
Precompose on the two outer factors with the retractions just described,
clearing their denominators on the left and right Cartans respectively.
The result is an integral element of $M_X(B_a K B_{b_0})$.
Generically it is supported on $\{1,r\}$, since the two outer coefficients
are pure $a$ and $b_0$ components. Its comparison is integral by
Corollary~\ref{cor:pair}. By Lemma~\ref{lem:mult} it is rationally the
same construction on $\gamma_K(x)$, with the same cleared retractions.
In particular, pulling back by the standard inclusions at the two ends
gives an integral representative of \eqref{eq:transport} for the spectral
seed, multiplied by the two clearing factors.

We describe explicitly how to recover $\gamma_K(x)$ from this representative.
Choose integral maps $g_a:X\to\Delta_aX$ and
$g_{b_0}:X\to\Delta_{b_0}X$ on the spectral side with
\[
 g_a f_a=\Delta_a(c_a),\qquad f_{b_0}g_{b_0}=c_b ,
\]
where $c_a$ is a unit at $\pp$ and $c_b$ is a unit at both
$\varphi_e^{-1}\pp$ of our part. Such multiples of the inverses exist.
For instance the possible values of $f_{b_0}g_{b_0}$ form an ideal of
$A$ contained in neither of the specified primes. Prime avoidance gives
one value outside both. The other assertion follows in the same way.
Postcompose with $g_a$, cancel the equivalence $\Delta_a$, and
precompose with $K(g_{b_0})$. We obtain an integral map $KX\to X$ which
rationally equals $\gamma_K(x)$ multiplied on the left by $c_a$ and on
the right by $c_b$, together with the transported clearing factors.
A left clearing factor $l\in R$ acts after cancellation by
$\varphi_a^{-1}(N^*l)$, a unit at $\pp$. A right clearing factor $l'$
acts by the right scalar $\varphi_{b_0}(N^*l')$, a unit at
$\varphi_e^{-1}\pp$ for both $e$. All these identities can be checked
on the rational lines using \eqref{eq:graphprod}. Thus we have obtained
an integral element of precisely the desired part of $M_X(K)_\pp$.
Lemma~\ref{lem:separate} permits division there by each of the listed
scalars. This proves integrality of $\gamma_K(x)$.

If there is no relevant line, for a singleton $\{d\}$ take $a=d^{-1}$
and $b_0=1$. All the required equations are units. The same argument
uses just the identity lattice of Lemma~\ref{lem:unit-lattice}.
Interchanging the two seeds proves the reverse inclusion at every prime
of height one. Lemma~\ref{lem:parfil} and intersection of these
localizations give the assertion. If $Y$ is a point there is no
localization to check and \eqref{eq:gamma} already suffices.
\end{proof}

\begin{theorem}\label{thm:alg}
For each pure label the ordinary algebra $B_{X_{\rm a}}$ and the
degree-zero periodic algebra $B_{X_{\rm s}}$ of \eqref{eq:gens} are
isomorphic. The isomorphism preserves the individual word idempotents
and agrees with the marking $A$ on the empty word.
\end{theorem}

\begin{proof}
Use \eqref{eq:adj} entry by entry with Proposition~\ref{prop:integral}.
The identities for composition hold over $Q$ by Lemma~\ref{lem:mult}.
The target modules are torsion-free over $A$, so the identities hold
over $A$. The identity fiber of the splitting acts as the identity on
the empty-word coefficient $A$. Evaluation for each word is respected
by naturality, giving the idempotents.
\end{proof}

We will also need the comparison before restricting to the reduced
words in $U_X$. For a fixed pure label write $c_{K,L}$ for the map
on degree-zero morphisms $KX\to LX$ obtained from
$\gamma_{L^\vee K}$ by \eqref{eq:adj}. In the formulas below we
identify kernel maps on the two sides by
Theorem~\ref{thm:even-kernels}, transporting the adjunction maps with
them. We use $c(f)$ when the words are clear.

\begin{lemma}\label{lem:integral-action}
For arbitrary words the maps $c_{K,L}$ preserve composition and
identities. If $f:KX_{\rm a}\to LX_{\rm a}$ has degree zero,
$J$ is a word and $h:J\to J'$ is a degree-zero map of words, then
\[
 c_{JK,JL}(J(f))=J(c_{K,L}(f)),\qquad
 c_{JK,J'K}(h_{KX_{\rm a}})=h_{KX_{\rm s}} .
\]
The assertions include empty words.
\end{lemma}
\begin{proof}
For $a\in M_X(D)$ and $b\in M_X(E)$ write
$a\diamond b=a\circ D(b)$. For a kernel map $p:D'\to D$ we have
\begin{align*}
 \gamma_{D'}(a\circ p_{X_{\rm a}})
   &=\gamma_D(a)\circ p_{X_{\rm s}},\\
 \gamma_{DE}(a\diamond b)
   &=\gamma_D(a)\diamond\gamma_E(b).
\end{align*}
Indeed both sides belong to the indicated lattices by
Proposition~\ref{prop:integral}. Their differences vanish over $Q$
by the naturality in \eqref{eq:gamma} and Lemma~\ref{lem:mult}.
Each target embeds in its localization by Lemma~\ref{lem:parfil}.
This argument compares the values on each pair $a,b$ and retains
the two distinct actions in \eqref{eq:pairing}.

Let $\operatorname{ev}_L:L^\vee L\to\one$ and
$\operatorname{coev}_L:\one\to LL^\vee$ be the adjunction maps.
For $f:KX\to LX$ let $\bar f=(\operatorname{ev}_L)_X\circ L^\vee(f)$.
If $g:LX\to MX$, the triangle identity gives
\[
 \overline{g\circ f}=(\bar g\diamond\bar f)\circ
       (M^\vee\operatorname{coev}_L K)_X .
\]
In fact $L(\bar f)\circ(\operatorname{coev}_L)_{KX}=f$.
The two identities for $\gamma$ thus recover the composition
calculation of Theorem~\ref{thm:alg} for all words. The adjoint of
$\id_{KX}$ is $(\operatorname{ev}_K)_X$. More generally, for
$p:D\to\one$ naturality applied to $\id_X\in M_X(\one)$ gives
$\gamma_D(p_{X_{\rm a}})=p_{X_{\rm s}}$, since the comparison on
the empty word fixes $1\in A$.

Finally $(JL)^\vee=L^\vee J^\vee$. Evaluating the inner pair first
and using naturality of $\operatorname{ev}_J$ yields
\begin{align*}
 \overline{J(f)}
    &=\bar f\circ(L^\vee\operatorname{ev}_J K)_X,\\
 \overline{h_{KX}}
    &=\big(\operatorname{ev}_K\circ
        (K^\vee\operatorname{ev}_{J'}K)\circ
        (K^\vee(J')^\vee h K)\big)_X .
\end{align*}
The first line uses precomposition by a kernel map. The second
is the value on the seed of a kernel map to $\one$. These are exactly
the two cases just verified. For the empty word both adjunction maps
are the identity of the unit.
\end{proof}

\section{Relative formality of operads by completion}\label{sec:obstructions}

We turn to the higher multiplications on the spectral side. The ordinary
real endomorphism algebra has cohomology in degree zero. Its formality
follows by truncation. The spectral algebra has an invertible cohomology
class of degree two, and the same truncation would remove its period.
We first give an algebraic criterion for testing formality, then construct
its local models by completing at the semisimple conjugacy class of the
square of an odd element.

There are two distinct issues. A comparison on unary maps must extend to
substitutions with any number of inputs, and this extension must respect
the chosen scalars on the unit. Parity does not settle the first issue.
For instance, a four-vertex operation has degree $-2$ and can take
degree-zero inputs to a multiple of $u^{-1}$. We keep the entire
substitution complex and take a relative complex for the second issue.

\subsection{Detecting formality after completion}\label{sec:formal-algebra}

Throughout this subsection let $Z$ be a commutative algebra of finite type over $\C$
and let $B$ be an associative algebra finite as a module over the central image of $Z$.
For $\mi\in\Spec Z$ a closed point, let $B_\mi^\wedge=B\otimes_Z\widehat Z_\mi$.
All Hochschild cochains in the next lemma are ordinary $\C$-linear cochains. In particular
no continuity of a choice of quasi-isomorphism at $\mi$ will be required.

\begin{lemma}\label{lem:hoch}
For every $j\geq0$ the first map below is injective and the second is surjective.
\begin{align*}
 \HH^j(B,B)&\longrightarrow\prod_{\mi}\HH^j(B,B_\mi^\wedge),\\
 \HH^j(B_\mi^\wedge,B_\mi^\wedge)&\longrightarrow\HH^j(B,B_\mi^\wedge).
\end{align*}
The maps are induced by change of coefficients and restriction of the arguments,
respectively.
\end{lemma}

\begin{proof}
Let $D=B\otimes_\C B^{\op}$ and $S=Z\otimes_\C Z$. The algebra $D$ is finite over the
noetherian central ring $S$. Choose a resolution $L_\bullet\to B$ by finite free left
$D$-modules, successively resolving the finitely generated kernels. Each term of
$\Hom_D(L_\bullet,B)$ is finite over $Z$. Tensoring the complex with $\widehat Z_\mi$
gives $\Hom_D(L_\bullet,B_\mi^\wedge)$ and commutes with cohomology by flatness. A
nonzero class in a finite $Z$-module is nonzero after completion at some maximal ideal
containing its annihilator. This proves the first assertion.

For the second, write $B'=B_\mi^\wedge$ and let $\mathfrak n$ be the maximal ideal
$\mi\otimes Z+Z\otimes\mi$ of $S$. The complex
$L'_\bullet=\widehat S_{\mathfrak n}\otimes_S L_\bullet$ resolves $B'$, because the
$\mathfrak n$-adic filtration on the diagonal $S$-module $B$ is its $\mi$-adic
filtration. The two maps $Z\to S$ extend to maps
$\widehat Z_\mi\to\widehat S_{\mathfrak n}$. They give a homomorphism
\[
 B'\otimes_\C(B')^{\op}\longrightarrow \widehat S_{\mathfrak n}\otimes_S D .
\]
Thus $L'_\bullet$ is an exact augmented resolution in $B'$-bimodules. Each cocycle
$L_j\to B'$ extends to $L'_j\to B'$ by using the diagonal action of
$\widehat S_{\mathfrak n}$ on $B'$. The extension is still a cocycle. Compose with a
comparison from the free bar resolution of $B'$ to $L'_\bullet$ lifting the identity.
This gives an ordinary Hochschild cocycle of $B'$. On the bar resolution of $B$, the
resulting comparison with $L'_\bullet$ and the one through $L_\bullet$ lift the same
map $B\to B'$. They are homotopic since the source is projective term by term and the
target is a resolution. This verifies the claimed restriction. No projectivity of
$L'_j$ over the algebraic tensor product of the two copies of $B'$ is needed.
\end{proof}

A $P$-linear dg algebra $D_0$ is called formal over $P$ if it is equivalent as an
associative $P$-algebra to $H^\bullet D_0$ with zero differential. We spell out the
descent argument since the categories to be compared are periodic. A multiplication of
arity four has degree $-2$, so parity alone cannot give its vanishing.

\begin{proposition}\label{prop:formal-descent}
Let $D_0$ be a unital dg algebra over $P$ with $H^\bullet D_0=B\otimes P$, where $B$ is
in degree zero. For each closed point $\mi$ of $\Spec Z$, suppose there is a map of
associative $P$-algebras $D_0\to D(\mi)$ inducing $B\to B_\mi^\wedge$ in degree zero
and with $H^\bullet D(\mi)=B_\mi^\wedge\otimes P$. If every $D(\mi)$ is formal over
$P$, then $D_0$ is formal over $P$.
\end{proposition}

\begin{proof}
If $B=0$ the map to the zero algebra is already a quasi-isomorphism.
Otherwise the unit represents a nonzero class. A graded $P$-module is specified
by its two parity spaces. We can therefore split cycles and boundaries
$P$-linearly and preserve the unit. Use the minimal $A_\infty$ model
on $B\otimes P$. Its operations $m_i$ have degree $2-i$, $m_1=0$, and $m_2$ is the
given multiplication. We recall the construction. Split the complex as cohomology and
contractible pairs and let $i,p,h$ be the inclusion, projection and contracting homotopy,
with $pi=1$, $dh+hd=1-ip$ and $hi=ph=h^2=0$. In the suspended tensor coalgebra one
extends the inclusion recursively. At length $a$, the defect in commuting with the two
bar differentials, using the components of smaller length, is a cycle for the
target differential. This follows by applying the differential again and using the
identities already obtained in smaller lengths. Its projection by $p$ gives $m_a$,
and its remaining part is killed using $h$. Equivalently, one sums binary trees with
$i$ on the leaves, multiplication at the vertices, $h$ on internal edges, and $p$ at
the root. The identities follow by replacing $dh+hd$ on each internal edge by $1-ip$.
The terms with $1$ cancel by associativity, and the terms with $ip$ are the two-stage
substitutions of the operations. The splitting with $i(1)=1$ makes the construction
strictly unital. This is the usual minimal model construction
\cite[\S\S3.3--3.5]{Ke01}. In particular the given maps and local formality supply
$A_\infty$ maps $f$ from the minimal model to the strict algebras
$B_\mi^\wedge\otimes P$, with first components the indicated completions. A graded
automorphism of a target cohomology algebra can be undone on the strict target.

Suppose $m_3,\ldots,m_{n-1}$ have been killed. The relation in arity $n+1$ says that
$m_n$ is a Hochschild cocycle for $m_2$. It is zero for odd $n$. For even $n$ it
represents an ordinary class in $\HH^n(B,B)$ times $u^{1-n/2}$. Fix $\mi$ and take a
map $f$ as above. We first arrange that $f_2,\ldots,f_{n-2}$ vanish. If the terms
before $f_j$ have been removed, the morphism relation in length $j+1<n$ says that
$f_j$ is a Hochschild cocycle with values in $B_\mi^\wedge\otimes P$, using $f_1$ for
the two actions. Its only possible period factor is $u^{(1-j)/2}$ when $j$ is odd.
By Lemma~\ref{lem:hoch} the class extends to the strict target. Choose a normalized
cocycle for the negative of an extension. On the suspended tensor coalgebra of that
target its coderivation has degree zero, decreases length by $j-1$, and commutes
with the bar differential. Exponentiation is finite on every word and gives an
automorphism with identity linear term. Postcomposition leaves the preceding terms
fixed and makes $f_j$ a coboundary.

For clarity, a coboundary at this step can be removed without assuming anything
about the subsequent components. Write $b,b'$ for the suspended differentials and
$F$ for the current coalgebra map. Prescribe the length-one projection of a degree
$-1$ homotopy $h'$ to be the negative primitive in arity $j-1$ and zero in other
arities, with the sign determined by the suspended differential. Solve successively
in tensor length
\[
 G-F=b'h'+h'b,\qquad
 \Delta h'=(F\otimes h'+h'\otimes G)\Delta .
\]
Here $\Delta$ denotes deconcatenation. In the second identity every nonempty word on
which $G$ is needed is shorter than the input. The first identity gives $b'G=Gb$
by squaring the differentials. Applying $\Delta$ to it and using the second identity
gives $\Delta G=(G\otimes G)\Delta$. The change first occurs in arity $j$ because
both unary operations vanish, and is the Hochschild differential of the chosen
primitive. Normalized cochains suffice throughout, since the degenerate bar terms
are contractible by insertion of the unit. This completes the induction on $j$.

In length $n$ the morphism equation now expresses $f_1m_n$ as a Hochschild
coboundary, with primitive $\pm f_{n-1}$. The injectivity in Lemma~\ref{lem:hoch}
shows that $[m_n]=0$ globally. Conjugating the source differential by the exponential
of a normalized primitive in arity $n-1$ removes $m_n$ and leaves the smaller
operations unchanged. These changes stabilize on each finite word. Their limit is
a unital $A_\infty$ isomorphism to the strict cohomology algebra, as required.
\end{proof}

\subsection{Keeping the convolution and the action}\label{sec:trees}

An algebra of endomorphisms records chains of composable maps. To compare
the action one must also allow several maps to be convolved before they
are composed. For instance, given maps $K_1K_2\to L$ and $LM\to N$,
one obtains a map $K_1K_2M\to N$. One can instead start with a map
$K_2M\to M'$ and a map $K_1M'\to N$. The two operations have different
inputs but the same space of values. We need one comparison of this
space for all such factorizations.

We describe the algebra that records these operations. Choose a finite
list of kernel objects and a finite list of module objects, called
colors. Include the unit among the kernels. The allowed lists of inputs
are kernels alone for kernel output, and kernels followed by one module
object for module output. Include the empty list with product the unit.
For inputs $\mathbf x$ and output $y$ let
\begin{equation}\label{eq:multi}
 \mathscr D(\mathbf x;y)=
       \RHom(x_1\star\cdots\star x_k,y).
\end{equation}
When the last input $x_k$ is a module object, the product ends with
the action on $x_k$. Substitution means applying a map in one slot and
then composing with the outer map. These complexes form a colored
nonsymmetric operad. The order of the inputs matters. For example, the
unary identity at the color $\one$ lies in $\mathscr D(\one;\one)$.
The map exhibiting the empty product as the unit lies in
$\mathscr D(\varnothing;\one)$. Although both are represented by
$\id_{\one}$, substituting the latter removes a slot.

We will use the following elementary property of this description.
Suppose that the colors generate the two categories under colimits and
are compact. Suppose also that every allowed product of colors is a
retract of a finite sum of colors of the output type.
Then an equivalence of the systems \eqref{eq:multi} gives a monoidal
equivalence on kernels and an equivalence of their module categories
with all action constraints. Indeed the unary complexes give the full
enriched categories of generators. Adjoin finite sums and retracts.
For each $\mathbf x$, the functor in $y$ in \eqref{eq:multi} represents
the product, with universal element its identity. Substitution of
universal elements is universal. The enriched Yoneda identification
therefore recovers the product functors and their associativity and unit
constraints. To see the assertion about coherences, for each tree take
the representing object of the composite functor together with the
representing map. Its space of choices is contractible, since it is
an initial object in the category of elements. The same holds with
the intermediate products specified, by substitution. This constructs
the comparison on every tree compatibly with contraction. Finite cones
and ind-completion extend it to the stable categories. Equivalently one
uses the module categories over the unary categories and extends each
operation separately by colimits from the representable modules.
The bar presentation of a module by free modules proves uniqueness of
each such extension, including for natural transformations.

We give the details of the formality argument for \eqref{eq:multi}.
We will keep fixed the full subsystem on the color $\one$ of the unit.
The distinction will allow us to prescribe the action of the parameter
ring. Let $\mathscr B$ be an ordinary operad of the preceding types
over $\C$. The following hypotheses concern ordinary vector spaces.
\begin{enumerate}
\item\label{it:multi-finite}
Each space $\mathscr B(\mathbf x;y)$ is finite over a common finitely
generated commutative $\C$-algebra $Z$. Substitution is $Z$-linear in
each argument, with the same action of $Z$ at every edge.
\item\label{it:multi-rep}
In the additive idempotent completion of the unary category every list
has a representing product, compatibly with substitution as above.
\end{enumerate}
For example the algebra of unary maps for either type is the matrix
algebra with entries $\mathscr B(x;y)$ of that type. It is a finite
$Z$-algebra with the identities of the individual colors as orthogonal
idempotents. Write $\widehat{\mathscr B}$ for the termwise completion
at a maximal ideal $\mi$ of $Z$. The representing products persist
under completion since their defining retractions involve finite sums.
Some colors can become zero after completion. If the identity of a
color vanishes, every space involving it vanishes, by substitution
of this identity on the corresponding edge. We retain its name and
use zero for the corresponding entries. In a bar complex the color
idempotent for such an entry acts by zero.

\subsubsection*{The cochains}

For a planar rooted tree $D$ color its edges, including the outer
edges, so that every vertex has an allowed profile of input and output
colors. Write $\mathscr B(v)$ for the space of that profile and
$\mathscr B(\partial D)$ for the space for the list of leaves and
the root. For $\mathscr E=\mathscr B$ or $\widehat{\mathscr B}$, a
cochain of degree $n\geq1$ is a family of linear maps
\begin{equation}\label{eq:tree-cochain}
 \bigotimes_{v\in D}\mathscr B(v)\longrightarrow
             \mathscr E(\partial D),\qquad |D|=n,
\end{equation}
where $|D|$ counts vertices and tensors are over $\C$. We take all
trees with $n$ vertices, with no bound on their valences. We normalize
by requiring vanishing when a unary input is an identity. Write
$C^\bullet(\mathscr B,\mathscr E)$ for this complex, and
$C^\bullet_{\rm rel}$ for the kernel of restriction to trees whose
edges all have color $\one$. The restriction is surjective on cochains
by extension by zero. For the completed operad also use
$C^\bullet_{\rm cts}(\widehat{\mathscr B},\widehat{\mathscr B})$,
where \eqref{eq:tree-cochain} is a continuous map out of the completed
tensor product, the inverse limit of the tensor products of finite
quotients in every factor.

The differential contracts one inner edge by substitution before
applying the cochain, or removes one extremal vertex and substitutes
its image into the result or the result into its image. In the latter
terms use the given map $\mathscr B\to\mathscr E$. The signs are the
bar signs. More precisely suspend each vertex space by $[1]$ and use
the Koszul rule for moving suspended factors. The degree-one map
$b_2$ on a parent and its child is the suspended substitution, with
the parent first, extended by summing over inner edges. For equal
source and target the differential is the commutator with $b_2$ on
coderivations of the cofree conilpotent tree cooperad. Here this
cooperad is the direct sum of decorated trees, with decompositions
given by partition into connected subtrees. A coderivation acts on
one connected subtree at a time. With coefficients one uses the
same commutator along the map of cooperads, applying the given map
on untouched vertices. Two disjoint substitutions cancel in the
square by the sign rule, and the two orders on three adjacent
vertices cancel by associativity. This gives $b_2^2=0$ and the
cochain differential. For a unary identity, contracting to either
side, or contracting and using the outer action at an end, gives
opposite terms. This verifies normalization. The differential is
$Z$-linear for the action on values by \ref{it:multi-finite}.

\subsubsection*{Resolving the unary substitutions}

Call a vertex with $k$ inputs a vertex of valence $k$. Erase all
unary vertices from a tree and retain the outer edges. Fix the
resulting shape $D_0$ with at least one vertex and the types of the
edges, allowing the colors within a type to vary. The part of the
differential inserting unary vertices is denoted by $d_{\rm u}$.
In the following calculation the degree of a cochain for $d_{\rm u}$
counts only the unary vertices.

\begin{lemma}\label{lem:unary-tree}
Let the output and the $a$ inputs of $D_0$ have unary algebras
$B_0,B_1,\ldots,B_a$. Let $D'=B_0\otimes_\C
 B_1^{\op}\otimes_\C\cdots\otimes_\C B_a^{\op}$ and let $L$ be the
sum of the spaces $\mathscr B(\partial D_0)$ over the outer colors.
Then $d_{\rm u}$-cohomology in degree $j$ is
\begin{equation}\label{eq:unary-tree}
 \Ext^j_{D'}(L,L_{\mathscr E}),\qquad
 L_{\mathscr B}=L,\quad
 L_{\widehat{\mathscr B}}=L\otimes_Z\widehat Z_\mi .
\end{equation}
Contracting an edge between two vertices of valences at least two
induces the identity under these identifications, up to the bar
orientation sign. With completed coefficients, restriction from the
continuous complex of the completed tree induces an isomorphism
on this cohomology.
\end{lemma}

\begin{proof}
For each vertex use its space of operations summed over colors, with
the unary output action on the left and input actions on the right.
Along an inner edge with unary algebra $B$ join the two modules by
the two-sided bar complex over $B$. Thus an edge with $j$ unary
vertices contributes $j$ copies of the unary algebra between the two
modules. Tensor consecutive entries over the product of the copies
of $\C$ belonging to the color idempotents, so the indices match.
Use the normalized bar complex by quotienting out identity insertions.
On each outer edge include a free last factor as well, giving the
bar resolution for its exterior action. Totalize these complexes by
summing in each homological degree. Call the resulting complex of
$D'$-modules $Q_\bullet$.

The outside free factors make each term projective, a sum of modules
$D'e$ for the outer color idempotents $e$. Applying
$\Hom_{D'}(-,L_{\mathscr E})$ removes the free factors and gives exactly
\eqref{eq:tree-cochain} with the differential $d_{\rm u}$. In this
description a unary map next to a vertex acts on its input or output
slot. At an exterior end it acts on the coefficient module. Two
successive unary maps on the same edge are multiplied. These are all
terms of the bar differential.

There is an augmentation $Q_\bullet\to L$ by substitution. First collapse
the outer resolutions, which are exact by the extra degeneracy inserting
the identity. On an inner edge starting at a lowest vertex, fix its
input colors. As a left $B$-module its output is a summand of a finite
sum of $Be$, by \ref{it:multi-rep}. The inner two-sided bar therefore
has homology just its ordinary balanced product. For $Be$ the balanced
product evaluates the parent module at $e$. Taking finite sums and the
representing retract gives the parent evaluated at the product of the
child inputs. By the compatibility in \ref{it:multi-rep} the map to the
contracted vertex is precisely this isomorphism. This argument includes
a child of valence zero. Successively collapsing from the leaves gives
$L$. These successive homology calculations are valid for the total
complex because there are finitely many edges and all bar degrees are
nonnegative. We have proved \eqref{eq:unary-tree}. For a specified
inner contraction, augment the bar on that edge and substitute the
two operations. This gives a comparison of the two resolutions over
$\id_L$, zero on positive bar degrees at that edge. Its dual is exactly
the indicated component of the differential. To check the chain
map at bar degree one on this edge, let $m$ be the parent label,
$a$ the unary label and $n$ the child label. The two faces give
$(ma)\otimes n-m\otimes(an)$, which vanishes after substitution.
Higher positive degrees still have a bar factor after taking a face.
At degree zero the outside actions commute with the substitution.
Thus the comparison is a lift of $\id_L$ between projective resolutions,
and any two such lifts are chain homotopic. In particular, after fixing
an exterior resolution of $L$, each contraction induces its identity
on Ext. The only sign is the one from ordering the suspended vertices.

For the continuous assertion let $S'=Z^{\otimes_\C(a+1)}$ and
let $\mathfrak n$ be the sum of the copies of $\mi$ in $S'$. The
completed tensor product of the exterior algebras is
$D''=\widehat S'_{\mathfrak n}\otimes_{S'}D'$. Indeed the sums of the
powers in the separate factors give a cofinal system with the powers
of $\mathfrak n$. All the completed vertex modules are inverse limits
of finite-dimensional vector spaces. In this category short exact
sequences split continuously as vector spaces. One can dualize to
ordinary vector spaces, split there and dualize back. In particular
completed tensor products over $\C$ are exact, and completed free
modules $D''e\widehat\otimes_\C V$ are projective for continuous
maps of such modules. The latter assertion follows by lifting a map
on the generating space $V$ through a continuous linear splitting.
The completed bar construction thus gives a projective resolution of
$\widehat L$ in this category. The argument with the outer degeneracy
and the inner finite retracts works verbatim, since completed tensor
product over $\widehat B$ with $\widehat B e$ again evaluates at $e$.

To compare with ordinary cochains, take a resolution $P_\bullet\to L$
by finite free $D'$-modules. It exists since $D'$ is finite over the
noetherian central ring $S'$ and $L$ is finite over $S'$. By flatness
$\widehat S'_{\mathfrak n}\otimes_{S'}P_\bullet$ resolves $\widehat L$,
since on $L$ all copies of $Z$ act through the same copy. Its continuous
dual into $\widehat L$ is exactly
$\Hom_{D'}(P_\bullet,\widehat L)$, by finiteness of each free basis.
Compare the ordinary bar resolution with $P_\bullet$ and the completed
bar resolution with the completed $P_\bullet$. The two maps from the
ordinary bar resolution into the completed $P_\bullet$ lift the same
augmentation $L\to\widehat L$. They are homotopic by ordinary
projectivity of the source. Thus the identification on finite free
resolutions computes the actual restriction map on cohomology.
\end{proof}

\begin{lemma}\label{lem:tree-unary-only}
For a tree consisting only of unary vertices, the cohomology of the
cochain complex with differential $d_{\rm u}$ commutes with the change
of coefficients $Z\to\widehat Z_\mi$. With completed coefficients it
is computed equally by continuous cochains of the completed algebra.
\end{lemma}
\begin{proof}
For each type this is the normalized Hochschild complex of its unary
algebra $B$ relative to the product of copies of $\C$ on the color
idempotents, with degree zero omitted. The full complex computes
$\Ext^\bullet_{B\otimes B^{\op}}(B,-)$ by the exterior bar resolution,
since the idempotent algebra is semisimple. The finite free comparison
in Lemma~\ref{lem:unary-tree} applies to this resolution, with one
input and one output. Its complexes on finite free resolutions commute
with completion of the coefficient module by flatness. The same holds
for the omitted degree-zero term, the sum of the diagonal corners.
The exact sequence with this quotient gives both assertions for the
truncated complex.
\end{proof}

\subsubsection*{Why only finitely many shapes contribute in a fixed degree}

Finiteness of the color list does not bound the number of slots in a
vertex. In particular tensoring an unrestricted product of cochain
spaces with $\widehat Z_\mi$ would not justify change of coefficients.
We use the following description of the associahedron.

\begin{proposition}\label{prop:associahedron}
For $p\geq2$ the planar rooted trees with $p$ ordered leaves and all
vertices of valence at least two index the nonempty faces of a convex
polytope. A tree with $r$ vertices indexes a face of dimension
$p-1-r$. The facets of that face are obtained by expanding a vertex
into two vertices of valence at least two.
\end{proposition}
\begin{proof}
\cite[Proposition~1(4)--(5)]{MTTV21}.
\end{proof}

\begin{lemma}\label{lem:tree-bound}
Give a tree $D$ the integer
$f(D)=\sum_{v\in D}|k_v-1|$, where $k_v$ is its valence. Cochains
vanishing for $f(D)<l$ form a complete decreasing filtration
$F^l C$. In the associated graded piece for $l$ the cohomology in
degree $n$ vanishes for $n<l$. It is finite over $Z$ for ordinary
coefficients, commutes with completion of the coefficients, and for
completed coefficients is computed by continuous cochains of
$\widehat{\mathscr B}$.
\end{lemma}
\begin{proof}
Expanding a vertex of valence $i+j-1$ into vertices of valences $i,j$
cannot decrease $f$, by the triangle inequality. Attaching a vertex
also cannot decrease it. Equality for an expansion holds if one of
$i,j$ is one or both are at least two. Equality for an attachment
requires a unary vertex. This describes the differential of the
associated graded. Completeness follows from the product convention
in \eqref{eq:tree-cochain}.

For $l=0$ use Lemma~\ref{lem:tree-unary-only}. For $l>0$ fix the
number $q$ of nullary vertices. Erase the unary vertices and replace
each nullary vertex by a marked leaf. Let $p$ be the number of leaves
of the resulting tree, counting the marks, and $r$ its number of
branching vertices. Counting the input edges at the branching vertices
gives $\sum_{k_v\geq2}(k_v-1)=p-1$. Consequently
\[
 l=q+p-1,\qquad r\leq p-1,\qquad
 \#\{\text{external inputs of the original tree}\}=p-q .
\]
In particular $p=1$ gives the single marked edge, with $r=0$ and
$q=1$. Fix the positions of the marks and the external types. The
intervening types are forced. A module input has to be last, and a
nullary operation has kernel output.

Filter this associated graded complex further by $r$. The first
differential is $d_{\rm u}$. By Lemma~\ref{lem:unary-tree} its cohomology
in unary degree $j$ depends only on the outer profile, independently of
the shape. The next differential expands a vertex into two positive
branching vertices. It is the incidence differential on the faces of
Proposition~\ref{prop:associahedron}, with this constant coefficient
group. Indeed each allowed edge contraction occurs once and acts by
the identity up to sign by Lemma~\ref{lem:unary-tree}. The signs can
also be checked without choosing orientations in advance. Two
successive contractions in opposite orders give opposite incidence
products by the suspended rule. For a fixed refinement the expansions
from the corolla are indexed by orders on its inner edges. Any two
orders differ by adjacent interchanges. The ratio with the cellular
incidence signs is therefore independent of the order. Rescaling each
face by that ratio identifies the two differentials.

The correspondence uses ordinary cellular chains, with no augmentation.
In fact a contraction involving a marked nullary vertex and a branching
vertex strictly lowers $f$, and so it supplies no extra face in this
graded piece. The cellular chains of the convex polytope have homology
only in dimension zero. For $p=1$ use a point. Hence only $r=p-1$ remains,
and the total cochain degree is
\[
 n=r+q+j=l+j.
\]
There is no further differential in this filtration. In each fixed
$l$ there are finitely many choices of $p,q$, marks, types and reduced
shapes. The finite free resolutions in Lemma~\ref{lem:unary-tree}
give finite $Z$-modules in every cohomological degree and commute with
the flat change of coefficients. The same lemma identifies the maps
from continuous cochains. This proves all the assertions.
\end{proof}

\begin{proposition}\label{prop:tree-detection}
For the relative cochains and every $n$, the first of the following
maps is injective and the second is surjective.
\begin{align*}
 H^n C_{\rm rel}(\mathscr B,\mathscr B)
 &\longrightarrow\prod_{\mi}
 H^n C_{\rm rel}(\mathscr B,\widehat{\mathscr B}_\mi),\\
 H^n C_{\rm rel}(\widehat{\mathscr B}_\mi,\widehat{\mathscr B}_\mi)
 &\longrightarrow H^n C_{\rm rel}(\mathscr B,\widehat{\mathscr B}_\mi).
\end{align*}
\end{proposition}
\begin{proof}
First omit the relative condition. Lemma~\ref{lem:tree-bound} gives
the change of coefficients and the comparison with continuous cochains
on every finite filtration quotient, by the exact sequences of
successive quotients. To pass to the limit, let $C_l=C/F^l C$. The
kernel of $C_{l+1}\to C_l$ has zero cohomology below degree $l$.
Thus for $l>n+1$ the maps on $H^{n-1}$ and $H^n$ are isomorphisms.
The transition maps are surjective on cochains. Completeness and the
inverse-limit exact sequence give
\[
 0\longrightarrow\varprojlim\nolimits_l^1 H^{n-1}(C_l)
 \longrightarrow H^n(C)
 \longrightarrow\varprojlim\nolimits_l H^n(C_l)\longrightarrow0 .
\]
The left term vanishes by stabilization, and the right term is already
$H^n(C_{n+2})$. This works for each of the three complexes under
comparison. Thus the comparison in degree $n$ reduces to the finite
quotient, and $H^n(C)$ is finite over $Z$ for ordinary coefficients.

Apply this calculation also to the single color $\one$. Its products
are represented by $\one$, so both hypotheses are still valid. Take
kernels of the degreewise surjective restrictions, using the long exact
sequence and flatness. The resulting relative cohomology is finite over
$Z$, its coefficient change is tensor product with $\widehat Z_\mi$,
and restriction from the continuous relative cochains is an isomorphism
on cohomology. Completion at all maximal ideals detects a nonzero element
of a finite module. Finally the continuous restriction factors through
the second arrow of the statement, proving surjectivity.
\end{proof}

\subsubsection*{From the cochains to a coherent comparison}

We record the passage from the linear calculation to operations on
complexes. Throughout, $P=\C[u,u^{-1}]$, $|u|=2$. All splits of
complexes in this argument can be made $P$-linearly by working in the
two parities. We use fixed colors, allowing distinct names for the same
object. Zero objects can be omitted from a list of generators.

\begin{lemma}\label{lem:tree-model}
Let $\mathscr D$ be a system of complexes \eqref{eq:multi} with
coherent substitutions over $P$ and with cohomology
$\mathscr B\otimes P$. Assume the unary identities of the colors are
nonzero in cohomology. Suppose a comparison from the strict cohomology
system on the color $\one$ to $\mathscr D|_{\one}$ inducing the identity
is specified. There is a minimal model with the following description.
\begin{enumerate}
\item On the suspended spaces $(\mathscr B\otimes P)[1]$ the differential
of the tree cooperad is $b=b_2+b_3+\cdots$, $b^2=0$. Here $b_i$
contracts a connected subtree on $i$ vertices and $b_2$ is substitution.
On desuspending, the $i$-vertex operations have degree $2-i$.
The operations for $i>2$ are normalized and vanish on the specified
single-color subsystem.
\item A coherent map from this model to a strict system $\mathscr E$
can be represented by a cooperad map $F$ with $b'F=Fb$, where $b'$
uses the differential and substitutions of $\mathscr E$. Its projection
to corollas consists of maps $f_i$ on $i$ vertices of degree $1-i$
before suspension, normalized for $i>1$. If the restriction of the
map to the single-color subsystem is homotopic to a given strict map,
we may take that restriction to be the strict map.
\end{enumerate}
An isomorphism of minimal models by such a map gives an equivalence
of the original systems of operations.
\end{lemma}

\begin{proof}
We explain the resolutions involved. The tree conventions are those
of \cite[\S4, in particular Example~4.7 and Definition~4.9]{vdL04},
with edges colored and inputs ordered. We give details also for the
units and the prescribed restriction.

For fixed colors one can compute coherent systems by localizing
ordinary dg operads at termwise quasi-isomorphisms. Here is the
free-object argument for the ordered version of this description
(cf.\ \cite[Corollary~5.1.9 and Proposition~5.2.2]{CH19}).
The free system on a collection is the sum over planar trees of
the tensors of the collections at the vertices, with an empty edge
for each identity. There are no automorphisms of a planar tree
fixing its ordered structure. Consequently this formula preserves
quasi-isomorphisms and computes the derived free system. In the dg
model the free and forgetful adjunction transfers the model structure
with surjections as fibrations and termwise quasi-isomorphisms as weak
equivalences. Indeed the lifting factorizations are obtained by freely
adjoining generators for the individual profiles, using the generating
cofibrations and trivial cofibrations of complexes. We verify the
quasi-isomorphism condition for the latter extensions before using
the hypothesis on the identities of $\mathscr D$.

Let $\mathscr O$ be any unital dg operad on the fixed colors. Write
$F$ for the free operad functor and consider $\mathscr O\to
\mathscr O\amalg F(V)$, where $V$ is any direct sum of pairs
$P e_i\to P f_i$ with $d e_i=f_i$, $d f_i=0$ and $|f_i|=|e_i|+1$.
Each pair may have any allowed profile, including a nullary one.
These are the pushouts for sets of generating trivial cofibrations.
If $1_c=0$ for a color $c$, every operation having $c$ at an input
or output is zero by substitution of $1_c$. This holds in the
extension as well. Omit these profiles and their generators.

For each remaining color choose a complement to $P1_c$ in
$\mathscr O(c;c)$ as graded $P$-modules, using a basis in each parity.
A chain complement need not exist. For instance in the unary algebra
$\bigwedge_P(h)$ with $|h|=-1$ and $dh=1$, a chain projection fixing
the unit would send the boundary $dh$ to a nonzero class.
Let $\overline{\mathscr O}$ denote the collection of complexes
obtained by quotienting out $P1_c$ in each such unary profile and
leaving all other profiles unchanged.

As graded modules the extension is a sum over reduced planar trees.
Compose each maximal connected subtree of old vertices in $\mathscr O$.
Expand any resulting unary endomorphism in the chosen splitting and
replace its identity term by an edge with the indicated scalar.
Thus no two old vertices are adjacent and the remaining old labels
are representatives in the graded complements wherever a splitting
was made. This reduction is inverse to sending a reduced tensor to
its composite in the extension. Indeed the only relations besides
multilinearity are substitution among old labels and the unit laws.
The composite on a connected old subtree is unchanged by performing
any of its substitutions first, by graded associativity and interchange,
and inserting an identity leaves its reduction unchanged. These
arguments include a subtree whose entire value is an identity.

Let $C_p$ be the summand with $p$ new vertices. The differential
preserves $p$ and $C_0=\mathscr O$. For $p>0$ let $F_q C_p$ consist of
trees with at most $q$ old vertices, starting with $F_{-1} C_p=0$.
The component of an old differential in $P1_c$ deletes a vertex
and lowers $q$. Thus for the set $\mathcal R_{p,q}$ of reduced trees
with exactly $p$ new and $q$ old vertices in a given profile we have
\[
 F_q C_p/F_{q-1} C_p
 \simeq \bigoplus_{D\in\mathcal R_{p,q}}\ \bigotimes_{v\in D} L_v,
 \qquad L_v=
 \begin{cases}
 V(v)&\text{at a new vertex},\\
 \overline{\mathscr O}(v)&\text{at an old vertex}.
 \end{cases}
\]
Here each label is taken in the profile at $v$, and the tensor product
over $P$ carries the ordinary tensor differential.

Order vertices starting at the root and visiting the input subtrees
from left to right. At the first new vertex, say the $j$th, apply
$h_V(f_i)=e_i$, $h_V(e_i)=0$. On a homogeneous tensor of labels
$a_1,\ldots,a_{p+q}$ multiply this operation by
$(-1)^{\sum_{l<j}|a_l|}$. The resulting homotopy $H$ is $P$-linear
since $u$ is even. In $dH+Hd$ the terms at other vertices cancel
by the Koszul sign, and at the $j$th vertex
$d h_V+h_Vd=\id$. Hence every successive quotient is contractible.
The exact sequences of finite filtration stages give acyclicity
for every finite $q$, then for their increasing union by exactness
of filtered colimits. Summing over $p>0$ proves the required
quasi-isomorphism. The same exactness applies to successive unions
of free extensions, since every tree uses only finitely many labels.

For clarity, the free resolution comparing the two descriptions has
terms $(FU)^{j+1}D$, with $F$ free and $U$ forgetful. The degeneracies
insert the identity of the free construction. After forgetting, its
augmentation is split by an extra degeneracy. In the dg model this is
a resolution by free objects with split generating degeneracies.
Its skeletal realization computes the derived realization, since the
latching inclusions are free extensions on the nondegenerate generators.
Forgetting computes the realization on collections. On each finite
tree the shuffle map from the tensor of the realizations of the
label complexes to the realization of their diagonal tensor product
is a quasi-isomorphism. Equivalently the free monad preserves
sifted homotopy colimits, by its tree formula. The identical resolution
in complexes up to quasi-isomorphism thus has the same monad, with
multiplication grafting trees. The free resolutions give the comparison
on maps by free adjunction in each degree and totalization. Conversely
realizing the free resolution of a coherent system on the dg side
recovers it after passage to complexes up to quasi-isomorphism. This
justifies the use of strict targets and derived maps, including with a
fixed list of profiles.

For an explicit free resolution use the cobar construction on the tree
cooperad with differential $b$. A generator is a tree with suspended
labels desuspended once at the output. Its differential is the sum of
the internal differential, the contractions specified by $b$, and
the terms cutting an inner edge to form a substitution of two generators.
The cut and contraction have opposite signs for a tree with two vertices.
The square vanishes. The terms with two cuts cancel in pairs, those
with a cut and a contraction cancel by the coderivation rule, and the
terms with two contractions give $b^2$. Identify a corolla labeled by
a unary identity with the corresponding operadic identity and discard
larger generators containing a unary identity. This is a differential
quotient, by cancellation at the two sides of an identity, including
the cut term when the identity is extremal. More explicitly, at an
interior unary identity the contractions on its two incident edges
give the same tree with opposite suspension signs. At an outer end
the cut isolates the identity corolla and gives the contraction with
the opposite sign. Every other cut leaves an identity in a larger
generator. The empty product is a nullary vertex, so none of these
relations deletes it.

For the dg operad with cohomologically nonzero identities in the lemma,
take $b=b_1+b_2$. The augmentation of this
resolution to it is a quasi-isomorphism. To check this, filter a
composite of generators by the number of original vertices after
grafting. On the associated graded an inner edge is either cut or
uncut. The differential besides the differential of the labels
changes an uncut edge to a cut one. Thus for a fixed grafted tree
one obtains a tensor of the two-term complexes
$\C\xrightarrow{1}\C$, one for each inner edge, with the label
complexes. For the identity normalization choose a chain complement
to each unary identity line. Such a complement exists since the
identity represents a nonzero cohomology class. In the cut-edge
calculation a tree using an identity label has either been discarded
or represents a composite with fewer vertices. Only corollas and the identities survive.
The filtration is increasing and exhaustive, and the assertion follows
on successive finite stages and then by union. The same argument
shows that a map of tree models inducing quasi-isomorphisms on the
one-vertex complexes induces a quasi-isomorphism on their cobar
constructions. To see cofibrancy, order the free generators by
vertex number. Apart from the differential on their
label complexes their differentials use only earlier generators.
For a subsystem on one color the inclusion of resolutions is a
relative free extension in this order, adjoining all remaining
generators. This uses trees with all their edges of the specified color
for the subsystem, even when a larger tree has that color on its
outer edges.

\smallskip
\noindent\emph{Transfer relative to the unit.}
Choose representatives of cohomology in a strict model, including
representatives of the identities. Take on the
specified subsystem a map of the free resolution just described
representing the given comparison. Use its representatives and its higher components there.

To extend the transfer, suppose the components
of a map $I$ to the strict model and the operations of the source have
been constructed through $n-1$ vertices. The map on all trees is
given by summing over partitions into connected subtrees and applying
one component on each block. Set the unknown $n$-vertex terms to
zero for this step. The defect $E=b'I-Ib$ satisfies
\[
 b'E+Eb=(b')^2I-b'Ib+b'Ib-Ib^2=-Ib^2 .
\]
By induction the projections of $E$ to corollas vanish below size $n$.
In a partition with more than one block the marked block on which
$E$ acts is smaller than $n$. Thus at size $n$ only the differential
of the corolla projection remains on the left, and the right side
is $-I_1(b^2)_n$. Passing to cohomology kills the left side. The map
$I_1$ induces an isomorphism and $(b^2)_n$ is independent of $b_n$
because $b_1=0$. Hence $(b^2)_n=0$. The defect is a cycle. Choose
$b_n$ to be its cohomology class via $I_1$ and solve for $I_n$ by
taking a primitive of the remaining boundary with the opposite sign.
For $n=2$ this gives the prescribed substitutions. On the specified
subsystem the map already chosen solves these equations with no
higher source operations. On a unary identity the equations reduce
to the lower equations by the cancellation above. This gives the
normalized transfer on all trees. Its cobar map to the strict model
is a quasi-isomorphism by the cut-edge filtration.

Finally a map out of this free resolution is exactly the choice of
the $f_i$ in the statement. The differential on a generator says
$b'F=Fb$ after projection to one vertex. If the given restriction is
homotopic to a strict map, lift this homotopy along the relative free
extension. Explicitly use the path object
$\mathscr E\otimes\C[t,dt]$ with $d(t)=dt$. Evaluation at $0$ is
a surjective quasi-isomorphism by integration of polynomials.
To see the extension explicitly, let $V$ be the next complex of free
generators in a fixed profile, with the previously treated terms of
its differential denoted by $q$. Thus $d(v)=d_Vv+q(v)$ and
$dq+qd_V=0$. Let $H$ be the path already defined on the earlier
generators. Choose a graded lift $s$ on $V$ with the required value at
$t=0$. The defect $d s-s d_V-Hq$ vanishes at $0$ and is a degree-one
cycle in $\Hom_P(V,\ker(\operatorname{ev}_0))$, by the identity for $q$.
For a homogeneous label $e$ the integration homotopy kills
$e\otimes p(t)$ and sends $e\otimes p(t)\,dt$ to
$(-1)^{|e|}e\otimes\int_0^t p(r)\,dr$. Its graded commutator with
the differential is the identity minus constant extension of the
value at $0$. Postcomposition therefore contracts the indicated Hom
complex. Subtracting a primitive from $s$ gives the required extension
without changing either the initial value or the prescribed subsystem.
Evaluation at $1$ gives the asserted map. This proves both parts.
\end{proof}

Here is how the two comparisons of Proposition~\ref{prop:tree-detection}
enter the obstruction argument. Write $H^n(A;D)$ for relative cohomology
of trees with labels in $A$ and values in $D$. For one maximal ideal
abbreviate $B=\mathscr B$ and $B'=\widehat{\mathscr B}_\mi$. The diagram is
\[
 \begin{CD}
 H^n_{\rm cts}(B';B') @>>> H^n(B';B')\\
 @V{\sim}VV                  @VV{\mathrm{res}}V\\
 H^n(B;B')             @=    H^n(B;B').
 \end{CD}
\]
The top map forgets continuity. The vertical maps restrict the labels
without changing the values. In particular the right arrow is surjective,
so a correction to a local comparison can be made on its target. In the
other direction the maps changing only the values give an injection
$H^n(B;B)\hookrightarrow\prod_\mi H^n(B;\widehat B_\mi)$. This detects
the global obstruction once the lower terms of the local comparisons
have been removed. No commutation of completion with an infinite product
of cochains is used.

\begin{theorem}\label{thm:tree-descent}
Let $\mathscr D$ have cohomology $\mathscr B\otimes P$ as in
Lemma~\ref{lem:tree-model}, with \ref{it:multi-finite} and
\ref{it:multi-rep}. Prescribe an identification on the color $\one$
as in that lemma. For every closed point $\mi$ suppose there is a
coherent map
\[
 \mathscr D\longrightarrow\widehat{\mathscr B}_\mi\otimes P
\]
to the strict completed system inducing completion on cohomology.
Suppose its restriction under the prescribed identification is
homotopic to the ordinary completion map on the single color.
Then there is an equivalence
$\mathscr B\otimes P\simeq\mathscr D$ inducing the identity on
cohomology and the prescribed identification on $\one$.
\end{theorem}

\begin{proof}
Use Lemma~\ref{lem:tree-model} and take the local maps to be strict on
the specified color. We argue by induction on the number of vertices,
as for Proposition~\ref{prop:formal-descent}. Assume $b_i=0$ for
$3\leq i<n$. Projecting $b^2=0$ at size $n+1$ gives $[b_2,b_n]=0$.
For odd $n$ the operation is zero by parity. For even $n$ the
desuspended operation is an ordinary relative cocycle in degree $n$
times $u^{1-n/2}$. We show that its class vanishes.

Fix $\mi$. Write $F$ for the corresponding local map and $b'$ for
the target bar differential. We first remove $f_j$ for
$2\leq j\leq n-2$, in that order. Once the preceding components have
been removed, the equation $b'F=Fb$ at size $j+1$ gives the relative
cocycle condition for $f_j$, with coefficients through $f_1$.
Only odd $j$ can occur, with factor $u^{(1-j)/2}$. By
Proposition~\ref{prop:tree-detection} its negative class extends to
a normalized relative cocycle on the completed operad. After restoring
the period this cocycle gives a degree-zero coderivation commuting
with $b'$. It decreases vertex number by $j-1$, so its exponential
is finite on each tree. It respects the cooperad structure because
the coderivation rule gives the exponential in every factor of every
decomposition by the multinomial formula. Postcomposing $F$ with
this automorphism makes $f_j$ a coboundary and leaves the lower
components and the specified restriction unchanged.

Here is an explicit homotopy removing that coboundary. Take a normalized
relative primitive in size $j-1$ with the sign for the negative
coboundary. As a suspended map $h$ it has degree $-1$. Starting with
$F(0)=F$, let $H(t)$ be given by the partition formula for $F(t)$,
using $h$ on exactly one block and $F(t)$ on the others. Solve on the
corolla projections
\begin{equation}\label{eq:tree-flow}
 \frac{dF(t)}{dt}=b'H(t)+H(t)b .
\end{equation}
Since neither differential has a unary part, this determines each
component by integrating a polynomial in smaller components. The
identity holds on all projections. Indeed differentiating a partition
marks one block, and the coderivation rule on the right gives the
same sum, with the terms on unmarked blocks cancelling by
$b'F(t)=F(t)b$ in smaller sizes. In turn the derivative of
$b'F(t)-F(t)b$ is zero by \eqref{eq:tree-flow} and the two square-zero
identities. This proves both equations inductively, starting at one
vertex. The first change is the indicated coboundary at size $j$.
Evaluation at $t=1$ removes it. All changes are zero on the specified
color.

In size $n$ the map equation now expresses $f_1 b_n$ as the
differential of $\pm f_{n-1}$. The injection in
Proposition~\ref{prop:tree-detection} gives a global normalized relative
primitive. Conjugate the source differential by the exponential of
the corresponding degree-zero coderivation in size $n-1$, taking
the sign that cancels $b_n$. Its commutator with $b_2$ is the required
change and all further commutators have larger size. Precompose the
local comparisons by the inverse change of model. This starts the
next induction. Each tree is affected by only finitely many changes,
so their composite gives the claimed equivalence. In particular the
choices of primitives made at different points need not agree.
\end{proof}

\section{Symmetric flags, purity and the local comparison}\label{sec:local}

\subsection{The two completions of a mapping algebra}\label{sec:two-completions}

We shall compare the maps between the completed objects in two
ways. First we use central torsion to complete each space of maps over
$Z$. Then we identify the torsion categories with summands of categories
of equivariant $D$-modules. In the latter description periodization
involves a product of ordinary Ext groups. Keeping these two operations
separate will allow us to apply Theorem~\ref{thm:tree-descent} to a
single system of maps, including the maps on the unit.

\begin{lemma}\label{lem:torsion-end}
Let $\Dcal$ be a presentable stable $Z\otimes P$-linear category and let $M$ be compact.
Assume that $H^i\REnd(M)$ is finite over $Z$ for $i=0,1$. Let $\Gamma_\mi$ be the right
adjoint projection to the subcategory of objects vanishing after inverting any generator
of $\mi$. The algebra map induced by the projection satisfies
\[
 H^i\REnd(\Gamma_\mi M)
   \simeq H^i\REnd(M)\otimes_Z\widehat Z_\mi
\]
in every degree, with the original map given by completion.
\end{lemma}

\begin{proof}
Write $\mi=(z_1,\ldots,z_a)$ and let $K_n$ be the tensor product over $Z$ of the
complexes $[Z\xrightarrow{z_j^n} Z]$ in degrees $-1,0$. The map $K_{n+1}\to K_n$
uses multiplication by $z_j$ in degree $-1$ and the identity in degree zero on each
factor. The colimit of the duals is the tensor product of the fibers of
$Z\to Z[z_j^{-1}]$. Hence
$\Gamma_\mi M=\colim_n K_n^\vee\otimes_Z M$. Indeed this object is torsion, and the
cone of its map to $M$ is built from localizations, which receive no
maps from torsion objects. Adjunction moves the torsion projection off
the target. Mapping out of the colimit and using duality of the finite
Koszul complexes now give
\begin{align*}
 \RHom(\Gamma_\mi M,\Gamma_\mi M)
   &\simeq\RHom(\Gamma_\mi M,M)\\
   &\simeq \lim_n\RHom(K_n^\vee\otimes_Z M,M)\\
   &\simeq \lim_n(K_n\otimes_Z\REnd(M)).
\end{align*}
The map from $\REnd(M)$ comes from the degree-zero inclusions
$Z\to K_n$. If the ideal is zero the empty tensor product is $Z$.

For a finite $Z$-module $L$, the inverse systems $H^{-i}(K_n\otimes_Z L)$ are
pro-zero for $i>0$. To see this, fix $n$ and let $C$ be the cycles in degree $-i$
of $K_n\otimes_Z L$, a submodule of $L^{\binom ai}$. The image from level $n+b$ lies
in $C\cap\mi^b L^{\binom ai}$. By Artin--Rees this lies in $\mi^{b-c} C$ for a
constant $c$ independent of $b$. Every $z_j^n$ is null-homotopic on $K_n$, so for
$b$ large this image consists of boundaries. In degree zero we obtain the quotients
by $(z_1^n,\ldots,z_a^n)$, cofinal with the $\mi$-adic quotients. Now filter by the
Koszul degrees and apply this calculation to each $H^j\REnd(M)$. There are only
$a+1$ columns even for a periodic complex. The inverse systems of the other columns
are pro-zero, the quotient column has surjective transition maps, and the derived
inverse limit has the claimed cohomology. The isomorphism respects products since
multiplication is $Z$-bilinear and continuous for the $\mi$-adic filtrations in
each variable, and the original cohomology is dense.
\end{proof}

\begin{lemma}\label{lem:prodperiod}
Let $L$ be a bounded regular holonomic equivariant $D$-module complex on a
finite union of quotients of smooth complex varieties by linear algebraic groups.
Use the usual presentable category of $D$-modules and its extension of scalars
to $P$. Suppose that the ordinary dg algebra
$D=\REnd(L)$ is formal. Then the endomorphism algebra of $L\otimes P$ is formal
over $P$, and in degree $i$ its cohomology is
\[
 \prod_{j\in\Z}\Ext^{i+2j}(L,L)u^{-j}.
\]
\end{lemma}

\begin{proof}
Let $v=u^{-1}$, so $|v|=-2$. For $J=\Z$ or $\Z_{\geq0}$ we claim that
the natural map $\bigoplus_{j\in J}L[2j]\to\prod_{j\in J}L[2j]$ is an
equivalence before taking maps out of $L$. We check this by smooth descent.
Use a smooth affine atlas
and refinements by smooth affine varieties in its nerve. At each level a smooth
inverse image of $L$ is bounded, and on a smooth affine variety $D$-modules are
modules over the ring of differential operators. Products of modules are exact.
Thus the indicated sums and products agree there, since only finitely many
cohomology groups contribute in each degree. The maps of the nerve preserve
the sums, and the same argument identifies them with the products after
pullback. The systems of levelwise products consequently represent the products
in the descent category. In particular $L\otimes\C[v]$ is the inverse limit of
$L\otimes\C[v]/(v^n)$ on underlying objects.

Extension of scalars gives a map of associative algebras
\[
 \REnd_{\C[v]}(L\otimes\C[v])\longrightarrow
       \lim_n\bigl(D\otimes\C[v]/(v^n)\bigr).
\]
The algebra on each finite quotient has this form by free-module adjunction and
finite direct sums. The same adjunction on the left, followed by preservation of
limits by $\RHom(L,-)$, proves that the map is an equivalence. After inverting
$v$, the natural map from the localized endomorphism algebra to
$\REnd_P(L\otimes P)$ is an equivalence as well. Indeed, by the
sum-to-product comparison and free-module adjunction the latter has
cohomology $\prod_{j\in\Z}\Ext^{i+2j}(L,L)v^j$ in degree $i$.
Since $\Ext^k(L,L)$ vanishes below a fixed bound, only finitely many
negative indices are needed in any one degree. This is precisely
localization at $v$. Substituting
the formal model for $D$ in the finite quotients gives the asserted algebra with
zero differential. Products are well defined because only finitely many pairs of
nonzero Ext degrees contribute to any fixed Ext degree.
\end{proof}

\subsection{Removing the nonsemisimple odd classes}

We return to $Z=\OO(T)^W$. The invariant functions of $a^2$ give a central
$Z$-action before and after the Tate construction. They come from $[G/G]$
with its conjugation turn, so they act equivariantly on the diagonal.
Let $\mi$ correspond to a semisimple conjugacy class $[b_1]$ in $G$.
We use $\Gamma_\mi$ for the projection of Lemma~\ref{lem:torsion-end} on
the full and partial flag parameter stacks. We will also use it on
$V_{P_I}$ and $V_{L_I}$ via the map of invariant rings to the Levi,
keeping the actual square in $G$. The rings for the full Cartan and the
Levi invariants are finite over $Z$.

For any of these stacks the torsion subcategory is generated by the
images of equivariant bounded coherent complexes supported on the
classical fiber over $\mi$. In fact if $K_1$ is the Koszul complex of
a generating set of $\mi$, the objects $K_1\otimes F$ for compact
generators $F$ generate the torsion subcategory. This follows from the
formula for $\Gamma_\mi$ in Lemma~\ref{lem:torsion-end}, using successive
triangles for powers of the generators. The objects just listed are
supported on the fiber. Conversely an equivariant coherent sheaf supported
there is killed by a power of $\mi$, also in the equivariant heart because
its mapping spaces in that heart are discrete. A bounded complex has a
finite such Postnikov tower. This argument works with the generation of
compact objects up to retracts throughout.

The next lemma proves the vanishing needed to replace this fiber by a
finite collection of formal neighborhoods. For an affine algebraic group
$C_0$ let $BC_0$ be its classifying stack. A central element $c$ defines
a circle action on it by the homomorphism $\Z\to C_0$, $1\mapsto c$.
Its full turn is the corresponding central automorphism.

\begin{lemma}\label{lem:central-unip}
If the unipotent part of $c$ is nontrivial, the image of $u$ in
$H^\bullet(\RR\Gamma(BC_0,\OO)^{hS^1})$ is nilpotent. In particular
the equivariant structure sheaf is zero after inverting $u$.
\end{lemma}

\begin{proof}
Let $D_c$ be the Zariski closure of the group generated by $c$. It is
central and is the product of a diagonalizable group and one copy of
$\bG_a$. Indeed both Jordan factors belong to the closed subgroup, and
the logarithm of the unipotent part generates a one-dimensional
additive subgroup. The map $\Z\to D_c$ has nonzero additive projection.
Consequently restriction gives a quasi-isomorphism
\[
 \RR\Gamma(BD_c,\OO)\longrightarrow C^\bullet(B\Z,\C).
\]
The diagonalizable factor has exact invariants and the cohomology of
$\bG_a$ is exterior on its additive coordinate in degree one, by the
one-dimensional Lie cochain complex. The target is also exterior in
cohomology, and the degree-one map is nonzero by the additive projection.
Restriction is equivariant for translations by $S^1=B\Z$, so the
homotopy invariants on the left are $\C$, since translation on $S^1$
has contractible homotopy quotient.

Let $q_0:BC_0\to B(C_0/D_c)$ be the central gerbe. The base has trivial
circle action. The unit map
$\OO\to(\RR q_{0*}\OO)^{hS^1}$ is an isomorphism. Indeed after pullback
to the point atlas it is the preceding calculation. Flat base change for
the gerbe is the ordinary group cochain calculation on a trivialization.
The bounded below cochains also allow passage of the flat pullback through
the tower for circle invariants, degree by degree. Taking global sections,
which commute with limits, gives
\[
 \RR\Gamma(BC_0,\OO)^{hS^1}
       \simeq \RR\Gamma(B(C_0/D_c),\OO).
\]
The latter is cohomologically bounded. The reductive quotient has exact
invariants in characteristic zero and the unipotent radical has a Lie
cochain complex of finite length. This proves nilpotence of the class in
degree two. Since this is the action of $u$ on the unit, inversion kills
the unit and every object on which it acts.
\end{proof}

\begin{lemma}\label{lem:semisimple}
For the torsion subcategory just described it suffices to take the
equivariant bounded coherent complexes supported over semisimple odd
conjugacy classes. These classes are finite in number, and different
classes give orthogonal summands.
\end{lemma}

\begin{proof}
First use the ambient odd group $G\tau$. If an odd element has
semisimple part $s$, the semisimple part of its square is $s^2$.
Conjugate this square to $b_1$. If one solution $s$ exists, the others
are $gs$ with $g\in G_{b_1}$ and
$g\Ad(s)(g)=1$. The action of $\Ad(s)$ on $G_{b_1}$ is an involution.
The orbits for twisted conjugation on this solution scheme are open.
In fact at a solution the tangent condition translates to the negative
eigenspace of the involution $\Ad(gs)$, and the differential of the orbit
map is $1-\Ad(gs)$ onto that space. Since the orbits are smooth and locally
closed, equality with the tangent dimension makes the scheme smooth
there and the orbit open. The scheme is of finite type, so this open
cover by disjoint orbits is finite. Each solution is semisimple,
since its unipotent part has square one in characteristic zero.
The centralizer $G^s$ is reductive, possibly disconnected, and has
finitely many unipotent classes. Indeed unipotents lie in its identity
component, by the one-parameter subgroup obtained from the logarithm,
and we use finiteness of nilpotent orbits for a reductive Lie algebra.
Thus the entire classical fiber in the odd quotient is stratified by
finitely many classes.

Over the orbit of a nonsemisimple $a$, the odd quotient is $BC_0$ with
$C_0=Z_G(a)$. The boundary turn there is $a^2$, whose unipotent part is
nonidentity. Pulling back the unit of Lemma~\ref{lem:central-unip} to
the classical inverse image of the orbit kills every equivariant sheaf
on it after inverting $u$. This uses only the equivariant map to the odd
orbit, so also applies to the stable-parabolic incidence.

For the passage to supports, let $S$ be the closed union of classes
still under consideration. If it contains a nonsemisimple class, choose
one, $\mathcal O$, maximal for the closure order. It is open in $S$.
Remove $S\setminus\mathcal O$ from the base. On the resulting open a
bounded coherent complex supported over $S$ is built by its Postnikov
and ideal filtrations from sheaves on the reduced inverse image of
$\mathcal O$. Both filtrations respect the circle, as in
Lemma~\ref{lem:localization}. The restriction is consequently zero
after inverting $u$. The same lemma places the complex in the thick
subcategory supported over $S\setminus\mathcal O$. This decreases
the number of classes. The semisimple classes are closed, and every
other class contains its semisimple class in its closure by contraction
of the unipotent part in $G^s$. Repeating the argument
leaves just those closed classes. They are disjoint, so the supported
categories are orthogonal.

For the Levi the same proof applies to the finitely many possible
semisimple squares in the Levi. For the stable $I$-parabolic the
semisimple classes over an ambient $s$ are indexed by the $G^s$-orbits
of $s$-stable parabolics of this type. There are finitely many, since
on the smooth fixed locus the infinitesimal orbit map surjects onto
the invariant tangent space by exactness of invariants for the closure
of the semisimple cyclic group. Hence all orbits are open and closed
there. This also gives the asserted separation in the parabolic case.
\end{proof}

\subsection{The slice and its circle action}

Let $U$ be one of $G,P_I,L_I$, with its odd component, and let $F$ be a
smooth projective $U$-variety. In this subsection $F$ is a full or partial
flag variety for $G$, or the full Levi flag variety for $P_I$ or $L_I$.
The radical of $P_I$ acts trivially on the Levi flags. Write
$\mathcal L X=\operatorname{Map}(S^1,X)$ and let $\widehat{\mathcal L}X$
denote its completion at the constant loops. We use the presentation
\begin{equation}\label{eq:odd-pullback}
 V(U,F)=[U\tau/U]\dprod_{[U/U]}\mathcal L[F/U].
\end{equation}
The first arrow to $[U/U]$ is the square, the second forgets the flag.
For $P_I$ this presentation follows by first choosing the stable parabolic.
A Borel inside it is a Levi Borel with the unipotent radical included.
The condition on the square inside the parabolic is the inverse image of
the condition on its Levi projection.

Fix a semisimple odd element $s_0$ and write
\[
 b_0=s_0^2,\qquad K_U=Z_U(s_0),\qquad
 X(U,F,s_0)=[F^{b_0}/K_U].
\]
The fixed locus in this formula is classical. It is smooth by linearization
in the completed local rings for the action of the diagonalizable closure
of $\langle b_0\rangle$. The element $b_0$ is central in $K_U$ and acts
trivially there on $F^{b_0}$. In particular its gauge gives a second
circle action on $X(U,F,s_0)$ and hence on its loops. By rotation shifted
by $b_0$ we mean the diagonal of ordinary rotation and this second action.

\begin{lemma}\label{lem:slice}
The completion of \eqref{eq:odd-pullback} over the odd orbit of $s_0$ is
$\widehat{\mathcal L}X(U,F,s_0)$ with rotation shifted by $b_0$. This
identification commutes with flag projections. It also commutes with the
maps induced by the inclusions of the Levi and the parabolic when $s_0$
belongs to the smaller odd group.
\end{lemma}

\begin{proof}
Write $\mathfrak u_0=\Lie U$ and $\mathfrak k_0=\Lie K_U$. The map
$[K_U/K_U]\to[U\tau/U]$ given by $z\mapsto s_0z$ identifies the completion
at $1$ with the indicated odd completion. Indeed, before dividing by $U$,
use $U\times^{K_U}K_U\to U\tau$. It identifies the zero orbit with the
orbit of $s_0$. In tangent spaces the orbit directions map by
$1-\Ad(s_0)$ on $\mathfrak u_0/\mathfrak k_0$, and the slice directions
map by the inclusion of $\mathfrak k_0$. They are complementary since
$\Ad(s_0)$ is semisimple. Thus the map is étale along the orbit, proving
the assertion also for the nonreductive parabolic. The square is now
$b_0z^2$. The map $z\mapsto w=z^2$ is an equivariant formal isomorphism
at $1$ since its differential is $2\id$.

The derived condition $b_0w x=x$ on $F$ reduces, over this formal base, to
$w x=x$ on $F^{b_0}$. In fact the latter derived fixed locus maps naturally
to the former. It is an isomorphism on reduced points. The relative
tangent comparison in the normal directions of $F^{b_0}\subset F$ has
cone given, up to shift, by
$[N_x\xrightarrow{1-b_0}N_x]$ at $w=1$. It is acyclic. The derived
infinitesimal lifting criterion therefore gives an isomorphism on the
completions. Retaining the derived fixed equation in the tangent directions
is what produces the loops of $[F^{b_0}/K_U]$.

For the circle, first form the map on loops induced by the fixed flags
and the inclusion of $K_U$ in $U$. On the source multiply the gauge $w$
by $b_0$. This is the central shift of
\cite[Appendix~A.2.3, Corollary~A.18]{BCHN25}. It intertwines shifted
rotation with rotation. Concretely the diagonal action adds the central
turn $b_0$ to the universal turn $w$, and on the flags the added turn is
trivial. In the odd factor the map sends $w$ to $s_0\sqrt w$, using the
unique formal square root at the identity. Its closing gauge is
$(s_0\sqrt w)^2=b_0w$. Thus the two homomorphisms from $\Z$ to
the inertia group send $1$ to the same element. Their products on
every level of the action nerve coincide, which gives the equivariant
map to the pullback. In particular the change of variable $w=z^2$ does
not replace the boundary action by its double. All maps just used commute
with the indicated projections and inclusions.
\end{proof}

We spell out the passage from this formal stack to differential operators.
For a smooth stack $X$ write $\Dcal(X)$ for the ordinary presentable category
of $D$-modules, defined by smooth descent with extraordinary inverse images.
We use right $D$-modules. The notation $\Dcal(X)_\per$ denotes extension
of scalars to $P$. The coherent objects on the formal loop space used in
the next assertion are the bounded coherent objects supported on the
zero section in the ambient loop space. This distinction affects the
endomorphisms of noncompact objects on a stack.
The renormalization of the circle invariants and the choice of a category
of differential modules are separate conventions. We use compactly
renormalized invariants on the loop side and the usual $\Dcal(X)$ on the
other side, as in \cite[version~3, Theorem~3.4.12]{Ch23}.
Ind-completing coherent differential modules would give the different
target of \cite[version~3, \S3.4.10 and Corollary~3.4.11]{Ch23}.

\begin{theorem}\label{thm:koszul}
Let $X$ be a smooth finite-type quotient stack with affine diagonal
over $\C$. The formal exponential identifies the formal loop
space with the completion of $T_X[-1]$ at zero, with rotation induced by
the action of $B\bG_a$. The graded Tate construction on ind-coherent
sheaves there, with compactly renormalized invariants, is equivalent to
$\Dcal(X)$. The comparison commutes with schematic extraordinary
pullback and proper direct image.
\end{theorem}
\begin{proof}
\cite[version~2, \S6 and Theorem~6.9]{BN12} and
\cite[version~3, Definitions~3.1.9 and~3.1.11, Proposition~3.2.5
and Theorem~3.4.12]{Ch23}.
\end{proof}

The diagonal hypothesis holds for the quotients $[Z/H]$ used here.
The variety $Z$ is separated and $H$ is affine. The pullback of the
diagonal to $Z\times Z$ is the projection of the closed graph
$\{(z,z',h):hz=z'\}$ in $Z\times Z\times H$. It is affine, and
affineness descends. For the signs and shifts of the functorial
comparison we give the calculation on the zero section in
Section~\ref{sec:right-model}. It uses the mixed description and
the descent theorem, with the right module actions computed below.

\begin{lemma}\label{lem:untwist}
Let $X=X(U,F,s_0)$ and let $D_0$ be the diagonalizable closure of
$\langle b_0\rangle$. The Tate category generated by the bounded equivariant
coherent objects over the odd orbit of $s_0$ is equivalent to a full direct
summand of $\Dcal(X)_\per$. The equivalence is $P$-linear. Before applying
Theorem~\ref{thm:koszul} the summand is the trivial $D_0$-character summand
of the ordinary rotation category. For the flag projections, open
restrictions, the stable-parabolic immersion and the Levi section in
Lemma~\ref{lem:slice}, the comparison respects extraordinary pullback
along schematic maps and direct image along proper maps.
\end{lemma}

\begin{proof}
Coherent complexes with the given support may be computed on the completion.
For instance a coherent sheaf with this support has a finite ideal filtration
by sheaves on the orbit inverse image. The mapping complexes between such
sheaves are unchanged by completion, as one sees from finite-type resolutions
in each degree in affine charts and flatness of noetherian completion.
Descent, bounded Postnikov towers and taking circle invariants preserve the
comparison. Thus Lemma~\ref{lem:slice} applies.

The group $D_0$ acts trivially on the fixed flags and by conjugation
trivially on $K_U$. Its inertia decomposes the category into characters,
including on the formal loops. On the trivial character the gauge twist
is canonically trivial as an action. Indeed in the quotient presentation
the equivariant descent data in this character descend to $K_U/D_0$,
where the central turn is the identity. This gives the identification of
actions on all levels of the action nerve. In other characters no nonzero
bounded coherent complex supported at the constant loops has shifted
equivariance. To see this, take a nonzero cohomology sheaf and reduce
modulo the ideal of the constant loops. This quotient is nonzero by
nilpotence of the ideal on the sheaf. On the quotient the full turn is
multiplication by the value of the character at $b_0$. Equivariance in
the heart forces this value to be one, and $b_0$ generates a dense subgroup
of $D_0$. This proves the assertion about the twist.

Here are details of the comparison with the ungraded Tate construction.
For ordinary rotation all supported equivariant coherent objects are
generated by pushforwards of coherent sheaves from the constant section.
Indeed the cohomology sheaves inherit equivariance, and their ideal
filtrations are equivariant as in Lemma~\ref{lem:localization}. On each
successive quotient there is only the canonical equivariance, since
the section is constant and a sheaf has discrete automorphism space.
These generators lift to $B\bG_a\rtimes\bG_m$-equivariant objects by
the zero section of the odd tangent bundle. The same filtration in
the graded setting uses their character shifts. To check this last
assertion, the $B\bG_a$ descent for a heart object on the section is
unique, since the cochains of $(B\bG_a)^j$ have no negative degrees
and have just the constants in degree zero. The ordinary grading is
a finite sum of characters on a coherent sheaf on the section.

For two lifted objects the bar comparison from $B\bG_a$ to $S^1$
is an equivalence on maps before taking the grading invariants.
At level $j$ the map on cochains is
\[
 \RR\Gamma((B\bG_a)^j,\OO)\longrightarrow
 C^\bullet((B\Z)^j,\C).
\]
It is an isomorphism on cohomology, the exterior algebra on $j$ generators
in degree one, using the inclusion $1\mapsto1$ in $\bG_a$. Tensoring
with the ordinary mapping complex computes maps between the pullbacks
at that level, since the two objects have equivariant structures.
Equivalently this follows from the tensor-product description of the
small action nerve in \cite[Definition~3.1.9]{Ch23}. The comparison
respects all faces, so it gives the required equivalence on totalizations.

Before inverting $u$ these mapping complexes are bounded below. In a
fixed cohomological degree only finitely many steps of the normalized
bar tower can contribute, since the level complexes have a common lower
bound and cosimplicial degree adds to total degree. Their cohomology is
rational for the grading torus. For the ordinary supported Hom this
follows by computing finite ranges with finite-type equivariant
resolutions on the quotient, and the bar calculation preserves it.
Taking the direct sum of all weight pieces consequently recovers the
ungraded maps. Inverting $u$ now commutes with this sum. As $u$ has
degree two and generates the grading lattice up to sign, multiplication
by its powers identifies the sum after inversion with the weight-zero
maps tensored with $P$. The weight-zero calculation is exactly graded
Tate, or, in the unsheared notation of \cite[Definition~3.1.11]{Ch23},
restriction to $\bG_m/\bG_m$. This is a comparison of mapping complexes
with their compositions, induced by the forgetful functor. Generation,
retracts and ind-completion therefore give the equivalence with
$\Dcal(X)_\per$ for ordinary rotation. Applying the character projection
proves the first assertion.

Finally, the inclusions used here send the central element to the same
central element. Extraordinary pullbacks preserve its characters, and
proper direct images do so by adjunction. To compare direct images,
take a supported object on the source and a supported test object
on the target. The proper map on the ambient incidences sends the
first object to one with the indicated target support. Its maps to
the test object are computed by extraordinary adjunction. Restricting
that adjunction to the formal neighborhoods gives the same maps,
since maps out of supported objects factor through the torsion
projection. On formal neighborhoods the map is the map of loops of
Lemma~\ref{lem:slice}. Theorem~\ref{thm:koszul} identifies its
extraordinary inverse image with the corresponding $D$-module
operation, hence also identifies their left adjoints. This argument
uses the adjunction in the presentable categories and does not require
the right adjoint to preserve compact objects. Forgetting the grading
commutes with these comparisons.
\end{proof}

\subsection{The image of the closed object}

We first work in $L=L_I$. Write $j$ for the open on which the flags are
opposite and $D_1=T^\delta$. After a choice of splitting of a torus
quotient this open is $Y\times BD_1$. The regular line on it is denoted
by $F_0$. Proposition~\ref{prop:clean} gives both extension adjunctions
before completion. We now identify the object after completion.

\begin{lemma}\label{lem:torus-image}
Suppose a semisimple odd class meets the opposite open of the Levi.
On the corresponding component of the formal slice its open substack
of constant loops is $BD_1$ and the image of $\Gamma_\mi F_0$ under
Lemma~\ref{lem:untwist} is the periodization of the local system of
$\chi_\xi$ on $BD_1$, up to a shift.
\end{lemma}

\begin{proof}
The point of the opposite open is represented by a torus multiple of
a fixed lift of $w_I\theta$. Its square is in $(T^\delta)^\circ$ by
the norm marking, hence is central in $L$. Thus $F^{b_0}$ is the full
Levi flag variety. Its opposite locus for $s_0$ is open, and the stabilizer
of any of its flags in $K_L$ is $D_1$ in the flag marking. The quotient of
this locus has finitely many isomorphism classes, since they are indexed
by points of $Y$ with the specified square and the norm is finite.
An open subset of the irreducible flag variety with finitely many orbits
of equal dimension is a single orbit. Its quotient is $BD_1$. Denote the
corresponding point of $Y$ by $y$.

Let $\mathfrak d_1=\Lie D_1$. The completed map to the boundary gauge
divided by $b_0$ identifies the formal neighborhood of $y$ with that of
$1$ in $D_1$ since the norm is an isogeny in characteristic zero.
Logarithm then gives the completed local ring
$S_0=\widehat{\operatorname{Sym}}(\mathfrak d_1^*)$. This is precisely
the loop coordinate of Lemma~\ref{lem:slice}. The twist acts trivially on
$\chi_\xi$. On this formal torus chart the torsion projection of the
free line is the character tensored with
\begin{equation}\label{eq:matlis}
 \RR\Gamma_{\mathfrak n}(S_0)=
 \colim_n\RHom_{S_0}(S_0/\mathfrak n^n,S_0),\qquad
 \mathfrak n=\mathfrak d_1^*S_0.
\end{equation}
Indeed the radical of the central ideal at $y$ is $\mathfrak n$, and the
Koszul description of Lemma~\ref{lem:torsion-end} gives the same colimit
using powers of any system of regular coordinates. This calculation is
equivariant. The gauge on a weight $\chi_\xi$ is identically one and
the algebra of functions has its ordinary grading in cohomological
degree zero. In particular there is no extra choice of a mixed operator
on a single coherent sheaf in this character. Each finite term on the
right is such a sheaf shifted by $-\dim D_1$, by the Koszul resolution
and a composition series of the finite length quotient. The transition
maps are the duals of the quotient maps. Thus \eqref{eq:matlis} has a
graded lift, with the ordinary dilation grading of the Lie algebra on
the finite quotients and its induced grading on their duals.

Let $V=\mathfrak d_1$, $d=\dim V$ and $M=\Gamma_\mi F_0$ on this chart.
The map on formal odd tangents induced by the point atlas of $BD_1$
factors as $\mathrm{pt}\xrightarrow{i}\widehat V\xrightarrow{r}[\widehat V/D_1]$,
where $i$ is the origin. First forget the group action as in
\cite[version~3, \S3.5.2]{Ch23}. Suppressing the character line, we get
\[
 i^!r^*M\simeq\RHom_{S_0}(\C,\RR\Gamma_{\mathfrak n}(S_0))
   \simeq\RHom_{S_0}(\C,S_0)\simeq\det(V)[-d].
\]
The middle isomorphism is torsion adjunction and the last is the top
dual of the Koszul resolution on $V^*$. The infinitesimal action in
Chen's formula vanishes since $D_1$ is abelian and $d\chi_\xi=0$.
The coefficient mixed operator vanishes on each shifted sheaf as well.

For the geometric extraordinary inverse image we must also take
$r^!=r^*\otimes\det(\Lie D_1)^\vee[d]$, since the vertical tangent
of the smooth atlas is the group direction. Forgetting dilation gives
\[
 (ri)^!M\simeq\det(V)[-d]\otimes\det(\Lie D_1)^\vee[d]\simeq\C .
\]
Thus for $D_1=\bG_m$ the first calculation has cohomology in degree
one and the second in degree zero. With dilation, the linear functions
in $V^*$ have weight $-1$, so the top Koszul dual has weight $d$.
Dilation fixes the group direction. The remaining weight $d$ contributes
$[2d]$ upon unshearing, an even shift before periodization. Restoring
the character gives descent by $\chi_\xi$, since conjugation on both
determinants is trivial. This includes $d=0$.
\end{proof}

We recall the form of Riemann--Hilbert used below.
\begin{theorem}\label{thm:rh}
For a smooth complex algebraic variety the de Rham functor identifies
bounded regular holonomic complexes with bounded algebraically
constructible complexes of complex vector spaces, compatibly with
duality, direct images and inverse images.
\end{theorem}
\begin{proof}
\cite[\S\S7.1--7.2, Theorem~7.2.2]{HTT08}.
\end{proof}

On a quotient of a smooth variety by a smooth group we apply this result
on the action nerve. The derived de Rham functor gives a map of mapping
complexes compatible with composition. It is a quasi-isomorphism on each
level by the theorem applied to all shifts. Taking the limit gives the
equivariant comparison on these objects. We use the isomorphisms for
smooth inverse images in descent, with the relative dimension shift
when passing between the two inverse image conventions.

We will use both adjunction maps for an open immersion $j_0$ applied to
a bounded regular holonomic complex $L_0$ on the open, also when the
other argument of the adjunction is unbounded. Here are details for the
less direct map out of $j_{0!}L_0$. On a smooth scheme write
$j_{0!}L_0=\mathbb D j_{0*}\mathbb D L_0$, with $\mathbb D$ the
$D$-module duality. For a coherent complex in the other argument, duality,
restriction of duals and the right adjunction give the left adjunction.
Both $L_0$ and $j_{0!}L_0$ are compact on these schemes. Indeed a coherent
complex on a smooth affine chart has a finite resolution by finitely
generated projectives over the differential operators, by finite global
dimension, and one can use a finite affine cover. Such complexes generate
the presentable category. This extends the formula to arbitrary targets.
The maps are compatible with smooth base change and thus descend on the
nerve. For free periodizations one can apply the underlying adjunction
after forgetting the $P$-module structure. The ordinary direct image along
an open of this kind commutes with sums, as can be checked on the same
charts by a finite affine cover of the open. Hence the direct image of
a free periodization is the free periodization of the direct image.

\begin{lemma}\label{lem:e-ic}
In the direct sum of the categories of Lemma~\ref{lem:untwist} for the
Levi, $\Gamma_\mi e_\xi$ is a finite sum of periodized shifts of
equivariant intersection complexes.
\end{lemma}

\begin{proof}
Restriction to the opposite open commutes with $\Gamma_\mi$, by the
Koszul formula. The map
\[
 \REnd(\Gamma_\mi e_\xi)\longrightarrow
       \REnd(\Gamma_\mi F_0)
\]
is an equivalence by Proposition~\ref{prop:clean} and
Lemma~\ref{lem:torsion-end}, since $A$ is finite over $Z$.
In particular no nonzero direct summand has zero restriction.

In a summand meeting this open, Lemma~\ref{lem:torus-image} identifies
the restriction with a shift of the periodized character local system.
Let $j_0$ denote the open symmetric orbit in the Levi flag quotient.
Its character local system $\mathcal E$ has clean extension. To verify
this use the cover $L_{\rm der}^{\rm sc}\times Z(L)^\circ\to L$.
It induces an isomorphism of flag varieties. On the semisimple factor
a torus multiple of the opposite lift is conjugate to the opposite
lift, since the lift acts by inversion and the squaring map on the torus
is surjective. The central factor acts trivially on flags. The pullback
of the character on the derived torus stabilizer is the one in
Proposition~\ref{prop:clean}. Thus $j_{0!}\mathcal E\to j_{0*}\mathcal E$
is an isomorphism on the flag atlas, which detects the assertion.
For an empty derived root system this map is the identity.

Let $M_0$ be the image of the given summand under
Lemma~\ref{lem:untwist}, and let $L_0=j_0^! M_0$. In the full periodic
$D$-module category the adjunctions give
\[
 j_{0!}L_0\longrightarrow M_0\longrightarrow j_{0*}L_0 .
\]
The composite restricts to the identity, hence is the clean isomorphism
by adjunction. Its source is the corresponding shifted periodized
intersection complex by Theorem~\ref{thm:rh}. It splits off $M_0$, and
the complementary projector restricts to zero. Full faithfulness and
the endomorphism calculation at the beginning of the proof kill that
projector. On summands not meeting the open the identity itself restricts
to zero. There are finitely many summands by Lemma~\ref{lem:semisimple}.
\end{proof}

\begin{lemma}\label{lem:par-ic}
The image of $\Gamma_\mi X_{\rm s}$ on the full flag slices is a finite
sum of periodized shifts of equivariant intersection complexes.
\end{lemma}

\begin{proof}
Write $N_I$ for the radical of $P_I$. A semisimple odd element preserving
$P_I$ preserves a Levi of $P_I$. Indeed the variety of Levis is an
$N_I$-torsor, and the diagonalizable closure of the cyclic subgroup
acts on it compatibly with its action on $N_I$. A cocycle of this group
in $N_I$ is a coboundary, by successively taking invariant origins in
the vector quotients of the central series. We can therefore choose
$s_0\in L\tau$ in each such orbit. We have
$K_{P_I}=K_L\ltimes N_I^{s_0}$ and $N_I^{s_0}$ is connected unipotent,
by the equivariant logarithm.

Use the section $i:V_L\to V_{P_I}$ induced by $L\subset P_I$.
It is schematic and $i^!q^*=\id$. In fact, after fixing the Levi data,
the remaining coordinates and their gauges give $[N_I/N_I]$ with
conjugation twisted by the Levi odd element. The section chooses the
identity coordinate with its trivialized gauge. It factors through
the gauge atlas, smooth of relative dimension $\dim N_I$, by the
regular identity section of codimension $\dim N_I$. In extraordinary
pullback the determinant of the gauge cotangent space and the determinant
of the coordinate tangent space at the identity cancel as Levi modules,
and the two shifts also cancel. Equivalently the relative dualizing
complex of $q$ is trivial on the section. The isomorphism is equivariant
for the closing gauge, since that gauge acts on both factors by the
same conjugation. These operations preserve bounded coherence and
commute with the Koszul formula for $\Gamma_\mi$.

On the corresponding constant loops $i$ induces
\[
 [\Bcal_L^{b_0}/K_L]\longrightarrow
 [\Bcal_L^{b_0}/K_{P_I}].
\]
This is a smooth bundle with fiber $N_I^{s_0}$. Its extraordinary
inverse image is an equivalence of $D$-module categories. Indeed smooth
inverse image with the dimension normalization is fully faithful by
de Rham homotopy invariance, checked after trivializing the bundle on
the smooth atlas. The de Rham complex along the affine-space fiber
contracts onto the constants by the Euler operator on the positive
homogeneous degrees. The quotient homomorphism $K_{P_I}\to K_L$ gives
a retraction, which implies essential surjectivity. In particular
a complex pulling back to an intersection complex is an intersection
complex up to shift, by smooth descent or by the identical orbit and
component-group data. The retraction also works on periodizations.
Lemma~\ref{lem:untwist} applied to $i$ and Lemma~\ref{lem:e-ic}
therefore identify $\Gamma_\mi q^* e_\xi$.

For $k$ the map of constant loops is a closed immersion. To see this,
the orbit of the chosen parabolic under $K_G$ is closed and open in
$(G/P_I)^{s_0}$ by the tangent argument of
Lemma~\ref{lem:semisimple}, and is closed in $(G/P_I)^{b_0}$.
Its inverse image in $\Bcal_G^{b_0}$ is the bundle over this orbit
with fiber $\Bcal_L^{b_0}$, so its quotient by $K_G$ is just
$[\Bcal_L^{b_0}/K_{P_I}]$. Direct image thus views an intersection
complex on its support as the same intersection complex on the full
flag space. The direct image $k_*$ is proper, commutes with the central
projection and agrees on the supported categories with this operation by
Lemma~\ref{lem:untwist}. Summing over the stable parabolic orbits gives
the assertion.
\end{proof}

\subsection{Averaging and purity on the flag slices}

\begin{theorem}\label{thm:decomp}
For a projective morphism of complex varieties and a simple perverse
sheaf of geometric origin, the perverse cohomology sheaves of its
direct image are semisimple. The powers of a relative ample class
identify the perverse cohomology in degrees $-d$ and $d$ for $d\geq0$.
\end{theorem}
\begin{proof}
\cite[Theorems~6.2.5 and~6.2.10]{BBD82}.
\end{proof}

\begin{lemma}\label{lem:word-ic}
For every word $\mathbf s$, the image of $\Gamma_\mi(\Xi_{\mathbf s}X_{\rm s})$
on the full flag slices is a finite sum of periodized shifts of equivariant
intersection complexes.
\end{lemma}

\begin{proof}
On the slice of $s_0$ let $M_0=Z_G(b_0)^\circ$.
The components of $\Bcal_G^{b_0}$ are flag varieties of $M_0$.
Indeed the orbits are open by the tangent calculation for fixed points,
and $B'\cap M_0$ is a Borel of $M_0$ for a Borel $B'$ containing $b_0$,
as is seen by choosing a maximal torus of $B'$ containing $b_0$.
For partial flags one obtains partial flag varieties of $M_0$ by the
same root calculation. Thus for a simple reflection $s$ the projection
on fixed flags
\[
 f:\Bcal_G^{b_0}\longrightarrow (G/P_s)^{b_0}
\]
is componentwise a smooth projective homogeneous fibration. Its fibers
on each component are points or projective lines. All this is
$K_G$-equivariant, allowing permutations of components.

The simple correspondence on the parameter side acts by $p_s^*p_{s*}$.
One also has $p_s^!=p_s^*$. Indeed the projection of the Grothendieck
resolutions has relative dualizing line the quotient of the determinant
lines for the change of flag and the corresponding change of Lie algebra
inside the parabolic. These come from the same space
$\Lie(P_s)/\Lie(B)$, with opposite exponents, and the relative virtual
dimension is zero. The identification survives derived base change by
the square, with the same gauge on the two determinants. The projection
is proper and perfect. Hence, by Lemmas~\ref{lem:slice} and
\ref{lem:untwist}, on the supported summands the operator becomes
$f^!f_*$ on the quotient by $K_G$. The central torsion projection
commutes with these operations by the projection formula.

We verify the decomposition of $f_*$. The local systems on a homogeneous
orbit factor through the finite component group of the stabilizer. They
have geometric origin since they are summands of pushforwards from finite
étale covers. On forgetting equivariance an equivariant simple perverse
sheaf is a sum of intersection complexes of this kind. Theorem~\ref{thm:decomp}
therefore applies on the flag varieties. A relatively ample class lifts
equivariantly, for instance by taking the restriction of an ample
$G$-linearized line bundle. Its Lefschetz isomorphisms lift since the
forgetful functor is conservative and exact with the normalized
perverse convention. Semisimplicity also lifts. A splitting of a perverse
subobject is automatically equivariant for the identity component,
since the two pullbacks of a morphism under the equivariance
identifications agree at the identity and a degree-zero morphism between
constant families of perverse sheaves on a connected smooth base is
determined on one fiber. This last assertion follows from the Künneth
formula and vanishing of negative perverse Ext. Average over the finite
component group to obtain an equivariant splitting.

For completeness, let $C$ be the equivariant direct image, of perverse
amplitude contained in $[-d,d]$, and let $h:C\to C[2]$ be cup product
with the chosen class. For $d>0$ the composition
\[
 {}^pH^{-d}(C)[d]\longrightarrow C
    \xrightarrow{h^d} C[2d]\longrightarrow {}^pH^d(C)[d]
\]
is invertible. It splits the bottom truncation, and after shifting,
the first two arrows supply a section of the top truncation using the
inverse Lefschetz map. Project that section off the bottom summand.
This splits both extremal terms. On the complement the projected
operator retains all interior Lefschetz isomorphisms, since in computing
them none of the intermediate degrees meets an extreme. Induction on
$d$ splits the whole direct image into shifted semisimple perverse
sheaves. Finally smooth pullback takes an intersection complex to the
intermediate extension of the pulled-back local system up to a dimension
shift. This follows from smooth base change for the two extensions and
perverse exactness after shifting. The resulting finite-monodromy
systems are semisimple. This proves stability under $f^!f_*$, so
Lemma~\ref{lem:par-ic} starts the induction on the word.
\end{proof}

We give the purity argument for the entire endomorphism algebra. It is
important here that all the Hom complexes and their composition acquire
the same auxiliary grading.

\begin{theorem}\label{thm:virk}
Let $M_0$ be a connected complex reductive group with a nonidentity
algebraic involution $\sigma$, let $K_0=M_0^\sigma$ be the full fixed
group and let $B_0$ be a stable Borel. The $K_0$-orbits on $M_0/B_0$
are finite in number and their stabilizer component groups have exponent
two. For irreducible equivariant local systems of weight zero on orbits
of dimensions $d_\lambda,d_\mu$, let $L_\lambda,L_\mu$ denote their
perverse intersection complexes. The mixed Hodge structure on
$\Ext^n_{K_0}(L_\lambda,L_\mu)$ is pure of weight
$n+d_\mu-d_\lambda$.
\end{theorem}
\begin{proof}
\cite[version~5, \S3 and Theorem~4.4]{V14}, under the
equivalent $B_0\times K_0$ action on $M_0$.
\end{proof}

\begin{theorem}\label{thm:weights}
On a finite type quotient stack over $\C$, the derived category of mixed
Hodge modules has a closed symmetric monoidal enhancement with the six
operations. Its bounded constructible part realizes the equivariant
theory on a presentation by a group action. Rational realization commutes
with the internal Hom of bounded constructible objects and the direct
image to a point for bounded below constructible complexes. On mixed
Hodge structures the underlying complex vector space functor admits
an exact symmetric monoidal lift to weight-graded vector spaces with
weight pieces the complexified associated graded for the weight filtration.
\end{theorem}
\begin{proof}
\cite[version~3, Theorem~3.1 and Propositions~3.16 and~3.39]{T25}
and \cite[version~2, Lemma~3.3]{CH20}.
\end{proof}

\begin{lemma}\label{lem:purity}
On $[\Bcal_G^{b_0}/K_G]$ the ordinary dg endomorphism algebra of any
finite sum of shifts of equivariant simple intersection complexes is
formal over $\C$.
\end{lemma}

\begin{proof}
As before let $M_0=Z_G(b_0)^\circ$. The automorphism $\sigma=\Ad(s_0)$
on $M_0$ is involutive. Each flag component is one copy of $\Bcal_{M_0}$.
Its stabilizer in $K_G$ is exactly $M_0^\sigma$. Indeed if an element of
$K_G$ preserves the component, after multiplication by an element of $M_0$
it fixes a Borel $B'$ in the component. Then it belongs to
$B'\cap Z_G(b_0)$, which is connected. For a maximal torus of $B'$
containing $b_0$ this intersection is the torus times the product of
the positive root groups fixed by $b_0$. Thus the given element is in
$M_0$, proving the assertion. The quotient of each orbit of components
therefore has the form in Theorem~\ref{thm:virk}. A stable Borel may be
chosen independently of the flag used above. For the identity involution
the same purity assertion follows by taking the product with $\bG_m$
with inversion, whose fixed group is $\mu_2$. The flag is unchanged,
and the added factor $B\mu_2$ has just the constants in cohomology.
Pull back with trivial character on this factor.

Let $J_\lambda=L_\lambda[-d_\lambda]$, in degree zero on the open
orbit of its support. The orbit characters are signs by
Theorem~\ref{thm:virk}, so admit rational variations of Hodge
structure of type $(0,0)$. Use their intermediate extensions, with
the indicated shifts, as Hodge lifts. We obtain
\[
 \Ext^n(J_\lambda,J_\mu)
  =\Ext^{n+d_\lambda-d_\mu}(L_\lambda,L_\mu)
      \quad\text{pure of weight }n.
\]
Changing from the group to the flag presentation subtracts the same
dimension $\dim B_0$ from the two orbit dimensions. The displayed
weight is consequently independent of that change.

Here we explain why the purity is multiplicative at the complex level.
For the structure morphism $a$ to a point take the objects
\[
 a_*\underline{\Hom}(J_\lambda^H,J_\mu^H)
\]
in the ind-completion of the bounded derived category of graded
polarizable mixed Hodge structures. The superscript denotes the chosen
lifts. Internal composition and the lax symmetric monoidal structure
of $a_*$ give the composition maps, including their coherences, by
Theorem~\ref{thm:weights}. The internal Hom is bounded constructible,
as can be tested on the smooth atlas using duality. Its global
cohomology is bounded below and finite in each degree. Indeed on
the action nerve the pullbacks have a common lower bound and each
term has finite-dimensional cohomology in each degree. Rational
realization thus gives the ordinary complexes of equivariant maps
with composition. This is the equivariant mixed Hodge structure used
in Theorem~\ref{thm:virk}, by the comparison on quotient presentations
in Theorem~\ref{thm:weights}. More precisely, the sign variations and
their intermediate extensions are defined over $\mathbb Q$. Extension
to $\R$ gives the real Hodge structures in Theorem~\ref{thm:virk}
and detects purity, since it is faithful on each weight quotient.
Theorem~\ref{thm:rh} identifies the
complexified algebras with those of the corresponding $D$-modules.

Apply the symmetric monoidal splitting in Theorem~\ref{thm:weights}
on complexes and then extend by filtered colimits. Denote the weight
$w$ complex of maps by $C_{\lambda\mu,w}$. Purity says it has cohomology
only in degree $w$. Use the natural zigzag on each weight
\[
 C_{\lambda\mu,w}\ \longleftarrow\
 \tau_{\leq w} C_{\lambda\mu,w}\ \longrightarrow\
 H^w(C_{\lambda\mu,w})[-w].
\]
Both arrows are multiplicative in the weight-graded category. Explicitly
the tensor product of truncations in degrees at most $w$ and $w'$ is
in degrees at most $w+w'$, so its structure map factors through the
truncation at $w+w'$. The map on the top degree is the tensor product
of the two top cohomology maps by Künneth. These factorizations are
functorial and associative by the truncation adjunction, giving the
zigzag also for associative algebra objects. Both arrows are equivalences
for the indicated complexes. Taking direct sums over weights forgets
the grading. Finally the construction was simultaneous for all ordered
pairs. Shifting the entries for shifts of the $J_\lambda$ and forming
finite matrices, with the ordinary shift signs, gives the assertion
for the required sums.
\end{proof}

\subsection{Right modules and the common period}\label{sec:right-model}

The comparison of Theorem~\ref{thm:koszul} will be used for several
incidences at once. We need to know which map it gives on an external
product, and how that map behaves under extraordinary pullback. We
compute both on the zero section. In particular we fix the signs of
the mixed operator and of the transfer for right modules.

Let $U$ be smooth affine, let $z_U$ be the zero section of $T_U[-1]$
and write $G_U=z_{U*}\OO_U$ with constant equivariance. Write
$\langle m\rangle$ for an increase in weight by $m$. Before
unshearing, a one-form and the mixed operator $\delta$ have
(cohomological degree, weight) $(-1,-1)$, and $u$ has $(2,1)$.
Unshearing replaces the weight $w$ piece $M_w$ by $M_w[2w]$.
Thus forms of order one and $\delta$ now have $(1,-1)$ and the
parameter $t$ corresponding to $u$ has $(0,1)$. Let $S=\C[t]$.

Use the mixed description of \cite[version~3, Definition~3.2.12
and Proposition~3.2.15]{Ch23} on coherent objects. In the unsheared
notation the graded algebra $C_U$ has zero internal differential.
It is generated by forms and $\delta$, with relations
\[
 \delta^2=0,\qquad
 \delta\alpha-(-1)^{|\alpha|}\alpha\delta=d_{\rm dR}\alpha .
\]
The right module of $G_U$ is the augmentation $\OO_U$. Indeed the
positive forms vanish on the zero section and the rotation on it
is trivial. Let $R_U=\bigoplus_{m\geq0}R_{U,m}$ be the Rees algebra,
$R_{U,m}=t^m\mathscr D_U^{\leq m}$. In \'etale coordinates $x_i$
let $P_i=t\partial_{x_i}$. Thus $[P_i,f]=t\partial_i f$.
In what follows internal Hom keeps all weights, with a direct sum
over the weights.

\begin{lemma}\label{lem:right-resolution}
The graded endomorphism algebra of $G_U$ after unshearing is $R_U$
in degree zero, with multiplication by composition. The action of the
positive period is multiplication by $t$.
\end{lemma}
\begin{proof}
We give the resolution, including the balance over functions. Suppress
$U$ in the subscripts. For comparison, on the graded $(C,R)$-bimodule
$C\otimes_{\OO}R$ with $e=1\otimes1$ the cochain convention gives
\[
 d(e)=\delta e t-\sum_i dx_i\, eP_i,\qquad
 d(aer)=(-1)^{|a|}a\,d(e)r .
\]
The minus sign in front of the vector fields is forced by our two
commutators. Indeed
\[
 d(e)f-fd(e)=df\,et-\sum_i dx_i\,et\,\partial_i f=0 .
\]
With a plus sign the expression for $f=x_1$ would be $2dx_1\,et$.
This explains our sign convention relative to the coordinate expression
in \cite[version~3, (3.2)]{Ch23}. The mixed terms in $d^2(e)$ cancel
by $\delta dx_i+dx_i\delta=0$, the pure form terms cancel by
$[P_i,P_j]=0$, and $\delta^2=0$ kills the remaining term.
The sum pairing forms with vector fields is coordinate independent.

For the actual computation use a resolution of the right augmentation.
Let
\[
 \mathscr P=\bigoplus_{m\geq0}
      \underline{\Hom}_{\OO\text{-left}}(R_m,C),\qquad
 (d\varphi)(r)=-\delta\varphi(tr)+\sum_i dx_i\,\varphi(P_i r),
                    \quad r\in R_{m-1}.
\]
The Hom is left $\OO$-linear, the right $C$-action multiplies the
values, and the differential is zero on the summand $m=0$.
The difference between $(d\varphi)(fr)$ and $f(d\varphi)(r)$ is
$-df\,\varphi(tr)+\sum_i dx_i\,(\partial_i f)\varphi(tr)=0$.
This also shows why the order $P_i r$ matters. Under a change of
coordinates the matrix expressing the new vector fields multiplies
$P_i r$ on the left and cancels the inverse matrix on forms. Thus the
differential is intrinsic. The same anticommutation relations give
$d^2=0$.

Let $e_{\alpha,k}$ be dual to the ordered left basis $t^kP^\alpha$
of $R_m$, $|\alpha|+k=m$. It has degree zero and weight $-m$.
For $\epsilon_i$ the $i$-th standard vector,
\begin{equation}\label{eq:right-resolution}
 d e_{\alpha,k}=-e_{\alpha,k-1}\delta
                  +\sum_i e_{\alpha-\epsilon_i,k}dx_i ,
\end{equation}
where negative indices give zero. The filtration by $m$ makes this
a semifree right module. Augment by sending $e_{0,0}$ to $1$ and
the other generators to zero. To verify exactness, order the forms
$dx_i$ followed by $\delta$ and move functions to the far right.
The exterior monomials in these odd generators are a right
$\OO$-basis. In that basis \eqref{eq:right-resolution} is the tensor
of the one-variable complexes with $e_j\mapsto\pm e_{j-1}\theta$
for $j>0$ and $e_j\theta\mapsto0$. Each pair
$e_{j+1},e_j\theta$ contracts, leaving just $e_0$. This proves that
$\mathscr P\to\OO$ is a resolution, including when $U$ is a point.

For $s\in R$ let $(L_s\varphi)(r)=\varphi(rs)$ with the weights
matched. This commutes with the differential because its multiplications
inside the argument are on the left. We have $L_s L_v=L_{sv}$.
After composition with the augmentation the resulting map in weight
$m$ is evaluation at $s\in R_m$ followed by $C\to\OO$. These evaluations
identify $R_m$ with the weight $m$ part of
$\underline{\Hom}_C(\mathscr P,\OO)$ by finite local freeness. The
latter differential is zero by \eqref{eq:right-resolution}. Since
$\mathscr P$ is semifree, composition with the augmentation computes
the same cohomology as $\underline{\End}_C(\mathscr P)$. This proves
the algebra assertion, with no reversal of the product.

At the point, before unshearing, choose $\delta$ from the positive
circle chain. In the augmentation sequence the kernel is
$\C\delta=\C[1]\langle-1\rangle$. Lift the identity of $\C$ to the
cochain sending $e_{0,0}$ to $1$ in $\Lambda(\delta)$ and the other
generators to zero. Its coboundary on $e_{0,1}$ is $+\delta$, since
$d e_{0,1}=-e_{0,0}\delta$. Thus the positive transgression pairs
to $1$ with the length-one generator. This is exactly the class of
$L_t$. The map from the point sends the mixed operator to the same
operator on the zero section, and the product calculation below
identifies this action on every $U$.
\end{proof}

Here is how the calculation enters the renormalization. On a smooth
affine scheme the weight shifts of $G_U$ generate the small category
of equivariant coherent objects under shifts, cones and retracts. Use
the bounded truncation and zero-section filtration in
Lemma~\ref{lem:untwist}, then resolve coherent sheaves on $U$ by
finite projectives. On these tests we compute the maps by the mixed
model before taking the ind-completion. The comparison $\kappa_U$
is the restricted Yoneda functor with these tests, followed by its
colimit extension. Lemma~\ref{lem:right-resolution} identifies the
target with graded right $R_U$-modules and takes $G_U$ to $R_U$.
This is the zero-section monad of
\cite[version~3, proof of Theorem~3.4.5]{Ch23} with its right action
specified. In particular the use of a resolution above is confined
to maps in the small category. At a point the ordinary complex
$(\Lambda(\delta)\otimes S,d(e)=\delta et)$ becomes acyclic when
$t$ is inverted. Tensoring in the ordinary derived category against
that localized complex would lose the generator.

\begin{lemma}\label{lem:diagonal-period}
For smooth affine $U,V$ let $W=U\times V$. For diagonal rotation
there is a natural equivalence
\[
 \beta_{M,N}:\kappa_W(M\boxtimes N)
     \xrightarrow{\ \sim\ }
       \kappa_U(M)\boxtimes_S\kappa_V(N).
\]
The equivalences respect all groupings of the factors, the unit and
permutations.
\end{lemma}
\begin{proof}
Let $C=C_U\boxtimes C_V$. The map $C_W\to C$ uses the direct sum
of forms and $\delta_W\mapsto\delta_U\otimes1+1\otimes\delta_V$.
The two sets of operators on $W$ commute. The ordered bases give
\[
          R_U\boxtimes_S R_V\xrightarrow{\ \sim\ }R_W .
\]
They also give flatness over $S$. To see that the geometric product
induces this map, precompose the left duals with the multiplication
$R_U\boxtimes R_V\to R_W$ over $\C$ and extend the values along
$C_W\to C$. In coordinates this gives the right $C_W$-linear map
\[
 \Delta:\mathscr P_W\longrightarrow
          (\mathscr P_U\boxtimes\mathscr P_V)|_{C_W},\qquad
 e_{(\alpha,\beta),k}\longmapsto
             \sum_{p+q=k}e_{\alpha,p}\boxtimes e_{\beta,q}.
\]
Only finitely many terms occur at each weight. In the differential
the terms lowering $p$ and those lowering $q$ combine to give
$-\Delta(e_{(\alpha,\beta),k-1})\delta_W$. The other terms lower
one index of $\alpha$ or $\beta$. Hence $\Delta$ is a chain map,
and it lifts the product identification on the augmentations.
For operators $s,v$ on the factors, precomposition with multiplication
gives $\Delta L_{sv}=(L_s\boxtimes L_v)\Delta$. In particular both
operators $L_t$ give $L_t$ on the product.

The product of the zero-section generators is $G_W$. The calculation
identifies its action by the two endomorphism algebras, which determines
the comparison first on finite free diagrams and then on retracts and
colimits in each variable. For three factors either iteration of
$\Delta$ sums over $p+q+r=k$. For any finite set of factors the map
sums over all distributions of $k$, once each, independently of the
order of grouping. The generators have degree zero and permutation
on their coefficients is graded interchange. For the empty product
the algebra is $S$, and convolution of the point factor uses the
same parameter. These equalities of chain maps give the coherent
product constraints on the generators and hence on the extensions.
\end{proof}

Let $f:X\to Y$ be a map of smooth schemes. Write $f_{\rm odd}$
for its odd tangent map and let $\omega_X^{\rm top}=\det\Omega_X^1$.
Work on components of dimensions $n,m$ respectively, and let
$r=n-m$ and $\lambda_f=\omega_X^{\rm top}\otimes f^*(\omega_Y^{\rm top})^{-1}$.
In this calculation $!$ on the geometric side is the ind-coherent
extraordinary inverse image. On smooth ordinary schemes this is
$f^!_{\rm coh}A=\lambda_f[r]\otimes\LL f^*A$.

\begin{lemma}\label{lem:right-transfer}
In the comparison on the zero-section generators the bimodule for
$f_{\rm odd}^!$ is
\begin{equation}\label{eq:normalized-transfer}
 T_f=f^{-1}R_Y\otimes_{f^{-1}\OO_Y}\lambda_f[r] .
\end{equation}
The line has weight zero. If $x_j,y_i$ are \'etale coordinates,
$f_i=f^*y_i$, and $g$ denotes the coefficient of the coordinate
volume ratio, the right action is
\begin{equation}\label{eq:transfer-action}
 (a\otimes g)P_{X,j}=
       \sum_i a P_{Y,i}\otimes g\,\partial_j f_i
                -a\otimes t\partial_j g .
\end{equation}
The identifications respect composition and exterior products, with
the constraints of Lemma~\ref{lem:diagonal-period}.
\end{lemma}
\begin{proof}
We first determine the underlying module and its shift. The forgetful
functor from the Rees side of the comparison is the zero-section test
on the mixed side. Before unshearing, it takes $z_X^!$ and then
invariants for the translation action of $B\bG_a$, retaining the
weights. Indeed maps out of a shifted $z_{X*}A$ with constant action
first use the adjunction for $z_X$ and then that for the constant
action. This describes the test on the small category. On its
ind-completion use the continuous extension of this test.

Since $f_{\rm odd}z_X=z_Y f$, the underlying comparison is fixed by
\begin{equation}\label{eq:test-transitivity}
       z_X^! f_{\rm odd}^!\simeq f^!_{\rm coh} z_Y^!.
\end{equation}
Here and below the invariant test of this formula is taken on the
constant sections. We explain the calculation for the two maps
in a graph factorization. This will also justify using the formula
after renormalization.

For a closed immersion $i:X\hookrightarrow Y$, direct image by
$i_{\rm odd}$ preserves coherent tests. Its ind-extension therefore
has a continuous right adjoint. We use this right adjoint, without
requiring that it preserve coherence. For a perfect test $A$ on $X$
and a target $N$ on the odd tangent of $Y$, adjunction gives in
each weight
\[
 \RHom(z_{X*}A,i_{\rm odd}^!N)
     \simeq\RHom(z_{Y*}i_*A,N).
\]
The direct image on the right is still a coherent test. This identifies
the underlying module by ordinary coherent duality for $i$ and
commutes with the action of endomorphisms of $N$. In particular for
$N=G_Y$ it gives the right $\OO_Y$-module $R_Y$ pulled back by
$i^!_{\rm coh}$. One can see the shift directly. In normal coordinates
$h_1,\ldots,h_c$ the right Rees module of $i_*\OO_X$ is
$R_Y/\sum h_jR_Y$, by resolving $\OO_X$ over $\OO_Y$ and inducing.
Dualizing this right free Koszul resolution into $R_Y$ gives
\[
 \Ext^q_{R_Y}(R_Y/\textstyle\sum h_jR_Y,R_Y)=
 \begin{cases}
  (R_Y/\sum R_Yh_j)\otimes_{\OO_X}\det N_{X/Y},&q=c,\\
  0,&q\ne c .
 \end{cases}
\]
Indeed the original differential uses left multiplication by the
equations and the dual uses right multiplication. Ordered bases
on both sides give the required flatness. The top dual of the
equations gives the normal determinant, in weight zero.
For the origin of $\bA^1$ the input is $R/xR$ and the output,
in the coordinate frame, is $(R/Rx)[-1]$, with cohomology in
degree $+1$.

For a smooth factor $Z$ of dimension $d$ first consider its map to
a point. The inverse image of the unit is the dualizing object of
$T_Z[-1]$. Before unshearing its underlying module of forms is
$\Omega_Z^{-\bullet}\langle d\rangle$. Indeed the finite projection
to $Z$ gives
\[
 \underline{\Hom}_{\OO_Z}
   (\Omega_Z^{-\bullet},\omega_Z^{\rm top}[d])
           \simeq\Omega_Z^{-\bullet}\langle d\rangle
\]
by the top exterior pairing. The dual of the top forms, of weight
$-d$, contributes weight $d$. In local coordinates the even and
odd differentials transform by the same Jacobian, so the two
determinants in the dualizing frame cancel. The infinitesimal
translation $\sum_i dx_i\partial_i$ has zero divergence in that
frame, since $\partial_i(dx_i)=0$. Thus the frame is invariant.
On a $p$-form the right mixed action is
$\alpha\delta=(-1)^{p+1}d_{\rm dR}\alpha$, as follows also by
moving $\delta$ to the left of $\alpha$.

To compute the test, first omit the weight shift of the frame.
After unshearing, mapping from $\mathscr P_Z$ into the forms gives
$\Omega_Z^\bullet\otimes_{\OO_Z}R_Z$. On $\alpha\otimes a$ the
differential is
\[
 -d_{\rm dR}\alpha\otimes ta
       -\sum_i dx_i\wedge\alpha\otimes P_i a .
\]
Indeed the two terms are precomposition with the two terms of
\eqref{eq:right-resolution}, with sign $-(-1)^p$ and the right
mixed action just computed. The right action by $L_s$ multiplies
$a$ on the right. Filter by the order in the $P_i$ minus the form
degree. The associated graded differential is exterior multiplication
by $-\sum_i dx_i\,\xi_i$, where the $\xi_i$ are the symbols of the
$P_i$. This is the Koszul cochain complex for polynomial variables.
The filtration is finite in each weight. Only top degree remains,
with generator the coordinate volume and coefficients in $\OO_Z[t]$.
Taking the differential of a $(d-1)$-form missing $dx_i$ gives
$(g\,\mathrm{vol})P_i=-t(\partial_i g)\,\mathrm{vol}$ on this quotient.
For $d=0$ the calculation gives $S$ on a point.

The uncorrected top line is
$\omega_Z^{\rm top}[t][-d]\langle-d\rangle$.
Restoring the frame contributes $[2d]\langle d\rangle$ after
unshearing. The result is $\omega_Z^{\rm top}[t][d]$ of initial
weight zero. This explains the normalization relative to the
filtered volume line in \cite[version~3, \S3.3.5 and (3.5)]{Ch23}.
In relative dimension $r$ the corresponding adjustment of the two
volume lines is $[2r]\langle r\rangle$. It is already included in
\eqref{eq:normalized-transfer}.

For $p:Y\times Z\to Y$, extraordinary pullback is exterior product
with this dualizing object, with diagonal translation. This follows
from the relative dualizing pairing above after base change to the
first factor. On affine charts it suffices to test
on $G_Y$ and all its weight shifts together with their graded
endomorphisms, since the operation is continuous.
Lemma~\ref{lem:diagonal-period} now gives the projection case of
\eqref{eq:test-transitivity} on the tests, with the stated weight,
degree and right action. The map on volumes sends the coordinate frame to the class of the
corresponding top form by the pairing above. The calculation is on a bounded
coherent object. Together with the closed immersion calculation
this avoids interchanging an unbounded invariant limit with an
ind-completion.

For general $f$ work locally and take its graph in $Y\times X$,
followed by projection to $Y$. Write $h_i=y_i-f_i(x)$ for the
normal equations near the graph. Projection gives
$R_Y\boxtimes\omega_X^{\rm top}[t][n]$ over $S$. The Koszul
cochains for the $h_i$ have cohomology only in degree $m$ before
the shift $[n]$, by right flatness in the $Y$ coordinates. The
top line is $f^*(\omega_Y^{\rm top})^{-1}$. This proves
\eqref{eq:normalized-transfer}. To see the tangential action in
the closed immersion calculation, use coordinates $(x,h)$.
There the restriction of resolutions sends
$e_{(\alpha,\beta),k}$ to $e_{\alpha,k}$ if the normal multi-index
$\beta$ vanishes, and to zero otherwise. Coefficients restrict by
$h_i=dh_i=0$. Equation~\eqref{eq:right-resolution} verifies the chain
map and it intertwines $L_t$ and the tangential operators. Thus
on the induced direct image the left tangential action is the
one in these coordinates. On the dual Koszul cochains the same
tangential operators act on the right, since they commute with
all the $h_i$. Keeping $h$ fixed lifts $P_{X,j}$ to
\[
              P_{X,j}+\sum_i(\partial_j f_i)P_{Y,i}.
\]
The first summand acts on the volume by the negative derivative
just calculated, and the other summands act by right multiplication
on $R_Y$. This is \eqref{eq:transfer-action}. For the identity map
the two terms combine by $P_jg-gP_j=t\partial_j g$ to give ordinary
right multiplication on $ag$.

For clarity, the underlying identifications are transitive.
On the zero-section tests they are induced by the equality of
composites in \eqref{eq:test-transitivity}. The closed calculation
uses its adjunction map and the projection calculation uses the
top pairing sending the coordinate volumes to their product. In
particular the graph identifications use precisely the determinant
of the cotangent triangle. For $X\xrightarrow f Y\xrightarrow g Z$
the underlying tensor of transfers cancels the middle volume by
$\lambda_f\otimes f^*\lambda_g\simeq\lambda_{gf}$. There is no
extra Tor term, since $T_g$ is flat over $\OO_Y$ up to its shift
and the second transfer is induced on the left. The right action
of $P_{X,j}$ on the coordinate frames has coefficients
$\sum_i(\partial_j f_i)f^*(\partial_i g_k)$ at $P_{Z,k}$.
These equal $\partial_j(g_k\circ f)$, and the derivative on a
coefficient is still $-t\partial_j$. This proves transitivity as
bimodules. The description by the cotangent triangle, or the same
calculation for \'etale coordinate changes, identifies the local
formulas on overlaps.

For products the Jacobian is block diagonal. The determinant
pairings are the products of the two pairings, with the sign of
the permutation grouping each shifted line with its dual. This
is the graded interchange sign in the external product. For
several maps all parenthesizations evaluate the same intervening
lines in the ordered tensor product. The identification agrees on
underlying tests with Lemma~\ref{lem:diagonal-period} by the product
of the zero sections and the augmentation of $\Delta$. All
composite transfers for a fixed map are in the same single degree.
Their mapping spaces as graded bimodules are therefore discrete,
and forgetting the actions is faithful on maps in that degree.
The identities just checked give the coherent constraints on the
transfers. Tensoring with them gives the constraints on arbitrary
inputs.
\end{proof}

\subsection{Convolution on a completed fiber}\label{sec:complete-convolution}

We now identify the local maps required by Theorem~\ref{thm:tree-descent}.
The incidence with more than two flags is useful here. It allows a
single base change calculation to compare all the ways of multiplying
kernels. Choose a representative $b_0$ of the semisimple class of the
square at $\mi$. Write
\[
 D=Z_G(b_0),\qquad F=\Bcal_G^{b_0},\qquad
 E_j=[F^j/D],\qquad A_j(s_0)=[F^j/Z_G(s_0)] \quad (j\geq1),
\]
where $s_0^2=b_0$ and we take one representative per $D$-class.
Write $Q_b=E_1$. In the formulas below the subscript $0$ on a
$D$-module category denotes the trivial character for the closure
$D_0$ of the group generated by $b_0$ in the inertia. The same
convention applies to $Z_G(s_0)$. We will use the functors
\begin{equation}\label{eq:chain-action}
 (K_1,\ldots,K_a,L)\longmapsto
  (p_0)_*\, d^!(K_1\boxtimes\cdots\boxtimes K_a\boxtimes L),
 \qquad
 A_{a+1}(s_0)\xrightarrow{d} E_2^a\times A_1(s_0).
\end{equation}
Here $d$ takes the consecutive pairs $(F_{i-1},F_i)$ and the last flag
$F_a$, and $p_0$ keeps the first flag. For multiplication of $a\geq1$
kernels use $E_{a+1}\to E_2^a$ and the projection to the first and last
flags. The unit is the direct image of the dualizing object of $Q_b$
on the diagonal. We take products and direct images on stacks with
the extraordinary inverse image convention.

\begin{lemma}\label{lem:external}
For the formal loop spaces in Lemma~\ref{lem:untwist}, the comparison
for ordinary rotation carries the external product with diagonal
rotation to the external product of $D$-modules over the same period.
The identification is compatible with iterated products, permutations,
schematic extraordinary inverse images and proper direct images.
For shifted rotation it has the same property on the indicated
trivial-character summands.
\end{lemma}
\begin{proof}
The assertion on a product of smooth affine charts is
Lemma~\ref{lem:diagonal-period}. For maps $f:U'\to U$ and $g:V'\to V$
between charts let $c_f,c_g$ denote the identifications from
Lemma~\ref{lem:right-transfer}. We write $!$ for the operations on
the respective sides. The compatibility required on a chart is
\[
\begin{CD}
 \kappa_{U'\times V'}((f\times g)^!(M\boxtimes N))
   @>{c_{f\times g}}>> (f\times g)^!\kappa_{U\times V}(M\boxtimes N)\\
 @V{\beta_{f^!M,g^!N}}VV @VV{(f\times g)^!\beta_{M,N}}V\\
 \kappa_{U'}(f^!M)\boxtimes_S\kappa_{V'}(g^!N)
   @>{c_f\boxtimes c_g}>> f^!\kappa_U(M)\boxtimes_S g^!\kappa_V(N).
\end{CD}
\]
The vertical maps include the product identifications for pullbacks.
After evaluating at the two generators the horizontal maps use
\eqref{eq:normalized-transfer}. Both routes act on the two operator
algebras by multiplication into the product algebra. The relative
volume lines are identified by the top exterior pairing for the
direct sum. Equation~\eqref{eq:transfer-action} gives the same action
on the first block of variables on both routes, and likewise on the
second. This proves the square as a square of bimodule maps. Its
compatibility with composition follows from the last part of
Lemma~\ref{lem:right-transfer}.

Theorem~\ref{thm:koszul} compares the charts of a smooth nerve as in
\cite[version~3, proof of Theorem~3.4.9 and Theorem~3.4.12]{Ch23}.
On each connected chart $U$ let $\mathsf Q_U=[2\dim U]\langle\dim U\rangle$.
For a smooth map $p:U\to V$ of relative dimension $r$, the adjustment
already included in \eqref{eq:normalized-transfer} is
$\mathsf Q_U\mathsf Q_V^{-1}=[2r]\langle r\rangle$.
For $U\to V\to W$ the middle shifts cancel, leaving
$\mathsf Q_U\mathsf Q_W^{-1}$. On a product chart
$\mathsf Q_{U\times V}=\mathsf Q_U\mathsf Q_V$ by additivity of dimension.
Thus descent and products use the same normalization without a further shift.

Use the preceding square on the product of two such nerves. It
commutes with each face and degeneracy in either direction. The
product of the resolutions in Lemma~\ref{lem:diagonal-period}
gives the same map after any iterated refinement. Thus the maps
on charts define a map of descent data. Its inverse is obtained by
the inverse equivalences on the same charts. We use the descent
description of the comparison here, without moving a localization
through a totalization. For a schematic map refine the atlases of
source and target by their fiber product to compute its pullback.
The same squares identify this operation on the two sides.
On the generic Rees fiber the transfer is the ordinary right
$D$-module transfer with relative shift $[\dim U'-\dim U]$.
Forgetting the grading on the indicated generators as in
Lemma~\ref{lem:untwist} keeps the single positive period by
Lemma~\ref{lem:right-resolution}.

For a proper map use the left mate of the pullback comparison.
The unit and counit are then the corresponding adjunction maps.
In a Cartesian square the proper base change map is itself the mate
of transitivity of inverse image. Pasting these comparisons cancels
an adjacent unit and counit by the triangle identity. It follows
that the mates preserve the product and composition constraints
just proved. Finally, for the shifted action the gauge on a product
is the pair of gauges. On the selected summands each central turn
acts trivially and the two trivializations multiply. This gives
the same comparison with shifted rotation.
\end{proof}

Convolution uses ordinary pullback to match a flag and its holonomy.
The comparison with differential operators uses extraordinary pullback.
We compare the two functors before completion, over $X_B=[B/B]$ with
its action by rotation of loops in the classifying stack of $B$.

\begin{lemma}\label{lem:matching-orientation}
Let $Y$ be a product of the even and odd incidences, possibly with some flags
already matched. For two consecutive endpoint maps $f,g:Y\to X_B$, let
\[
\begin{CD}
 Y' @>{q}>> X_B\\
 @V{d}VV @VV{\Delta}V\\
 Y @>{(f,g)}>> X_B\times X_B
\end{CD}
\]
be the derived pullback square. There is a rotation-equivariant identification
$d^!M\simeq d^*M$ for bounded coherent $M$, natural under derived base change
of the matching. It holds also for the continuous extensions from these objects.
For any finite chain the identifications commute with reordering the matches,
grouping consecutive matches and inserting the diagonal unit.
\end{lemma}

\begin{proof}
We first fix the trivialization on the original diagonal. For a perfect
cotangent complex $L$ write $\det(L)[\rk L]$ for its shifted determinant.
Let $\mathfrak b=\Lie(B)$. Right translation identifies the tangent complex
of $X_B$ at $b$ with
$\big[\mathfrak b\xrightarrow{1-\Ad(b)}\mathfrak b\big]$ in degrees $-1,0$.
A change of frame $h$ acts by $\Ad(h)$ on both terms. The determinant of the
cotangent complex is thus trivialized by evaluation of a line against its dual.
The closing arrow of rotation at $b$ is precisely the change of frame $h=b$.
In particular it preserves this evaluation, as do its iterates. This checks
equivariance on the action nerve. Indeed the action on the loop groupoid is
given by this central automorphism of the identity, and isomorphisms of lines
on the classical stack $X_B$ form a discrete space. The cotangent triangle
identifies $L_\Delta$ with $L_{X_B}[1]$. We use the inverse determinant
trivialization for $\Delta$, of virtual rank zero. Thus the relative
duality formula below gives $\Delta^!\OO_{X_B^2}\simeq\OO_{X_B}$
with its rotation action already fixed.

Here is the relative duality calculation, including the base change in the
statement. On the atlas $B\times B$ of the target, $\Delta$ is the map
$(b,h)\mapsto (b,hbh^{-1})$. Factor it by adjoining the variable $h$ and
then imposing the graph equation $b'=hbh^{-1}$. The projection is smooth
of dimension $m=\dim B$ and the graph is cut out locally by $m$ regular
equations. Under an arbitrary derived pullback the graph is represented over
the smooth chart ring $A$ by the pulled back Koszul algebra $K$ on those
equations. Let $V$ be the free module of equations, so that
$V[1]$ generates the graded algebra of $K$. Exterior multiplication
followed by projection to the top exterior power identifies
\[
 \RHom_A(K,N)\simeq K\otimes_A N\otimes_A(\det V)^\vee[-m].
\]
Here the tensor products are derived. The formula holds for every $N$ since
$K$ is finite free as a graded module. The left side computes the right
adjoint of restriction of scalars for the graph. The smooth inverse image
contributes $\det(\Omega_{\rm rel})[m]$. Together these give precisely
\[
 d^!M\simeq d^*M\otimes q^*\bigl(\det(L_\Delta)[\rk L_\Delta]\bigr).
\]
The graph contributes the inverse determinant because its conormal occurs
in degree $-1$. A change of equations acts on the top Koszul term by its
determinant, giving the transition map of the conormal determinant. The
smooth factors transform by the determinant on relative differentials.
These are the local expressions of the natural Gorenstein comparison
on schemes \cite[version~7, Proposition~7.2.9, \S7.3.4 and
Proposition~7.3.8]{Ga12}. The charts are of finite type and the displayed
factorization has finite Tor amplitude and invertible relative dualizing
complex. Thus the comparison descends on smooth presentations and is
preserved by derived base change even when the new equations cease to be
regular. In particular $d^*$ preserves bounded coherent objects. Pulling
back the evaluation fixed on $X_B$ gives the required equivariant map.
No trivialization has to be chosen on the derived intersection. Restricting
to compatible supports and extending by filtered colimits gives the same
map on the indicated ind-completions.

For two matches let $Y_i$ impose match $i$ and let $Y_{12}$ impose both.
Write $\epsilon_i$ for the comparison on $Y_i$ and use a second index
after a vertical bar for a match already imposed. The two squares are
\[
\begin{CD}
 Y_{12} @>{d_{2|1}}>> Y_1\\
 @V{d_{1|2}}VV @VV{d_1}V\\
 Y_2 @>{d_2}>> Y
\end{CD}
\qquad
\begin{CD}
 d_{2|1}^!d_1^! @>{\epsilon_{2|1}\,\epsilon_1}>>
 d_{2|1}^*d_1^*\\
 @V{\simeq}VV @VV{\simeq}V\\
 d_{1|2}^!d_2^! @>{\epsilon_{1|2}\,\epsilon_2}>>
 d_{1|2}^*d_2^* .
\end{CD}
\]
The first is Cartesian since both orders pull back the product of the
two diagonals, even if the two pairs use a common flag. The vertical maps
in the second square are transitivity for the two factorizations. In the
simultaneous Koszul model the horizontal maps evaluate the two pulled back
determinants. Interchanging the graph factors contributes $(-1)^{m^2}$
and interchanging the two smooth factors contributes the same sign.
Equivalently each full shifted determinant has degree zero. For any number
of matches the tensor product of the Koszul pairings is the pairing for
the direct sum, with its exterior signs. This single map realizes every
parenthesization and every permutation, hence also their compatibilities.

Finally, on inserting the unit, the new flag is first repeated and then
identified with its neighbor. Over $X_B$ this is the section $\Delta$ of
a projection $\operatorname{pr}_i:X_B^2\to X_B$. In the cotangent triangle
for $\operatorname{pr}_i\Delta=\id$, the relative cotangent of the projection
restricts to $L_{X_B}$ and the graph term is $L_{X_B}[1]$. Their determinants
cancel by the very evaluation used above. The two projections give the
same cancellation since changing the sign of the difference map has
determinant $(-1)^{\rk L_{X_B}}=1$. In convolution the unit is pushed
forward by $X_B\to X_B\dprod_{[G/G]}X_B$. This map is proper since
$X_B\to[G/G]$ is representable and separated. Moving this direct image
through the matching by proper base change leaves the graph of the
endpoint map as a section of $Y\times X_B\to Y$. This is the base change
of the preceding section calculation. Projection back to $Y$ thus
gives the identity, with the same comparison for either unit. Tensoring
with the remaining matches proves the assertion for a chain.
\end{proof}

\begin{theorem}\label{thm:local-actions}
There are simultaneous equivalences
\begin{equation}\label{eq:completed-modules}
 \begin{aligned}
 \Gamma_\mi\Tcal(\mathfrak Z)&\simeq\Dcal(E_2)_{0,\per},\\
 \Gamma_\mi\Tcal(V_G)&\simeq
          \bigoplus_{s_0^2=b_0\,/\,D}\Dcal(A_1(s_0))_{0,\per}.
 \end{aligned}
\end{equation}
Here the index denotes $D$-conjugacy classes of square roots in the
odd component. The first equivalence is monoidal and the second
intertwines its action with \eqref{eq:chain-action}. The projection
$\Gamma_\mi$ is compatible with the products, with the projected unit
as unit in the torsion category. The unit comparison is induced by
the symmetric monoidal comparison on the single-flag diagonal.
\end{theorem}
\begin{proof}
For any number of flags take the even incidence
$\mathcal L[\Bcal_G^j/G]$ and its odd pullback by the square. In the
even case the proof of Lemma~\ref{lem:semisimple} uses the central
gauge $g$ on the class $[g]$ in $[G/G]$. A nontrivial unipotent part
kills the torsion contribution by Lemma~\ref{lem:central-unip}. On the
remaining semisimple class use $w\mapsto b_0w$ from the completion of
$D$ at $1$. The normal operator is $1-\Ad(b_0)$ on $\Lie G/\Lie D$.
On each flag the moving normal directions are removed by $1-b_0$,
as in Lemma~\ref{lem:slice}. This gives the completed loops of $E_j$
with turn $b_0 w$. The odd calculation gives those of $A_j(s_0)$,
with exactly the same boundary variable $w$, using $s_0\sqrt w$ on
the odd factor. The argument of Lemma~\ref{lem:untwist} identifies
the torsion categories on these incidences with the stated summands
of the periodic categories. The inclusions $Z_G(s_0)\subset D$
are the maps on groups upon forgetting the odd root. All of this
commutes with repeating and forgetting flags.

We describe the pullback used to compose kernels. Two neighboring
flags are matched over $X_B=[B/B]$. At the constant loops the matching
is over $Q_b$. For example
\[
 A_2(s_0)=E_2\times_{Q_b}A_1(s_0).
\]
Indeed the second factor supplies the reduction of the common
$D$-torsor to $Z_G(s_0)$, and the matching identifies the last flag
on the two torsors. Iterating gives the varieties of chains in
\eqref{eq:chain-action}. The matching maps $d$ to the products are schematic and smooth
on the constant stacks. To see this, the components of $F$
are homogeneous for $D^\circ$. An element of $D$ preserving a
component belongs to $D^\circ$. Indeed after multiplication by an
element
of $D^\circ$ it belongs to $B'\cap D$ for a flag $B'$ in that
component, and this intersection is connected by the root description
in Lemma~\ref{lem:purity}. Thus $Q_b$ is a disjoint union of classifying
stacks of Borels of $D^\circ$. Its diagonal is smooth and schematic,
and matching is its base change. Forgetting the internal flags is
proper, with projective flag fibers.

Apply Lemma~\ref{lem:matching-orientation} to the original product of
incidences. It replaces each ordinary matching pullback in convolution by
extraordinary pullback, compatibly with every grouping of the flags.
All the resulting maps
on completed loops are induced by maps of the constant stacks.
Indeed the boundary parameter maps to the same $w$ in each even factor.
Use Lemma~\ref{lem:external} for external products, then
Lemma~\ref{lem:untwist} for the matching and the proper projection.
The result is \eqref{eq:chain-action}. To check substitution let $p$ forget the flags internal to one
block and let $d'$ match its remaining endpoint with the next
block. Pull $p$ back along $d'$ to a map $\widetilde p$ and
write $\widetilde d$ for the other projection. Then
\[
            (d')^!p_*\simeq\widetilde p_*\,\widetilde d^{\,!}.
\]
Here $p$ is proper and the matching is smooth on the constant
stacks. The square is also derived Cartesian before applying the
comparison. Lemma~\ref{lem:external} identifies the mate defining
this map. Moving each inner projection past the next matching
reduces a grouped operation to the single chain in
\eqref{eq:chain-action}. For three consecutive blocks the two
reductions are the mate of the same composite pullback square.
For any number of blocks all internal units and counits cancel
in pairs by the triangle identities. The coherent pullback
comparisons of Lemma~\ref{lem:right-transfer} and the determinant
evaluations of Lemma~\ref{lem:matching-orientation} thus give
the same constraints for all substitutions.

For the torsion projection let $C_\mi=\Gamma_\mi Z$ be the tensor
of the fibers of $Z\to Z[z_i^{-1}]$ in Lemma~\ref{lem:torsion-end}.
The map $C_\mi\to Z$ induces an isomorphism
$C_\mi\otimes_Z C_\mi\to C_\mi$ using either factor, since each
localization kills $C_\mi$. More generally all maps from a torsion
object to $M$ factor uniquely up to contractible choice through
$\Gamma_\mi M$. The two maps and their iterates thus agree with all
coherences. Every flag in a chain has the same invariant of its
boundary, so the projection formula moves $C_\mi$ through any
factor of the product. Applying it on each factor identifies the
product of the projections with the projection of the product. The
projected unit acts as the identity on torsion objects.

Finally use the one-flag category on $X_B$ with ordinary tensor
product. Its torsion category has unit $\Gamma_\mi\OO_{X_B}$ and
tensor product given by extraordinary pullback on the diagonal
of $X_B$ by Lemma~\ref{lem:matching-orientation}.
The comparison is symmetric monoidal by Lemma~\ref{lem:external}
and the diagonal formula. On $Q_b$ the character projection is the
identity. On each classifying stack of a connected Borel the action
of a stabilizer on the fiber of an equivariant local system factors
through its component group. This also detects the projector on
arbitrary complexes by inverse image to the point and cohomology
there. The unit on $Q_b$ for the extraordinary tensor product is its
dualizing object $\omega_{Q_b}$. Indeed on a smooth chart $a:U\to Q_b$
we have $a^!\omega_{Q_b}=\omega_U$ by transitivity, with the chart
normalization of Lemma~\ref{lem:external}. Direct image by the proper map
repeating a flag is monoidal from this tensor product to convolution,
by the same matching square. It carries the unit to the diagonal
kernel and gives the stated compatibility.
\end{proof}

\subsection{Purity for all substitutions}

For the reader's convenience we give the weight facts needed in
addition to Theorem~\ref{thm:weights}. We use the convention that
$C$ is pure of weight $w$ if its perverse cohomology in degree $i$
has weight $w+i$. On a smooth stack of dimension $d$ the dualizing
complex is $\mathbb Q(d)[2d]$ and has weight zero, also for $d<0$.

\begin{theorem}\label{thm:stack-weight}
For algebraic stacks of finite type over $\C$ with affine stabilizers,
smooth extraordinary inverse image and representable proper direct
image preserve purity of bounded constructible mixed Hodge complexes.
A pure complex splits into its shifted perverse cohomology objects
and the pure perverse objects are semisimple.
\end{theorem}
\begin{proof}
\cite[version~3, Theorem~3.1(4),(7), Definition~3.19,
Propositions~3.21--3.22 and Corollaries~3.23--3.24]{T25}.
\end{proof}

\begin{lemma}\label{lem:multi-pure}
On $E_2$ and $A_1(s_0)$ let $C,C'$ be bounded pure equivariant Hodge
complexes of weights $w,w'$. Then $\Ext^n(C,C')$ on their underlying
constructible complexes has weight $n+w'-w$. Each projected kernel
word admits a lift of weight zero. Each projected module word is a
finite sum of periodizations of pure complexes. The lifts may be chosen
so that products of homogeneous entries have weight the sum of their
weights.
\end{lemma}
\begin{proof}
On $A_1(s_0)$ use the description by symmetric flag quotients in
Lemma~\ref{lem:purity}. For $E_2$ an element of $D$ preserving a
component of a pair preserves the first component, and hence is in
$D^\circ$. The quotient for an orbit of components is therefore
a pair of flags of $D^\circ$ modulo diagonal $D^\circ$. It is the
symmetric flag quotient for $D^\circ\times D^\circ$ with interchange
of the factors. In both cases Theorem~\ref{thm:virk} applies. The
identity involution is handled as in Lemma~\ref{lem:purity}.

By Theorem~\ref{thm:stack-weight} it suffices to calculate on shifted
intersection complexes. On an orbit the equivariant pure variation
pulls back to a constant Hodge structure on the acting group by
equivariance. Its descent at the stabilizer factors through the
component group. The sign projectors for that group are rational
Hodge morphisms. Thus it is a sum of the sign variations tensored
with pure Hodge structures. Intermediate extension respects these
finite sums and constant tensor factors. In the notation of
Lemma~\ref{lem:purity} a typical pair is
$J_\lambda[d]\otimes V$ and $J_\mu[e]\otimes V'$ with $V,V'$ pure
of weights $h,h'$. The weights of the objects are $w=d+h$ and
$w'=e+h'$. The Ext group in question is
\[
 \Ext^{n+e-d}(J_\lambda,J_\mu)\otimes V^\vee\otimes V',
\]
with weight $n+e-d-h+h'$ by Theorem~\ref{thm:virk}. This proves the
first assertion. The shift from a variety to its quotient affects
both dimensions in that theorem equally.

To determine the kernel lifts, let $F_s=(G/P_s)^{b_0}$, and use the
maps
\[
 Q_b \xleftarrow{\,p\,} [F\times_{F_s}F/D]
       \xrightarrow{\,i\,} E_2 .
\]
The map $p$ keeps the first flag. On the original incidence the
structure sheaf of $\mathfrak Z_{\{s\}}$ is the extraordinary
pullback of $\OO_{X_B}$ by this projection, by
Lemma~\ref{lem:even-incidence}. The argument of
Theorem~\ref{thm:local-actions} applies with the common partial flag
retained. Consequently $\Gamma_\mi C_s$ becomes
$i_*p^!\omega_{Q_b}$. The middle space is smooth, since on components
$F\to F_s$ is a flag projection, and $p^!\omega_{Q_b}$ is the
dualizing object. The closed direct image gives a pure lift of weight
zero. The same conclusion for the unit follows from the diagonal.
For the module seeds use Lemma~\ref{lem:par-ic} and take the
intersection complex of each sign variation with its given shift.

For iterated products take external products first, which add the
weights. The matching maps are smooth by Theorem~\ref{thm:local-actions}.
On a component of relative dimension $d$, the formula
$f^!=f^*(d)[2d]$ preserves the weight, since the twist contributes
$-2d$ and the shift contributes $2d$. The remaining projections are
representable and proper, and all stabilizers in these quotient stacks
are affine. Thus Theorem~\ref{thm:stack-weight} preserves the sum of the
weights through both operations. We use these products as lifts of the
word objects. If a seed has several summands they are kept separate
in this calculation, and the resulting maps are assembled in finite
matrices.
\end{proof}

We apply the Riemann--Hilbert correspondence of Theorem~\ref{thm:rh} to all flag chains at once.
Recall the smooth constant quotient stacks of \eqref{eq:chain-action} and
Theorem~\ref{thm:local-actions},
\[
 D=Z_G(b_0),\quad F=\mathcal B_G^{b_0},\quad
 E_j=[F^j/D],\quad A_j(s_0)=[F^j/Z_G(s_0)],\quad Q_b=E_1.
\]
Include their products, partial-flag versions, repeating-flag maps, and the Cartesian squares used
to substitute convolution words. Every positive-arity matching map $d$ here is representable
smooth. Every internal-flag projection $p$ is representable proper, as checked in the proof of
Theorem~\ref{thm:local-actions}. For a partial flag the fixed locus is again a finite union of
homogeneous spaces under $D^\circ$. Indeed a parabolic containing $b_0$ contains a maximal torus
through $b_0$, and one can conjugate that torus to the fixed one by $D^\circ$. Only finitely many
parabolics of a given type contain the fixed torus. On the quotient this gives classifying stacks
of smooth stabilizers, with smooth diagonal. The fibers of the projections forgetting intermediate
flags are projective. Module chains are included, since
\[
 A_2(s_0)=E_2\times_{Q_b}A_1(s_0)
\]
and matching is a base change of the smooth diagonal of $Q_b$. Handle the nullary kernel operation
separately as $\delta_*\omega_{Q_b}$, where $\delta:Q_b\to E_2$ repeats a flag. The structural map
$Q_b\to\mathrm{pt}$ is smooth but need not be representable.

Write $f_D^\star$ for the D-module inverse image corresponding to ordinary sheaf inverse image
$f^{-1}$ under de Rham. This is the convention of \cite[\S3]{Pau13}, with
\[
 f_D^\star\dashv f_{D*},\qquad f_D^\star=\mathbb D_Xf_D^!\mathbb D_Y.
\]
For a smooth map of relative complex dimension $r$,
\begin{equation}\label{eq:shifts}
 f_D^!=f_D^\star[2r],\qquad f_B^!=f_B^{-1}[2r].
\end{equation}
On mixed Hodge modules, the formula is $f_H^!=f_H^*(r)[2r]$. Retain the Tate twist until
realization. The unit is the normalized dualizing object $\omega_X^D=a_X^!\C$, whose realization
is $\omega_{X^{\mathrm{an}}}$. Stack dimensions, which can be negative, and the existing chart
normalizations are included.

We recall the partial adjoint construction in the form needed for proper projections.
A square with right adjoints in one direction is right adjointable if its mate in that
direction is invertible.

\begin{lemma}\label{lem:partial-adjoints}
Let $I$ be a set of directions, $J\subseteq I$, and let $R_\bullet$ be an $I$-simplicial
set. Suppose a functor from its diagonal to $\mathrm{Cat}_\infty$ takes edges in the
directions of $J$ to functors admitting right adjoints. Suppose every square with one
direction in $J$ and the other in $I\setminus J$ is right adjointable in the former
direction. There is then a functor on the diagonal with the directions of $J$ reversed.
It uses the right adjoints there, leaves the other directions unchanged, and takes mixed
squares to their mates. The construction is compatible with restriction of diagrams and
reindexing of directions preserving the distinguished subset by inverse image.
\end{lemma}
\begin{proof}
\cite[version~3, Proposition~1.4.4 and Remark~1.4.5(1), (3), (5)]{LZ17}.
\end{proof}

\begin{proposition}\label{prop:rh}
On the indicated smooth quotient stacks, the de Rham equivalences give
\begin{equation}\label{eq:rhconv}
 \DR\!\left(p_*d^!(M_1\boxtimes\cdots\boxtimes M_a)\right)
 \simeq p_*^{\mathrm{an}}d^{\mathrm{an},!}
 \left(\DR(M_1)\boxtimes\cdots\boxtimes\DR(M_a)\right)
\end{equation}
for bounded regular holonomic inputs. These comparisons preserve all substitutions of kernel and
module chains, permutations of external factors, and units, with their higher coherences. On $Q_b$
they give a symmetric monoidal comparison for
\[
 L\otimes^!M=\Delta_{Q_b}^!(L\boxtimes M),\qquad\text{unit }\omega_{Q_b}.
\]
They preserve the resulting commutative enhancement of the endomorphism algebra of this unit and
its identification with the diagonal convolution unit.
\end{proposition}

\begin{proof}
\emph{Products, pullbacks, and descent.}
On a smooth scheme compute the derived de Rham complex with a Spencer resolution. The product
resolution is the total tensor product of the factor resolutions. Exterior product of forms gives
the product comparison, and permutations give the Koszul signs. All parenthesizations use the same
ordered tensor product, providing coherent associativity and symmetry.

Use the enhanced natural comparison
\[
 \DR_Xf_D^\star\simeq f_B^{-1}\DR_Y
\]
as in \cite[\S\S3--5]{Pau13}. The standard de Rham comparison with Verdier duality is induced by
the derived duality pairing on these resolutions, and is compatible with external products and
evaluation. Together they give
\[
 \DR_Xf_D^!\simeq f_B^!\DR_Y
\]
for arbitrary morphisms between the smooth charts. Apply these comparisons to the whole diagram of
action nerves and common refinements, and take the limit in enhanced categories.

This use of arbitrary inverse images matters: degeneracy arrows in an action nerve need not be
smooth. Also, a smooth map of stacks need not induce a smooth map between arbitrarily chosen
action-nerve terms. For smooth purity, use Cartesian pullbacks of target atlases or the already
descended operations. Formula \eqref{eq:shifts} is applied only to the actual smooth maps. Their
relative dimensions are additive and invariant under the base changes in question.

\emph{Proper direct images by mates.}
For a representable proper map $p:X\to Y$ among the correspondences above, let
\[
 c_p:\DR_Xp_D^\star\xrightarrow{\sim}p_B^{-1}\DR_Y.
\]
Define its direct-image comparison as the right mate of $c_p$:
\begin{align*}
 \DR_Yp_{D*}M
 &\xrightarrow{\eta_B}p_{B*}p_B^{-1}\DR_Yp_{D*}M\\
 &\xrightarrow{p_{B*}c_p^{-1}}p_{B*}\DR_Xp_D^\star p_{D*}M\\
 &\xrightarrow{p_{B*}\DR_X(\epsilon_D)}p_{B*}\DR_XM.
\end{align*}
The adjoint pairs are $p_D^\star\dashv p_{D*}$ and $p_B^{-1}\dashv p_{B*}$. Since the vertical de
Rham functors are equivalences identifying the left adjoints, this mate is an equivalence. It
includes the closed immersion $\delta$ and identifies the adjunction units and counits.

\emph{Base change and higher coherence.}
Proper base change is the mate of the corresponding identity for pullbacks. Thus the choices above
identify the base-change transformations. Smooth purity changes them into
\[
 g^!p_*\xrightarrow{\sim}p'_*g'^!
\]
on the matching/projection squares.

To record all coherences, take the multisimplicial diagram of Cartesian squares generated by the
proper projections, smooth matchings, external products, and their iterates. Add a simplicial
interval direction encoding the enhanced de Rham natural equivalence. Take $J$ in
Lemma~\ref{lem:partial-adjoints} to consist of the proper directions, initially acting by inverse
image. These edges have the right adjoints just described. For a remaining pullback direction the
mate is proper base change. For an exterior product the mate is the proper K\"unneth map, obtained
from base change and the projection formula one factor at a time. Squares involving the de Rham
direction are adjointable because its vertical maps are equivalences identifying pullbacks. Thus
the lemma applies to each diagram and is compatible with forgetting or grouping directions. The
result is a functor on the whole multisimplicial diagram with those directions reversed by right
adjoints, not merely a collection of transformations in homotopy categories. The exterior-product
constraints are included in this construction. Smooth purity then gives precisely the convention
of \eqref{eq:rhconv}.

Every contraction of a finite tree of convolution operations is a pasting of the
matching/projection squares. Its direct flattening and any succession of intermediate contractions
are images of this one enhanced diagram. Hence their comparison includes every higher simplex.
This proves the required tree compatibilities without an assumption that the relevant mapping
spaces are discrete.

\emph{The symmetric unit subsystem.}
By the proof of Theorem~\ref{thm:local-actions}, $Q_b$ is a disjoint union of classifying stacks
of connected Borels. Its diagonal is smooth and representable. The product and diagonal-pullback
comparisons give the symmetric monoidal comparison for $\otimes^!$, with its normalized dualizing
unit. The same base-change diagram gives
\[
 \delta_*L\star\delta_*M\simeq\delta_*(L\otimes^!M).
\]
Since $\delta$ is a closed immersion, $\delta_*$ is fully faithful. This transports the specified
symmetric monoidal structure on the diagonal subcategory, and therefore the $E_\infty$ refinement
of the endomorphisms of its unit. No symmetry of the whole convolution category is asserted.
\end{proof}

\begin{lemma}\label{lem:local-system-formal}
Take any finite list of the kernels and module objects just described,
including the unit. Their system \eqref{eq:multi} on the right of
\eqref{eq:completed-modules} is formal over $P$. On the subsystem
of the unit this formality is induced by a comparison of commutative
algebras of endomorphisms of $\omega_{Q_b}$ for the extraordinary
tensor product.
\end{lemma}
\begin{proof}
First remove the period and fix the homogeneous summands of Lemma~\ref{lem:multi-pure}. For each
profile $\pi=(x_1,\ldots,x_a;y)$ let $a_\pi:X_\pi\to\mathrm{pt}$ be the structure map of the
output stack and take the mixed complex
\[
 \mathcal M_\pi
 =(a_\pi)_*\RR\mathcal Hom\bigl(\mathsf C_\pi(x_1^H,\ldots,x_a^H),y^H\bigr),
 \qquad \mathsf C_\pi=p_*d^!\boxtimes,
\]
where superscripts denote the chosen Hodge lifts. For the nullary kernel let $\mathsf C_\pi$ be
the Hodge lift of $\delta_*\omega_{Q_b}$. Substitution is obtained by external product of
evaluations, smooth matching, proper projection, and composition. The projection formula and
counit define these maps with the same adjunction conventions as above.

The enhanced six-operations formalism of Theorem~\ref{thm:weights} and its realization
transformation on correspondences \cite[version~3, Theorem~3.1 and Proposition~3.16]{T25} show
that rational realization preserves this whole system. The internal Hom is bounded constructible.
Its direct image to a point is in the bounded-below range of Proposition 3.16, with cohomology
finite in each degree as in Lemma~\ref{lem:purity}. After extension of scalars from $\mathbb Q$ to
$\C$, composing realization with Proposition~\ref{prop:rh} identifies it with the D-module system
\eqref{eq:multi} for \eqref{eq:chain-action}, including its specified commutative unit subsystem.
For a profile $(x_1,\ldots,x_a;y)$ shift the weight index on maps
by assigning the new weight
\[
          b_{\rm new}=b_{\rm old}+\sum_{i=1}^a w(x_i)-w(y).
\]
At each substitution the two occurrences of the internal color cancel.
Thus this indexing is additive for all substitutions, and by
Lemma~\ref{lem:multi-pure} weight $b_{\rm new}$ has cohomology only
in that degree. Apply the symmetric monoidal splitting of
Theorem~\ref{thm:weights} and the truncation zigzag of
Lemma~\ref{lem:purity} in this index to every profile. For the piece $\mathcal M_{\pi,b}$ of new
weight $b$ this gives
\[
 \mathcal M_{\pi,b}\longleftarrow\tau_{\leq b}\mathcal M_{\pi,b}
 \longrightarrow H^b(\mathcal M_{\pi,b})[-b]
\]
The tensor of truncations in bounds $b_i$ has bound $\sum_i b_i$. Truncation adjunction gives the
coherent factorizations for every substitution, since the map into the truncation is determined by
its composite into the untruncated complex on sources in that range. This gives the zigzag for the
entire operad and its symmetric unit subsystem and induces the identity on cohomology.The
reassembly of the homogeneous summands by matrices commutes
with substitutions, since along each inner edge one sums over the
same finite list of summands.

The process also applies to the extraordinary tensor product on $Q_b$,
where the dualizing object has weight zero. In this case it is symmetric
monoidal. The map repeating a flag is a closed immersion on the
constant stacks and its direct image is fully faithful, as is seen
by restriction to its image. Under this direct image the operation
on the unit is the one on the diagonal by
Theorem~\ref{thm:local-actions}. Applying the zigzag simultaneously
to this map and to the preceding profiles identifies the restriction
to the unit with the comparison of commutative endomorphism algebras.

It remains to pass from ordinary to periodic maps. Let $v=u^{-1}$, of
degree $-2$. For a profile $\pi$ of inputs and output let $M_\pi$ be
its ordinary mapping complex, and let $D_A(\pi)$ be the mapping complex
between the freely extended objects over $A$. Write $A_l=\C[v]/(v^l)$.
There are natural maps
\begin{equation}\label{eq:multi-period}
 D_P(\pi)\ \longleftarrow\ D_{\C[v]}(\pi)[v^{-1}]
   \ \longrightarrow\
 \widehat M_\pi[v^{-1}],\qquad
 \widehat M_\pi=\varprojlim_l (M_\pi\otimes_\C A_l).
\end{equation}
The left arrow extends scalars and the right arrow reduces at every
finite level before localization. Both are equivalences by the proof
of Lemma~\ref{lem:prodperiod}, applied to the product of the inputs
and the output. Indeed smooth matching and proper projection give
bounded regular holonomic products. A product of free extensions is
free on the ordinary product, since all factors use the same scalar
ring. At each finite level free-module adjunction gives
$D_{A_l}(\pi)\simeq M_\pi\otimes_\C A_l$.

For clarity let $B_\pi=D_{\C[v]}(\pi)[v^{-1}]$ and
$C_\pi=\widehat M_\pi[v^{-1}]$. For a finite ordered tree with vertex
profiles $\pi_i$ and outside profile $\pi$, we obtain a commutative
diagram with tensor products over $P$
\[
\begin{CD}
 \bigotimes_iD_P(\pi_i) @<<< \bigotimes_iB_{\pi_i}
                  @>>> \bigotimes_iC_{\pi_i}\\
 @VVV @VVV @VVV\\
 D_P(\pi) @<<< B_\pi @>>> C_\pi .
\end{CD}
\]
Each vertical arrow substitutes along the internal edges. On the right,
before inverting $v$, project all factors to the same $A_l$, tensor
over $A_l$, substitute there and pass to the limit. This defines a map
from the tensor of the limits without interchanging tensor and inverse
limit. Both squares commute because extending scalars for a map and
then substituting gives the extension of the substituted map. At each
$l$ this holds on complexes for every contraction of edges, including
the empty product for a unit. The transition maps preserve these
identities. Thus the diagram compares the entire systems of operations.

In degree $n$ the cohomology of the right side of \eqref{eq:multi-period}
is $\prod_{j\in\Z}H^{n+2j}(M_\pi)v^j$. Each factor in a substitution has
a lower bound on its ordinary Ext degrees. For fixed input degrees $n_i$
in the periodic complexes this bounds each exponent $j_i$ below.
The coefficient of $v^j$ therefore involves only finitely many tuples
with $\sum_i j_i=j$. Applying the diagram to both arrows of the weight
comparison gives the assertion over $P$, with the symmetric comparison
on the unit.
\end{proof}

\subsection{The comparison with the parameter fixed}\label{sec:marked-action}

Choose as kernel colors the reduced words of \eqref{eq:gens} before
application to a seed, including the empty word $\one$. Take as module
colors their translates of the seeds for all $\xi$, omitting zero
objects. Denote the two systems \eqref{eq:multi} by
$\mathscr D_{\rm a}$ and $\mathscr D_{\rm s}$, using periodization
on the real side. Let $\mathscr B_{\rm a},\mathscr B_{\rm s}$ be
their degree-zero cohomology systems.

\begin{lemma}\label{lem:system-colors}
These lists consist of compact generators. Every product is a retract
of a finite sum of colors of its output type. The two cohomology
systems have the form $\mathscr B_{\rm a}\otimes P$ and
$\mathscr B_{\rm s}\otimes P$, with the properties
\ref{it:multi-finite} and \ref{it:multi-rep} for $Z=R^W$.
There is an isomorphism
$\mathscr B_{\rm a}\simeq\mathscr B_{\rm s}$ preserving all
substitutions. On kernel maps it is the degree-zero comparison of
Theorem~\ref{thm:even-kernels} and on unary maps for each label it
is Theorem~\ref{thm:alg}.
\end{lemma}
\begin{proof}
The top-standard induction of Corollary~\ref{cor:words} before applying
the words to a seed gives generation of the finite kernel category by
the chosen reduced words. In the ordinary kernel category the maps
between all words are concentrated in degree zero by
Lemma~\ref{lem:even-words}. A word $J$ is a retract of a bounded
complex of finite sums of reduced words. Compute the two maps also
allowing $J$ in the additive category of terms. By degree-zero
concentration this computation takes place in its bounded homotopy
category. As $J$ is in degree zero, a composite homotopic to its
identity equals the identity in that degree. Hence $J$ is a retract
of the degree-zero term. Transport this retraction to the spectral
kernels by Theorem~\ref{thm:even-kernels}, or apply either action to
a seed. This proves the required finite retraction statement, also
for any product with a module input. Generation for the module objects
is Corollary~\ref{cor:words} and Theorem~\ref{thm:input}.

The same results on maps give the two cohomology descriptions and
finiteness over $Z$. For a kernel the two maps from $Z$ agree, since
the flags have the same invariant of their common boundary. Thus
an invariant scalar in any slot in a chain gives the same map as
that scalar on the output. This proves \ref{it:multi-finite}.
Representability in \ref{it:multi-rep} follows from the retractions
just constructed, since evaluation at the product is the corresponding
summand of evaluation on a finite sum.

It remains to compare the operations themselves. With only kernel
inputs use the monoidal comparison of Theorem~\ref{thm:even-kernels}.
For a module profile fix its label and write the kernel inputs as
$J_1,\ldots,J_r$, the last input as $KX$ and the output as $LX$.
Let $D=J_1\cdots J_r$. On the space of maps $f:DKX\to LX$ use
$c_{DK,L}$ of Lemma~\ref{lem:integral-action}. Here $DK$ is the
concatenated word. This definition uses no decomposition of the
product into summands.

Consider simultaneous substitution. Let $u_i:P_i\to J_i$ be the
kernel operations, with $P_i$ the product of the inputs of $u_i$,
and let $h:EX\to KX$ be the last operation, with $E$ including
its last input word. Let $u=u_1\star\cdots\star u_r$. The substituted
map is
\[
 (P_1\cdots P_r)EX\xrightarrow{u_{EX}}DEX
             \xrightarrow{D(h)}DKX\xrightarrow{f}LX .
\]
Lemma~\ref{lem:integral-action} identifies the first arrow with
$u_{EX_{\rm s}}$, the second with $D(c(h))$, and the composite
with $c(f)\circ D(c(h))\circ u_{EX_{\rm s}}$. This also covers
$P_i=\one$ for a nullary kernel operation. For $r=0$ it is ordinary
composition. Contracting the incoming subtrees at the root now gives
the comparison for any finite tree by induction on its vertices.
On a summand specified by idempotents $e,e'$ the operation space
is the image of $f\mapsto e'fe$, which is respected by the same
composition calculation. Distinct labels are orthogonal and the
action preserves each label. This proves the comparison on the
whole degree-zero system.
\end{proof}

For a commutative $P$-algebra $C$ let $\mathscr S(C)$ be the
one-color system with $C$ in every arity, including zero, and
substitution given by multiplication. This is the system on the
unit of $\Mod(C)$ with its symmetric tensor product. In particular
a map of commutative algebras gives a coherent map of such systems.

\begin{lemma}\label{lem:fixed-scalar}
On both sides there is a specified equivalence from
$\mathscr S(R\otimes P)$ to the subsystem on $\one$. The resulting
action on module objects is right monodromy on the real side and
tensor product by the marked square on the spectral side. For each
$\mi$, the comparison to the strict completed cohomology system
obtained by applying $\Gamma_\mi$ and Lemma~\ref{lem:local-system-formal}
restricts, under this specification, to a map homotopic to
\[
       \mathscr S(R\otimes P)\longrightarrow
       \mathscr S\big((R\otimes_Z\widehat Z_\mi)\otimes P\big)
\]
induced by completion.
\end{lemma}
\begin{proof}
On the real identity position use the regular local system on the
frame torus. Local systems on the torus are modules over the group
algebra of its fundamental group, since its universal cover is
contractible. Their normalized convolution is the balanced tensor product.
In fact on the fiber of multiplication the action
of a loop is the action on the first variable and its inverse on the
second. Compact integration with the unit normalization gives the
derived coinvariants for this action, by oriented torus duality.
The bar resolution of the middle group identifies these coinvariants
with the relative tensor product over $R$. For a chain of frames
one takes the bar resolution in each middle variable. This identifies
all the associative constraints and the action on the last frame.
In particular the free rank-one system has precisely the required
scalar action. Equivalently the degree-zero comparison on this
position extends by ordinary truncation before periodization.

For the spectral unit let $\alpha:X_B\to T$ be the Cartan map and
$\Delta:X_B\to\mathfrak Z$ the diagonal. The functor on perfect
complexes $D\mapsto\Delta_*\alpha^*D$ is monoidal for convolution
by matching equal flags. It acts by tensoring with $p^*D$ where
$p:V_G\to T$ is the marked square. This follows by applying the
projection formula on the matching diagram with one diagonal edge,
also for repeated edges. The functor factors through the symmetric
tensor category on $X_B$ with its rotation. On the free rank-one
object the resulting map of systems is an equivalence by the unit
calculation of Lemmas~\ref{lem:even-heart} and~\ref{lem:even-words},
with the descent of Lemma~\ref{lem:par-tilt}.

The point of retaining the symmetric tensor structure on the diagonal
is that its scalar map after projection and purity is a map of
\emph{commutative} $P$-algebras. Indeed projection on the single
flag is symmetric monoidal with the projected unit by
Theorem~\ref{thm:local-actions}, and the comparison of
Lemma~\ref{lem:local-system-formal} on that unit is symmetric.
Let $\Delta_b:Q_b\to E_2$ be the map repeating a fixed flag.
Its direct image is fully faithful, and it sends $\omega_{Q_b}$ to
the convolution unit on the completed category. We therefore have
\[
 H^0\REnd_{\Dcal(Q_b)_\per}(\omega_{Q_b}\otimes P)
 \simeq H^0\REnd_{\Gamma_\mi\Tcal(\mathfrak Z)}(\Gamma_\mi\one)
 \simeq R\otimes_Z\widehat Z_\mi .
\]
The last map is Lemma~\ref{lem:torsion-end} for the diagonal kernel.
Its odd endomorphisms vanish by the same lemma. This gives the target
algebra after adjoining the period and identifies the degree-zero map
with completion.

Choose a basis of $X^*(T)$. The commutative algebra $R\otimes P$ is
obtained from the free commutative $P$-algebra on the corresponding
degree-zero variables by inverting them. A map into a commutative
$P$-algebra amounts to points in its underlying mapping space from
$P$, one for each variable, in components invertible in $H^0$.
More precisely, for a commutative target $D$, restriction to these
variables identifies the space of maps of commutative $P$-algebras with
$\prod_{i=1}^{\dim T}\mathrm{GL}_1(D)$, where $\mathrm{GL}_1(D)$ is
the union of the invertible components of $\operatorname{Map}_{P}(P,D)$.
Here one uses characteristic zero to identify the free commutative
algebra on degree-zero generators with the polynomial algebra.
The two scalar maps give the same classes in $H^0$. Choose a path
between the two images of each of the finitely many variables. Each
path stays in a component of units, so the universal property of
localization extends these paths to a homotopy of commutative
$P$-algebra maps. This gives the asserted homotopy after applying
$\mathscr S$. Agreement on degree-zero endomorphisms of a unit
without the commutative lift would not justify this step.
\end{proof}

\begin{theorem}\label{thm:simultaneous}
With the choices of colors above there is an equivalence of systems
of operations over $P$
\begin{equation}\label{eq:operad-comparison}
 \mathscr D_{\rm a}\simeq\mathscr B_{\rm a}\otimes P
   \xrightarrow{\ \sim\ }\mathscr B_{\rm s}\otimes P
   \simeq\mathscr D_{\rm s}.
\end{equation}
It induces Lemma~\ref{lem:system-colors} on degree zero and restricts
to the specified identification of $\mathscr S(R\otimes P)$.
\end{theorem}
\begin{proof}
Before periodization on the real side every profile has maps only in
cohomological degree zero by Lemma~\ref{lem:system-colors} and its
proof. Nonpositive truncation is compatible with all substitutions by
the tensor bound on degrees. It gives the first comparison, including
the given ordinary scalar system, after tensoring with $P$.
For the middle map extend Lemma~\ref{lem:system-colors} over $P$.
On a tree with vertex entries $u^{j_v}f_v$ of homogeneous degrees
$2j_v$, substitution gives $u^{\sum_v j_v}$ times the substitution
of the $f_v$ in degree zero. The period is central and even. Thus
the same comparison works on every profile over $P$, including
the entire subsystem on $\one$.

On the spectral side project every color to its $\mi$-torsion object.
Theorem~\ref{thm:local-actions} identifies this as a map of systems.
For any profile the induced map on cohomology is completion. Apply
Lemma~\ref{lem:torsion-end} to the direct sum of the product of the
inputs and the output and take the corresponding off-diagonal entry.
The products are compact and the cohomology is finite over $Z$ by
Lemma~\ref{lem:system-colors}. The completion identifications on
the different profiles respect substitution. Indeed, moving a central
scalar through the matching correspondence proves $Z$-linearity in
each slot after projection. A multilinear operation therefore sends
a tuple with one entry in $\mi^l$ times its module into $\mi^l$ times
the output module. It is continuous, and it agrees on dense images
with the original operation. This proves compatibility with the
completed substitutions, including arity zero. Thus the strict
cohomology target of
Lemma~\ref{lem:local-system-formal} is
$\widehat{\mathscr B}_{{\rm s},\mi}\otimes P$. Take the formality
zigzag to induce the identity on cohomology. Its required restriction
is Lemma~\ref{lem:fixed-scalar}. All hypotheses of
Theorem~\ref{thm:tree-descent} now hold at every maximal ideal of
$Z$. That theorem gives the last equivalence in
\eqref{eq:operad-comparison}.
\end{proof}

\begin{theorem}\label{thm:formality}
For each pure label $\xi$ the spectral endomorphism algebra
$\REnd(U_{X_{\rm s}})$ is formal as an associative $P$-algebra.
\end{theorem}

\begin{proof}
Let $B=B_{X_{\rm s}}$ and $U'=U_{X_{\rm s}}$. By
Corollary~\ref{cor:words} this is a compact object with endomorphism
cohomology $B\otimes P$, where $B$ is finite over the central ring $Z$.
For each maximal ideal $\mi$ use the algebra map
\[
 \REnd(U')\longrightarrow \REnd(\Gamma_\mi U')
\]
induced by the torsion projection. Its cohomology is the completion
homomorphism by Lemma~\ref{lem:torsion-end}. By
Lemmas~\ref{lem:semisimple} and~\ref{lem:untwist} we may calculate the
target in the finite direct sum of the periodic categories of the
symmetric flag quotients at the semisimple odd classes. All summands
of $\Gamma_\mi U'$ there are given by Lemma~\ref{lem:word-ic}. Therefore
Lemma~\ref{lem:purity} gives formality of their joint ordinary mapping
algebra, and Lemma~\ref{lem:prodperiod} gives $P$-linear formality of
the target itself. An empty fiber gives the zero algebra and needs no
choice. Proposition~\ref{prop:formal-descent} now gives formality before
completion.
\end{proof}

\section{Hecke-compatible duality in families}\label{sec:assembly}

Let $\Gamma=\operatorname{Gal}(\C/\R)$. In the topological fixed stack of
$N_H\backslash H/N_H$ we use conjugation for the quasi-split form and
interchange of the two enhanced flags. Equivalently we use the presentation
by a pair of points of $H/N_H$ modulo diagonal $H$. On the spectral side
$\Lcal_\eta$ denotes the parameter stack with the geometric square and
boundary rotation of Section~\ref{sec:real}. Thus
$\Lcal_\eta=[G\tau/G]\dprod_{[G/G]}[B/B]$.

Let $\Hcal$ be the finite universal monodromic Hecke category of $H$.
Its unit has endomorphism ring $R=\OO(T)$, and the scalar action on each
$\Acal_\xi$ is right monodromy. On the other side the kernel stack is
$\mathfrak Z=[B/B]\dprod_{[G/G]}[B/B]$, with the common boundary rotation.
Write $p:\Lcal_\eta\to T$ for the marked square. Let $P=\C[u,u^{-1}]$ with
$|u|=2$. We use the large categories generated by the compact objects
specified in Section~\ref{sec:real}.

\begin{theorem}\label{thm:final}
Let $H_0$ be a connected quasi-split reductive group over $\R$, with
complexification $H$ and complex dual $G$ in the geometric extension.
There are a $P$-linear monoidal equivalence
$\Phi_G:\Hcal_\per\xrightarrow{\sim}\Tcal(\mathfrak Z)$ and an equivalence
of its module categories
\begin{equation}\label{eq:final}
 F:\Shv_{\Ncal}\bigl((N_H\backslash H/N_H)^\Gamma\bigr)_\per
     \xrightarrow{\ \sim\ }
 \Tcal(\Lcal_\eta).
\end{equation}
For $K\in\Hcal_\per$ and $M$ in the source of $F$ there are coherent
equivalences
\begin{equation}\label{eq:coherent-action}
             F(K\star M)\simeq \Phi_G(K)\star F(M)
\end{equation}
respecting the unit, iterated convolution and adjunctions.
The equivalence $F$ is $R\otimes P$-linear for right monodromy
and the action through $p$. The functor $\Phi_G$ sends $\Xi_s$ to
$C_s$ and induces the comparison of Theorem~\ref{thm:even-kernels}
on degree-zero maps of words. The summand of \eqref{eq:final}
indexed by $\xi\in H^1(\R,H_0)$ corresponds to the localizing
subcategory generated by the finite Hecke translates of $k_*q^*e_\xi$.
The regular object of the closed orbit maps to $k_*q^*e_\xi$ with
the marking of its coefficient ring.
\end{theorem}

\begin{proof}
A descent datum for the pair of enhanced flags is a real structure on
the underlying $H$-torsor together with a first enhanced flag. The
second flag is the conjugate of the first for that structure. More
explicitly, on choosing a frame the real structure is represented by
$z\in H$ with $z\bar z=1$. It sends a flag $x$ to $z\bar x$ and sends
the latter back to $x$. A change of frame by $h$ takes $z$ to
$hz\bar h^{-1}$ and $x$ to $hx$. The residual group in the frame $z$
is $H_\xi(\R)$ for $\xi=[z]$. These are open and closed pieces of the
cocycle stack, as follows also from the tangent calculation with the
real involution $\Ad(z)\circ\overline{(\ )}$. Local constancy in the
Cartan fibers is exactly the weak monodromy condition on the remaining
flag. This gives the decomposition of the left side as
$\bigoplus_\xi(\Acal_\xi)_\per$, including repeated isomorphism types
of real groups whenever the torsors differ.

Apply Theorem~\ref{thm:simultaneous} to the colors of
Lemma~\ref{lem:system-colors}. They are compact, and all their
products are retracts of finite sums of colors. The reconstruction
following \eqref{eq:multi} gives the monoidal functor $\Phi_G$ on
kernels and the functor $F$ on the module objects. Here is the
construction of the comparison map on products. For colors $K,M$
the chain of identifications in the variable $N$ is
\[
 \RHom(\Phi_G(K)\star F(M),F(N))
   \simeq \RHom(K\star M,N)
   \simeq \RHom(F(K\star M),F(N)).
\]
The first uses the two-input profile, the second the unary comparison
on the representing retract. Yoneda, followed by inversion if needed,
gives \eqref{eq:coherent-action}. For several inputs the same formula
with the corresponding profile gives the comparison with the product
of all the images. Every grouping gives that comparison by substitution
of the representing identities. The maps of systems in
\eqref{eq:operad-comparison} supply the homotopies for these statements
on every tree. In particular the two composites for $K,L,M$ agree
under the associators, and the empty product gives the unit constraint.
The evaluation and coevaluation of a dual pair correspond, since the
comparison carries their compositions and the triangular identities to
those of the images. This gives the adjunctions for the self-adjoint
averages and for the mutually inverse standard and costandard kernels.

For each list the unary equivalence extends to an equivalence of
presentable categories. Explicitly, take the sum $U$ of the colors of
one type. The functor $\RHom(U,-)$ to right modules over $\REnd(U)$
has left adjoint $-\otimes_{\REnd(U)} U$. The unit and counit are
equivalences on the free module and on $U$, respectively. Both
functors preserve colimits by compactness, so generation proves the
claim. Applying the multilinear extensions of the same comparison
in every slot gives \eqref{eq:coherent-action} for arbitrary objects.
In particular the monoidal comparison sends the simple averages to
the specified kernels, and the empty-word idempotent in each module
list gives the claimed seed, with its endomorphism ring by
Lemma~\ref{lem:system-colors}. Theorem~\ref{thm:input} identifies
the resulting orthogonal summands.

Finally restrict the comparison to the color $\one$ in all kernel
slots. Theorem~\ref{thm:simultaneous} fixes the specified system
$\mathscr S(R\otimes P)$, so after stable extension it identifies
the two monoidal functors from $\Perf(R\otimes P)$ and their actions.
By Lemma~\ref{lem:fixed-scalar} these are precisely monodromy and
the marked square. This gives $R\otimes P$-linearity, including its
coherences, and completes the proof.
\end{proof}

The monoidal and module functors in this theorem are chosen together.
Theorem~\ref{thm:even-kernels} determines the objects and degree-zero
maps used to construct them. We need no uniqueness assertion for
periodic monoidal lifts of those maps. Also, the two $R$-actions on a
general kernel need not coincide. The invariant ring $Z$ can be moved
through a convolution, whereas a choice of the marked boundary is
part of the assertion about $R$.

\section{Derived specialization and geometric fibers}\label{sec:specialization}

\subsection{The comparison functor}

Consider two ways to impose a value of the marked square. We can
extend scalars on the category of the family. We can also impose
the equation on the stack before taking circle invariants. Pullback
gives a functor from the first category to the second. Even for a
torus its image can be proper.

Let $p:V=\Lcal_\eta\to T$ be the marked square. For a commutative
derived $R$-algebra $S$ and a presentable $R\otimes P$-linear category
$\mathcal C$, let
\[
 \mathcal C_S=\mathcal C\otimes_{\Mod(R\otimes P)}\Mod(S\otimes P).
\]
Equivalently one takes $S$-module objects in $\mathcal C$. The generator
of the period has the same image in both factors. The geometric fiber
product is $V_S=V\dprod_T\Spec S$. We give $\Spec S$ the trivial circle
action. Write $j:V_S\to V$ for the projection.

\begin{lemma}\label{lem:finite-change}
Suppose $S$ is an ordinary commutative $R$-algebra finite as an $R$-module.
Pullback induces a fully faithful $S\otimes P$-linear functor
\begin{equation}\label{eq:geo-change}
 J_S:\Tcal(V)_S\longrightarrow\Tcal(V_S).
\end{equation}
Its image is the localizing subcategory generated by the pullbacks of
compact objects of $\Tcal(V)$. The right orthogonal to this image is
$\ker(j_*:\Tcal(V_S)\to\Tcal(V))$.
\end{lemma}
\begin{proof}
The ring $R$ is regular of finite global dimension, so $S$ has a bounded
resolution by finite projective $R$-modules. Its pullback resolves the
algebra of the derived fiber product on $V$. In particular $j^*$ and
$j_*$ preserve bounded coherence, the latter by finiteness. Their
adjunction is equivariant. It persists after inverting $u$ on the
mapping complexes and extending to ind-objects. On the resulting
categories the projection formula reads
\begin{equation}\label{eq:restriction-induction}
 j_*j^*D\simeq S\dten_R D .
\end{equation}
Indeed this is extension and restriction of scalars for the pulled-back
algebra, including its multiplication. The finite resolution makes the
right side a finite construction before ind-completion.

The $S$-action on the pullback gives \eqref{eq:geo-change} by extension of
scalars. For compact objects $C,D$ of $\Tcal(V)$ we have
\[
 \RHom_{\Tcal(V_S)}(j^*C,j^*D)
  \simeq \RHom_{\Tcal(V)}(C,S\dten_R D)
  \simeq \RHom_{\Tcal(V)_S}(S\dten_R C,S\dten_R D).
\]
The first equivalence uses \eqref{eq:restriction-induction} and the second
is free-module adjunction. The inverse composite is the map induced by
$J_S$, since its adjoint is the unit $D\to j_*j^*D$. The free modules on
compact generators are compact generators after base change, as restriction
of scalars is conservative and preserves sums. Their images are compact by
the adjunction for $j$, since the ind-extension of $j_*$ preserves sums.
Thus the calculation extends first in the target by colimits and then in
the source by sending colimits to limits. It gives full faithfulness and
the description of the image. For any $E$ in the target the complexes
$\RHom(j^*C,E)=\RHom(C,j_*E)$ vanish for all compact $C$ precisely when
$j_*E=0$.
\end{proof}

For a closed point $t\in T$ let $\mathfrak n_t$ be its maximal ideal and
let $S_n=R/\mathfrak n_t^n$ for $n\geq1$. We define the category
on the formal neighborhood of $t$ by
\begin{equation}\label{eq:formal-tower}
 \widehat{\mathcal C}_t=\lim_{n\geq1}\mathcal C_{S_n},
 \qquad E_n\simeq S_n\dten_{S_{n+1}} E_{n+1}.
\end{equation}
The transition maps in this formula are derived. The category
$\mathcal C_{\widehat R_t}$ defined by extension of scalars to the completed
ring is also useful. We keep these two constructions separate.

\begin{theorem}\label{thm:base-change}
For $H_0,H,G$ and $p$ as in Theorem~\ref{thm:final}, let
$\mathcal A=\bigoplus_{\xi\in\Theta}(\Acal_\xi)_\per$ and
$\mathcal C=\Tcal(\Lcal_\eta)$. For every commutative derived
$R$-algebra $S$ there is an equivalence
\[
                   F_S:\mathcal A_S\xrightarrow{\ \sim\ }\mathcal C_S
\]
compatible with further derived extension of scalars. For a closed
point $t$ it induces equivalences
\[
 \mathcal A_{\C_t}\simeq\mathcal C_{\C_t},\qquad
 \widehat{\mathcal A}_t\simeq\widehat{\mathcal C}_t,\qquad
 \mathcal A_{\widehat R_t}\simeq\mathcal C_{\widehat R_t}.
\]
At every finite level $S_n$, including the residue field, the spectral
category identifies with the full localizing subcategory of
$\Tcal(V_{S_n})$ generated by $j_n^*(\Xi_{\mathbf w}X_{\rm s})$ for
the chosen words and all pure labels. Here $j_n:V_{S_n}\to V$ is
the fiber projection. If the kernel parameter is also changed, the
family of comparisons respects the action with the input and output
marks changed separately.
\end{theorem}
\begin{proof}
The last assertion of linearity in Theorem~\ref{thm:final} permits
tensoring $F$ and its inverse with $\Mod(S\otimes P)$ over
$\Mod(R\otimes P)$. The two inverse identities remain identities
after tensoring. For $S\to S'$ the two-step tensor product equals
extension directly to $S'$ by associativity, compatibly for chains.
Take $S=\C_t$, then take $S=\widehat R_t$, and finally take the
limit of the comparisons for $S_n$ with the transition maps in
\eqref{eq:formal-tower}. This proves all three assertions. For the
description inside $\Tcal(V_{S_n})$ apply
Lemma~\ref{lem:finite-change} and the compact generation of
Corollary~\ref{cor:words}. In particular at the finite levels the
transition maps on these subcategories are defined by base change
of the family. No finite Tor assumption on $S_n$ over $S_{n+1}$
is necessary for that statement.

To make the last assertion precise, let $\mathcal R=\Mod(R\otimes P)$,
$\mathcal S_i=\Mod(S_i'\otimes P)$ for two derived $R$-algebras
$S_0',S_1'$, and let $\mathcal K$ be either kernel category. Give it
the left and right $\mathcal R$-actions of the output and input marks.
For its corresponding module category $\mathcal M$ there is an action
\[
 (\mathcal S_0\otimes_{\mathcal R}\mathcal K
             \otimes_{\mathcal R}\mathcal S_1)
 \otimes_{\mathcal S_1}(\mathcal S_1\otimes_{\mathcal R}\mathcal M)
 \longrightarrow \mathcal S_0\otimes_{\mathcal R}\mathcal M.
\]
It uses restriction of scalars $\mathcal S_1\to\mathcal R$ at the
middle mark and then the original balanced action. The comparison
intertwines these maps because it preserves the two unit actions
and \eqref{eq:coherent-action}. This formula retains the middle
derived tensor product even when the two marks are the same point.
\end{proof}

\subsection{Which objects on a geometric fiber come from the family?}

We give a test on the geometric category itself. It does not
require a choice of generators of the real category. Throughout
this subsection all the fiber products of stacks are derived,
including the self-intersection of a fiber.

First let $S$ be finite as in Lemma~\ref{lem:finite-change}.
For $E\in\Tcal(V_S)$ let
\[
 N_S(E)=\cone(j^*j_*E\longrightarrow E),\qquad
           \partial_E:E\longrightarrow N_S(E)
\]
using the counit. Write $\partial_E^{(m)}$ for the composite
of the $m$ successive maps $\partial_{N_S^i(E)}$, starting
with $i=0$. This notation does not require a multiplication
on $N_S$.

\begin{proposition}\label{prop:fiber-test}
An object $E$ of $\Tcal(V_S)$ belongs to the image of $J_S$
if and only if
\[
 \colim\big(E\xrightarrow{\partial_E}N_S(E)
             \xrightarrow{\partial_{N_S(E)}}N_S^2(E)\to\cdots\big)=0 .
\]
For compact $E$ this is equivalent to $\partial_E^{(m)}=0$ for
some $m\ge1$.
\end{proposition}
\begin{proof}
The functor defined by the colimit is exact and preserves sums.
For $E=j^*D$ the counit admits the section given by applying
$j^*$ to the unit at $D$. Thus $\partial_E=0$. More explicitly
$N_S(E)$ is a retract of $(j^*j_* E)[1]$ in this case, so the
same argument shows by induction that every transition is zero.
The colimit vanishes on the image by Lemma~\ref{lem:finite-change}.

Conversely the fiber of $\partial_{N_S^i(E)}$ is $j^*j_*N_S^i(E)$.
Consequently the fiber of every $\partial_E^{(m)}$ belongs to
the image, by the triangle of fibers of a composite. If the
colimit vanishes, the colimit of these fibers is $E$, since
filtered colimits are exact. This proves the converse. If $E$
is compact and the colimit vanishes, its identity becomes zero
at a finite stage of the direct limit of the degree-zero maps
out of $E$. Conversely when $\partial_E^{(m)}=0$, the object
$E$ is a retract of its fiber, so belongs to the image.
\end{proof}

For a complete intersection the test has an explicit form in
terms of commuting operators. We give the construction to make
clear that it uses the circle action on the derived fiber. For
the corresponding cohomology operators on modules see
\cite[\S\S2.1--2.5]{ILLP22}.

Let $f_1,\ldots,f_b$ be a regular sequence in $R$ and suppose the
quotient $S$ is finite over $\C$. For example, in coordinates $x_i$
from a basis of torus characters, $f_i=x_i-t_i$ gives a point. Taking
$f_i=(x_i-t_i)^{a_i}$ with $a_i\geq1$ gives a thickening of the same
point. Let $Y=V_S$.
View $Y$ as the zero fiber over $\bA^b$ of the composite of $p$
with $(f_1,\ldots,f_b)$. For one coordinate let
$B_i=\C\dten_{\C[z_i]}\C$, with $z_i$ the coordinate on
the corresponding affine line and both maps evaluation at zero.
Let $B_*=\bigotimes_i B_i$. Each $B_i$ is an exterior algebra
on a generator $\epsilon_i$ in degree $-1$, by the two-term
Koszul resolution. With both actions retained, we have
\begin{equation}\label{eq:operator-triangle}
 \C[1]\xrightarrow{\epsilon_i} B_i\longrightarrow\C
                   \xrightarrow{\chi_i}\C[2]
\end{equation}
in $B_i$-modules. Extend these three terms by the augmentation
module at every other coordinate. We explain how the last arrow
acts on $\Tcal(Y)$.

\begin{lemma}\label{lem:fiber-operators}
The $\chi_i$ induce natural maps of the identity to its shift
by two on $\Tcal(Y)$. The operators $d_i=u^{-1}\chi_i$ commute.
Writing $K_i(E)=\fib(d_i:E\to E)$, one has
\[
             K_1\cdots K_b(E)\simeq j^*j_*E .
\]
At a reduced point the operators are the values on a basis of
a canonical linear map from $T_tT$ to the natural endomorphisms
of the identity.
\end{lemma}
\begin{proof}
The two trivializations of the zero value give a map
$q:Y\times_V Y\to\Spec B_*=0\times_{\bA^b}0$. For a bounded
finite-dimensional $B_*$-module complex $D$, use the operation
\[
 E\longmapsto
   p_{1*}(q^*D\otimes p_2^* E),\qquad p_i:Y\times_VY\to Y .
\]
The maps and the kernels are equivariant since the map to the
base is equivariant with trivial action on the base. In the
presentation using the second projection the self-intersection
is $Y\times\Spec B_*$, by base change. Thus for bounded coherent
$E$ the tensor in this formula is bounded coherent. Over the second
projection it is just $E\otimes_\C D$. The projection $p_1$
is finite. The operation therefore passes to compactly
renormalized invariants, inversion of $u$ and ind-completion.
The augmentation module acts by the diagonal identity, and
$B_*$ itself acts by $p_{1*}p_2^*=j^*j_*$ by derived base
change.

On $Y\times_VY\times_VY$ the outer trivializations differ by
the composite of the two changes. The corresponding coproduct
of the Koszul algebra takes each $\epsilon_i$ to
$\epsilon_i\otimes1+1\otimes\epsilon_i$. For example in a
resolution with three null-homotopies the difference of the
first and third is the sum of the two successive differences.
Hence composition of operations uses the tensor product over
$\C$ with this diagonal action, by the projection formula on
the triple. This calculation holds on longer chains by addition
of successive differences. In particular the endomorphisms of
the unit in even degrees commute. The fiber in
\eqref{eq:operator-triangle} of its last arrow is $B_i$.
After multiplying the arrow by $u^{-1}$ the fiber is unchanged
up to the given periodic identification. The tensor of these
$b$ kernels, each extended by the augmentation in the other
variables, is $B_*$ with its regular action. This proves the
formula.

For a point, independently of the chosen coordinate map to
$\bA^b$, the algebra is $\C_t\dten_R\C_t$ by the Koszul
resolution of $\C_t$. Its cohomology in degree $-1$ is
$\mathfrak n_t/\mathfrak n_t^2$. Truncation in degrees
$[-1,0]$ gives a triangle of modules over the self-intersection
algebra
\[
 (\mathfrak n_t/\mathfrak n_t^2)[1]\longrightarrow
 \tau_{\geq-1}(\C_t\dten_R\C_t)\longrightarrow
 \C_t\xrightarrow{\partial}(\mathfrak n_t/\mathfrak n_t^2)[2].
\]
Projecting the first term onto the $i$th coordinate corresponds
to killing the other exterior generators in the middle term.
The resulting triangle is \eqref{eq:operator-triangle}. Pairing
$\partial$ with a tangent vector and dividing by $u$ therefore
gives exactly the indicated linear combination of the $d_i$.
This construction is independent of the chosen basis.
\end{proof}

\begin{theorem}\label{thm:fiber-support}
Let $S=R/(f_1,\ldots,f_b)$ be finite and given by a regular
sequence as above. For the categories and equivalence of
Theorem~\ref{thm:base-change} one has
\begin{equation}\label{eq:fiber-support}
 \mathcal A_S\simeq\mathcal C_S
   \xrightarrow[\ J_S\ ]{\ \sim\ }
   \{E\in\Tcal(V_S): E[d_i^{-1}]=0\ \text{for every }i\}.
\end{equation}
Here $E[d_i^{-1}]$ is the telescope of $d_i$ on $E$.
Equivalently every element of $H^\bullet\RHom(D,E)$ for every
compact $D$ is annihilated by some power of the ideal of the
operators. For $S=\C_t$ this is support at the origin of
$T_t^*T$. The description also computes the formal comparison
by using the cofinal sequence $f_i=(x_i-t_i)^n$.
\end{theorem}
\begin{proof}
For a natural endomorphism $d$ of the identity, inverting $d$
by its telescope is exact, preserves colimits, and kills the
fiber of $d$ on any object. It follows from
Lemma~\ref{lem:fiber-operators} that $j^*j_*E$ is killed after
inverting any $d_i$, since the corresponding factor can be
taken last. Each $j^*D$ is a retract of $j^*j_*j^*D$ by the
triangle identity. This proves the inclusion of the image in
the right side of \eqref{eq:fiber-support}.

On that right side each $K_i$ is conservative. Indeed if its
value vanishes then $d_i$ acts invertibly and the object is
already its zero telescope. Each $K_i$ preserves this subcategory
by exactness of the telescopes and naturality of the operators.
Thus $j^*j_*$ is conservative there. For an object $E$ of this
subcategory let $E'$ be the cone of the counit $J_S J_S^R E\to E$,
where $J_S^R$ is the right adjoint. This cone is still in the
subcategory and is right orthogonal to the image by full
faithfulness. Hence $j_*E'=0$ by Lemma~\ref{lem:finite-change}.
Conservativity gives $E'=0$, proving equality.

Maps out of compact objects commute with the telescopes. Such
maps detect zero and there are only finitely many commuting
operators. If powers $d_i^{m_i}$ kill a given class, the power
$1+\sum_i(m_i-1)$ of their ideal kills it, since each monomial
of that degree is divisible by some $d_i^{m_i}$. In particular for
a reduced point the condition for one basis implies the condition
for every tangent vector. The resulting polynomial algebra is
$\operatorname{Sym}(T_tT)=\OO(T_t^*T)$ and the ideal is the maximal
ideal of its origin. For the formal comparison, when $b>0$ use
\[
 \mathfrak n_t^{\,b(n-1)+1}
    \subset ((x_1-t_1)^n,\ldots,(x_b-t_b)^n)
    \subset \mathfrak n_t^n .
\]
The two systems are cofinal for the derived transitions of
\eqref{eq:formal-tower}. For $b=0$ the fiber operation and the
empty product of the $K_i$ are the identity.
\end{proof}

\subsection{When does specialization give the entire geometric category?}

A point of the derived fiber remembers more than the value of the marked
square. It still carries the Cartan torsor of the flag. To see its effect,
let $N$ be the unipotent radical of $B$ and let
\[
  c:V\longrightarrow [B/B]\longrightarrow [T/T]=T\times BT
\]
be induced by $B\to B/N=T$. On the right the turn at $h$ is $h$.
Projection on the first factor recovers $p$. For $t\in T$ let
$\Lambda_t=\{\lambda\in X^*(T):\lambda(t)=1\}$. On $\{t\}\times BT$
the line of character $\lambda$ admits circle equivariance precisely
for $\lambda\in\Lambda_t$, since its turn is $\lambda(t)$. Let
$L_\lambda$ be its pullback to $V_t$ with this equivariance. We use
additive notation for the characters, so that tensoring by
$L_{-\lambda}$ inverts tensoring by $L_\lambda$.

\begin{lemma}\label{lem:character-kill}
Let $j_t:V_t\to V$ be the projection. For every $D\in\Tcal(V)$ and
every nonzero $\lambda\in\Lambda_t$ one has
\[
              j_{t*}(L_\lambda\otimes j_t^*D)=0 .
\]
\end{lemma}
\begin{proof}
Let $i_t:\{t\}\times BT\to T\times BT$ and let $Q$ be the direct
image under $i_t$ of the line of weight $\lambda$. In this weight
the turn on $T$ is the function $\lambda(h)$. By
Lemma~\ref{lem:turn} the algebra computing the circle invariants is
\[
                \big(R[\varepsilon],\ d\varepsilon=1-\lambda\big),
                  \qquad |\varepsilon|=-1 .
\]
Since $\lambda\ne0$, the equation is a nonzero divisor and cuts out
a smooth, possibly disconnected kernel in $T$. Indeed after translation
to the identity its differential is the nonzero linear form
$-d\lambda$. The algebra is therefore quasi-isomorphic to the regular
ring $R/(1-\lambda)$. Every bounded coherent module is perfect over
this ring. Its free generator has no self-map in degree two, so
inverting $u$ kills this weight, in particular $Q$.

The underlying complex of $Q$ is perfect on $T\times BT$. Pulling
back equivariant perfect complexes by $c$ and tensoring with a
bounded coherent complex defines an operation on the small invariants.
It commutes with $u$, hence factors through inversion of $u$.
In the derived Cartesian square for $c$ and $i_t$, base change and
the projection formula identify the operation of $Q$ with
$j_{t*}(L_\lambda\otimes j_t^*(-))$. It is zero by the preceding
calculation. Extension by colimits gives the assertion for all $D$.
\end{proof}

\begin{lemma}\label{lem:nonempty-mark}
The stack $V_t$ is nonempty if and only if $s^2=t$ for some
$s\in G\tau$. In this case $\Tcal(V)_{\C_t}$ is nonzero.
\end{lemma}
\begin{proof}
Conjugate the flag of a geometric point to $B$. The semisimple part
of its square belongs to $B$ and projects to $t$. A maximal torus
of $B$ containing this semisimple part is conjugate to $T$ by $N$.
Conjugating the odd semisimple part by the same element gives the
required $s$. Conversely $(s,B)$ defines a point of $V_t$.

Choose a position $z$ met by this point. By Lemma~\ref{lem:intrinsic}
the mark on $S_z$ factors through
\[
           Y_\epsilon\longrightarrow T,\qquad
                       [h]\longmapsto h\epsilon(h).
\]
Indeed the projection of $(h a_z)^2$ is this norm and the unipotent
factor projects to $1$. In particular the map takes some $y$ to $t$.
By Lemma~\ref{lem:minor} choose the object $D$ on the reduced closure
whose restriction is the trivial line, pushed to $V$. In the quotient
for this position, Proposition~\ref{prop:positions} identifies
$\C_t\dten_R D$ with
\[
             \big(\C_t\dten_R\OO(Y_\epsilon)\big)\otimes P
\]
in the trivial factor. The quotient functor commutes with this finite
Koszul complex of functions of the mark. The ordinary tensor product
has a quotient $\C$ by evaluation at $y$, so the displayed complex
is nonzero. Thus $j_{t*}j_t^*D\ne0$ by
\eqref{eq:restriction-induction}, which proves the assertion.
\end{proof}

\begin{theorem}\label{thm:whole-fiber}
Let $H_0$ be connected, reductive and quasi-split over $\R$, and
suppose $s^2=t$ has a solution in $G\tau$. For $\lambda\in\Lambda_t$
the functors
\[
      J_{t,\lambda}:\Tcal(V)_{\C_t}\longrightarrow\Tcal(V_t),
      \qquad E\longmapsto L_\lambda\otimes J_{\C_t}(E)
\]
are fully faithful, with nonzero, pairwise orthogonal images.
Moreover $J_{\C_t}$ is an equivalence if and only if the cyclic
subgroup generated by $t$ is Zariski dense in $T$. If there is
no solution, both categories vanish.
\end{theorem}
\begin{proof}
Full faithfulness follows from Lemma~\ref{lem:finite-change} and
invertibility of $L_\lambda$. Lemma~\ref{lem:nonempty-mark} gives
nonvanishing. For $\lambda\ne\mu$ and $C,D\in\Tcal(V)$ one has
\[
 \RHom(L_\lambda\otimes j_t^*C,L_\mu\otimes j_t^*D)
    \simeq
 \RHom\big(C,j_{t*}(L_{\mu-\lambda}\otimes j_t^*D)\big)=0
\]
by Lemma~\ref{lem:character-kill}. The free modules on compact
generators suffice in both variables because their images are compact.
The character group of $T/\overline{\langle t\rangle}$ is
$\Lambda_t$. A proper closure therefore gives a nonzero character,
and the image of its twist is orthogonal to the image of $J_{\C_t}$.
In fact all integral multiples give distinct copies.

Now suppose the closure is $T$. Then $Z_G(t)=T$. Every square of
mark $t$ is conjugate to $t$, because after conjugating its semisimple
part to $t$ the commuting unipotent part belongs to $T$. An odd square
root $s$ is semisimple and centralizes the dense cyclic group, hence
all of $T$. Thus $Z_G(s)=T$. There is just one flag fixed by $t$
with mark $t$. Indeed if the flag is $gB$, one can multiply $g$ on
the right by an element of $B$ to arrange $g^{-1}tg=t$, and then
$g\in T$. There are finitely many odd classes by
Lemma~\ref{lem:semisimple}.

For each of these classes Lemma~\ref{lem:slice} now gives the formal
loop space of $BT$. In coordinates it is
$\widehat T_1\times BT$, with mark $w\mapsto tw$. Here $w$ is
the square of the slice coordinate in that lemma. Translation identifies
$\widehat T_1$ with $\widehat T_t$, so the derived fiber is $BT$. These
computations exhaust $V_t$, since its classical support is the
disjoint union of the closed classes just considered. The turn on
each copy is $t$. Only the trivial weight is equivariant, by density.
It generates a copy of $\Mod(P)$ by Lemma~\ref{lem:turn} at a point.
The pullback of $\OO_V$ contains each of these trivial lines as a
direct summand, proving essential surjectivity. Finally, if there is
no square root, Lemma~\ref{lem:nonempty-mark} gives $V_t=\varnothing$,
and full faithfulness gives the vanishing of the source as well.
\end{proof}

\begin{proposition}\label{prop:extra-weights}
Even for a split torus and a reduced point $t$, the functor $J_{\C_t}$
of Lemma~\ref{lem:finite-change} need not be essentially surjective.
\end{proposition}
\begin{proof}
Take $H_0=\bG_m$ split. Then $G=T=\bG_m$, $V=\bG_m\times B\bG_m$,
and $p(a)=a^2$. The full turn is the automorphism $a^2$ of the
torsor. Proposition~\ref{prop:positions} has just one position in this
case. The stabilizer torus is connected, so only its trivial character
survives in the family. The regular line generates and has endomorphism
algebra $\C[a,a^{-1}]\otimes P$, with $R$ acting through $a^2$.

At $t=1$ the square map is étale and $V_t$ is the disjoint union of
two copies of $B\bG_m$, indexed by $a=1,-1$. On each copy the closing
gauge is the identity, so rotation is trivial. Each character
$z\mapsto z^k$, $k\in\Z$, gives a line with endomorphism algebra $P$,
and maps between different characters vanish by exactness of torus
invariants. The two weight-zero lines generate the image of $J_{\C_t}$,
since the idempotents $(1\pm a)/2$ split the restricted regular line.
Every line of nonzero weight lies in its right orthogonal.
In the notation of Lemma~\ref{lem:fiber-operators} the unique operator
$d_1$ is therefore invertible on every such line, since its fiber is
$j^*j_*$ and $j_*$ kills these lines. On each weight-zero line $d_1$
is nilpotent by Theorem~\ref{thm:fiber-support} applied to its identity,
hence zero because the degree-zero endomorphisms are scalars. Thus
the extra summands occur even though the geometric fiber is smooth.
\end{proof}

\subsection{Differential operators on the marked fiber}\label{sec:marked-diff}

The orthogonal subcategories of Theorem~\ref{thm:whole-fiber} can still
miss objects. We describe the entire geometric category and identify
the image of specialization in terms of differential operators.
The additional directions come from keeping a frame of the Cartan
torsor. First we give the version of the loop comparison that we need.
The distinction between the two quotients in the next lemma is the one
in \cite[Remark~3.4.13]{Ch23}.

Let $Q$ be a smooth quasi-projective variety with commuting actions of
a reductive group $K$, possibly disconnected, and a torus $T$. Suppose
$Q\to F$ is a $T$-torsor over a smooth variety.
The $K$-action descends to $F$. Let
\[
         Y=[Q/K],\qquad X=[F/K],\qquad q:Y\longrightarrow X.
\]
We use strong $K$-equivariance throughout. Write $\Dcal_T^{\rm w}(Y)$
for weakly $T$-equivariant right $D$-modules on $Y$. More explicitly,
on the action nerve of $K$ take $D$-modules on $K^i\times Q$ with
an algebraic $T$-linearization intertwining the differential operators.
In the linearization over $T^j\times K^i\times Q$ use differential
operators relative to $T^j$. Take descent in the $K$-direction by
extraordinary inverse image. Thus the linearization does not require
the infinitesimal action of $T$ to equal the action by vector fields.

On a smooth chart $U$ of the nerve $K^\bullet\times F$ let
$q_U:Q_U\to U$ be the torsor. Equivalently the category on this chart
consists of right modules over
\[
                    \mathscr A_U=(q_{U*}\mathscr D_{Q_U})^T.
\]
Indeed $T$-equivariant quasi-coherent sheaves on $Q_U$ descend along
the torsor. In a trivialization the multiplication operators by
characters identify all the weight spaces with translates of weight
zero. The operators on this weight are $\mathscr D_U$ and the
commuting invariant vector fields $E_v$ on $T$, $v\in\mathfrak t=\Lie T$.
Conversely on a translate by a character $x$ the right action is
determined by $(m x)E_v=(mE_v)x-dx(v)m x$. This reconstructs the
module and all its maps. Here $dx$ denotes the differential at $1$.
Taking weight zero and extending back are exact and inverse, also on
complexes. The local description
$\mathscr A_U=\mathscr D_U\otimes\operatorname{Sym}(\mathfrak t)$
depends on a frame. The central elements $E_v$ do not, since a change
of frame translates the torus by a function of the base.

Let $\Tcal_0$ on a quotient of a formal loop space denote the category
defined using bounded coherent complexes supported at the constant
loops, as in Lemma~\ref{lem:untwist}. Use ordinary rotation for now.

\begin{lemma}\label{lem:weak-koszul}
There is a $P$-linear equivalence
\[
     \Tcal_0([\widehat{\mathcal L}Y/T])
             \simeq \Dcal_T^{\rm w}(Y)_\per .
\]
A change of $T$-linearization by a character is the same change on both
sides. For the map $i:[\widehat{\mathcal L}Y/T]\to\widehat{\mathcal L}X$
the pullback $i^*$ corresponds to extraordinary pullback along $q$
with its canonical weak $T$-linearization.
\end{lemma}
\begin{proof}
We give the descent argument, since taking the Tate construction
through an arbitrary limit of categories would require justification.
Write $z:Y\to\widehat{\mathcal L}Y$ for the constant section. Before
taking the torus quotient the comparison of
Theorem~\ref{thm:koszul} and Lemma~\ref{lem:untwist} takes $z_*A$,
with the constant equivariance, to the periodization of the induced
right $D$-module on $A$. Here $A\in\Coh(Y)$ and we use the
identification of ind-coherent and quasi-coherent objects on a
smooth stack in the induction convention of
\cite[Theorems~3.4.5 and~3.4.12]{Ch23}. We explain the algebraic
naturality used to keep the $T$-linearization.

Let $B_0=T^j$ be a parameter scheme. In both constructions on
$B_0\times Y$ take loops and differential operators relative to $B_0$.
For objects pulled back from $Y$, extending to this parameter scheme
extends the comparison by $\OO(B_0)$. On the loop side this follows
on the generators $z_*A$ from flat base change for their maps,
using finite resolutions in each degree and the bounded below bar
tower before inverting $u$, as in Lemma~\ref{lem:untwist}.
On the differential operator side extension to a parameter scheme
is formation of $\OO(B_0)$-module objects. This can be done before or
after descent in the $K$-direction, since a module structure on a
descent datum is a compatible system of module structures. The induced
objects under consideration are compact, by adjunction to the
continuous restriction functor to quasi-coherent complexes and
perfection of $A$.

Let $U_i=K^i\times Q$ and $B_j=T^j$. A map of the torus nerve
over a fixed $U_i$ has the form
\[
 F:B_m\times U_i\to B_j\times U_i,\qquad
 (b,y)\longmapsto(\varphi(b),g(b)y).
\]
In the convention of composing arrows in chronological order the
first face drops $t_1$ and translates by $g=t_1$. The interior
faces multiply two successive elements and the last drops the last
element, all with $g=1$. A degeneracy inserts $1$. Composing two
maps multiplies the translating elements after pulling the second
one back along the first base map.

Use $C_{j,i},R_{j,i},\mathscr P_{j,i}$ for the relative mixed algebra,
Rees algebra and right resolution of Lemma~\ref{lem:right-resolution}.
They are pulled back from $U_i$ with scalars extended by $\OO(B_j)$.
Write $F^\natural$ for derived extension of scalars along $\varphi$,
followed by pullback along the isomorphism
$(b,y)\mapsto(b,g(b)y)$ over $B_m$. In particular there is no
extraordinary shift from the parameter scheme. The mixed commutator
with a form $\alpha$ is $d_{/B_j}\alpha$. Let $C(F)$ be pullback on
relative forms fixing $\delta$, and $R(F)$ the change of variables on
operators fixing $t$. The latter pulls functions back and transports
vector fields by the inverse relative differential.

In each Rees weight the induced map $\rho_F$ on the resolution is
given by the following evaluation square, with $D$ a relative operator
and $\psi$ left linear over functions:
\[
\begin{CD}
 F^\natural R_{j,i,l} @>{F^\natural\psi}>> F^\natural C_{j,i}\\
 @V{R(F)}V{\sim}V @VV{C(F)}V\\
 R_{m,i,l} @>{\rho_F(\psi)}>> C_{m,i}.
\end{CD}
\]
Here the index $l$ restricts the argument of $\psi$ to Rees weight $l$.
Equivalently $\rho_F(\psi)(D)=C(F)\big((F^\natural\psi)(R(F)^{-1}D)\big)$.
The term $-\delta\psi(tD)$ is unchanged by transport. In the remaining
term of the differential the change on the relative forms cancels
the change on the vector fields because $\psi$ is left linear and
$d_{/B_m}g(b)=0$. Moreover $\rho_F L_s=L_{R(F)s}\rho_F$ by right
multiplication in the argument. This proves compatibility with the
algebra of endomorphisms, including its period. Each left dual is of
a finite locally free module, and the resolution before translation
is extended from $\C$ in the parameter variable. Its contraction in
the proof of Lemma~\ref{lem:right-resolution} is linear over that
variable. Thus the calculation also holds for the nonflat
degeneracies. Composition of the evaluation squares gives
$\rho_{F\circ F'}=\rho_{F'}\circ(F')^\natural\rho_F$ and
$\rho_{\id}=\id$. Precomposing with multiplication of operators
shows that the product maps $\Delta$ commute with these changes.

To compare the two descent directions, let $a:U_k\to U_i$ be a map
of the $K$-nerve. It commutes with $T$ by the commuting actions on
$Q$. Write $F_i,F_k$ for the same torus map on the two terms.
With $\kappa_{j,i}$ the relative comparison, the square on an object
$M$ over $B_j\times U_i$ is
\[
\begin{CD}
 F_k^\natural\kappa_{j,k}(a^!M)
   @>{F_k^\natural c_a}>> F_k^\natural a^!\kappa_{j,i}(M)\\
 @V{\rho_{F_k}}VV @VV{a^!\rho_{F_i}}V\\
 \kappa_{m,k}(a^!F_i^\natural M)
    @>{c_a}>> a^!\kappa_{m,i}(F_i^\natural M).
\end{CD}
\]
We use $\rho$ also for the induced comparison on objects. The
vertical maps include the base change $F_k^\natural a^!\simeq
a^!F_i^\natural$. For the scalar extension this follows by tensoring
the transfer bimodule from $a$ with the new parameter algebra.
For the translation, the square of relative differentials commutes
by differentiating $a(g(b)y)=g(b)a(y)$ at fixed $b$. The volume
ratio of $a$ is identified by the induced map of relative
determinants. In \eqref{eq:transfer-action} the chain rule
intertwines the terms $P_{Y,i}\partial_j a_i$ and the negative
Lie derivative transforms with this volume ratio. More explicitly,
when a change of frame multiplies a volume by $h$, differentiating
$hg$ contributes $-t(\partial_j h)g$ in addition to
$-th\partial_j g$. This is the derivative of the frame in the
transformed action. The inverse volume contributes the opposite
logarithmic derivative. No term differentiates the parameter $b$.
Thus the two sides of the square are the same identification of
the transfer of Lemma~\ref{lem:right-transfer}, with its relative
shift. This proves the assertion first on the tests and then
on their colimit extensions. The same identity for composites handles
all faces and degeneracies on the descent diagram of
\cite[version~3, proof of Theorem~3.4.9]{Ch23}. Forgetting the grading
and passing to the common period preserve these maps. Thus an
algebraic linearization on the loop side gives a weak linearization
on the comparison objects, compatibly with composition.

Consider first the full subcategory of the $z_*A$ for $T$-linearized
$A$. It generates the category on the left by the equivariant ideal
filtration of the constant loops in Lemma~\ref{lem:untwist}.
Between two such generators the mapping complex on the quotient is the
weight-zero part of the original mapping complex. Indeed the terms
of the descent complex are obtained by tensoring
the underlying maps with $\OO(T^j)$ by the preceding calculation.
With the action faces these form the complex computing invariants of
a rational $T$-complex. Invariants are exact and commute with sums.
Equivalently the projection onto the constant character contracts the
augmented group cochains onto invariants, by integration in the first
group variable with the invariant functional on $\OO(T)$. This
contraction also works on product totalizations. Thus on the left
one can take invariants before inverting $u$ and on the right one
can take them on maps out of the induced objects before or after
periodization. By the algebraic naturality just verified the ordinary
comparison identifies these two weight-zero parts, with composition.

The weakly linearized induced objects are compact before periodization.
Indeed maps out of an induced object to an arbitrary weakly linearized
target are computed by the same invariants. On each parameter scheme
one uses free-module adjunction for extension of scalars and compactness
of the underlying induced object.
Thus the maps commute with sums. For generation, twist the test
objects by all characters of $T$. Vanishing against these twists
gives vanishing of every weight, hence of the underlying maps. We
can take the underlying $A$ to include the pullbacks of all perfect
objects of $X$. They generate quasi-coherent complexes on $Y$, since
$q$ is affine and $X$ is a smooth quotient with affine stabilizers.
Restriction of $D$-modules to quasi-coherent complexes is conservative,
as can be checked on the smooth atlas. Induction adjunction gives
vanishing of the underlying target, and forgetting a linearization
is conservative. Free extension to $P$ preserves this generating
property. This proves the equivalence by ind-completion, as well as
the compatibility with character twists.

Finally let $r:\widehat{\mathcal L}Y\to[\widehat{\mathcal L}Y/T]$
be the torsor. Since $Y=X\times_{BT}\mathrm{pt}$, taking loops
gives a Cartesian description
\[
   [\widehat{\mathcal L}Y/T]
     =\widehat{\mathcal L}X\dprod_{\widehat T_1}\{1\},
     \qquad ir=\widehat{\mathcal L}q .
\]
Indeed the map to $\mathcal L BT=T\times BT$ records monodromy and
the torsor at the chosen point. Trivializing the second after imposing
unit monodromy gives $r$. If $b=\dim T$, then $i^!$ differs from
$i^*$ by $\det(\mathfrak t)[-b]$, by dualizing the Koszul resolution
at $1$. For the smooth torsor $r$, extraordinary inverse image
differs from ordinary pullback by $\det(\mathfrak t)^\vee[b]$.
These lines and shifts cancel, with their $T$-actions, since the
adjoint action of $T$ is trivial. Both orientations are rotation
invariant. The equations are pulled back from the monodromy and
constant translations give the vertical frame. Thus
$r^*i^*=(\widehat{\mathcal L}q)^!$. Apply
Theorem~\ref{thm:koszul} to $q$. The relative pullback calculation
above, with $q$ in place of a map of atlas terms, identifies the
linearization with that of $q^!$. This proves the last assertion.
\end{proof}

Let $U_q$ denote $q^!$ with this weak linearization, and let
$S_{\rm v}=\operatorname{Sym}(\mathfrak t)$. Write
$\C_0$ for the augmentation at zero of $S_{\rm v}$. The following
description concerns the localizing subcategory generated by the
image of $U_q$. The functor $U_q$ itself need not be fully faithful.

\begin{lemma}\label{lem:weak-zero}
The localizing subcategory of $\Dcal_T^{\rm w}(Y)_\per$ generated by
$U_q\Dcal(X)_\per$ consists exactly of the objects $M$ such that
$M[E_v^{-1}]=0$ for every $v\in\mathfrak t$.
\end{lemma}
\begin{proof}
In a frame over $U$ the smooth inverse image is the exterior product
with the dualizing $D$-module of $T$. The invariant volume form on
$T$ is killed by the right action of every $E_v$. Consequently on
taking weight zero the functor is restriction along
$\mathscr A_U\to\mathscr D_U$ killing $\mathfrak t$, up to the
smooth shift and the invariant volume line. A new frame changes a
lift of a vector field by a vertical field with coefficients on $U$.
The quotient by vertical fields is therefore canonically $\mathscr D_U$.
More precisely, these frames identify the quotient with the action
on functions pulled back from $U$. The local descriptions agree
under smooth pullback in the descent diagram. In a pulled-back frame
the transfer bimodule is the one for the base tensored with
$S_{\rm v}$, since the map is a product with the identity on $T$.

It follows both that the stated telescopes vanish on the generators
and that $\C_0\dten_{S_{\rm v}}M$, viewed again as a weak object,
is in the image of $U_q$. To see the latter assertion, reduce the
chart modules by the derived tensor product over $S_{\rm v}$. The
algebra $\mathscr A_U$ is flat over $S_{\rm v}$ by the frame
description, so reduction supplies right $\mathscr D_U$-modules.
The preceding pullback formula gives their descent, and we undo the
common shift and volume line. The calculation uses finite Koszul
complexes and remains valid after extension to $P$.

Let $v_1,\ldots,v_b$ be a basis. Replacing the $E_{v_i}$ in the
Koszul complex by positive powers gives objects in the same localizing
subcategory, by the triangles for composites in each variable.
For a single operator $e$ the colimit of the fibers of $e^n$ on $M$
is $\fib(M\to M[e^{-1}])$, using the identity on the sources
and $e$ on the targets. Apply this successively to the commuting
$E_{v_i}$. If every telescope vanishes, the iterated colimit of
the Koszul fibers is $M$. This proves the converse, including
$b=0$ with the empty Koszul complex.
\end{proof}

We apply the lemmas to the flags of a prescribed mark. Let
$M_t=Z_G(t)$ and choose one $s$ in each $M_t$-conjugacy class of
solutions of $s^2=t$ in $G\tau$. Let
\[
 \begin{aligned}
 K_s&=Z_G(s),&
 F_t&=M_t/(M_t\cap B),&
 Q_t&=M_t/(M_t\cap N),\\
 X_s&=[F_t/K_s],&
 Y_s&=[Q_t/K_s],&
 q_s&:Y_s\longrightarrow X_s .
 \end{aligned}
\]
The frame action on $Q_t$ is $(k,h)aN=kahN$ for $k\in K_s$,
$h\in T$. The element $(t,t^{-1})$ is central in $K_s\times T$
and acts trivially on $Q_t$. Let the subscript $\mathrm{triv}$
on $\Dcal_T^{\rm w}(Y_s)$ mean the trivial character of the
diagonalizable closure of this element. Concretely one combines
the $K_s$-equivariance at $t$ and the weak linearization at $t^{-1}$
and requires the resulting automorphism to be the identity.

\begin{lemma}\label{lem:framed-slice}
In computing $\Tcal(V_t)$ one can restrict to the disjoint formal
neighborhoods of the odd classes of the $s$ above. At the class of
$s$ the formal stack with its circle action is
$[\widehat{\mathcal L}Y_s/T]$ with rotation shifted by $(t,t^{-1})$.
The map to the corresponding formal loop space of $X_s$ is the
map $i$ of Lemma~\ref{lem:weak-koszul}, with shift $t$ on the target.
\end{lemma}
\begin{proof}
The proof of Lemma~\ref{lem:semisimple} works on $V_t$ itself.
Indeed all squares have semisimple part conjugate to $t$. On each
nonsemisimple stratum the equivariant map to the odd orbit survives
the derived fiber product over $T$. The unit pulled back from
that orbit is killed by Lemma~\ref{lem:central-unip}. Bounded
truncations and the ideal filtration on the classical support then
remove the stratum by Lemma~\ref{lem:localization}. These operations
apply to the derived fiber since the point of $T$ has a finite Koszul
resolution, so the new stack is still bounded and noetherian.
This leaves exactly the stated finite set of closed orbits, with
the corresponding support convention of Lemma~\ref{lem:untwist}.

A flag fixed by $t$ with mark $t$ is represented by $gB$ with
$g^{-1}tg\in B$ projecting to $t$. Conjugating in $B$ we may assume
$g^{-1}tg=t$. Thus the flags are $F_t$ and the restriction of the
Cartan torsor $G/N$ is $Q_t$. These flags form a union of components
of the smooth fixed locus, since the possible marks form a finite
Weyl orbit. In Lemma~\ref{lem:slice} the square is $tw$ with $w$
a formal loop gauge in $K_s$. Its image in the Cartan of the flag
is $t$ times the monodromy of the frame torsor for $w$. Indeed on
a frame $gN$ the first factor acts by $gN\mapsto gtN$, and the
second acts by the image of $g^{-1}wg$ modulo $N$. This is the
loop map of $X_s\to BT$ on the second factor, so the formula holds
on the derived incidence as well. Imposing the mark by derived
pullback is precisely imposing unit frame monodromy. The Cartesian
description in Lemma~\ref{lem:weak-koszul} gives the desired stack.
The additional turn $t$ acts on a frame by right translation by
$t$. To leave the frame fixed one must compensate by $t^{-1}$.
The same calculation for every power of the turn gives the stated
shift on rotation and its compatibility with $i$.
\end{proof}

\begin{theorem}\label{thm:framed-fiber}
For any $t\in T$ the geometric category admits an equivalence
\[
       \Tcal(V_t)\simeq
          \bigoplus_{s^2=t\ {\rm mod}\ M_t}
                \big(\Dcal_T^{\rm w}(Y_s)_{\mathrm{triv}}\big)_\per .
\]
Under this equivalence the image of $J_{\C_t}$ consists of the
objects killed by localization at each vertical Euler operator $E_v$.
In particular the support condition of Theorem~\ref{thm:fiber-support}
is equivalent to generalized eigenvalue zero for the vertical action
of $\mathfrak t$. Tensoring by $L_\lambda$, $\lambda\in\Lambda_t$,
changes the weak linearization by the character of the corresponding
associated line.
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:framed-slice} the extra turn at $s$ is central
and acts trivially on the presentation space $Q_t$. On a coherent
sheaf on the constant section it acts by the value of its inertia
character at $(t,t^{-1})$. The character and ideal filtrations of
Lemma~\ref{lem:untwist} therefore leave just the trivial character.
There rotation is ordinary rotation. Apply
Lemma~\ref{lem:weak-koszul}. Its comparison maps respect the central
automorphism. On $Q_t$ and the action nerve this automorphism uses the
given linearizations and acts by the identity on forms and vector fields.
In the Cartesian description of that lemma the condition on monodromy
has already been imposed as a derived fiber. The remaining choice is
a trivialization of the $BT$-coordinate at the base point, precisely
the torsor $r$. Its associated lines therefore give the indicated
changes of weak linearization.

For the assertion about the image we can use just pullbacks from
the subcategory supported at the mark $t$ in $\Tcal(V)$. Indeed
every $j_t^*D$ is a retract of $j_t^*j_{t*}j_t^*D$, and the middle
object $j_{t*}j_t^*D$ is supported there. Conversely all pullbacks
are in the image by Lemma~\ref{lem:finite-change}.

To isolate the mark, let $\mi$ be the maximal ideal of $Z=R^W$
below $t$ and let $\mathfrak n_{t'}$ be the ideal of $t'$ in $R$.
The finite map $T\to T/W$ gives
\[
 \sqrt{\mi R}=\bigcap_{t'\in Wt}\mathfrak n_{t'},\qquad
 R\otimes_Z\widehat Z_\mi\simeq
       \prod_{t'\in Wt}\widehat R_{t'}.
\]
Indeed powers of the radical and powers of $\mi R$ are cofinal,
and the distinct maximal ideals are comaximal. The same decomposition
of torsion objects follows by separating the disjoint closed supports,
first on bounded coherent generators and then under colimits. On the
slices of Lemmas~\ref{lem:semisimple}--\ref{lem:untwist} the $t$-summand
retains exactly the components with marked flag in $F_t$, by
Lemma~\ref{lem:framed-slice}. Thus on this summand the source is
computed on the formal loops of $X_s$, with the trivial character
of the closure of $t$. On each component pullback corresponds to
$U_{q_s}$ by the two preceding loop calculations.

The character projector for $(t,t^{-1})$ commutes with $U_{q_s}$
and corresponds on its source to the projector for $t$. Indeed
the compensating translation on the torsor is forgotten on $F_t$.
Consequently the projection of the localizing subcategory generated
by all $U_{q_s}$ is generated by the images of their respective
trivial summands. The Euler operators commute with the projections.
Apply Lemma~\ref{lem:weak-zero} and then
Theorem~\ref{thm:fiber-support}. This identifies the two vanishing
conditions without any choice of sign for a generator of rotation.
\end{proof}

\subsection{The possible Euler eigenvalues}

We finish the description by determining when the character twists
exhaust the geometric category. For a twisted involution $z\in W$
let $\epsilon=z\theta$, $A_z=T^\epsilon$ and
$\mathfrak a_z=\Lie A_z$. Let
\[
 \mathcal Z_t=\{z\in W:z\theta(z)=1,\ t\in A_z^\circ\}.
\]
A character of a disconnected $A_z$ will mean a character of the
whole diagonalizable group. Its differential sees only $A_z^\circ$.

\begin{lemma}\label{lem:marked-orbits}
The positions of $(F,sF)$ on the stacks $X_s$, as $s$ varies, are
precisely $\mathcal Z_t$. There are finitely many orbits. On an
orbit $O\subset F_t$ of position $z$, the stabilizer in $K_s$
maps onto $A_z$ on a frame, with connected unipotent
kernel, and the projection admits a section.
\end{lemma}
\begin{proof}
A pair $(s,F)$ is taken to a pair $(a,B)$ with $a^2=t$ by an
element of $M_t$. Move the partner flag to $ {}^z B$ by an element
of $B$, temporarily allowing the square to move in $B$. By
Lemma~\ref{lem:intrinsic} the resulting element belongs to
$J_z a_z$, with $J_z=T U_z$. We can conjugate it by $U_z$ to
$h a_z$ for $h\in T$. In fact the cyclic closure of the semisimple
odd element is diagonalizable and intersects $U_z$ trivially.
Its lift from the quotient by $U_z$ is a cocycle with values in
$U_z$. In each vector quotient of the descending central series,
the corresponding affine action fixes a point by exactness of
diagonalizable invariants. Conjugating by a lift of that point
makes the cocycle take values one step deeper, proving the claim.

The square now lies in $T$ and has retained its mark. Hence
$h\epsilon(h)=t$ and the total conjugation from the initial pair
belongs to $M_t$. Conversely every such $h a_z$ gives a pair.
The image of the norm is $A_z^\circ$ since its differential is
$1+\epsilon$ and its source is connected. Conjugation by $T$
changes $h$ by $(1-\epsilon)T$. The induced norm
$T/(1-\epsilon)T\to A_z^\circ$ is an isogeny by the two eigenspaces
of $\epsilon$ on $\mathfrak t$, proving finiteness.
An element fixing both $a$ and $B$ also fixes $aB$, hence lies in
$J_z$. In our final coordinates its stabilizer is
\[
           J_z^{\Ad(h a_z)}
             =U_z^{\Ad(h a_z)}\rtimes A_z .
\]
The fixed unipotent group is connected by the equivariant
logarithm. Projection to the Cartan is exactly the action on frames.
\end{proof}

Use the right frame action as above. For the associated line of
character $\lambda$ the change of trivialization on frames sends
a coefficient $m$ to $\lambda(h)^{-1}m$ on changing the frame
by $h$. Thus in the weak linearization we twist by $-\lambda$.
A weight-zero local section in a frame becomes $m x^{-\lambda}$
in the twisted linearization, where $x^\lambda$ is the character
function on the torus factor. The right module formula gives
\begin{equation}\label{eq:shift-euler}
       (m x^{-\lambda}) E_v
        =(mE_v+d\lambda(v)m)x^{-\lambda}.
\end{equation}
The possible lifts of a stabilizer character will enter only
through the restriction of this formula to $\mathfrak a_z$.

\begin{lemma}\label{lem:orbit-euler}
Over an orbit $O$ of position $z$ the weak category of
Theorem~\ref{thm:framed-fiber}, with the trivial-character condition,
is equivalent to
\[
 \prod_{\substack{\nu\in X^*(A_z)\\ \nu(t)=1}}
       \Mod\big(\operatorname{Sym}(\mathfrak t/\mathfrak a_z)
                  \otimes P\big).
\]
Label the factors by the inverse of the weak stabilizer character.
In the factor $\nu$ choose any extension $\lambda\in X^*(T)$ of
$\nu$. Then $E_v$ acts by $d\lambda(v)+\bar v$, where $\bar v$ is
the image of $v$ in $\mathfrak t/\mathfrak a_z$ acting by multiplication.
\end{lemma}
\begin{proof}
Choose a point and frame on the orbit and write $C$ for the
stabilizer of the point. Over $O$ the framed stack $Y_s$ is $[T/C]$,
where $C$ acts by its projection onto $A_z$. The section
$A_z\to C$ gives a map $[T/A_z]\to[T/C]$ with a retraction.
As in Lemma~\ref{lem:par-ic}, pullback by this map is an equivalence
on $D$-modules. Indeed its fiber is the connected unipotent kernel
in Lemma~\ref{lem:marked-orbits}. On a trivialization the relative
de Rham contraction proves full faithfulness and the retraction
gives essential surjectivity. This calculation commutes with the
weak $T$-linearization, since right translations commute with all
the maps and the contraction is along the unipotent factor. We
are left with $D$-modules on $T/A_z$ weakly equivariant for $T$.

Equivariant quasi-coherent sheaves on this homogeneous space are
representations of $A_z$, by taking the fiber at the identity coset.
The tangent bundle has an invariant basis from $\mathfrak t/\mathfrak a_z$.
Invariant vector fields commute. A right $D$-action therefore amounts
to their commuting endomorphisms on the corresponding coefficients.
To see this in a fixed character, extend $\nu$ to $\lambda$ on $T$,
which is possible by exactness of character groups for diagonalizable
groups. Remove the character twist. In this trivialization the module
is freely extended over the functions from the space of invariant
sections. The right Leibniz rule uniquely extends the commuting
endomorphisms from these sections to all sections, and the commutator
relations of the differential operators hold by that rule. The two
constructions are exact inverses and apply to complexes. This gives
the polynomial algebra in the assertion. For derived descent one
can also check this on the free modules in each character.
Their underlying $D$-modules are free of rank one on the torus
$T/A_z$, with linearizations differing by the extended characters.
Maps out of these compact objects are obtained by taking the
corresponding character of global sections, by the invariants
calculation of Lemma~\ref{lem:weak-koszul}. This detects all
objects since the torus is affine. Maps between the generators are
zero across distinct stabilizer weights, and in one weight the
invariant differential operators form the displayed polynomial
ring in degree zero. A representation of $A_z$
is the direct sum of its weights, with arbitrary families of weight
spaces allowed, which gives the product of categories.

In the untwisted factor the field $v$ descends to $\bar v$. Indeed
one can pull back first to $K_s\times T$ over the orbit and then
compute on the factor $T\to T/A_z$. The relative invariant volume
of the $A_z$-torsor is killed by vertical fields, and the other
factor is constant under right translations of $T$. The same holds
for the relative line of $K_s\times T\to K_s\times^C T$, since
these translations commute with $C$. This proves the formula for
$\nu=0$. Now apply \eqref{eq:shift-euler}. The compensating turn
acts by the stabilizer character at $t^{-1}$, so precisely the
weights with $\nu(t)=1$ remain. Periodizing gives the stated formula.
\end{proof}

\begin{lemma}\label{lem:vertical-restriction}
Extraordinary restrictions to the orbits in the preceding lemma
are jointly conservative, commute with $E_v$, and preserve sums.
Each has a fully faithful direct image commuting with $E_v$.
\end{lemma}
\begin{proof}
On a chart with a frame these are the operations on the base
with coefficients in $S_{\rm v}$. For an open immersion the direct
image is computed by the ordinary derived direct image of the
underlying modules, using a finite affine cover. For a smooth
closed subvariety the direct image in local normal coordinates
$y_1,\ldots,y_d$ adjoins the polynomial variables
$\partial_{y_1},\ldots,\partial_{y_d}$ to a right module on the
subvariety. Multiplication on the right by $y_i$ differentiates
in the variable $\partial_{y_i}$, since
$\partial_{y_i}y_i-y_i\partial_{y_i}=1$. Its extraordinary
restriction is computed by the Koszul cochains of the $y_i$,
with common kernel in degree zero. On the direct image these
cochains give just the constants, by polynomial de Rham
contraction. In particular the direct image is fully faithful.
Both calculations commute with sums and use the same central
operators on the two sides.

For a complex zero on the complement of the closed subvariety,
extraordinary restriction detects vanishing. Indeed multiplication
by each $y_i$ has zero telescope locally on the underlying
quasi-coherent complex. The successive Koszul fibers are then
conservative by the argument of Theorem~\ref{thm:fiber-support}.
These local calculations are compatible with smooth base change
by taking pulled-back normal coordinates and open covers. On
changing frames they are identified by the corresponding
isomorphism of the frame bundles over the base, which preserves
the vertical fields. Thus they descend, commute with the character
projection and hold after periodization. Factor an orbit inclusion
as a closed immersion followed by an open immersion. Joint
conservativity follows by removing open orbits and applying the
closed-support test at each step, using the smooth orbit as closed
subvariety in the open obtained by deleting its boundary. More
explicitly, if a nonzero complex remains, take a maximal orbit
in the closure order among those meeting the support of its
cohomology on the atlas. This support is a union of orbits by
equivariance. Remove the closures of the other orbits in the
support. On a neighborhood of the selected orbit the complex
then has closed support on that orbit and is detected there.
\end{proof}

Call $c\in\mathfrak t^*$ a simultaneous eigenvalue if there is
a nonzero object on which $E_v=c(v)\id$ for every $v$. This
definition does not require a decomposition of arbitrary modules
into generalized eigenspaces.

\begin{theorem}\label{thm:all-euler}
The simultaneous eigenvalues on the category of
Theorem~\ref{thm:framed-fiber} are precisely
\[
       \bigcup_{z\in\mathcal Z_t}
       \ \bigcup_{\lambda\in\Lambda_t}
                  \big(d\lambda+\mathfrak a_z^\perp\big)
                       \ \subset\ \mathfrak t^* .
\]
The functor induced by the twists of Theorem~\ref{thm:whole-fiber}
\[
    \bigoplus_{\lambda\in\Lambda_t}\Tcal(V)_{\C_t}
           \longrightarrow\Tcal(V_t)
\]
is fully faithful. It is an equivalence if and only if
$z\theta$ acts trivially on $T$ for every $z\in\mathcal Z_t$.
Otherwise there is a nonzero object orthogonal in both directions
to all these copies.
\end{theorem}
\begin{proof}
A nonzero eigenobject has nonzero restriction to an orbit by
Lemma~\ref{lem:vertical-restriction}. In a nonzero factor of
Lemma~\ref{lem:orbit-euler} its eigenvalue on $\mathfrak a_z$
must equal $d\lambda|_{\mathfrak a_z}$, and $\lambda(t)=1$
since $t\in A_z$. Conversely on this factor use the residue
module of the polynomial algebra at the covector $c-d\lambda$
on $\mathfrak t/\mathfrak a_z$. Its direct image from the orbit
is nonzero with eigenvalue $c$ by
Lemma~\ref{lem:vertical-restriction}. This proves both inclusions.
Full faithfulness of the displayed functor follows from pairwise
orthogonality and compactness of the images of the free compact
generators in Theorem~\ref{thm:whole-fiber}.

Suppose first that every $z\theta$ in the assertion acts trivially.
Since $\theta$ preserves positive roots, this forces $z=1$ for
every occurring position. All flags in $F_t$ are then fixed by
$s$ for every square root $s$ under consideration. Each $K_s$-orbit
is open in $F_t$. Indeed the tangent surjection from
$\Lie M_t$ to the tangent space of $F_t$ at a flag is equivariant
for $s$. Its target is fixed, so taking invariants gives a
surjection from $\Lie K_s$. The orbits are also closed since they
are all open. Thus Lemma~\ref{lem:orbit-euler} computes the whole
category as a finite sum of products over $\nu\in\Lambda_t$
with $\mathfrak t/\mathfrak a_z=0$. By
Theorem~\ref{thm:framed-fiber} the zero factors in the character
index are precisely the image of specialization. Twisting them
gives every other factor by \eqref{eq:shift-euler}, and arbitrary
objects are sums of their components. This proves essential
surjectivity, also for the empty set of positions.

Finally suppose that some $\mathfrak a_z$ is proper. Choose a
cocharacter of $T$ with differential $v\notin\mathfrak a_z$ and
$c\in\mathfrak a_z^\perp$ with $c(v)=1/2$. The first part furnishes
a nonzero object $M$ with this eigenvalue. On the $\lambda$-copy
of the specialized category $E_v-d\lambda(v)$ has zero telescope
by Theorem~\ref{thm:framed-fiber} and \eqref{eq:shift-euler}.
Here $d\lambda(v)\in\Z$. Let $a=d\lambda(v)-1/2$ and
$N=E_v-d\lambda(v)$. For any compact test object and any class
$x$ of maps from it into the $\lambda$-copy, choose $m$ with
$N^m x=0$. Then
\[
 (E_v-1/2)^{-1}x
   =a^{-1}\sum_{j=0}^{m-1}(-N/a)^j x .
\]
The value is independent of a larger choice of $m$, and multiplication
by $a+N$ on either side gives $x$. Thus $E_v-1/2$ is invertible on
this copy, since the compact objects detect isomorphisms. It vanishes
on $M$. Naturality kills maps in both directions in every degree,
as required.
\end{proof}

The two criteria can differ even for the two central markings of the
same rank-one group. Let $H_0$ be split $\mathrm{PGL}_2$, so that
$G=\mathrm{SL}_2$ and $\theta=1$. Use the coordinate $q$ on
$T=\{\operatorname{diag}(q,q^{-1})\}$ to identify the character
lattice with $\Z$ and $\mathfrak t^*$ with $\C$. For the nontrivial
reflection $w$, inversion gives $A_w=\{I,-I\}$, $A_w^\circ=\{I\}$
and $\mathfrak a_w=0$. For the identity position $A_1=T$.

At $t=I$ both positions occur by Lemma~\ref{lem:marked-orbits}. The
reflection contributes the whole line $\mathfrak t^*$, whereas twisting
the scalar specialization gives only integral generalized eigenvalues.
At $t=-I$ only the identity position occurs. The condition
$\lambda(-I)=1$ says exactly that $\lambda$ is even. The spectrum is
then $2\Z$, and the twists exhaust the category by
Theorem~\ref{thm:all-euler}. At both markings the subgroup generated by
$t$ is finite, so scalar specialization by itself is proper by
Theorem~\ref{thm:whole-fiber}.

There is also a regular example with a parameter of infinite order.
Let $H_0=\operatorname{Res}_{\C/\R}\mathrm{PGL}_2$. Then
$G=\mathrm{SL}_2\times\mathrm{SL}_2$ and $\theta$ exchanges the
factors. Use the preceding coordinates in both factors and let
$t=(a,a)$ with $a\in\C^\times$ of infinite order. The twisted
involutions are $1$ and $(w,w)$. The fixed torus for the latter is
$\{(q,q^{-1})\}$, which excludes $t$ since $a^2\ne1$. Thus
$\mathcal Z_t=\{1\}$ and $A_1=T_{\rm diag}$. Moreover
$\Lambda_t=\{(m,-m):m\in\Z\}$, since $a^{m+n}=1$ forces $m+n=0$.

One can see the entire spectrum on this slice. Regularity gives
$M_t=T$ and $F_t$ a point. Every odd square root $s$ of $t$ commutes with $t$, as does $a_1$.
Hence $s=(h_1,h_2)a_1$ with $h_1h_2=a$ in torus coordinates. Conjugation by
$(q_1,q_2)$ multiplies the two entries by $q_1/q_2$ and $q_2/q_1$,
respectively. Hence there is one orbit and $K_s=T_{\rm diag}$.
Only the trivial stabilizer character has value one at $t$.
On $T/T_{\rm diag}$ with coordinate $q=q_1/q_2$ the two Euler
fields descend to $E=q\partial_q$ and $-E$. The invariant operators
are polynomials in $E$, since translation invariance forces the
coefficients in the powers of $E$ to be constant. Thus
Lemma~\ref{lem:orbit-euler} gives the algebra $P[E]$ and simultaneous
spectrum $\{(x,-x):x\in\C\}$. Character twists of the specialized
category have generalized eigenvalues $(m,-m)$ by
\eqref{eq:shift-euler}. The residue module $P[E]/(E-1/2)$ has
eigenvalue $(1/2,-1/2)$ and is nonzero. Since $E-1/2$ acts
invertibly on every twisted copy and by zero on this module,
all maps in either direction vanish.

\end{document}